\documentclass[11pt]{article}

\usepackage[numbers]{natbib}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{placeins}
\usepackage{array}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{tabularx}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{caption}
\usepackage{algpseudocode}
\usepackage{enumitem}\usepackage[margin=1in]{geometry}

\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,hypertexnames=false}
\allowdisplaybreaks

\newcommand{\paperTitle}{An $O(n^{0.13594})$-Coloring Algorithm for 3-Colorable Graphs}
\newcommand{\paperAuthor}{Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}. This is the second version of this paper. The first version was completed on September 28, 2026. In the acknowledgement, we provide a detailed comparison between different versions.}}

\DeclareMathOperator{\tr}{tr}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R} 
\renewcommand{\d}{\mathrm{d}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{definition}

\begin{document}

\date{December 14, 2026}
\title{\paperTitle}
\author{\paperAuthor}
\maketitle

\begin{abstract}
We study polynomial-time coloring of $3$-colorable $n$-vertex graphs. Williamson and Shmoys list finding a polynomial-time $O(\log n)$-coloring algorithm for such graphs among the ten open problems in \emph{The Design of Approximation Algorithms}~\cite{ws11}. The recent $4$-to-$1$ games result of Fei, Minzer, and Wang~\cite{fmw26} implies that coloring such graphs with any fixed constant number of colors is NP-hard. Deguchi, Kawarabayashi, H. Yoneda, and M. Yoneda~\cite{dkyy26} give a randomized polynomial-time algorithm using $O(n^{0.1537})$ colors. We give a randomized polynomial-time algorithm using
$O(n^{0.13594})$ colors.

\end{abstract}

\newpage

\section{Introduction}

Given an $n$-vertex graph that is promised to be $3$-colorable, how few colors
can a polynomial-time algorithm guarantee? Very little about this question is
settled. Earlier work established NP-hardness of coloring a
$3$-colorable graph with four colors \cite{gk04} and then five colors
\cite{bbko21}, while conditional results ruled out every constant number of
colors under variants of the Unique Games Conjecture \cite{dmr09}. On
the algorithmic side no bound of the form $n^{o(1)}$ is known. The history of
the problem is therefore the history of a single exponent, and it has moved
slowly.

Wigderson's trick opened the line with $O(n^{1/2})$ colors \cite{wig83}, and
Blum improved it to $\widetilde O(n^{3/8})$ by combinatorial means
\cite{blu94}. Karger, Motwani, and Sudan then introduced the vector-coloring
relaxation together with its hyperplane rounding and obtained
$\widetilde O(n^{1/4})$ \cite{kms98}.
Blum and Karger combined the semidefinite and combinatorial approaches for
$\widetilde O(n^{3/14})$ \cite{bk97}. Arora,
Chlamt{\'a}{\v c}, and Charikar \cite{acc06}, and then Chlamt{\'a}{\v c}
\cite{chl07}, brought in the Arora--Rao--Vazirani algorithm for sparsest cut
and the sum-of-squares hierarchy, reaching $\widetilde O(n^{0.2111})$ and
$\widetilde O(n^{0.2072})$.

Progress then returned to combinatorial methods, with Kawarabayashi and Thorup
reaching $\widetilde O(n^{0.19996})$ \cite{kt17} and, together with Yoneda,
$\widetilde O(n^{0.19747})$ \cite{kty24}. Bansal, Huang, and Lee have gone
back to the semidefinite side very recently. Extending the analysis of second
neighborhoods to third neighborhoods, and supplying a new vector
$5/2$-coloring, they obtain $O(n^{0.19539})$ \cite{bhl26}. Makarychev and
Makarychev sharpen the Gaussian cover estimate and obtain
$O(n^{0.17794})$ colors \cite{mm26}. Narang and Tang obtain
$O(n^{0.17507})$ colors \cite{nt26}, and Anand obtains
$O(n^{0.17392})$ colors \cite{ana26}. Song gives an
$O(n^{0.16523})$-coloring algorithm \cite{son26}.
Deguchi, Kawarabayashi,
H. Yoneda, and M. Yoneda obtain $O(n^{0.1537})$ colors
\cite{dkyy26}.

In a recent work, Fei, Minzer, and Wang~\cite{fmw26} prove the
$4$-to-$1$ Games Conjecture with perfect completeness.
Together with the reduction of Guruswami and Sandeep~\cite{gs20}, this
implies that, for every fixed integer $k\geq3$, finding a proper
$k$-coloring of a $3$-colorable graph is NP-hard.
This establishes hardness for every constant number of colors, while
leaving a substantial gap to the polynomial-color guarantees considered here.

Williamson and Shmoys~\cite[Chapter~17, Problem~9]{ws11} include coloring
$3$-colorable graphs among the ten open problems in their book
\emph{The Design of Approximation Algorithms}.
They ask for a polynomial-time algorithm that colors every $n$-vertex
$3$-colorable graph with $O(\log n)$ colors, presenting this logarithmic bound
as an open algorithmic target.

\subsection{Our Result}

\begin{table}[!ht]
\centering
\caption{History of polynomial-time coloring bounds for $3$-colorable graphs.}
\label{tab:coloring_history}

\begin{tabular}{|l|l|l|l|}
\hline
Year & Authors & Reference & \# colors \\
\hline
1983 & Wigderson & \cite{wig83} & $O(n^{1/2})$ \\
1994 & Blum & \cite{blu94} & $\widetilde O(n^{3/8})$ \\
1994 & Karger, Motwani, and Sudan & \cite{kms98} & $\widetilde O(n^{1/4})$ \\
1997 & Blum and Karger & \cite{bk97} & $\widetilde O(n^{3/14})$ \\
2006 & Arora, Chlamt{\'a}{\v c}, and Charikar & \cite{acc06} & $\widetilde O(n^{0.2111})$ \\
2007 & Chlamt{\'a}{\v c} & \cite{chl07} & $\widetilde O(n^{0.2072})$ \\
2017 & Kawarabayashi and Thorup & \cite{kt17} & $\widetilde O(n^{0.19996})$ \\
2024 & Kawarabayashi, Thorup, and Yoneda & \cite{kty24} & $\widetilde O(n^{0.19747})$ \\
2026 & Bansal, Huang, and Lee & \cite{bhl26} & $O(n^{0.19539})$ \\
2026 & Makarychev and Makarychev & \cite{mm26} & $O(n^{0.17794})$ \\
2026 & Narang and Tang & \cite{nt26} & $O(n^{0.17507})$ \\
2026 & Anand & \cite{ana26} & $O(n^{0.17392})$ \\
2026 & Song & \cite{son26} & $O(n^{0.16523})$ \\
2026 & Deguchi, Kawarabayashi, H. Yoneda, and M. Yoneda & \cite{dkyy26} & $O(n^{0.1537})$ \\
2026 & This paper & Theorem~\ref{thm:main_informal} &
$O(n^{0.13594})$ \\
\hline
\end{tabular}
\end{table}

We state our result as follows.

\begin{theorem}[Main result, informal version of Theorem~\ref{thm:main_formal}]
\label{thm:main_informal}
A randomized polynomial-time algorithm colors every $3$-colorable
$n$-vertex graph with $O(n^{0.13594})$ colors.
\end{theorem}

{\bf Organization of this paper.}

Section~\ref{sec:upper} gives the coloring algorithm and proves the main
result by bounding the number of possible endpoints of the labeled walk.
Section~\ref{sec:joint_entropy} gives a lower bound on the information
carried by these endpoints and develops the Gaussian walk estimates.
Section~\ref{sec:list_rounding} gives the list rounding procedure and
bounds the entropy of the walk on vertices.
Section~\ref{sec:finite_comparison} proves the coefficient estimates
and completes the finite comparison.

\section{Preliminaries}

\subsection{Notation}

For a positive integer $n$ write $[n]:=\{1,\ldots,n\}$. For $x\in\R$
put $x_+:=\max\{x,0\}$. Write ${\bf1}_A$ for the indicator of an
event $A$. All logarithms are natural unless a base is specified.
We use $\widetilde O$ to suppress polylogarithmic factors.

{\bf Graphs.}
Let $G$ be an undirected graph with vertex set $V$ and edge set $E(G)$.
For $S\subseteq V$ write $G[S]$ for the subgraph induced by $S$ and put
\[
 N(S):=\{y\in V\setminus S:xy\in E(G)\text{ for some }x\in S\}.
\]
Write $N(x):=N(\{x\})$. A set $S$ is independent if $G[S]$ has no edges.

{\bf Vectors and matrices.}
For Euclidean vectors write $u\cdot v=\langle u,v\rangle$ and
$\|u\|^2=u\cdot u$. For a linear map $A$ write $A^*$ for its adjoint.
For real matrices $A,B$ of the same size the Hilbert--Schmidt inner
product is $\langle A,B\rangle:=\tr[A^*B]$. Write $I$ for the identity
and $A\succeq B$ if $A-B$ is positive semidefinite.

{\bf Prefixes.}
For a sequence $A_1,\ldots,A_m$ write $A_{<j}:=(A_1,\ldots,A_{j-1})$
and $A_{\le j}:=(A_1,\ldots,A_j)$. On the uniform partition of $[0,1]$
into $m$ intervals put $\Delta:=1/m$ and $v_j:=(j-1)\Delta$.

\subsection{Probability and information theory}

{\bf Probability.}
Write $\Pr[A]$ for the probability of an event $A$ and $\E[Z]$ for
the expectation of $Z$. An algorithm on an $n$-vertex graph succeeds
with high probability if its failure probability is at most $n^{-\Omega(1)}$.

{\bf Local color laws.}
For each vertex set $S$ of at most a prescribed size we have a law
on proper colorings of $G[S]$. These laws are consistent if their
marginals agree on intersections. We do not assume that they extend
to a law on proper colorings of the whole graph.
For fixed vertices write $\E_{\mathrm{col}}[Z]$ for the expectation
under the corresponding law. Repeated occurrences of a vertex use
the same color. For vertices sampled by a walk we first average over
the colors at the realized vertices and then over the walk. Thus
\[
 \E_{\mathrm{joint}}[Z]:=\E[\E_{\mathrm{col}}[Z]].
\]

{\bf Averaged inner products.}
For square-integrable random vectors $U,V$ the pointwise inner
product is $U\cdot V$. When averaging over the underlying law we write
\[
 \langle U,V\rangle:=\E[U\cdot V],\qquad
 \|U\|^2:=\langle U,U\rangle.
\]
For random matrices we average the Hilbert--Schmidt inner product.
The color inner product $\E_{\mathrm{col}}[U\cdot V]$ keeps the
vertices fixed.
When an array pairing includes a time average, each of the $m$
increments has weight $\Delta$.

{\bf Reversible walks.}
Let $P$ be a transition matrix on a finite set. A law $\pi$ is
stationary if $\pi P=\pi$. The walk is reversible with respect
to $\pi$ if $\pi(x)P(x,y)=\pi(y)P(y,x)$ for all
$x,y$. For vector fields $f,g$ put
\[
 (Pf)(x):=\sum_y P(x,y)f(y),\qquad
 \langle f,g\rangle_\pi:=\sum_x\pi(x)\langle f(x),g(x)\rangle.
\]
For a reversible walk, exchanging $x$ and $y$ in the sum gives
$\langle Pf,g\rangle_\pi=\langle f,Pg\rangle_\pi$.

{\bf Entropy.}
For a finite-valued random variable $Y$ with law $p$ put
$H(Y):=-\sum_y p(y)\log p(y)$, with $0\log 0:=0$.
Write $H(Y\mid Z)$ for the expected entropy of the conditional law
of $Y$ given $Z$. For finite-valued $X,Y$ we have
\[
 H(X,Y\mid Z)=H(X\mid Z)+H(Y\mid X,Z),\qquad
 H(Y\mid X,Z)\le H(Y\mid Z).
\]
For a walk $(X_i)_{i\ge0}$ at scale $E>1$, its endpoint entropy in
units of $\log E$ is $H_i:=H(X_i\mid X_0)/\log E$.

{\bf Relative entropy and mutual information.}
If $\mu$ is absolutely continuous with respect to $\nu$, write
$\mu\ll\nu$ and put
\[
 \mathcal D(\mu\|\nu):=\int \log\frac{\d\mu}{\d\nu} \d\mu.
\]
Otherwise put $\mathcal D(\mu\|\nu):=+\infty$.
Write $P_{X\mid Z}$ for the conditional law of $X$ given $Z$. Define
\[
 I(X;Y\mid Z):=\E[\mathcal D(P_{X,Y\mid Z}\|P_{X\mid Z}\otimes P_{Y\mid Z})].
\]
If $Y$ is finite-valued, then even for a Gaussian input $X$ we have
\[
 I(X;Y\mid Z)=H(Y\mid Z)-H(Y\mid X,Z).
\]

\subsection{Gaussian transport inequality}

\begin{lemma}[Talagrand's Gaussian transport inequality~\cite{tal96}]
\label{lem:gaussian_transport}
Let $\Delta>0$ and let $\gamma$ be the centered Gaussian measure
with covariance $\Delta I$ on a finite-dimensional Euclidean space.
Let $\mu\ll\gamma$ be a probability measure with finite relative
entropy $\mathcal D(\mu\|\gamma)$. There is a coupling of
$X\sim\mu$ and $Y\sim\gamma$ such that
\[
 \E[\|X-Y\|^2]\le 2\Delta\mathcal D(\mu\|\gamma).
\]
\end{lemma}
\begin{proof}
Let $\mu_0,\gamma_0$ be the images of $\mu,\gamma$ under
$x\mapsto x/\sqrt\Delta$. Then $\gamma_0$ is standard Gaussian
and $\mathcal D(\mu_0\|\gamma_0)=\mathcal D(\mu\|\gamma)$ by a
change of variables. Talagrand's inequality for the standard Gaussian
gives a coupling of $X_0\sim\mu_0$ and $Y_0\sim\gamma_0$ with
$\E[\|X_0-Y_0\|^2]\le 2\mathcal D(\mu_0\|\gamma_0)$.
Taking $X:=\sqrt\Delta X_0$ and $Y:=\sqrt\Delta Y_0$ multiplies
the squared distance by $\Delta$, as required.
\end{proof}

\section{The coloring algorithm and the labeled walk}
\label{sec:upper}

\subsection{The main result}

\begin{theorem}[Main result, formal version of Theorem~\ref{thm:main_informal}]
\label{thm:main_formal}
There is a randomized polynomial-time algorithm that, with high
probability, colors every $3$-colorable $n$-vertex graph with
$O(n^{0.13594})$ colors.
\end{theorem}
\begin{proof}
Put $H:=7.356187$, $a:=1/H$ and $E:=n^a$. We first find either
$n^{1-a-o(1)}$ independent vertices or a nonempty independent set
$I$ with $|N(I)|\le E|I|$. If a vertex has degree at least $2n^{1-a}$, its neighborhood
is bipartite. A larger side of a bipartition is an independent set
of the required size. Hence we may assume that the maximum degree
is less than $2n^{1-a}$. Take the fixed order in
Lemma~\ref{lem:local_laws} sufficiently large as in Lemma~\ref{lem:list_order}. Use the local distributions
of Lemma~\ref{lem:local_laws}. If the neighborhood test of
Lemma~\ref{lem:neighborhood} succeeds, return its set. Otherwise
apply the tests of Lemmas~\ref{lem:balls} and~\ref{lem:count},
followed by the list tests of Theorem~\ref{thm:list_gain}. We also run
the matching test of Lemma~\ref{lem:predictable_mark} with the
directions of Lemma~\ref{lem:directions}. Keep the largest verified set.

Suppose the size bounds of all three tests hold. We claim
that some fixed choice of the local order, number of increments,
accuracy and mesh gives an expected number of unmatched marks at least
a fixed positive fraction of the expected number of marks in
one of its experiments, uniformly for all sufficiently large graphs.
Otherwise, at stage $j$ take the local order at least $j$ and
at least the fixed order of Lemma~\ref{lem:list_order}. Use the
$j$th choice of parameters in Lemma~\ref{lem:directions}. With these
parameters fixed there are arbitrarily large instances satisfying
the size bounds on which the fraction tends to zero in every
experiment. First take this limit, so in particular all loop errors
at the fixed mesh vanish, and then let $j$ tend to infinity.
Thus every fixed quadrature in Lemma~\ref{lem:tensor_hermite}
is eventually admissible. Only this contradiction argument lets the
local order increase; the algorithm uses one fixed choice.
Pass to subsequences for the bounded quantities in the proof. Write $H_i:=H(X_i\mid X_0)/\log E$ for
the walk of Lemma~\ref{lem:labels} on the mixture in
Lemma~\ref{lem:directions}, where $H(\cdot\mid\cdot)$ denotes conditional
entropy with natural logarithms. With $V,\eta,\mathfrak r$ as in
Lemma~\ref{lem:count}, we have
\begin{align*}
 9.21835+0.231085
 &< 1+H_2+0.29671956(H_4-2.61250457^2 V+4.65243517\eta)+0.29671956\mathfrak r\\
 &\le H+0.29671956(H-0.301554)\\
 &=9.44943459972148,
\end{align*}
where the first step follows from Theorem~\ref{thm:lower},
the second step follows from Lemma~\ref{lem:balls} and
Lemma~\ref{lem:count}, and the last step substitutes $H$.
This contradicts $9.21835+0.231085=9.449435$. The size bounds used here are
deterministic statements about the local distributions. If any
fails, the corresponding test succeeds with high probability.
Otherwise Lemma~\ref{lem:predictable_mark} gives the same guarantee.
The mixture is used only in the proof.

We now find a large independent set. Repeat the procedure on the
current induced graph, using its order $m$ in place of $n$ and
recomputing the local distributions. If the neighborhood test
succeeds, retain its set $I$ and delete $I\cup N(I)$. The retained
sets are pairwise nonadjacent. If the order drops below $n/2$, their
union has size at least $n/(2(1+n^a))$, since each deletion costs
at most $(1+n^a)|I|$ vertices. Otherwise a call with $m\ge n/2$
returns $m^{1-a-o(1)}$ independent vertices, which suffice by
themselves. In either case we obtain $n^{1-a-o(1)}$ independent
vertices. Deletions used in this search are temporary.

Give the independent set obtained a new color and repeat on the
remaining graph, using its order in place of $n$, until fewer than
$n^{1/10}$ vertices remain. Give those vertices distinct colors.
There are at most $n^2$ calls in total. With fresh randomness amplify
each to failure probability at most $n^{-5}$, keeping the largest
verified independent set if the neighborhood test fails.
By a union bound, with high probability every coloring step removes
at least a fraction $n^{-a-o(1)}$ of the remaining vertices.
Multiplicative decrease bounds the number of colors by
$n^{a+o(1)}\log n+n^{1/10}$. Since $0.13594H=1.00000006078>1$, this is
$O(n^{0.13594})$. All calls have polynomial cost.
\end{proof}

\subsection{Local color distributions}

\begin{lemma}[Local color laws]
\label{lem:local_laws}
For any fixed integer $D\ge 100$ we can compute in polynomial time consistent
probability laws of proper colors $C_x\in\mathbb Z/3\mathbb Z$ on sets
of at most $2D$ vertices, whose moment matrix through degree $D$
has least eigenvalue at least $-2^{-100n}$. The laws are invariant under permutations of the three colors. Write $\E_{\mathrm{col}}[Z]$ for
the expectation of $Z$ in these laws. For $v_x:=(\cos(2\pi C_x/3),\sin(2\pi C_x/3))$
and $\xi_{xy}:={\bf1}_{C_y=C_x+1}-{\bf1}_{C_y=C_x-1}$ we have
\[
 \langle v_x,v_y\rangle=(3\Pr[C_x=C_y]-1)/2,\qquad
 (2v_y+v_x)/\sqrt3=\xi_{xy}Jv_x\quad(xy\in E(G)),
\]
up to exponentially small errors, where $J$ is the quarter turn.
Here inner products are color expectations of pointwise products,
using the Euclidean dot product in the plane.
\end{lemma}
\begin{proof}
Use nonnegative local probabilities with the normalization,
consistency and edge equations. In the matrix indexed by products
of at most $D$ color indicators, each entry is the probability of
the joint assignment. Impose positive semidefiniteness after adding
$2^{-100n}$ to the diagonal. All dimensions are polynomial in $n$.

Here is the precision argument. In the polytope of local laws alone
find by linear programming a witness for each coordinate not forced
to vanish and average the witnesses. In the affine space obtained
by setting the forced zeros to zero, all remaining inequalities
have slack at least $2^{-\operatorname{poly}(n)}$ by rational bit
bounds. Mix a point mass on a proper coloring with weight $2^{-200n}$
of this average. The matrix slack is still at least $2^{-100n}/2$
for large $n$, since its dimension is polynomial. The intersection
therefore contains a relative ball of inverse exponential radius.
The point mass is needed only for existence. Rational symmetric
elimination gives a separating linear inequality from any negative
quadratic form. The ellipsoid method in this affine space suffices.
Average the resulting laws over the six color permutations.

Take Gram vectors after the diagonal perturbation, using two copies
for the planar coordinates. The assertions follow from the three
possible colors and the edge equations. Normalize unit vectors when
sampling. In polynomial families of bounded local expressions the
Gram entries change by at most $2^{-90n}$ for large $n$.
We use positivity also after restricting a square to a local
assignment: multiply its argument by the assignment indicator
and use idempotence. All subsequent restrictions have degree at
most $D$ per factor for a sufficiently large fixed $D$. Conditioning on an event on a fixed number
of vertices with probability bounded away from zero costs those
vertices in each factor and a bounded factor in the error.
Independent thinning of indicators preserves these comparisons
by averaging over independent Bernoulli variables. It is enough to
specify their products on the sets being queried. No probability
distribution on a coloring of the whole graph is used.
\end{proof}

\subsection{Gaussian marking and the matching walk}

\begin{lemma}[The matching test]
\label{lem:mark}
On a graph of order $N$ with unit moment vectors $f_x$ let
$E:=N^h$ for fixed $0<h<1$ and $t:=\sqrt{2\log E}$.
For a standard Gaussian $g$ mark $x$ if
$t\le\langle g,f_x\rangle\le t+1/t$. Match the marks greedily
and complete the matching by loops at unmatched marks.
Conditional on a uniform vertex being marked, the ordered pair
consisting of this vertex and its partner has a symmetric law
with uniform marginals. If the ratio of expected unmatched marks
to expected marks is bounded below by a positive constant, we can
find $N^{1-h-o(1)}$ independent vertices with high probability
in randomized polynomial time.
\end{lemma}
\begin{proof}
Each mark has probability $\Theta(1/(Et))$. For a fixed Gaussian
the matching with loops is an involution on the marked set, proving
symmetry after averaging. Maximality makes the unmatched vertices
independent. Since their number is at most $N$, the hypothesis
gives probability $\Omega(1/(Et))$ of returning at least
$N/(E\log N)$ vertices. Take the largest set in $N^3$ trials.

For completeness, one needs only the Gram matrix of the scores.
Compute a square root to sufficiently small inverse polynomial
operator error, for instance by rational elimination after adding
$N^{-80}I$ and approximating the diagonal square roots. Adding
this diagonal is equivalent to adding independent noise of standard
deviation $N^{-40}$ to the exact scores. Truncate standard normals at
$20\sqrt{\log N}$ and sample on a mesh $N^{-40}$, using the Gaussian
density integrated on the mesh intervals to total variation error
$N^{-20}$ per coordinate. Taylor expansion on this truncated interval
to polynomially many bits suffices. With probability $1-O(N^{-10})$
all scores and thresholds then differ by at most $N^{-10}$ from
the ideal ones, choosing the factor precision accordingly.
The bounded marginal densities and a union bound give disagreement
probability $O(N^{-9})$ per trial. These errors preserve the success
bound. Small fixed orders can be handled by enumeration.
\end{proof}

\subsection{Choosing the directions}

\begin{definition}[The marked move]\label{def:marked_move}
A trial consists of the common Gaussian input, the tapes used
to choose directions, and the independent coins used to mark
vertices. In the marked law we choose a uniform vertex $x$ and
condition on its being marked. Its partner $y$ is the other end
of its matching edge, or $x$ itself if it is unmatched. We call
the latter event a loop. Reversal exchanges $x$ and $y$ while
retaining the trial.
\end{definition}

\begin{lemma}[Marking in several increments]\label{lem:predictable_mark}
Put $D:=\log E$, $t:=\sqrt{2D}$, $\Delta:=1/m$ and
$v:=\sqrt3/2$. Use the isometries $I_x$ of Lemma~\ref{lem:rows}.
At each vertex $x$ choose $P_j$ of norm at most $u:=0.5$ from
$x$, a random tape and $K_{<j}$, where
\[
 h_j:=\sqrt{1-\|P_j\|^2},\qquad F_{xj}:=h_jv_x-I_xP_j,\qquad
 K_j:=I_x^*g_j+t\Delta P_j .
\]
Here $g_1,\ldots,g_m$ are independent centered Gaussian vectors
of covariance $\Delta I$, common to all vertices. Given these
vectors and the tapes, mark the vertices independently with probabilities
\[
 \min\{1,\exp(t\sum_j\langle g_j,F_{xj}\rangle-2D-D^{2/3})\}.
\]
Use a fixed greedy maximal matching of the marks with loops at the
unmatched marks. In the law of Definition~\ref{def:marked_move},
the ordered move $(x,y)$ is symmetric with uniform marginals.
A positive lower bound on the probability of a loop gives
$nE^{-1-o(1)}$ independent vertices with high probability in
polynomial time for the directions in Lemma~\ref{lem:directions}.
\end{lemma}
\begin{proof}
Fix the tapes and force the mark at $x$ by drawing
$g_j:=t\Delta F_{xj}+N_j$ successively with independent centered
Gaussian $N_j$ of covariance $\Delta I$, keeping the rule at the
other vertices. The log likelihood ratio for the Gaussian array
is $t\sum_j\langle g_j,F_{xj}\rangle-D$. Under this draw it has
law $N(D,2D)$ since every direction has norm one and is chosen
before the corresponding noise. Thus truncation loses a relative
mass at most $\exp(-D^{1/3}/4)$ and the exact mark probability
is independent of $x$ and the tapes. It is $E^{-1-o(1)}$.
The conditional law given the mark has density at most $1+o(1)$
relative to the forced draw, also with tapes included. Under the
forced draw $K_j=I_x^*N_j$, so the array $K$ is standard in its
row with increment covariance $\Delta I$.

The matching is an involution for each outcome, proving symmetry
also with the Gaussian array and tapes retained. The unmatched
vertices are independent. As in Lemma~\ref{lem:mark}, the bound on
their expectation gives inverse polynomial probability of returning
at least half that expectation. Repeat independently and keep the
largest set.
\end{proof}

\begin{lemma}[The choice at a prefix]\label{lem:directions}
Write $S:=P_{\mathcal S}\xi_{xy}$, zero on loops, and put
$\mathcal N_j:=I_y^*(I-I_xI_x^*)N_j/(t\Delta)$ on matches,
zero otherwise, with $N_j:=g_j-t\Delta F_{xj}$.
Pairings include expectation and averaging over $j$.
Set $\lambda:=0.29671956$, $B:=1+\lambda$, $\delta:=4.75$ and
$T_j:=(\sqrt3/2)(1-h_j)S$. Put
\[
 d_A:=(2A+\delta+4B)/\sqrt3,\qquad e:=8B/3,\qquad
 R_A:=18.90+2(A-9.35).
\]
There are finite families of polynomial-time experiments as
$m$ increases such that, if their loop probabilities tend to zero,
a mixture and $A\in[9.35,11.55]$ satisfy, in the limit,
\begin{align*}
 &\alpha:=\E[\sum_j\Delta h_j]+\langle P,S\rangle/\sqrt3,\qquad
 (A'-A)(\alpha^2-1)\ge0\quad(9.35\le A'\le11.55),\\
 &\langle P-U,d_A S-e\mathcal N-7T-R_AP\rangle\ge0
\end{align*}
for every $U_j$ of norm at most $u$ depending only on $x,K_{<j}$.
The comparison allows a different such function at each order.
\end{lemma}
\begin{proof}
Take a mesh including both endpoints. For each $A$ use a uniform
choice among $R$ rounds, common to all vertices. At a queried
prefix start at zero and perform the updates for rounds $i$
strictly before the chosen round. Each update projects
\[
 (1-\epsilon R_A)P+\epsilon b_i
\]
onto the ball of radius $u$. Here $b_i$ estimates the forced
expectation of $d_AS-e\mathcal N_j-7T_j$ at that prefix in round $i$.
To sample, fill the remaining scalar increments independently,
draw all the independent perpendicular noises and tapes, form
$g$ by the forced rule, and determine the partner. These calls
use smaller round indices. Use fresh tapes for different queries
and fix the tape for each vertex and increment in a trial.
There is no conditioning by rejection. In $T_j$ use the action
at the given prefix in the sampled round, with the same tape
as in that experiment. This term vanishes on loops and has norm
at most $(\sqrt3/2)(1-\sqrt{1-u^2})+o(1)$.

For fixed $m$, the conditional mean being estimated has norm
$O_m(1)$. Indeed in any fixed unit direction the noise contribution
is bounded by the maximum of at most $n$ absolute Gaussian projections
of variance at most $1/(t^2\Delta)$, with second moment $O_m(1)$.
This also holds given the tape generating the current action.
The vector second moment is polynomial by the dimension bound,
so a polynomial number of samples gives arbitrarily small fixed
mean norm error. Fix the prefix and let $\bar b_i$ be the mean
of the sampled payoff, averaging over the tapes in the actual
experiment of round $i$. Start with $p_1:=0$ and put
\[
 p_{i+1}:=\operatorname{proj}_{u}((1-\epsilon R_A)p_i+\epsilon\bar b_i).
\]
Here we project onto the ball of radius $u$. By expanding the
squared distances to $U_j$ we have
\[
 2\epsilon\sum_{i=1}^R\langle U_j-p_i,\bar b_i-R_Ap_i\rangle
 \le \|U_j\|^2+\epsilon^2\sum_{i=1}^R\|\bar b_i-R_Ap_i\|^2 .
\]
Thus the average loss in the comparison is at most
$2u^2/(R\epsilon)+O_m(\epsilon)$. The empirical iterates differ
in expected norm by at most $R\epsilon$ times the mean estimation
error when $\epsilon R_A\le1$, since $18.90\le R_A\le23.30$. In the comparison with the
sampled payoff use the same projection bound conditional on the
action tape in the direction of this difference. The bounded term
$T_j$ may use this tape as well. This proves the
comparison under the forced law. The density bound of
Lemma~\ref{lem:predictable_mark} and the second moment bound
transfer it to the marked law by Cauchy--Schwarz.

Take $\epsilon$ a sufficiently small multiple of $R^{-1/2}$,
then $R$ sufficiently large and the sampling error sufficiently
small for each $m$. Send the comparison error and mesh width to
zero. Use the left endpoint if $\alpha\ge1$ there and the right
endpoint if $\alpha\le1$ there. Otherwise take adjacent experiments
straddling one and mix to obtain $\alpha=1$. Mark probabilities
are identical. The comparison is linear for a common $U$ and
replacing adjacent coefficients by either one costs a vanishing
error since only the bounded terms change. This proves both claims.

For fixed parameters the recursion has bounded depth and polynomial
size. Compute the row maps by diagonalizing the scalar Gram matrix
to inverse exponential precision, choosing a cutoff in
$[2^{-n},2^{1-n}]$ separated from all singular values by at least
$2^{-n}/(4n^2)$, possible by counting. Use this cutoff also in
Lemma~\ref{lem:rows}. The inverse operations then require only
polynomially many bits. Truncate the Gaussian coordinates and couple
their mesh values as in Lemma~\ref{lem:mark}. Before the first
different discrete decision, errors increase by at most polynomial
factors per level and increment, by nonexpansiveness, $h_j\ge0.866$
and the Lipschitz bound one for $\min\{1,\exp(x)\}$. Couple the
independent marking coins by common uniforms. Precision can therefore
make the probability of any discrepancy inverse polynomial of
arbitrarily high order by a union bound.
\end{proof}

\begin{lemma}[Labels for a reversible walk]
\label{lem:labels}
Suppose the loop probability of Lemma~\ref{lem:mark} or
Lemma~\ref{lem:predictable_mark} tends to zero,
and adjacent vectors satisfy $\langle f_x,f_y\rangle=-l+o(1)$
uniformly for fixed $0<l<1$. Give each end of the ordered pair a
label determined by the pair, with $N^{o(1)}$ labels per vertex.
Let $X_i$ be the stationary Markov chain of the resulting symmetric
pair law, with transition matrix $P$, and write $f(X_i)$ for the
vector at its underlying vertex. The labels can be chosen so that
loops are separate, the one-step conditional covariance has operator
norm $o(1)$ in stationary average, and for $1\le j\le 8$,
\[
 \langle f(X_0),f(X_{2j})\rangle\ge l^{2j}-o(1)
\]
with probability $1-o(1)$.
\end{lemma}
\begin{proof}
Put $\epsilon:=1/\lceil(\log_2 N)^{1/20}\rceil$ and
$\delta:=\epsilon^4$. For any fixed list of unit-ball vectors on the
ordered pairs, split a class at a vertex whenever, for some vector
in the list, its inner product with one of its possible values has
variance above $\delta$ within the class. Split at the mean of this
inner product. Its centered positive and negative parts each have
mean at least $\delta/4$ by boundedness. The conditional average
of the squared norm of the vector mean therefore increases by at
least $\delta^2/16$. The analogous potentials for the other vectors
do not decrease. With $8$ tests, after depth
$\lceil 256/(\epsilon\delta^2)\rceil$ the mass of classes still
needing a split is at most $\epsilon$ by summing the increases.
In each terminal class, the inner product of two independent
copies has variance at most $2\delta$ by conditioning on one
copy and using convexity for the mean test. This variance dominates
the trace of the squared covariance by centering both copies.
Thus the covariance has operator norm at most $\sqrt{2\delta}$.

On the symmetric space of ordered pairs
let $J$ reverse the pair and let $\Pi_b$ be conditional
expectation given its first vertex and current label after
$b$ refinements. Write $f$ for the vector at that first vertex,
and $f_{b,j}:=(\Pi_b J)^j f$. These are the conditional means
after $j$ moves with the current labels. Start with the
loop separated. At refinement $b+1$ test each of
$J f_{b,j}$, $0\le j<8$, against its possible values
in the current class. All norms are at most $1+o(1)$.
The preceding splitting bound gives operator norms $o(1)$ in stationary average for the $8$ conditional covariances. Repeat for
$m:=\lceil1/\epsilon\rceil$ refinements. Total depth remains
$O(\epsilon^{-2}\delta^{-2})=o(\log N)$.

To justify the choice of a common refinement, let
$\Delta_{b,j}:=\|f_{b+1,j}-f_{b,j}\|_2$ on the pair space.
For each fixed $j$ its average over $0\le b<m$ tends to
zero. This is immediate at zero. Indeed, writing
$D_{b,j}:=\|(\Pi_{b+1}-\Pi_b)J f_{b,j}\|_2$, we have
\begin{align*}
 \Delta_{b,j+1}&\le\Delta_{b,j}+D_{b,j},\\
 D_{b,j}^2&\le\|f_{b+1,j+1}\|_2^2-\|f_{b,j+1}\|_2^2
                 +3\Delta_{b,j}.
\end{align*}
The first inequality uses contraction and the second uses
nested projections followed by the change from $f_{b,j}$
to $f_{b+1,j}$ inside the finer projection. Average and
telescope, then use Cauchy--Schwarz to finish the induction.
Choose $b$ with $\sum_{j<8}\Delta_{b,j}=o(1)$ and keep
the new labels. The covariance bounds persist for
$J f_{b+1,j}$ by the mean square estimate. Put $d:=8$, $F_i:=P^i f$,
$h_i(x):=\|F_i(x)\|$. In particular, for $0\le i<d$ the
covariance of $F_i(Y)$ given $X$ on a stationary step $(X,Y)$
has operator norm $o(1)$ in stationary average. By the
conditional covariance formula the same is true for
$f(X_j)$ given $X_0$ for each $1\le j\le d$.

For $1\le i<d$, test $F_{i-1}(X)$ against $F_i(Y)$ given
$Y$, and then $F_i(Y)$ against $F_{i-1}(X)$ given $X$.
The norms are bounded, so the two covariance estimates give
in probability
\[
 h_i(Y)^2=\langle F_{i-1}(X),F_i(Y)\rangle+o(1)
 =\langle F_{i-1}(X),F_{i+1}(X)\rangle+o(1).
\]
Use this also in the reverse direction. Along the alternating
sequence $x_0=X,x_1=Y,x_2=X,\ldots$ put $b_i:=h_i(x_i)$.
Cauchy--Schwarz gives $b_i^2\le b_{i-1}b_{i+1}+o(1)$
simultaneously for the fixed list of indices. We have
$b_0=1+o(1)$ and $b_1\ge l-o(1)$ by testing against
$f(Y)$ off the loop classes. Inductively
$b_{i+1}\ge(l-o(1))b_i$ since each preceding denominator
is bounded away from zero with probability tending to one.
Thus $h_j(X_j)\ge l^j-o(1)$ in probability by stationarity.
Conditional on $X_j$, the endpoints are independent draws
from its $j$-step law by reversibility. Their inner product
differs from $h_j(X_j)^2$ by $o(1)$ in probability by the
covariance bound, as required.
\end{proof}

\begin{lemma}[The two-step count]
\label{lem:balls}
For the parameters of Theorem~\ref{thm:main_formal} we can either
find $E^{H-1-o(1)}$ independent vertices in polynomial time or
ensure $1+H_2\le H+o(1)$ for the walk of Lemma~\ref{lem:labels}
on $f_x=v_x$ in the negligible loop case.
\end{lemma}
\begin{proof}
Use $\epsilon,\delta$ from Lemma~\ref{lem:labels} with $N=n$.
For every $r$ form $S_r:=\{y:\Pr[C_y=C_r]\ge(1-\epsilon)/2\}$.
For adjacent $x,y$ in this set the indicators of agreement with
$r$ are never both one, so they are equal with probability at most
$\epsilon$. Along a walk of length $j$ the probability of violating
the prescribed alternating parity at the endpoints is at most
$j\epsilon$: induct using only the law on $r$, the start and the
last two vertices. Hence there is no odd closed walk of length at
most $2d+1$, where $d:=\lfloor1/(4\epsilon)\rfloor$.

In the remaining induced subgraph of $S_r$ grow balls about any
vertex. Some $0\le i<d$ has $|B_{i+1}|\le n^{1/d}|B_i|$.
The distance parity classes in $B_i$ are independent by the odd
walk bound. Keep the larger one and delete $B_{i+1}$. No later
choice meets its neighborhood. This gives at least
$|S_r|/(2n^{1/d})$ independent vertices, as required if
$|S_r|\ge E^{H-1}$.

Otherwise, given the middle labeled state of a two-step walk, the
endpoints are independent samples from its row. On terminal classes
their inner product has variance at most $2\delta$ and mean at
least $1/4-o(\epsilon)$ by the edge inner product. Apart from mass
$o(1)$, the endpoint thus belongs to $S_r$ for starting vertex $r$.
Recording an exception flag, the endpoint and its label gives
$H_2\le H-1+o(1)$.
\end{proof}

\begin{lemma}[Independent sets and their neighborhoods]\label{lem:neighborhood}
Use the parameters of Theorem~\ref{thm:main_formal}. Take the pairs
$(1000t,1000u_t)$ to be
\[
 \begin{gathered}
 (300,36),\ (310,97),\ (320,155),\ (340,259),\ (360,348),\ (390,460),\\
 (500,564),\ (550,680),\ (580,750),\ (600,790),\ (620,829).
 \end{gathered}
\]
Put $u(r):=\max(\{0\}\cup\{u_t:t<r\})$. Suppose the size bounds
of Lemma~\ref{lem:balls} and Theorem~\ref{thm:list_gain} hold. In polynomial
time we can either find a nonempty independent set $I$ with
$|N(I)|\le E|I|$ or ensure, in the negligible loop case, that
\[
 H_2\le H-1-\mathcal S,\qquad
 \mathcal S:=\E[u(r)]
\]
in the limiting law, where $r$ is as in Lemma~\ref{lem:tensor_coordinates}.
\end{lemma}
\begin{proof}
For each vertex $x$ and each $t$ put $p:=1/2+2t/3$ and
\[
 I:=\{y:\Pr[C_y=C_x]\ge p-10^{-6}\}.
\]
The set $I$ contains $x$ and is independent by exclusion. Check its
neighborhood directly. Suppose no check succeeds. Conditional on
$C_x=1$, the probability of color one at each $y\in I$ is at least
$p-10^{-6}$ by symmetry. At each neighbor it is thus at most
$1-p+10^{-6}$, by the local law on the three vertices. Hence the
largest posterior $a$ there is at least $p/2-10^{-6}$ and the
smallest $c$ is at most $1-p+10^{-6}$.

We claim $|N(I)|\le O(1)E^{H-u_t}$. Vertices with $a>1/2$ are
covered by the three independent lists of Theorem~\ref{thm:list_gain}.
For the first six pairs use, in order,
\[
 10^4l=5714,\ 5848,\ 5981,\ 6238,\ 6486,\ 6841 .
\]
We have $1-p+10^{-5}<c_l$, so the remaining vertices are eligible
by Lemma~\ref{lem:list_contrast}. Use Lemma~\ref{lem:list_round}
at these odds or any earlier odds on its contrast grid. For the
last five pairs use the largest index on $\mathcal L_3$ with
$p_i<p/2-5\cdot10^{-6}$ and the binary rate attaining $Y_i$.
In both cases, if $Y$ is the largest reference saving through the
indicated index and $K=6.310481$, direct substitution gives
\[
 1-(H-1+10^{-6})(1-Y)/K>1-6.37(1-Y)/K>u_t .
\]
The lists used here are among those of Theorem~\ref{thm:list_gain},
proving the claim. Since the check failed,
$|I|<|N(I)|/E\le O(1)E^{H-1-u_t}$.

For a stationary two-step walk condition on its middle state $X$.
The squared norm of the row mean is $1/4+r+o(1)$ on nonloop
classes by Lemma~\ref{lem:tensor_coordinates}. By the covariance
bound of Lemma~\ref{lem:labels} the inner product of the two
independent endpoints differs from this by $o(1)$ in probability.
Thus the agreement probability of their underlying vertices is
$1/2+2r/3+o(1)$ in probability. Record the largest $t<r$ if one
exists, and an exception flag. Outside mass $o(1)$ the second
endpoint belongs to the set $I$ for the first endpoint and this
$t$. If no such $t$ exists, use the set of Lemma~\ref{lem:balls}.
The flag, index and endpoint label cost $o(\log E)$ bits in total.
The exceptional endpoints cost $o(\log E)$ on average. The claimed
bound follows since $u$ is bounded and lower semicontinuous, so its
limiting expectation is at most the lower limit of the expectations.
\end{proof}

\subsection{Gaussian increments}

\begin{lemma}[Passing an input to the next move]
\label{lem:increments}
At a labeled state $X$, let a move to $Y$ use a standard Gaussian
$K$ and fresh randomness. Write $K:=\sum_{j=1}^m A_j$ with
independent Gaussian increments of covariance $\Delta I$,
$\Delta:=1/m$, $v_j:=(j-1)\Delta$, and put
$L_j:=\E[A_j\mid X,Y,A_{<j}]$. There is an output array $B$
with the same product Gaussian law given $X,Y$, such that
\[
 \E[\|K-\sum_j(L_j+B_j)\|^2]\le2\Delta I(K;Y\mid X).
\]
Given the endpoints and both prefixes, subsequent output increments
are fresh, and the output prefix supplies no further information
about future input increments given the input prefix and endpoints.
For a finite endpoint $Z$ and tests $D_j$ measurable given
$X,Z,A_{<j}$, we have
\[
 I(K;Z\mid X)/\log E\ge
 \sum_j\Delta\E[2\langle A_j/(t\Delta),D_j\rangle-\|D_j\|^2]
\]
if $Z$ uses $A$ only through $K$, where $t:=\sqrt{2\log E}$.
Otherwise the same inequality holds with $I(A;Z\mid X)$.
\end{lemma}
\begin{proof}
Given the endpoints, generate each $A_j$ from its conditional law
given the preceding input increments. Couple $A_j-L_j$ to $B_j$
by Lemma~\ref{lem:gaussian_transport}.
The conditional mean square cost is at most $2\Delta$ times
the relative entropy of the input law from the centered Gaussian
of covariance $\Delta I$, since subtracting the mean can only
decrease this entropy. The errors are martingale differences.
Sum and use the chain rule, noting that $I(A;Y\mid X)=I(K;Y\mid X)$.
This construction gives both prefix assertions. It can equally be
sampled by first drawing the input and move, then the conditional
output. In particular a sequence of such moves, passing the output
to the next input, has the original Markov law: each new input is
standard given all states so far.

For the last claim use the chain rule over the input increments.
Each conditional divergence dominates the squared conditional mean
divided by $2\Delta$, by translation of the Gaussian. Complete the
square against $t\Delta D_j$. Throughout we take $m$ sufficiently
large for each graph, subject to the indicated divisibilities.
This subdivision is for the proof and is independent of the number
of increments used to decide marks.
\end{proof}

\begin{lemma}[Prediction from a prefix]
\label{lem:hermite}
Let $S$ be a bounded vector returned by the move, $M:=\E[S\mid X]$
and $F_j:=\E[S\mid X,A_{<j}]$. If $a_i$ is the mean squared norm
of the degree-$i$ Hermite component of $\E[S\mid X,K]$, then
\[
 \E[\|F_j-M\|^2]=\sum_{i\ge1}a_i v_j^i,\qquad
 \sum_{i\ge1}a_i\le\E[\|S\|^2] .
\]
If the next input uses increments $r_jB_j+\sqrt{1-r_j^2}N_j$
with fresh independent copies $N_j$, the predictor of the next
move from $B_{<j}$ has centered energies $a_i A(v_j)^i$ in
stationary average, where $A(v_j):=\sum_{l<j}\Delta r_l^2$.
Its cross moment at degree $i$ with the predictor for weights
$s_l$ is $a_i(\sum_{l<j}\Delta r_ls_l)^i$.
\end{lemma}
\begin{proof}
At fixed state expand in orthonormal Hermite polynomials. For
two standard inputs of cross covariance $qI$ the degree-$i$
multiplier is $q^i$, by comparing coefficients in the Gaussian
exponential generating function $\exp(\langle u,K\rangle-\|u\|^2/2)$.
For two conditionally independent completions of a prefix the
cross covariance is exactly the sum of the products of the
revealed weights times $\Delta$. Apply the multiplier and Parseval,
then average over the state. Conditioning a prefix prediction back
on the full sum likewise multiplies degree $i$ by $v_j^i$.
All replacements of left sums of $v^i$ by integrals on fixed
blocks cost $O(\Delta)$ uniformly in $i$, by monotonicity.
\end{proof}

\subsection{Observations from a common start}

\begin{lemma}[Row moments]\label{lem:row_moments}
Write $F_i:=P^if$ and $M_{ij}:=\langle F_i,F_j\rangle$ at the
current state. In the setting of Lemma~\ref{lem:count}, $s,c$
change by $o(1)$ in probability on any fixed even number of
steps. Up to errors tending to zero in probability we have
\begin{align*}
 &1/16\le s\le1,\quad M_{08}=c,\quad
 0\le d\le (25/16)(s-1/16),\\
 &\|F_8-cf\|^2\le(1+s)^2 d .
\end{align*}
\end{lemma}
\begin{proof}
On a stationary edge $XY$ the conditional covariance estimates
in Lemma~\ref{lem:labels} in both directions give, for $0\le i,j<8$,
\[
 M_{i,j+1}(X)=\langle F_i(X),F_j(Y)\rangle+o(1)
             =M_{i+1,j}(Y)+o(1)
\]
in probability. Compare the two ends of a two-step walk with
its middle. This gives the stated invariance, also for $M_{02}$.
Using the relation twice on the same edge gives $M_{22}=s+o(1)$
and $M_{08}=c+o(1)$. Lemma~\ref{lem:labels} and boundedness give
$M_{02}\ge1/4-o(1)$ and $s\ge1/16-o(1)$ by conditioning on $X$.

Put $D:=F_2-f/4$. Then $\|D\|^2=s-M_{02}/2+1/16+o(1)
\le s-1/16+o(1)$. By Jensen's inequality and invariance,
$\|P^2D\|^2\le P^2\|D\|^2=\|D\|^2+o(1)$. Here bounded errors
vanishing in probability vanish also in mean. Project
$F_4-f/16=P^2D+D/4$ off $f$ to obtain the bound on $d$.
Similarly $D':=F_4-sf$ satisfies $\|D'\|^2=d+o(1)$ and
$F_8-s^2f=P^4D'+sD'+o(1)$ since $P^4(sf)=sF_4+o(1)$ in norm.
Apply Jensen's inequality again and project off $f$.
\end{proof}

\begin{lemma}[Agreement at the observed vertices]\label{lem:agreement}
Use the observations of Lemma~\ref{lem:count}. Put
\[
 u:=(1+2s)/3,\quad w:=(1-s)/3,\quad v:=(1+2c)/3,\quad y:=(1-c)/3 .
\]
Condition on all observed vertices having color one. With
probability $1-o(1)$ over the walks, the odds of color one at
the start are bounded below, up to a vanishing error, by
$u/(1-u)$ for $A$ and by $u^2/(2w^2+2d/3)$ for $A,B$.
For $A,B,C$ a lower bound is
\[
 l_0:=\frac{u^2v}{2w^2 y+K(2d/3)}
\]
if $K=2/3+2w(1+s)$ and $l_0\ge u/(2w)$.
We may also take $K=1.15$ when $s\le0.08$, $c\le0.01$ and
$0.7\le l_0\le0.8$, allowing a further error of $10^{-8}$ in
probability. In the three-observation tests we use $s\le1/8$,
$d\le0.0061$. In all tests the conditioning event has probability
at least $0.01$. An odds bound $l_0$ means a probability bound
$l_0/(1+l_0)$, interpreted by continuity.
\end{lemma}
\begin{proof}
Let $Q_i,R_i$ be the averages of the color-$i$ indicators in
the four- and eight-step rows from $X$. Permute the three colors
so the starting color is first, and put $e:=Q-(u,w,w)$,
$g:=R-(v,y,y)$. Uniform color symmetry and
Lemma~\ref{lem:row_moments} give, up to errors vanishing in probability,
\[
 \E_{\mathrm{col}}[e]=\E_{\mathrm{col}}[g]=0,\qquad
 \E_{\mathrm{col}}[\|e\|^2]=2d/3,\qquad
 \E_{\mathrm{col}}[\|g\|^2]\le(1+s)^2(2d/3).
\]
Indeed on the zero-sum plane the squared norm of a linear
combination of the three color vectors is $3/2$ times the
squared coefficient norm. The combinations before permuting
are $F_4-sf$ and $F_8-cf$.

The probabilities of agreement on the starting color and on
a different common color for three observations are respectively
\[
 N:=\E_{\mathrm{col}}[Q_1^2R_1],\qquad
 D:=\E_{\mathrm{col}}[Q_2^2R_2+Q_3^2R_3]
\]
up to errors tending to zero in probability. Indeed replace one
indicator at a time by its row mean, testing against the product
of the other factors and the starting color indicator. Given
the start and the other walks this is a fixed bounded vector.
Apply the conditional covariance estimate of Lemma~\ref{lem:labels}
to each color coordinate, an affine function of the color vector.
The argument uses independence of the walks, not of their colors.
Symmetry divides both probabilities by three when the common
color is prescribed. Omitting factors gives the first two
claims since $\E_{\mathrm{col}}[Q_1^2]\ge u^2$ and
$\E_{\mathrm{col}}[Q_2^2+Q_3^2]\le2w^2+2d/3$.

Expand $N-l_0D$ keeping the terms $e_i^2R_i$ together.
The linear terms vanish. The mixed term is twice the pairing of
$e,g$ through $\operatorname{diag}(u,-l_0 w,-l_0 w)$. Its
compression to the zero-sum plane has eigenvalues $-l_0 w$ and
$(2u-l_0 w)/3$. Thus the mixed term is at least
$-2l_0 w(1+s)2d/3$ by Cauchy--Schwarz. Discard $e_1^2 R_1$
and use $e_2^2R_2+e_3^2R_3\le2\|e\|^2/3$ since
$2\|e\|^2/3-e_i^2=(e_j-e_k)^2/3$ for distinct indices.
This gives $N-l_0D\ge0$ up to vanishing errors. The same expansion
gives $N\ge u^2v-2u(1+s)2d/3>0.04$ on the indicated range.
With fewer observations the agreement probability is at least
$1/3$ before prescribing the color.

For the sharper bound put $h:=1/l_0$, $x:=Q_1$, $r:=x-u$,
$z:=(Q_2-Q_3)/2$. After the constant and linear terms of $D-hN$,
discard half of $-hr^2R_1$. What remains is
\begin{align*}
 &y\|e\|^2-(y+hv/2)r^2+J\cdot g,\\
 &J:=(-2hur-hr^2/2,2we_2+e_2^2,2we_3+e_3^2).
\end{align*}
The squared norm of the projection of $J$ onto the zero-sum plane is
\[
 B:=\tfrac23((2uh-w)r+(1/4+h/2)r^2+z^2)^2+2(2w-r)^2z^2.
\]
We use the inequality
\begin{align*}
 (1.08/1.64)B
 &\le (1.15-1/3-0.82\cdot1.08/2)(3r^2/2+2z^2)\\
 &\quad+(0.33+h/6)r^2 .
\end{align*}
The difference is separately concave in $h,z^2$. Take
$h=10/7,5/4$ and $z^2=0,(1-x)^2/4$. At zero divide out $r^2$.
On $[1/16,0.08]$ in $s$ and the eight intervals of length $1/8$
in $x$, the degree-four Bernstein coefficients in both variables
exceed $0.00378$. To check this, rescale each interval to $[0,1]$
and replace each power $t^i$ by $\binom ji/\binom4i$ at index
$0\le j\le4$, independently in the two variables. The basis
$\binom4j t^j(1-t)^{4-j}$ is nonnegative and sums to one.
Use $J\cdot g\le(1.08/1.64)B+0.82\|g\|^2/(2\cdot1.08)$,
$0.33\le y\le1/3$, $v\ge1/3$ and the two moment bounds.
The error beyond the constant is at most $1.15(2d/3)$.

To justify the scalar inequalities in the local laws, use empirical
means from $m$ independent state draws per row. A monomial of
degree at most four differs after averaging by at most $6/m$,
the collision probability of its indices. All coefficients are
uniformly bounded on the indicated compact range. Choose $m$
fixed so the total error after division by the agreement
probability is below $10^{-8}$ and take the order in
Lemma~\ref{lem:local_laws} above $2m+10$. This uses only a
joint law on these draws and the start. The unsharpened bounds
also follow directly by multiplying squares by single color events.
\end{proof}

\subsection{The first three moves}

\begin{lemma}[Scores of the indicator walk]
\label{lem:arrays}
Use the walk of Lemma~\ref{lem:labels} with $f=W$ as in
Lemma~\ref{lem:binary}, $E:=N^h$, $t:=\sqrt{2\log E}$,
$a:=\sqrt{(1+l)/(1-l)}$, $v:=\sqrt{1-l^2}$ and
$U_i:=(-1)^iW_{X_i}$. Use subscripts on indicators for the
underlying vertices. On edges put $e_i:=(U_{i+1}-lU_i)/v$,
and use zero on loops. Put $m_i:=\E[e_i\mid X_i]$ and
$c:=1-r^2$ for $0<r<1$.
Write
\[
 b:=\|m_1\|^2,\quad N_1:=\E[m_2\mid X_1],\quad
 u:=\|N_1\|^2,\quad g:=\langle m_1,m_2\rangle,\qquad
 D:=l^2 e_0+l e_1+e_2 .
\]
Use $m$ increments with $\Delta:=1/m$ as in
Lemma~\ref{lem:increments}. All array products include expectation and uniform averaging
over the increment index. There is a coupling to Gaussian
input arrays $A_i$ with sums $K_i$ standard given the
vertex history through $X_i$. For $i=0,1$ put
\begin{align*}
 T_{i,j}&:=\E[A_{i,j}\mid X_i,X_{i+1},A_{i,<j}]/(at\Delta)-e_i,\\
 F_{i,j}&:=\E[e_i\mid X_i,A_{i,<j}],\qquad
 F'_i:=F_i-m_i,\qquad J_i:=T_i+F_i,\\
 w&:=\|F'_0\|^2=\|F'_1\|^2,\qquad d:=\|J_0\|^2=\|J_1\|^2 .
\end{align*}
Up to $o(1)$ we have $J_0,J_1,F'_0$ pairwise orthogonal and
\begin{align*}
 H(X_3\mid X_0,A_0)/(a^2\log E)&\ge c(1+b+w+d),\\
 \|D\|^2&=1+l^2+l^4-4l^4 b-2l^3g,\\
 \E[\langle K_0,D\rangle]/(at)
 &=l^2+l+r+2(1-l^2)b+(1-l)g\\
 &\quad+\langle T_0,lF'_1+G_1\rangle
       +\langle T_0+T_1,P_2\rangle,\\
 \langle F'_0,D\rangle
 &=l^2 w+\langle F'_0,lF'_1+G_1+P_2+l m_1+N_1\rangle ,
\end{align*}
where $\|G_1\|^2\le(b-u)/2$, $\|P_2\|^2\le r^2w$ and
\[
 |\langle F'_0,l m_1+N_1\rangle|
 \le\sqrt{w(l^2b+2lg+u)/2}.
\]
\end{lemma}
\begin{proof}
Before labeling, conditional on the starting vertex and mark,
the negative of the perpendicular part of $g$, completed with
an independent standard coordinate, is standard. Given also
the starting label, couple it to a standard input $K_0$ by
Lemma~\ref{lem:gaussian_transport}. The averaged divergence is at
most the label entropy $o(\log N)$, so the root mean square
displacement is $o(t)$. Use the resulting conditional law of
the next state given the starting state and input. We have
$K_0/t=-g/t+W_0+o(1)$ in mean square. On edges both marks
give the score $(1+l)/v=a$ against $e_0$ up to vanishing
errors. By symmetry the conditional mean of $g/t$ given
$X_1$ is $W_1+o(1)$ in mean square, by the same label
entropy argument at the other vertex. Hence
\[
 \E[K_0/t-a e_0\mid X_1]
 =\E[W_0-W_1+a(W_1+lW_0)/v\mid X_1]+o(1)
 =a m_1+o(1).
\]
Here $m_1=\E[(W_0+lW_1)/v\mid X_1]+o(1)$ by
reversibility, and loops have vanishing mass. Reflect the input at alternate moves.
Use Lemma~\ref{lem:increments} with this kernel.
Use the first output array as the second input. If $B$
is the second output, set $A_2:=r B+\sqrt c B'$ with a fresh
independent standard increment array $B'$. Each move uses
its input sum and fresh randomness. Since every output has
the standard increment law given the extended vertex history,
the vertices still follow the ordinary Markov chain. Write
\[
 G_{1,j}:=\E[m_2-N_1\mid X_1,A_{1,<j}],\qquad
 P_{2,j}:=\E[e_2-m_2\mid X_2,B_{<j}].
\]
The prefix multiplier calculation of Lemma~\ref{lem:hermite}
gives the stated norm bounds. Indeed the centered conditional
mean of $m_2$ given $X_1,K_1$ has norm squared at most $b-u$.
At degree $i\ge1$ the prefix retains a fraction $s_j^i$
of the squared norm, where $s_j:=(j-1)\Delta$, with average
at most $1/2$. For $P_2$ the fraction is $r^{2i}s_j^i$,
so the sum is at most $r^2w$ by stationarity and reflection.
In the pairing with $l m_1+N_1$, conditioning $F'_0$
back on $X_0,K_0$ at each index and averaging gives degree
multiplier $\sum_j\Delta s_j^i$. Its square is at most half
this multiplier. The resulting squared norm is at most $w/2$,
and $\|l m_1+N_1\|^2=l^2b+2lg+u$. This conditioning is valid
since $X_1$ uses only $X_0,K_0$ and fresh randomness.

By the backward prefix property of Lemma~\ref{lem:increments},
conditioning also on the preceding vertices and input prefixes
does not affect the remaining input increments at a step.
Thus $J_i$ has conditional mean zero given all vertices
through $X_i$ and all input prefixes through step $i$.
This proves the orthogonality and $\|T_i\|^2=d+w+b$.

Conditioning also on $X_2,B$ leaves entropy at least
$H(X_3\mid X_2)-I(B;X_3\mid X_2)$.
For rational $r$ and $mr^2$ integral, the subtracted information
equals that of the first $mr^2$ input increments about a move,
by Gaussian regression. Indeed the normalized prefix sum and
the full sum have correlation $r$, and the prefix deviations carry
no further information. The information increments are nondecreasing
by independence and exchangeability before revealing the move.
This proves the entropy bound by the Gaussian mean estimate
of Lemma~\ref{lem:increments}, since
$\langle T_0,e_0\rangle=o(1)$ by the score and
$\|T_0\|^2=d+w+b$. We only use rational $r$.
Reversibility and $U_{i+1}=lU_i+v e_i$ on edges give
$\E[e_0\mid X_1]=v U_1-l m_1$ up to vanishing errors.
Also $\langle U_1,m_2\rangle=vb+o(1)$ by conditioning
$U_1$ on $X_2$. Therefore
\[
 \langle e_0,e_1\rangle=-lb+o(1),\qquad
 \langle e_0,e_2\rangle=v^2b-lg+o(1).
\]
Expanding the square of $D$ gives the norm formula.

For the score use $K_0/(at)=K_1/(at)+e_0+\sum_j\Delta T_{0,j}$
and the analogous identity with $K_1$ and the sum of $B$,
up to vanishing mean square errors. By regression the latter
sum has score $r+o(1)$ against $e_2$ after division by $at$.
The same prefix property gives
\begin{align*}
 \langle T_0,e_1\rangle&=b+\langle T_0,F'_1\rangle+o(1),\\
 \langle T_1,e_2\rangle&=b+\langle T_1,P_2\rangle+o(1),\\
 \langle T_0,e_2\rangle&=g+\langle T_0,G_1+P_2\rangle+o(1).
\end{align*}
Indeed the average of $T_i$ given $X_{i+1}$ equals
$m_{i+1}+o(1)$ in mean square by the reverse mean identity above.
For the last line first project $e_2$ onto $m_2+P_2$,
then $m_2$ onto $N_1+G_1$ in its pairing with $T_0$.
The resulting mean pairing is $\langle m_1,N_1\rangle=g$.
The same projections against $F'_0$ give the last identity
of the statement. Finally the first two score pairings
contribute $l^2+l(1-lb+b)$, and the third contributes
$r-lb+b+v^2b-lg+g$, apart from the displayed array
terms and vanishing errors. This gives the claimed score.
All these calculations allow the moment perturbation and
loops as in Lemma~\ref{lem:mark}; on exceptional
paths one uses $(U_3-l^3U_0)/v$ for the endpoint test, since
the two versions of $D$ differ only there and all directions
come from a polynomial family of bounded vectors.
\end{proof}

\begin{lemma}[The prediction at the last move]
\label{lem:shift}
At one increment of Lemma~\ref{lem:arrays} put $Y:=J_0-(1-k)F'_0$,
$B:=\langle Y,F'_1\rangle$, $q:=(1-k)^2$,
$D_j:=\|\E[Y\mid X_0,X_1]\|^2$ and $d_0:=1-h^2$.
Write $d_j,w_j$ for the energies of $J_0,F'_0$ at this index
and $w_j^{(1)},w_j^{(2)}$ for the linear and higher parts of $w_j$.
Let $0<h,\xi<1$, $y>0$, $\beta:=-(1-k)\alpha$ and put
\begin{align*}
 m&:=1+(1-h\xi)\beta,\\
 D_0&:=(1+(1-\alpha)^2+\xi^2\alpha^2+2h\xi(1-\alpha)\alpha)/d_0,\\
 W_0&:=(q+(1+\beta)^2+\xi^2\beta^2-2h\xi(1+\beta)\beta)/d_0.
\end{align*}
Here $m$ denotes a scalar, not the number of increments.
Up to errors vanishing in weighted absolute sum,
\begin{align*}
 2\langle Y+J_1-F'_1,P_2\rangle
 &\ge 2r(\alpha+m/(yd_0))B-ry(w_j^{(1)}+w_j^{(2)}/\xi^2)\\
 &\quad-r(D_0d_j+W_0w_j-\xi^2\alpha^2D_j)/y.
\end{align*}
\end{lemma}
\begin{proof}
At $X_2$ let $F'_2$ be the centered prefix prediction
using the second output array before mixing in the independent
Gaussian. This is a function of the state and output prefix;
it does not require changing the walk. By stationarity and
reflection of the input and output at alternate moves,
\[
 \langle\alpha J_1+\beta F'_1,F'_2\rangle
 =\langle\alpha J_0+\beta F'_0,F'_1\rangle+o(1).
\]
Indeed both adjacent pairs use the same transition and
increment coupling, with both factors negated under reflection.
The output prefix has the standard law given $X_2$.

Write $F'_2=\sum_{i\ge1}f_i$ for its Hermite expansion
in this prefix at each state and index. By the multiplier
identity of Lemma~\ref{lem:arrays},
\[
 P_2/r=\sum_{i\ge1}r^{i-1}f_i,\qquad
 \sum_{i\ge1}\|f_i\|^2=w_j+o(1).
\]
Put $L:=\alpha J_1+\beta F'_1$ and
$A:=Y+J_1-F'_1-L$. Subtracting $\langle L,F'_2\rangle$
from $\langle A+L,P_2/r\rangle$ gives the sum of
$\langle t_i A-(1-t_i)L,f_i\rangle$, where $t_i:=r^{i-1}$.
For each summand project $A,L$ onto the corresponding
orthogonal subspace, obtaining $A_i,L_i$. For $0\le t\le1$, convexity and two square completions give
\[
 \|t A_i-(1-t)\xi L_i\|^2\le
 \frac{\|A_i\|^2+2h\xi\langle A_i,L_i\rangle+\xi^2\|L_i\|^2}{d_0}.
\]
Indeed the differences at $t=1,0$ are the squares of
$h A_i+\xi L_i$ and $A_i+h\xi L_i$ divided by $d_0$.
For $i=1$ we need only the first endpoint. For $i\ge2$,
$\xi(r^{i-1} A_i-(1-r^{i-1})L_i)$ is a convex combination
of $A_i,-\xi L_i,0$ with weights $\xi r^{i-1},1-r^{i-1}$
and $(1-\xi)r^{i-1}$. Thus its squared norm has the same
upper bound.

Complete the square against $f_i$ with parameter $y$
at degree one and $y/\xi^2$ at all other degrees. Write $Q(A,L):=(\|A\|^2+2h\xi\langle A,L\rangle+
\xi^2\|L\|^2)/d_0$. Each positive-degree term $f_i$ has
zero mean given $X_1,X_2$ since the output prefix is standard
given the state history. Taking the projections onto their
individual spans and writing $\Pi$ for this conditional expectation,
the sum of the quadratic costs is at most
\[
 (Q(A,L)-Q(\Pi A,\Pi L))/y
 \le (Q(A,L)-\xi^2\|\Pi L\|^2)/y .
\]
The last step completes the square in $\Pi A$. By stationarity
$\|\Pi L\|^2=\alpha^2D_j$. Expanding the first form using
$J_1\perp Y,F'_1$ and $J_0\perp F'_0$ gives
$D_0d_j+W_0w_j-2m B/d_0$. Restore the subtracted pairing
and multiply by $r$.
\end{proof}

\begin{lemma}[Entropy after three moves]
\label{lem:three}
Apply Lemma~\ref{lem:arrays} with negligible loop probability at
\[
 l\in\{i/10^4:7691\le i\le9200\}\cup\{i/10^3:751\le i\le999\},\qquad i\in\mathbb Z.
\]
Write $v:=l-0.72$ for
the parameter formulas only. Use
\begin{align*}
 r&:=0.255-0.1v-0.7v^2,\quad z:=0.708+0.05v-v^2,
 \quad k:=0.696+0.53v,\\
 T&:=2.81,\qquad t_0:=0.74+0.5v,\qquad
 \delta:=0.138+0.08v,\\
 h_1&:=0.41+0.58v,\quad y_1:=8.83+17.8v+40v^2,\quad
 \xi_1:=0.655+0.47v,\\
 h_2&:=0.537+0.45v,\quad y_2:=4.273+8.9v+20v^2,\quad
 \xi_2:=0.991.
\end{align*}
Let $C_j:=\E[J_{0,j}-(1-k)F'_{0,j}\mid X_0,X_1]$, $D_*:=\|\sum_j\Delta C_j\|^2$
and let $\epsilon:=1/5$.
Then
\[
 H_3\ge R_3(l)+a^2\epsilon D_*-o(1),\quad
 R_3(l):=a^2(1-r^2+2z(l^2+l+r)-z^2(1+l^2+l^4)).
\]
\end{lemma}
\begin{proof}
Take the number of increments divisible by the denominators
of $r^2,\delta$. In the conditional entropy calculation of
Lemma~\ref{lem:arrays} charge the information of the first
fraction $r^2$ to the first fraction $\delta$, with multiplier
$r^2/\delta$. This is valid by monotonicity. Thus $c(d+w)$
can be replaced by $\sum_j\Delta\gamma_j(d_j+w_j)$, with
$\gamma_j:=1-r^2/\delta$ on $v_j<\delta$ and one elsewhere.
Indeed each normalized information increment is at least
$1+b+d_j+w_j-o(1)$ by conditional centering and the equal
score at every index by exchangeability.

In Lemma~\ref{lem:increments} test the first input against
$a(z(D-t_0m_0)-kF'_{0,j})$ at endpoint $X_3$.
Put $U:=T+2z^2t_0$. Using $Y,B,q$ from Lemma~\ref{lem:shift}
with array averaging, we have
\begin{align*}
 V&:=c+4z(1-l^2)+4z^2l^4+z^2(2t_0l^2-t_0^2),\\
 G&:=2z(1-l+zl^3)+2z^2t_0l,\qquad \theta:=l-G/(2U),\\
 R&:=c+2z(l^2+l+r)-z^2(1+l^2+l^4).
\end{align*}
Thus the lower bound on $H(X_3\mid X_0)/(a^2\log E)$ is
\begin{align*}
 R&+Vb+Gg+(U-T)u+\sum_j\Delta\gamma_j(d_j+w_j)+(2zkl^2-k^2)w+2zlB\\
 &+2z\langle Y+k\theta F'_1,G_1\rangle
 +2zk\langle F'_0,(l-\theta)m_1+N_1\rangle\\
 &+2z\langle Y+J_1-F'_1,P_2\rangle-o(1).
\end{align*}
Indeed $\langle D,m_0\rangle=l^2 b+lg+u$ by reversibility,
and stationarity gives $\langle F'_0,m_1\rangle
=\langle F'_1,m_2\rangle=\langle F'_1,G_1\rangle$.
Use this identity to transfer the term with $\theta$.

Complete the two squares in the second line with parameters
$T,U$, respectively, using the prefix bounds of Lemma~\ref{lem:arrays} with
$l-\theta$ in the last pairing. Their total is at least
\begin{align*}
 &-T(b-u)-U((l-\theta)^2b+2(l-\theta)g+u)\\
 &\quad-\frac{z^2}{2T}(d+(q+k^2\theta^2)w+2k\theta B)
 -\frac{z^2 k^2}{2U}w-o(1).
\end{align*}
This cancels both $g$ and $u$. On each block suppress its index and use Lemma~\ref{lem:shift} with
\[
 A:=\frac{l-zk\theta/(2T)+r/(yd_0)}
               {1-(1-k)(1-h\xi)/(yd_0)},\qquad
 \alpha:=-A/r,\qquad \beta:=(1-k)A/r .
\]
All denominators in $A$ are positive. This gives
$A=l+rm/(yd_0)-zk\theta/(2T)$.  Thus the remaining coefficient
of $B$ vanishes. The coefficients of $d_j,w_j^{(1)},w_j^{(2)}$
on block $i$ are respectively, with $\gamma_1:=1-r^2/\delta$ and $\gamma_2:=1$,
\begin{align*}
 D_i^*&:=\gamma_i-z^2/(2T)-zrD_0/y,\\
 W_i^*&:=\gamma_i+2zkl^2-k^2-z^2(q+k^2\theta^2)/(2T)
           -z^2k^2/(2U)-zr(y+W_0/y),\\
 W_i^{**}&:=W_i^*-zry(\xi^{-2}-1).
\end{align*}
The coefficient of $D_j$ is $K_i:=zr\xi^2\alpha^2/y$.
The fraction of the energy on the first block is $\delta^2$
for linear terms and at most $\delta^3$ for higher terms by
Lemma~\ref{lem:hermite}, up to vanishing additive errors.

Substitution at the indicated odds using rational arithmetic gives
$0<r^2<\delta<1$, $0<h_i,\xi_i<1$ and the denominator in $A$
above $0.92$. The following five quantities all exceed $0.001$:
\[
 V-T-G^2/(4U),\quad \min_i D_i^*,\quad W_2^{**},\quad
 \delta^2 W_1^*+(1-\delta^2)W_2^*,\quad
 \delta^3 W_1^{**}+(1-\delta^3)W_2^{**}.
\]
The reciprocal of $\delta/K_1+(1-\delta)/K_2$ exceeds $0.213$.
Weighted Cauchy--Schwarz gives $\sum_j\Delta K_{i(j)}D_j\ge\epsilon D_*$
where $i(j)$ denotes the block of $j$. This proves the claim.
\end{proof}

\subsection{The remaining moves}

\begin{lemma}[Information from a fresh first move]
\label{lem:last}
In the negligible loop case of Lemma~\ref{lem:binary}, let
$k:=6$ and take $l=i/10^4$ with $7691\le i\le9200$.
Set $\tau:=0.65$ for $l\le0.8$ and $\tau:=0$ otherwise.
Put $m:=2\tau-\tau^2$ and, for $4\le i\le k$,
\begin{align*}
 s_i&:=(-l)^i,\quad r_i:=\frac{(l+s_i)(1-s_i)}{1+l},\qquad
 b_i:=\frac{(-1)^i(1-l)-2l^i}{1+l},\\
 z_i&:=\frac{l^{i-1}+l^i}{1-l^{2i}-mr_i},\qquad
 R_k:=R_3+\sum_{i=4}^k z_i(l^{i-1}+l^i).
\end{align*}
Then $H_k\ge R_k-o(1)$, with $R_3$ from Lemma~\ref{lem:three}.
\end{lemma}
\begin{proof}
We give the calculation up to the spectral expansion also for
$k\in\{4,6\}$ at $\tau=1$ with any fixed $0<l<1$, for use in
Lemmas~\ref{lem:short_rate} and~\ref{lem:joint_six}. In that case
$R_k-R_3$ denotes only the sum from $4$ to $k$ above.
For each $i$ use the first input $K$ of Lemma~\ref{lem:arrays}
and then independent transitions with matrix $P$. Conditioning
also on $X_1$ gives $H(X_i\mid K,X_0)\ge H_{i-1}\log E$.
Write $\mu$ for the spectral measure of $-P$ at $W$ with
stationary weights and $c_j:=\int x^j\d\mu(x)$.
Then $c_0=1+o(1)$ and $c_1=l+o(1)$. Set $Z_i:=U_i-l^i U_0$,
$Y_i:=I_0Z_i$. By the reverse mean of the marked Gaussian
in Lemma~\ref{lem:arrays} and independence after the first edge,
\[
 \E[\langle K/t,Z_i\rangle]=\E[\langle U_0+U_1,U_i\rangle]+o(1)
 =c_i+c_{i-1}+o(1).
\]
Since the marginals
equal $p+o(1)$, the conditional probability of $I_i=1$
given $I_0=1$, averaged with the walk weights, is
$p+(1-p)(-1)^i c_i+o(1)$. Expanding the square on $I_0=1$
gives
\[
 \E[\langle Z_i,Y_i\rangle]
 =\E[\|Y_i\|^2]=r_i+b_i(c_i-l^i)+o(1).
\]
Indeed the square there is $(I_i-(l+s_i)/(1+l))^2/(p(1-p))$.
In particular $1-l^{2i}-r_i=(1-s_i)(1+ls_i)/(1+l)>0$, so $z_i$ is well defined.

Use the endpoint test $D_i:=z_i(Z_i-\tau Y_i)$.
The Gaussian mean inequality and completion of a square give
\[
 H_i-H_{i-1}\ge
 2\E[\langle K/t,D_i\rangle]-\E[\|D_i\|^2].
\]
Here $\E[\|Z_i\|^2]=1+l^{2i}-2l^ic_i+o(1)$ by stationarity.
When $\tau=0$ use $c_j\ge l^j-o(1)$ for $3\le j\le k$.
Indeed the tangent to $x^j$ at $l$ lies below it on $[-1,1]$:
for odd $j$ check also $-1$ by $jl^{j-1}+(j-1)l^j\ge1$
at the lower endpoint of the range, and use concavity on
$[-1,0]$. Thus summing and using Lemma~\ref{lem:three} suffices.

Otherwise put $u_i:=\tau z_i$.
Put $f:=\sum_i u_i((-P)^{i-1}-l^{i-1}{\rm Id})W$.
Condition on the first labeled edge and input. The conditional
mean of $U_i$ is $-((-P)^{i-1}W)(X_1)$. On an edge
$I_0(U_1-lU_0)=0$ by exclusion. Hence the conditional
mean of the sum of the $Y_i$ with weights $u_i$ is
$-I_0 f(X_1)$ up to vanishing errors. We may replace
$f(X_1)$ here by $B:=f(X_1)-(Pf)(X_0)$ in the pairing,
since $K$ is centered given $X_0$.

Use the first increment array of Lemma~\ref{lem:arrays}.
Its joint law with the first edge is unchanged. With increment width
$\Delta$, the conditional drift at index $j$ in units
of $at\Delta$ is
\[
 e_0+T_{0,j}=e_0-F_{0,j}+J_{0,j}.
\]
Both $I_0 e_0$ and $I_0 F_{0,j}$ vanish up to negligible
errors: the first by exclusion, and the second by conditioning
the same identity on $X_0$ and the input prefix. Thus
\[
 \E[\langle K/t,I_0 B\rangle]
 =a\sum_j\Delta\E[\langle C_j,I_0 B\rangle]+o(1).
\]
Indeed $I_0F'_{0,j}=0$ as well, and $I_0B$ is a function of
the first edge, so the conditional expectation defining $C_j$
in Lemma~\ref{lem:three} preserves the pairing. Its coefficient
$k$ there, distinct from the number of moves here, can be any
fixed coefficient on each block in this identity.
All errors in pair tests can be taken after projecting
$K/t$ onto the first edge by conditional expectation.
This projection has bounded mean square by the Gaussian
mean inequality and $H(X_1\mid X_0)=O(\log E)$.
In particular the loop classes of vanishing mass contribute
$o(1)$ for the bounded tests used here. Multiplication by
$I_0$ in the pair tests denotes multiplication of the
indicator polynomials before passing to moment vectors.
For the terms involving $F_{0,j}$ expand this conditional
average of edge residuals before taking inner products.
All these identities involve bounded degree and bounded
coefficient sums. The perturbations of
Lemma~\ref{lem:local_laws} are therefore negligible.

Since $I_0$ and $1-I_0$ are complementary indicators,
$\E[\|I_0 B\|^2]\le\E[\|B\|^2]+o(1)$ by positivity
of the squared norm of $(1-I_0)B$. By stationarity and
conditional centering we have
\[
 \E[\|B\|^2]=\|f\|^2-\|Pf\|^2
 =\int(1-x^2)(\sum_i u_i(x^{i-1}-l^{i-1}))^2\d\mu(x).
\]
For $j\ge2$ put
\[
 P_j(x):=\sum_{k=0}^{j-2}(j-1-k)l^{j-2-k}x^k,\qquad
 A(x):=\tau\sum_{i=4}^k z_i\sum_{j=0}^{i-2}l^{i-2-j}x^j,
\]
and define
\[
 S:=\sum_{i=4}^k(2z_i P_{i-1}
 +(2z_i(1+z_i l^i)+mz_i^2 b_i)P_i).
\]
Since $c_0=1+o(1)$ and $c_1=l+o(1)$, we have
$c_j-l^j=\int(x-l)^2P_j(x)\d\mu(x)+o(1)$.
Substitute in the tests and use
the preceding variance bound and Cauchy--Schwarz. With
$B:=\int(x-l)^2(1-x^2)A(x)^2\d\mu(x)$ we obtain
\[
 H_k-H_3\ge R_k-R_3+\int(x-l)^2 S(x)\d\mu(x)
 -2a\sqrt{D_*B}-o(1).
\]

For $k=6$ at $\tau=0.65$ and
$0.7691\le l\le0.8$, the degree-ten Bernstein coefficients of
$\epsilon S(x)-(1-x^2)A(x)^2$ exceed $2.67$ on each of the
four intervals with endpoints $-1,0,1/2,3/4,1$. Explicitly, for
each of the $310$ values and each interval $[b,c]$ expand
at $x=b+(c-b)y$ as $\sum_j f_jy^j$ and compare
$\sum_{j=0}^i f_j\binom{i}{j}/\binom{10}{j}$ for
$0\le i\le10$. These are the
coefficients in the nonnegative
basis $\binom{10}{i}y^i(1-y)^{10-i}$ summing to one.
Thus the integral at $S$ is at least $B/\epsilon$.
Adding Lemma~\ref{lem:three} leaves the nonnegative square
$(a\sqrt{\epsilon D_*}-\sqrt{B/\epsilon})^2$.
\end{proof}

\subsection{The joint six-step estimate}

\begin{lemma}[Information in the last input]\label{lem:indicator_time}
In Lemma~\ref{lem:arrays} use eight equal time intervals and
parameters $0<\rho<1$, $0<\gamma\le1$ constant on each interval.
Use bars for time averages, $s:=(j-1)/m$ and put
\[
 R(s):=\int_0^s\rho(u)\d u,\qquad V(s):=\int_0^s\rho(u)^2\d u,
 \qquad c:=1-V(1).
\]
Replace the last input by $A_{2,j}:=\rho B_j+\sqrt{1-\rho^2}B'_j$
with the arrays in that lemma. The score identity holds with
$R(1)$ in place of $r$. Put $U:=\E[K_0\mid X_0,X_1]$,
$C:=\E[UU^*\mid X_0]$ and $M_i:=\E[\tr[C^i]]/(at)^2$.
If $\bar\gamma<c$ and for $i=1,2$,
\[
 c_i<\frac{1-(1-c)^{i+1}}{i+1}-\overline{s^i\gamma}-(c-\bar\gamma),
\]
then
\[
 \frac{H(X_3\mid X_0,A_0)}{a^2\log E}
 \ge c(1+b)+\overline{\gamma(d_j+w_j)}+c_1M_2+c_2M_3-o(1).
\]
Here $d_j,w_j$ are as in Lemma~\ref{lem:shift}.
\end{lemma}
\begin{proof}
The input sum is still standard given the states. Regression of
$\sum B_j$ on it has coefficient $R(1)$. The sufficient statistic
in $B$ for the sum is $\sum\rho B_j$ of covariance $V(1)I$.
Thus as in Lemma~\ref{lem:arrays}, for $mV(1)$ integral the
conditional entropy dominates the information in the last $mc$
increments of an ordinary input given the preceding ones.

Condition on $X_0$, suppress the step subscript on $A_0$ and put
$G_i:=\sum_{j<i}A_j$, $s_i:=(i-1)/m$,
$Z_i:=\E[A_i\mid X_0,X_1,A_{<i}]/\Delta$ and $C_i:=\E[Z_i Z_i^*]$.
By exchangeability $Z_i$ is a martingale starting at $U$.
We have $0\preceq C\preceq I$ by conditional expectation.
The vector $G_i-s_i U$ is uncorrelated with $U$, has covariance
$s_i(I-s_i C)$ and cross covariance $-s_i C$ with $Z_i-U$,
by regression on $K_0$ and $\E[Z_iG_i^*]=0$.
Expanding the second moment of
$Z_i-U+C(I-s_i C)^{-1}(G_i-s_i U)$ gives
$C_i\succeq C(I-s_i C)^{-1}$.
For $j>i$ the cross covariances of $Z_i,Z_j$ with $G_j-G_i$
are $(s_j-s_i)C_i,0$, respectively. Expanding the second moment
of $Z_j-Z_i+C_i(G_j-G_i)$ gives
$C_j-C_i\succeq(s_j-s_i)C_i^2$.

Refine the Gaussian increments arbitrarily. At old times the
additional prefix information is an independent Gaussian bridge,
so the old conditional drifts do not change. Sum the last
inequality on the refinement, using monotonicity of the trace
of the square on positive matrices. Taking a limit gives
\[
 \tr[C_j-C_i]\ge
 \int_{s_i}^{s_j}\tr[C^2(I-uC)^{-2}]\d u .
\]
Consequently the normalized squared drift minus $s M_2+s^2 M_3$
is nondecreasing in time, by the power series. The last fraction
$c$ of the times majorizes any weights in $[0,1]$ of mean $c$ on
this difference. Increase $\gamma$ to have that mean. Each of its
first two moments increases by at most $c-\bar\gamma$. The squared
drift is $1+b+d_j+w_j+o(1)$ by the score calculation of
Lemma~\ref{lem:arrays}. Keep the constant part and drop the
increased weights on $d_j+w_j$. The Gaussian mean bound in
Lemma~\ref{lem:increments} and the two moment inequalities give
the result. Riemann errors vanish since $M_i\le M_1=O(1)$ by
the whole-input information bound.
\end{proof}

\begin{lemma}[The low degrees]\label{lem:indicator_low}
Let $a_i$ be the squared Gaussian degree-$i$ norm of
$\E[e_0-m_0\mid X_0,K_0]$. For $0.71925\le l\le0.769$ put
$q:=1-l$, $t_0:=3.45$, $s_0:=3.55$ and
\begin{align*}
 d&:=\frac{(t_0^2+s_0^2/2)^2}{352}
 +\frac{2(t_0^2+2s_0+s_0^2)^2}{164}
 +\frac{6t_0^2s_0^2}{124}+\frac{3s_0^4}{224},\\
 w&:=2t_0-qt_0^2+0.114(4t_0s_0-2qs_0^2-d).
\end{align*}
Then $w a_1-88b-41a_2-31a_3-28a_4\le0.222/(lq)+o(1)$.
\end{lemma}
\begin{proof}
Put $B:=1-I_0$, $\sigma^2:=pq$ and
$F:=\E[qB+\sigma e_0\mid X_0,K_0]$ as indicator polynomials.
On an edge $qB+\sigma e_0=B(1-I_1)$ by exclusion, and on a
loop this is $qB$. Let $Z$ be the linear Gaussian part of $F$,
$U:=\E_{K_0}[Z^2]$, $\mu:=\E_{K_0}[F]=qB+\sigma m_0$.
Inside the projection $B$ we have $0\le U\le\mu(B-\mu)\le B/4$
against squares. Indeed $\mu-\mu^2-U$ is the expectation of
$F-F^2+(F-\mu-Z)^2$. Expand $F-F^2$ using two independent
moves given the input, as nonnegative multiples of local events.
The last inequality follows by squaring $\mu-B/2$.

Write $A:=0.65+18(u-0.05)$, $t':=4+5(u-0.05)$,
$s':=7.69-27(u-0.05)$ and $P:=A^2+(t')^2u+2(s')^2u^2$.
Evaluate at $u=U$ and use the nonnegative expectation of
$F(A-t' Z+s'(Z^2-U))^2$, expanding $F$ in local events.
The components of the square in the Gaussian Hermite powers of
$Z$, of squared norms $i!U^i$, have coefficients
\[
 P,\quad -2At'-4t's'U,\quad (t')^2+2As'+4(s')^2U,
 \quad -2t's',\quad (s')^2 .
\]
Pair the constant with $qB$, and $P-1.52$ with $\sigma m_0$
since the latter has mean zero. The linear pairing is
$-(2At'+4t's'U)U$. Use $xy\le D x^2+y^2/(4D)$ on the other
pairings with $D=88,41,31,28$ for the centered constant and
degrees $2,3,4$. Since $\E_{\mathrm{col}}[U]=\sigma^2 a_1$ including
the starting average, the left side of the claim multiplied by
$\sigma^2$ is bounded by $\E_{\mathrm{col}}[B D_l(U)]+o(1)$, where
\begin{align*}
 D_l(u)&:=qP+(w-2At'-4t's'u)u+(P-1.52)^2/352\\
 &\quad+2u^2((t')^2+2As'+4(s')^2u)^2/164
 +24(t')^2(s')^2u^3/124+24(s')^4u^4/112 .
\end{align*}
Expand $D_l(x/4)$ in powers of $x$ and use the Bernstein rule
of Lemma~\ref{lem:agreement} with degree $1024$. The largest
coefficients at the two endpoints of the range are below
$0.21889,0.18992$, respectively. The coefficients are affine
in $l$. Substitution of $4U$ is valid: in
$(4U)^j(B-4U)^{1024-j}$ even powers are squares, and for odd
powers use the sum of squares for $4U$ and positivity of $B-4U$
against each square. The basis sums to $B$. Take the fixed degree
in Lemma~\ref{lem:local_laws} sufficiently large for these
products. The linear Gaussian coefficients have polynomial
coefficient sums by Bessel's inequality, and fixed powers preserve
this property. Thus the perturbations are negligible.
Now $\E_{\mathrm{col}}[B]=1/(1+l)$ gives the result.
\end{proof}

\begin{lemma}[Two predictions on the same edge]\label{lem:joint_predict}
Use Lemmas~\ref{lem:indicator_time} and~\ref{lem:shift}, allowing $0<\xi\le1$. Write
$C_j:=\E[Y\mid X_0,X_1]$, $\Lambda:=(1-h\xi)\alpha$,
$R_*:=zr/(yd_0)$ with $r,z>0$. For $s=(j-1)/m$ put
\[
 D_i(s):=\frac{V(s)^i}{r^2}
 +\frac{2h}{\xi}(\frac{R(s)^i}r-\frac{V(s)^i}{r^2})
 +\frac{s^i-2R(s)^i/r+V(s)^i/r^2}{\xi^2}.
\]
For each increment and any $t'$ we have, up to errors vanishing
in weighted absolute sum,
\begin{align*}
 2z\langle Y+J_1-F'_1,P_2\rangle
 &\ge 2(zr\alpha+R_*(m+t'))B-zry\sum_{i\ge1}a_iD_i(s)\\
 &\quad-zr(D_0d_j+W_0 w_j)/y
 +(zr\xi^2\alpha^2/y+R_*)\|C_j\|^2\\
 &\quad+R_*(2t'((1-\Lambda)b-\Lambda k w_j)-(t')^2(1-b)).
\end{align*}
Here $m$ in the coefficient of $B$ is the scalar in
Lemma~\ref{lem:shift}.
\end{lemma}
\begin{proof}
Use $A,L,Q$ of Lemma~\ref{lem:shift}. In the second output prefix
write $f_i,g_i$ for the degree-$i$ components of the unrefreshed
$F'_2$ and the actual $P_2$. Their squared norms are $a_i s^i$ and $a_i V(s)^i$, and
their pairing is $a_i R(s)^i$. Indeed the
conditional Gaussian generating function for coefficients
$d_j=1$ or $d_j=\rho$ is
\[
 \exp(\langle t,\sum_{u<j}d_u B_u\rangle
       -\|t\|^2\sum_{u<j}\Delta d_u^2/2).
\]
The expected product for two lists has exponent
$\langle t,t'\rangle\sum_{u<j}\Delta d_ud'_u$.
Compare homogeneous terms as in Lemma~\ref{lem:hermite}.
Subtract $\langle L,F'_2\rangle=\alpha B+o(1)$ from
$\langle A+L,P_2/r\rangle$. The degree-$i$ pairing is against
$(g_i/r,g_i/r-f_i)$. The inverse of the matrix of $Q$ has
diagonal $1,\xi^{-2}$ and off-diagonal $-h/\xi$. Its cost on
this pair is exactly $a_i D_i(s)$.

Complete squares as in Lemma~\ref{lem:shift}, projecting this
time onto the span of each pair. These spans are orthogonal to
all functions of the three states. Thus with $\Pi$ denoting
conditioning on those states we retain
\[
 (zr/y)Q(\Pi A,\Pi L)
 =zr\xi^2\alpha^2\|C_j\|^2/y+R_*\|\Pi(A+h\xi L)\|^2 .
\]
The second input is standard given the first edge, so the
projection of $A+h\xi L$ onto that edge is $C_j$.
In the orthogonal complement take the tangent at $t'(e_1-m_1)$.
The pairing with $e_1-m_1$ is
$B+(1-\Lambda)b-\Lambda k w_j$: project against $Y$ by the
backward prefix property and use $\langle J_1-F'_1,e_1\rangle=b$,
$\langle F'_1,e_1\rangle=w_j$ by the score and conditional
expectation. The squared norm of $e_1-m_1$ is $1-b+o(1)$.
Expanding the unprojected form as in Lemma~\ref{lem:shift}
proves the estimate.
\end{proof}

\begin{lemma}[The common edge remainder]\label{lem:edge_remainder}
Use $Q:=-P$ on states, $m:=(Q-l)W/v$,
$L_f:=-(f(Q)m)(X_1)$, $B_f:=L_f-\E[L_f\mid X_0]$ and
$\d\nu:=(x-l)^2\d\mu/v^2$, with $\mu$ of Lemma~\ref{lem:last}.
For a block parameter $p'$ write $R_j:=C_j-p'e_0$.
For positive block weights $S$ put $\kappa:=\bar S$ and let
$S_0,p'_0,k_0$ denote first-block values. Set
\[
 C_1:=0.0084,\quad C_2:=0.0027,\quad e:=0.94,\quad
 \delta:=0.28,\quad
 D:=8(1+\delta)/S_0-C_2/(C_1(C_1+C_2)).
\]
Suppose $D>0$. Let $\Pi$ denote multiplication by $I_0$,
$|\beta|<1$, and put $h:=(1-\beta)r_*+(1-l)A$ for polynomials
$r_*,A$. Then
\begin{align*}
 &C_1M_2+C_2M_3+\overline{S\|R_j\|^2}
 -2\overline{\langle R_j,B_{r_*}+(1-l)S\Pi B_A/\kappa\rangle}\\
 &\qquad\ge\sum_{i\ge1}a_i E_i-\int J(x)\d\nu(x)-o(1),
\end{align*}
where, with $b_*:=0.36$,
\begin{align*}
 E_1&:=C_1(2e(1+p'_0-k_0/16)-e^2)-(C_1e)^2D,\\
 E_i&:=-C_1e/(2i\cdot8^{2i-1})\quad(i\ge2),\\
 J(x)&:=(1-x^2)(\overline{1/S}+1/(8\delta S_0))r_*(x)^2\\
 &\quad+\frac{(1-x^2)(h(x)^2+(h(x)-b_*)^2)+(x+x^2)b_*^2/2}
 {\kappa(1-\beta^2)} .
\end{align*}
\end{lemma}
\begin{proof}
Use $U,C$ of Lemma~\ref{lem:indicator_time}. Put
$L:=\E[(e_0-m_0)K_0^*\mid X_0]$, $B_*:=LU$ and $D_1:=U/(at)$.
Then $\|L\|^2=a_1$ in mean squared Hilbert--Schmidt norm,
$\|B_*\|^2\le a_1$, $\langle e_0,B_*\rangle=a_1$ and
$\langle D_1,B_*\rangle=\langle C/(at),L\rangle$.
Complete the square in $C/(at)$ with right weight $C_1I+C_2C$.
Since $(C_1+C_2x)^{-1}\le1/C_1-C_2x/(C_1(C_1+C_2))$ on $[0,1]$,
\[
 C_1M_2+C_2M_3\ge 2C_1e\langle D_1,B_*\rangle-C_1e^2a_1
 +\frac{(C_1e)^2 C_2}{C_1(C_1+C_2)}\|B_*\|^2 .
\]
By exchangeability,
$R_j=D_1-(1+p')e_0+m_0+k\E[F'_0\mid X_0,X_1]$.
Projecting $F'_0$ first onto the full input sum gives degree
multiplier $s^i$ by Gaussian regression. Thus
\[
 2\langle F'_0,B_*\rangle\le2s a_1+\sum_{i\ge2}s^{2i-1}a_i
\]
by Young's inequality with weights $1/s,s$, also at zero by
continuity. Substitute for $D_1$ on the first eighth only and
average there. The average of $s$ is $1/16+o(1)$ and that of
$s^{2i-1}$ is at most $1/(2i\cdot8^{2i-1})$.

The remaining cost by a single completion in $R_j$ is
\[
 \overline{S^{-1}\|B_{r_*}+(1-l)S\Pi B_A/\kappa
             -8C_1e{\bf1}_{s<1/8}B_*\|^2}.
\]
Here $B_*\perp\Pi B_A$ up to negligible errors. For each fixed
outgoing edge, the row $(\Pi B_A)^*L$ has norm bounded by the
root mean square pairing of its test with $e_0-m_0$ by Bessel's
inequality. This is exponentially small by exclusion on every
outgoing edge before the Gram perturbation. Also $\|U\|=O(t)$.
For the other cross term on the first block use Young's inequality
with factors $1+1/\delta,1+\delta$. After subtracting the preceding
credit, the cost on $B_*$ is at most $(C_1e)^2Da_1$.

By conditional centering $\|B_f\|^2=\int(1-x^2)f(x)^2\d\nu(x)$.
The two terms involving $\Pi$ together equal
$(\|\Pi(B_{r_*}+(1-l)B_A)\|^2-\|\Pi B_{r_*}\|^2)/\kappa$.
For any vectors $X,Y$ we have
$(1-\beta^2)(\|X\|^2-\|Y\|^2)=\|X-\beta Y\|^2-\|Y-\beta X\|^2$.
Discarding the last square gives a cost bounded by
$\|\Pi B_h\|^2/(\kappa(1-\beta^2))$.
On the complementary event,
$\|(1-\Pi)B_1\|^2\ge\int(-x-x^2)\d\nu-o(1)$, where $1$
denotes the constant polynomial. Indeed $I_i m_i=0$, so
$\langle m_0,m_1\rangle$ is supported on $I_0=I_1=0$ and the
two restricted norms agree by reversal. Thus
$\|(1-\Pi)m_1\|^2\ge-\langle m_0,m_1\rangle=-\int x\d\nu$.
Centering subtracts at most $\int x^2\d\nu$.
Use $\|(1-\Pi)B_h\|^2\ge b_*^2\|(1-\Pi)B_1\|^2/2
-\|B_{h-b_*}\|^2$ and subtract from $\|B_h\|^2$.
This gives $J$ and proves the claim.
\end{proof}

\begin{lemma}[Six moves with the first prediction]\label{lem:joint_six}
For the odds $0.71925\le l\le0.769$ used in
Lemma~\ref{lem:grid} and Theorem~\ref{thm:list_gain},
use the parameters of Lemma~\ref{lem:six_data}. Take $z_i,r_i,b_i$
from Lemma~\ref{lem:last} at $\tau=1$, and use
Lemmas~\ref{lem:indicator_time}--\ref{lem:edge_remainder}.
Write $k$ for a block coefficient in this calculation. Put
\begin{align*}
 \alpha&:=-\frac{l+g_0-zk\theta/(TH')+r(1+t')/(yd_0)}
 {r(1-(1-k)(1-h\xi)/(yd_0))},\\
 S&:=zr\xi^2\alpha^2/y+R_*+z^2/(TH'),\qquad
 L:=S(p')^2+R_*(t')^2 .
\end{align*}
Then in the negligible loop case $H_6\ge R_6-o(1)$, where
\begin{align*}
 R_6&:=a^2(c-Tg_0^2-\bar L+2z(l^2+l+R(1))-z^2(1+l^2+l^4)
 -0.0021\cdot0.222/(l(1-l)))\\
 &\quad+\sum_{i=4}^6 z_i(l^{i-1}+l^i).
\end{align*}
\end{lemma}
\begin{proof}
For the last three moves let $q_j(x):=\sum_{u=0}^{j-1}l^{j-1-u}x^u$,
$A:=\sum_{i=4}^6 z_i q_{i-1}$ and put
\begin{align*}
 t_i&:=g_i z_i(1-l)/z,\quad V_*:=\sum_{i=4}^6 t_i q_{i-1},\quad
 m_*:=\sum_{i=4}^6 t_i l^{i-1},\qquad d_*:=\sum_{i=4}^6 g_i^2,\\
 f(x)&:=l-\theta+x+V_*(x),\qquad r_*:=-zf .
\end{align*}
Use Lemma~\ref{lem:last} with test
$z_i(Z_i-Y_i)-ag_i k F'_0$ at each increment. The first edge
has the same law as in Lemma~\ref{lem:arrays}. The extra term
has zero fresh score and is supported on $1-I_0$. Given the first
edge the mean endpoint is $l^{i-1}U_1+v L_{q_{i-1}}$ by factoring
$x^{i-1}-l^{i-1}$. Thus in units $a^2$ the extra terms are
$(2zk m_*-k^2d_*)w_j+2zk\langle F'_0,L_{V_*}\rangle$.
The projected score at $Y_i$ sums to
$-2(1-l)\langle R_j,\Pi B_A\rangle$, since $v/a=1-l$
and $I_0U_1=l I_0 U_0$ on edges. Only $D_1$ in $R_j$ survives
multiplication by $I_0$, so this term can use weights $S/\kappa$.
The spectral part is $(1-l)^2\int S_*(x)\d\nu(x)$, with $S_*$
the polynomial $S$ of Lemma~\ref{lem:last} at $\tau=1$.

For the first three moves use the test
$a(z(D-\E[D\mid X_0])-kF'_0)$ and the conditional entropy of
Lemma~\ref{lem:indicator_time}. As in Lemma~\ref{lem:three},
transfer $\theta$ using $\langle F'_0,m_1\rangle=\langle F'_1,G_1\rangle$
at each index. Apply Lemma~\ref{lem:joint_predict}. The two
remaining pairings, including the extra endpoint terms, in units
$2z$ are
\[
 \langle Y-C_j+k\theta F'_1,G_1\rangle+
 k\langle F'_0,B_f\rangle .
\]
Indeed $G_1,F'_1$ have zero mean given the first edge.
Subtract $g_0F'_1$ from $G_1$, restoring
$g_0(B+k\theta w_j)$. The adjusted predictor has squared norm
at most $s\|m_2-N_1-g_0(e_1-m_1)\|^2$ by Lemma~\ref{lem:hermite}.
Since $\overline{sH'}<1$, the first pairing after multiplication
by $2z$ costs at most
\[
 T\|m_2-N_1-g_0(e_1-m_1)\|^2
 +\overline{z^2\|Y-C_j+k\theta F'_1\|^2/(TH')}.
\]
This adds $z^2/(TH')$ to the coefficient of $\|C_j\|^2$.
The coefficient of $B$ vanishes by the choice of $\alpha$.
Expand $S\|C_j\|^2$ about $p'e_0$, using
$\langle C_j,e_0\rangle=b+k w_j+o(1)$.
The second pairing multiplied by $2z$ becomes
\[
 -2\langle R_j,B_{r_*}\rangle+
 2\langle D_1-e_0+m_0-p'e_0,B_{r_*}\rangle .
\]
Apply Lemma~\ref{lem:edge_remainder} and add $0.0021$ times the
nonpositive difference of the two sides in
Lemma~\ref{lem:indicator_low} to the lower bound.

For clarity the resulting coefficients, after subtracting
$R_6/a^2$, are as follows:
\begin{align*}
 D_*&:=\gamma-z^2/(TH')-zrD_0/y,\\
 W_*&:=\gamma+2zkl^2-k^2-z^2((1-k)^2+k^2\theta^2)/(TH')
 -zr(y+W_0/y)\\
 &\quad+2zk(\theta g_0+m_*)-k^2d_*+2k(Sp'-R_*t'\Lambda),\\
 B_*&:=2Sp'+R_*(2t'(1-\Lambda)+(t')^2).
\end{align*}
The drift contributes $\overline{D_*d_j}$. The coefficient at
$a_i$ is
\[
 \overline{s^i W_*-zry(D_i(s)-s^i)}+E_i+0.0021 u_i ,
\]
where $(u_1,u_2,u_3,u_4):=(w,-41,-31,-28)$ and $u_i:=0$ for
$i>4$. The remaining term is the integral against $\nu$ of
\begin{align*}
 \mathcal P(x)&:=(1-l)^2 S_*(x)+c+4z(1-l^2)+4z^2l^4+
 \overline{B_*}-88\cdot0.0021\\
 &\quad+2z(1-l+zl^3)x+z^2(l^2+lx+x^2)^2\\
 &\quad+T(g_0^2-2g_0(l+x)-(1-x^2))\\
 &\quad+2(1+x+\overline{p'}(l+x))r_*(x)
 -2\overline{p'}v^2\frac{r_*(x)-r_*(l)}{x-l}-J(x).
\end{align*}
Indeed $b,g,u$ in Lemma~\ref{lem:arrays} are the first three
moments starting at degree zero of $\nu$, by applying $Q$ to $m$.
Centering $D$ gives the square of $l^2+lx+x^2$.
Reversal gives $\langle e_1-m_1,m_2\rangle=-\int(l+x)\d\nu$
and $\E[D_1-e_0+m_0\mid X_1]=L_{1+x}+o(1)$.
Also $\E[e_0\mid X_1]=vU_1-lm_1+o(1)$, so
\[
 \langle e_0,B_h\rangle=\int(v^2(h(x)-h(l))/(x-l)-(l+x)h(x))\d\nu+o(1)
\]
by $\int(x-l)\d\mu=o(1)$. These identities give the last two
lines. All three coefficient tests hold by Lemma~\ref{lem:six_data},
which proves the assertion.
\end{proof}

\subsection{List estimates for the labeled walk}

\begin{lemma}[The indicator test]
\label{lem:binary}
Suppose the local laws give indicators $I_x$ of common marginal
$p:=l/(1+l)$ excluding each other on edges of an $N$-vertex
graph. For the labeled count use the odds in Lemma~\ref{lem:grid}
and the auxiliary odds in Lemma~\ref{lem:short_rate}. Below
$0.71925$ take the rate of Lemma~\ref{lem:short_rate}. For
$0.71925\le l<0.933$ set $k:=6$ and use $R_k$ of Lemma~\ref{lem:last}
except on $0.71925\le l\le0.769$, where $R_6$ is given by
Lemma~\ref{lem:joint_six}. Put $q:=(l+l^k)/(1+l)$. Set $R(l):=R_k$ if $q\ge0.50003$.
Otherwise set
\[
 t_*:=\min\{1/2,q\}-0.00005,\quad
 l_*:=10^{-3}(\lfloor10^3t_* /(1-t_*)\rfloor-1),\qquad
 R(l):=R_k\frac{R_3(l_*)}{1+R_3(l_*)},
\]
with $R_3$ of Lemma~\ref{lem:three}. For $l\ge0.933$ instead
take $R(l):=\max\{R(0.92),R_3(l)\}$. For every fixed
$1/(1+R(l))<h<1$ we can find $N^{1-h-o(1)}$ independent vertices
with high probability in randomized polynomial time.
\end{lemma}
\begin{proof}
For $l<0.71925$ use the four-step argument of Lemma~\ref{lem:short_rate},
whose auxiliary calls are all at odds above $0.71925$.
For $l\ge0.933$ either thin to odds $0.92$ or use the
three-step argument below directly at $l$. Otherwise for each vertex $x$ form
$A_x:=\{y:\Pr[I_y=1\mid I_x=1]\ge q-0.00002\}$.
In the upper case each $A_x$ is independent by exclusion.
In the lower case $0.751\le l_*<1$ by substitution on the six-step range where $q<0.50003$. Condition on $I_x=1$
and thin on $A_x$ to marginal $p_*:=l_* /(1+l_*)>3/7$.
On any such set of order $M$ growing polynomially with $N$
we can obtain $M^{R_3(l_*)/(1+R_3(l_*))-\gamma}$ independent
vertices for arbitrarily small fixed $\gamma>0$.

Indeed, for each new start take the vertices with conditional
probability above $1/2$ given that the starting indicator is zero.
This is an independent set containing every endpoint of a
three-edge walk from the start. If both endpoints are one,
the middle two are zero, an event of probability $1-2p_*$.
Thus the conditional probability is at least
$(3p_*-1)/(1-p_*)>1/2$. If none of these sets has size at least
$M^{1-h'}$, with $h':=1/(1+R_3(l_*))+\gamma/2$, use
Lemma~\ref{lem:mark} on the normalized indicators
$(I-p_*)/\sqrt{p_*(1-p_*)}$ with scale $M^{h'}$.
A negligible loop probability along a sequence would give
$H_3\le1/h'-1+o(1)$ by recording the endpoint, its label and
an exception flag, contradicting Lemma~\ref{lem:three}.
Thus the matching test supplies the asserted set.

Put $\beta:=R(l)/R_k$. Choose a fixed $b$ strictly between
$(1-h)/\beta$ and $h R_k$. If $|A_x|\ge N^b$ for some $x$,
the previous procedures suffice with small enough $\gamma$.
Otherwise use Lemma~\ref{lem:mark} on $W_x:=(I_x-p)/\sqrt{p(1-p)}$
at scale $E:=N^h$. Adjacent vectors have inner product $-l$ up
to the perturbation of Lemma~\ref{lem:local_laws}. In the negligible
loop case Lemma~\ref{lem:labels} puts the endpoint in $A_x$
with probability $1-o(1)$ since $p+(1-p)l^k=q$.
Hence $H_k\le b/h+o(1)<R_k$, contradicting Lemma~\ref{lem:last}
or Lemma~\ref{lem:joint_six}.
All tests query only bounded local laws. The labels and walks
are used only for the analysis.
The same argument applies to a fixed even $k$ with any certified
lower bound $H_k\ge R_k-o(1)$ in the upper case. In the lower case
one can use any auxiliary rate $R_*$ at odds $l_*$ with
$l_* /(1+l_*)<q-0.00002$ and $R_k<1+R_*$: replace $R_3(l_*)$
by $R_*$ and choose $b$ also below one, which is possible since
$h>1/(1+R_kR_* /(1+R_*))$. For a fixed number of such calls
the starting order can be increased by a fixed constant.
Conditioning uses events of probability bounded away from zero,
and thinning draws one independent coin for each distinct vertex;
the new moment forms are averages of the forms with the coins
fixed. The resulting polynomial factors in the perturbations of
Lemma~\ref{lem:local_laws} leave negligible errors.
\end{proof}

\begin{lemma}[Parameters for six moves]\label{lem:six_data}
The hypotheses and nonnegativity tests in
Lemma~\ref{lem:joint_six} hold for each of the required odds.
\end{lemma}
\begin{proof}
Put
\begin{gather*}
 (r,z,T,\theta,g_0):=(0.174147,0.803625,3.414196,1.004110,0.726696-l),\\
 (g_4,g_5,g_6,\beta):=(0.155322,0.068108,0.038285,0.661978).
\end{gather*}
Here $\beta$ is used in Lemma~\ref{lem:edge_remainder}, not in
the definition of $W_0$ in Lemma~\ref{lem:shift}.
On eight successive blocks of length $1/8$ take
$10^6(h,y,\xi,p',t',k,\rho,\gamma,H')$ to be respectively
{\small
\[
\begin{aligned}
 &(835223,15006607,952611,143000,-51805,607563,260800,318263,17023557),\\
 &(807303,10751399,594424,60283,27190,752133,279915,567146,6472820),\\
 &(804414,6708821,638775,106901,109956,813526,302808,871740,2379384),\\
 &(807409,5585102,703901,154572,152458,840089,330970,1000000,2060955),\\
 &(819238,5396814,772456,201746,137085,849887,368592,1000000,1881198),\\
 &(833520,5190031,845543,250411,78796,858762,420445,1000000,1594594),\\
 &(849020,4945878,921843,300894,-27276,867532,490682,1000000,1282999),\\
 &(861339,4558717,1000000,354165,-180605,878072,584608,1000000,938683).
\end{aligned}
\]}
Since $l+g_0=0.726696$, the coefficients $\alpha,S,D_*,B_*$
are constant in $l$ on each time block. As in Lemma~\ref{lem:joint_six}
put $\Lambda:=(1-h\xi)\alpha$. The contribution to $B_*$
beyond $2Sp'$ is $R_*(2t'(1-\Lambda)+(t')^2)$; that to
$W_*$ beyond the terms at $t'=0$ with fixed $\alpha$ is
$-2kR_*t'\Lambda$. These follow by expanding
$-R_*(t')^2(1-b)$ and the two linear terms of Lemma~\ref{lem:joint_predict}.
Direct substitution gives $\rho^8\le r$, $\overline{sH'}<1$,
$S,D>0$ and the denominator in $-r\alpha$ above $0.85$.
We have $c-\bar\gamma>10^{-6}$, both moment inequalities with
$c_i=C_i$, and $D_*>0.00004$.

For the coefficients of $a_i$ it suffices to take $l=0.71925$.
Indeed $w$ and $l^2+\theta g_0$ are increasing. Each summand of
$m_*$ is a positive multiple of
$l^{2j-2}(1-l)(1+l)^2/((1-(-l)^j)(1-(-l)^{j+1}))$
for $4\le j\le6$. Its logarithmic derivative is at least
$6/l-1/(1-l)-7l^4>0$ since only the odd exponent in the
denominator gives a negative term. Thus $W_*$ is increasing
on each block.
For $1\le i\le7$ multiply the coefficient of $a_i$ by $i+1$.
On each block $[a,b]$, write $[F]:=F(b)-F(a)$ and put
\[
 v_0:=[s^{i+1}],\qquad v_1:=[R^{i+1}]/(\rho r),\qquad
 v_2:=[V^{i+1}]/(\rho^2 r^2).
\]
Sum $v_0 W_*-zry(v_2+2h(v_1-v_2)/\xi+(v_0-2v_1+v_2)/\xi^2-v_0)$
over the blocks and add $(i+1)(E_i+0.0021u_i)$.
Each sum exceeds $0.00003$. For $i\ge8$ we have
$V(s)^i/r^2\le R(s)^i/r$, so $D_i(s)\le s^i/\xi^2$ by expansion.
Replace $W_*-zry(\xi^{-2}-1)$ on each block by the minimum of
this quantity on that and subsequent blocks. The resulting step
function is increasing and its integral against $(i+1)s^i$ is
least at $i=8$ since the distribution function is $s^{i+1}$.
At $8$ the sum using differences of ninth powers exceeds
$0.00004+3C_1 e/4096$, covering $-(i+1)E_i$ for all $i\ge8$.
Pass to integrals for each fixed graph before taking the graph
limit, by summability of the energies.

Finally put $U_j:=\sum_{a=0}^{j-1}(-l)^a$ and
$G:=U_4U_5U_6U_7$. We have $U_j>0$ and
$z_j=l^{j-1}/(U_jU_{j+1})$. In $l$, $Gz_j$ has degree $18-j$
and $b_j$ has degree $j-1$ after cancellation. Thus $GA,Gr_*$
and $G^2S_*$ have degrees at most $16,19,34$, respectively.
Expanding the difference quotient, $G^2(\mathcal P(x)-10^{-5})$
has degree at most $40$ in $l$ and $10$ in $x$ (the latter
from $(1-x^2)r_*^2$). On $[0.71925,0.769]$ in $l$ and each of
the $256$ equal intervals of $[-1,1]$ in $x$, all Bernstein
coefficients of bidegree $(40,10)$ exceed $10^{-8}$ by the rule
of Lemma~\ref{lem:agreement} in both variables. Equivalently,
compute the coefficients on the full rectangle and bisect eight
times in $x$ by adjacent averaging. Once all coefficients exceed
the threshold this holds also on all child intervals by convexity.
Thus $\mathcal P(x)>10^{-5}$ throughout.
\end{proof}

\begin{lemma}[Four moves at smaller odds]\label{lem:short_rate}
For $0<l<1$ use the hypotheses of Lemma~\ref{lem:binary}
and the coefficient tests below. In the negligible loop case
$H_4\ge R_4-o(1)$, where
\begin{align*}
 R_4&:=a^2(c-Tg_0^2-\bar L+2z(l^2+l+R(1))-z^2(1+l^2+l^4))+z_4(l^3+l^4),\\
 z_4&:=\frac{(l^3+l^4)(1+l)}{(1-l^4)(1+l^5)}.
\end{align*}
For the labeled lists take $l=j/1000$ with $557\le j\le719$ and
\[
 (r,z,T,\theta,g_0,g_4,\beta):=(0.145,0.750143,2.804939,1.16,0.606909-l,0.058491,0.771787).
\]
On blocks $0$--$2$ and $3$--$7$, respectively, use these values of $10^6(h,y,\xi,p',t',k,\rho,\gamma,H')$:
\begin{gather*}
 (845774,7489142,717355,98716,14198,645417,258701,657164,2652618),\\
 (882006,4235028,1000000,251500,-104167,736758,406844,1000000,1893138).
\end{gather*}
The conclusion of Lemma~\ref{lem:binary} holds at the rates below.
\end{lemma}
\begin{proof}
Repeat the proof of Lemma~\ref{lem:joint_six} with $i=4$ only in every last-move sum and with the coefficient of the low-degree indicator inequality set to zero. The first three moves use the same input, two-prediction and common-edge inequalities, none of which requires the odds restriction of the low-degree inequality. The first edge has the same joint law in the first three moves and the fourth-move test. In particular the two entropies bounded from below are $H_3$ and $H_4-H_3$, and the first prediction is used in both tests, not charged as two independent gains. Explicitly put
\[
 A=z_4(l^2+lx+x^2),\quad V_*=(1-l)g_4 A/z,\quad
 m_*=(1-l)g_4z_4 l^3/z,\quad d_*=g_4^2,
\]
\[
 S_*=2z_4(2l+x)+(2z_4(1+z_4l^4)+z_4^2 b_4)(3l^2+2lx+x^2),\quad
 b_4=(1-l-2l^4)/(1+l).
\]
These are the contributions of $z_4(Z_4-Y_4)-ag_4kF'_0$ alone. In the notation of the same lemma the residual after subtracting $R_4$ and dividing by $a^2$ is bounded from below by
\[
 \overline{D_*d_j}
 +\sum_{i\ge1}a_i(\overline{s^i W_*-zry(D_i(s)-s^i)}+E_i)
 +\int\mathcal P(x) \d \nu(x)-o(1).
\]
Use $D_*,W_*,B_*,r_*$ of that lemma with the preceding substitutions, and omit $-88\cdot0.0021$ from $\mathcal P$.
At each of the $163$ odds the degree and spectral tests of
Lemma~\ref{lem:six_data} hold by rational substitution, using
only $(i+1)E_i$ in the degree sums, in place of
$(i+1)(E_i+0.0021u_i)$. More precisely, the seven degree sums
exceed $0.00003$, the lower bound from ninth powers exceeds
$0.00004+3C_1e/4096$, and $D_*>0.00004$ on every block.
The Bernstein coefficients of $\mathcal P-10^{-5}$ in degree ten
on $64$ equal intervals of $[-1,1]$ are positive.
Thus the displayed lower bound follows.
For the 163 four-move odds, put $q=(l+l^4)/(1+l)$. At the 91 with $q<0.50003$, put $t_*=\min(1/2,q)-0.00005$ and take $l_*=(\lfloor1000t_* /(1-t_*)\rfloor-1)/1000$, lowering $l_*$ to $0.920$ on $(0.920,0.933)$. Direct substitution gives $0.721\le l_*\le0.995$, $l_* /(1+l_*)<t_*$ and $(l_*+l_*^6)/(1+l_*)>0.50003$. Thus the auxiliary call is in the upper branch. Use Lemma~\ref{lem:six_data} for these calls through $0.769$, and the rules of Lemma~\ref{lem:binary} above $0.769$. We have $R_*:=R(l_*)>15$ and $R_4<1+R_*$ throughout by substitution. Take $R(l)=R_4 R_* /(1+R_*)$, with $R(l)=R_4$ at the other 72 values. Indeed, for $1/(1+R(l))<h<1$ in the lower case there exists a fixed
\[
 (1-h)(1+R_*)/R_*<b<\min(1,hR_4)
\]
since $R_4<1+R_*$. Condition and thin on any list of size at least $N^b$ as in Lemma~\ref{lem:binary}. Otherwise the endpoint upper bound $H_4\le b/h+o(1)$ contradicts the four-move estimate.
\end{proof}

\begin{lemma}[The endpoint count]
\label{lem:count}
With the notation of Theorem~\ref{thm:main_formal}, a randomized
polynomial-time algorithm either finds $E^{H-1-o(1)}$ independent
vertices with high probability or gives the following bound on
the walk of Lemma~\ref{lem:labels} when the loop probability is
$o(1)$. Write $f(X_i):=v_{r_i}$ for the vector of the underlying
vertex $r_i$. Put
\begin{align*}
 M&:=P^4 f(X_0),\quad V:=\E[\|M\|^2]-1/256,\quad
 \eta:=\E[\langle f(X_0),M\rangle]-1/16 .
\end{align*}
Put $s:=\langle f(X_0),M\rangle$, $c:=\|M\|^2$, $d:=c-s^2$.
Use $H:=7.356187$, $L_0:=0.301554$, $C:=9.21835$,
$\lambda:=0.29671956$, $Z:=2.61250457$, $D:=2.50$, $W:=0.93$.
Define
\begin{align*}
 \pi(s,c)&:=4.65243517(s-1/16)-Z^2(c-1/256),&
 R(\pi)&:=\frac{\lambda(\pi_+)^2}{D-\lambda\pi_+},\\
 L(s,c)&:=L_0+\pi(s,c)+R(\pi(s,c))+W(\sqrt s-1/4)^2,&
 \Pi&:=4.65243517\eta-Z^2V .
\end{align*}
Here $\pi_+:=\max(0,\pi)$, and $R$ in $R(\pi)$ is distinct
from the list rate. Put $t:=\sqrt s-1/4$ and
\begin{align*}
 \mathcal E(s,c):=\max\{&
 (0.99-L(s,c))_+\min(1,1000(t-1/4)_+),\\
 & (0.61-L(s,c))_+\min(1,10^4(s-0.1349)_+)\}.
\end{align*}
Use square roots in the limiting law of Lemma~\ref{lem:row_moments},
or truncate $s$ to $[1/16,1]$ first. Then, with
$\mathfrak r:=\E[R(\pi)+W(\sqrt s-1/4)^2]$, we have
\[
 H_4+\Pi\le H-L_0-\mathfrak r-\E[\mathcal E(s,c)]+o(1).
\]
\end{lemma}
\begin{proof}
Put $X:=X_0$. Write $L_*:=L+\mathcal E$.
From $X$ run three independent walks of lengths $4,4,8$ with
endpoints $A,B,C$, respectively. Write $h$ for entropy in units
of $\log E$. By reversibility $(A,B)$ has the law of $(X_0,X_8)$.
Thus
\begin{align*}
 h(X,A,B,C)&=h(X)+2H_4+H_8,\\
 h(A,B,C)&\le h(A,B)+h(C)=2h(X)+H_8.
\end{align*}
Subtracting gives $2H_4\le h(X)+h(X\mid A,B,C)$.
The cost of observing $C$ cancels. Using just $A,B$ gives the
same inequality with $C$ omitted by subadditivity. With just $A$
we have $H_4=h(X\mid A)$.

We apply these inequalities separately according to $(s,d)$.
Pass to a subsequence on which this pair has a limiting law.
By Lemma~\ref{lem:row_moments} it is supported on the region
of Lemma~\ref{lem:grid}. Partition into rectangles of arbitrarily
small fixed mesh with boundaries of limiting mass zero. On a
cell of positive limiting mass the preceding inequalities hold
conditional on the cell up to $o(1)$, with $H_i$ replaced by the
conditional average of the $i$-step row entropy. Indeed, by
Lemma~\ref{lem:row_moments} the cell of $X$ agrees with that of
$A$ with probability $1-o(1)$. For the pair $(A,B)$ we may
therefore condition on the cell of $A$ instead. An error flag
and the full indices on errors cost $o(1)$ in our units, as all
alphabets have polynomial size. Conditional independence given
$X$ is unchanged. Each marginal entropy is $H+o(1)$, since
underlying vertices are uniform, labels have subpolynomial size
and the conditioning event has probability bounded below.

Choose a point of the support in the cell. If $L_*>0$ there,
Lemmas~\ref{lem:agreement} and~\ref{lem:grid} give a list from
one, two or three of the indicated endpoints. Except with
probability $o(1)$ it contains the starting vertex. Unless the
algorithm succeeds, it has size at most $E^{H-jL_*}$, where
$j=1$ for one observation and $j=2$ for either of the other
two tests. The probability and size comparisons have uniform
strict margins, so the same test works throughout a sufficiently
small cell. Here we use the expanded bounds in
Lemma~\ref{lem:agreement}, which are continuous even at the
boundary of a test, with an arbitrarily small loss. Encode the
start by its position and label, using full indices on exceptions.
This bounds the conditional four-step entropy by $H-L_*+o(1)$.
Where $L_*\le0$ use the full marginal bound. Average, let the
mesh tend to zero and use continuity of $L_*$. This gives
$H_4\le H-\E[L_*(s,c)]+o(1)$ on every such subsequence, as claimed.
\end{proof}

\begin{lemma}[The size tests]\label{lem:grid}
Write $L_*:=L+\mathcal E$ as in Lemma~\ref{lem:count}.
For $1/16\le s\le1$, $0\le d\le(25/16)(s-1/16)$ and
$c=s^2+d\le1$ with $L_*(s,c)>0$, we can select a test in
Lemma~\ref{lem:agreement} and odds $l$ from a fixed finite list.
The probability bound exceeds $p:=l/(1+l)$ by at least $2\cdot10^{-7}$.
If more than $E^{H-jL_*(s,c)}$ vertices have conditional probability
at least $p+10^{-7}$ of color one, we can obtain $E^{H-1-o(1)}$
independent vertices with high probability. Here $j=1$ for one
observation and $j=2$ otherwise.
\end{lemma}
\begin{proof}
Enumerate the ordered tuples of at most three vertices, conditioning
on their common color being one when this has probability at least
$0.01$. For each $l$ retain the indicated list and independently
thin its color-one indicators to marginal $p$, by retaining a one
at each vertex with probability $p$ divided by its conditional
marginal. Edge exclusion persists. By Lemma~\ref{lem:binary} it
suffices that
\[
 jL<0.999,\qquad (1-jL)R(l)>H-1+10^{-6}.
\]
Indeed $(H-jL)R(l)/(1+R(l))>H-1$ with uniform slack. Choose the
exponent in that lemma sufficiently close to $1/(1+R(l))$ from
above. There are only polynomially many calls, so amplify and
keep the largest verified set.
Here $L$ is the proposed deduction in a single test.
Since $c\ge s^2$, the maximum of $\pi$ is bounded by
$(4.65243517-Z^2/8)^2/(4Z^2)$. The denominator is positive and $R$ is
nondecreasing. For $s\ge1/4$ divide $[1/2,1]$ into 1000 equal
intervals in $\sqrt s$. On $[x,y]$ use
$\pi^+=4.65243517(y^2-1/16)-Z^2(x^4-1/256)$ and $\sqrt s\le y$.
Use $\max(0,\pi^+)$ in the correction. The upper bound for $L$ is below $0.99$ throughout by substitution.
Use odds $0.999$. By Lemmas~\ref{lem:binary} and~\ref{lem:three},
\[
 0.01R(0.999)\ge 0.01R_3(0.999)>50>H-1+10^{-6}.
\]
For $s\ge0.1349$ one observation likewise suffices with deduction
$0.61$ at odds $0.733$: we have
$0.733/1.733+10^{-5}<(1+2\cdot0.1349)/3$ and
$0.39 R(0.733)>6.414$. Choose the best of the applicable
one-observation deductions and the bound for $L(s,c)$.
Their maximum is at least $L_*(s,c)$, since the two increments
in Lemma~\ref{lem:count} are combined by a maximum.

For $s<1/4$ it remains to prove the bound using $L(s,c)$.
For a proposed odds lower bound $o$ in the rectangle rule, select $l$ as follows:
For $o<0.71926$ take $l=\min(719,\lfloor1000o-0.001\rfloor)/1000$, skipping values below $0.557$.
For $0.71926\le o<0.71928$ take $l=0.71925$.
Otherwise take $l=\min(0.999,(\lfloor mo\rfloor-1)/m)$ where $m=10^6$ below $0.733$, $10^4$ from $0.733$ to below $0.933$, and $10^3$ thereafter. Lower $l$ to $0.920$ on $(0.920,0.933)$.

For each odds bound used below, the selected probability gap $o/(1+o)-l/(1+l)$ is at least $1/4000000$.
Start with $[1/16,1/4]\times[0,1]$ in $(s,d)$.
Only in the rectangle endpoints write $D$ for the lower endpoint of $d$;
retain $2.50$ in $R(\pi)$. Discard a rectangle
$[a,b]\times[D,F]$ if $D>(25/16)(b-1/16)$.
To form an upper bound $L^+$ on
$s\in[a,b],d\in[D,F]$, replace $\pi$ by
$4.65243517(b-1/16)-Z^2(b^2+D-1/256)$ and $\sqrt s$ by
$(1+\lfloor10^8\sqrt b\rfloor)/10^8$. This is valid since
$4.65243517>Z^2/2$.
Stop if $L^+\le0$. Use $u,w$ at $a$ and $v,y$ at $a^2+D$.
Try the following lower odds bounds in order, using $L^+$ in
both size tests:
\begin{align*}
 q_1&:=u^2v/(2w^2y+1.15\cdot 2F/3),\\
 q_2&:=u^2v/(2w^2y+(2/3+2w(1+b))2F/3),\\
 q_3&:=u^2/(2w^2+2F/3),\qquad q_4:=u/(1-u).
\end{align*}
Use three observations for $q_1,q_2$, two for $q_3$ and one for $q_4$.
For $q_1$ require $b\le0.08$, $b^2+F\le0.01$ and
$0.7\le q_1\le0.8$. For $q_2$ require $b\le1/8$, $F\le0.005$,
$2(1-b)q_2\ge1+2b$ and $q_2>q_3$. The expansions in
Lemma~\ref{lem:agreement} apply directly with the proposed odds
in place of $l_0$: the constant term still covers the error bound.
For $q_1$ we have $F\le0.01-1/256<0.0061$.
For the fifth test use three observations.
Use $K=1.17$ when $s\le0.09$, $c\le0.018$, $d\le0.0061$ and
the lower odds are in $[0.7,0.85]$. Indeed, repeat the sharper
proof of Lemma~\ref{lem:agreement} with $\nu=0.82/1.09$ and compare
\[
 \frac B{2\nu}\le
 (1.17-1/3-1.09^2\nu/2)(3r^2/2+2z^2)+(0.327+h/6)r^2
\]
using the same $B,r,z,h$ as there. Take $h=20/17,10/7$ and
$z^2=0,(1-x)^2/4$ by separate concavity of the difference.
Divide out $r^2$ at zero. The bidegree $(4,4)$ Bernstein
coefficients exceed $0.00780$ on $[1/16,0.09]$ in $s$ and
each of sixteen equal intervals in $x\in[0,1]$. Since
$y\ge0.327$ and $1+s\le1.09$, the preceding proof applies,
including the probability allowance and conditioning cutoff.
Use upper endpoints for $s,c,d$ when imposing the restrictions,
and bound the three-observation odds from below as before. In that last test take the same formula for $l_0$ with $K=1.17$; use its lower bound on the rectangle as the odds for the list. The sharper argument uses $h$ equal to the reciprocal of this lower bound, so an actual odds value larger than $0.85$ on part of the rectangle presents no problem. Specifically, with this fixed $h$ the constant terms already have the required inequality and the error bound uses only $h\in[20/17,10/7]$.
Here $d=c-s^2$. Start at depth zero with $[1/16,1/4]\times[0,1]$ and bisect both coordinates when no test passes. Using $q_1,q_2,q_3,q_4$ in order followed by the fifth test gives $15,337$ leaves of maximum depth $18$, with $789$ discarded, six nonpositive and $10742$, $2220$, $689$, $138$, $753$ leaves for the five tests, respectively. On every retained positive box, with $j=1$ for the fourth test and $j=2$ otherwise, for the selected odds $l$,
\[
 jL^+<0.999,\qquad (1-jL^+)R(l)>H-1+10^{-6}.
\]
The probability gap $1/4000000$ still exceeds $2\cdot10^{-7}$ after
the error $10^{-8}$ in the agreement estimate. Thus
$(H-jL)R(l)/(1+R(l))>H-1$
with fixed slack, as required for the size tests.
\end{proof}

\subsection{Comparing the vertex and labeled walks}

\begin{lemma}[A tensor comparison]\label{lem:tensor_comparison}
Use the corrected stationary walk of Lemma~\ref{lem:vertex_moments} without labels for $m_2$
and $t_s$. These are the second vertex moment and the mean squared
four-step correlation, respectively. Use the stationary walk with
labels for $s,c$ as in Lemma~\ref{lem:count}. We use square roots in the limiting law, where $1/16\le s\le1$; equivalently, truncate to this interval first. Then
\[
 \E[(\sqrt s-1/4)^2]\ge
 J_*:=\frac{t_s-1/256-2.162(m_2-1/4)+b_1/16}{1.1175}
\]
in the limit, where $b_1=m_3-m_2+1/8$. In particular, we do not identify the two walk laws
after more than one move.
\end{lemma}
\begin{proof}
Denote the unlabeled transition by $P_u$ and set
$w_x=v_x\otimes v_x$ in the ordinary tensor product of the Euclidean
Gram space with itself. Thus $\langle w_x,w_y\rangle=
\langle v_x,v_y\rangle^2$; this is not a multiplication inside the
local color laws. For the spectral measure of $P_u$ at this field the
zeroth, first and fourth moments are $1,1/4,t_s$ up to vanishing errors.
Write $t_2$ for the second moment.

For a single move $x\to y$ put $V=v_y+v_x/2$,
$M_x=\E[V\mid x]$,
$M_X=\E[V\mid X]$ given the labeled starting state $X$,
and $B_x=\E[VV^{\mathsf T}\mid x]$. Since $V$ is orthogonal
to $v_x$ up to negligible errors on nonloops,
\begin{gather*}
 t_2=\E[\|\E[v_yv_y^{\mathsf T}\mid x]\|_F^2]
 \\
 =1/16+\tfrac12\E[\|M_x\|^2]+\E[\|B_x\|_F^2]+o(1),
 \quad \E[\|M_x\|^2]=m_2-1/4+o(1).
\end{gather*}
The covariance estimate of Lemma~\ref{lem:labels} gives
$B_x=\E[M_XM_X^{\mathsf T}\mid x]+\mathcal E_x$, where
$\mathcal E_x$ is positive semidefinite of bounded trace and expected
operator norm $o(1)$. Hence its mean squared Frobenius norm tends to
zero. Jensen gives $\E[\|B_x\|_F^2]\le\E[\|M_X\|^4]+o(1)$.
On a stationary labeled edge $XY$, Lemma~\ref{lem:row_moments} gives
\[
 1/4+\|M_X\|^2=\|F_1(X)\|^2+o(1)
 =\langle f(Y),F_2(Y)\rangle+o(1)
 \le\sqrt{s(Y)}+o(1)
\]
in probability, using $\|F_2(Y)\|^2=s(Y)+o(1)$. Boundedness and
stationarity now give
$\E[(\sqrt{s}-1/4)^2]\ge\E[\|M_X\|^4]
\ge\E[\|B_x\|_F^2]$ in the limit. It remains to bound
the last term from below.

Set
$p:=m_2-1/4$, $U:=\E[\|B_x\|_F^2]$. For $0<r<1$ we have
\[
 t_s-1/256\le(15/16+3r/8) U+
 (\frac{27}{32}(2-r)+\frac{1-r}{2r}
       +\frac{3}{4(2-r)}-\frac5{32})p-b_1/16.
\]
At $r=12/25$ the first coefficient is $1.1175$ and the second is strictly below $2.162$.
To see this, write $P$ for the unlabeled walk, $q=\sqrt3/2$, and
$\xi_{xy}$ for the edge sign, so $v_y=-v_x/2+q\xi_{xy}Jv_x$.
Here the multiplications use the local color laws. Use
$I_x L=LJv_x$, $N_x L=Lv_x$ for scalar color functions of bounded
degree. The maps preserve inner products and their images are
orthogonal. Put $S_{xy}L=\xi_{xy} L$; applying this map to one
tensor leg preserves its norm on an edge, and $S_{xy}^2L=L$.
These statements are used only by expanding pairings, not by
extending any map to the entire moment space. All factors are
convex averages or bounded linear combinations of products of
at most four edge signs and a color vector. Thus entrywise moment
errors give vanishing errors in all norm identities. We suppress
these errors. Loop events are likewise negligible by boundedness.

Set $m_x=q\E_y[\xi_{xy}]$, $C_x=q^2\E_y[
\xi_{xy}\otimes\xi_{xy}]$, where $y$ is a move from $x$. Now
$M_x=I_x m_x$, $B_x=(I_x\otimes I_x)C_x$,
$\E[\|m_x\|^2]=p$, $\|C\|^2=U$. Norms of fields include the
stationary average. Write
\[
 T_x=-\tfrac12(v_x\otimes M_x+M_x\otimes v_x),\qquad
 R=(P-1/4)w=B+T .
\]
We have $\langle B,T\rangle=0$ and $\|T\|^2=p/2$. Define
$\delta=U-\|PC\|^2$, nonnegative by contraction. Since
$I_x^* I_y=-1/2$ on edges, in the sense of pairings,
\[
 \langle B,PB\rangle=\tfrac14\langle C,PC\rangle
 \le U/4-\delta/8.
\]
Also, by reversibility,
\[
 \langle B,PT\rangle
 = (q/2)\E_{x,y}[\langle C_x,\xi_{xy}\otimes m_y\rangle]
 \le (q/2)\sqrt{\delta p}.
\]
Indeed replacing $C_x$ by $(PC)_y$ contributes a nonpositive
term since $\E[\xi_{xy}\mid y]=-m_y/q$ and $(PC)_y$ is
positive semidefinite. The difference has squared norm $\delta$
in the edge average.

For the term with two copies of $T$ put
$a_{xy}=\langle \xi_{xy},m_x\rangle$ and
$d_{xy}=\langle \xi_{xy},m_y\rangle$, where each pairing takes
the color average separately. Direct expansion of the ordinary
tensor products gives
\[
 \langle T,PT\rangle
 =\tfrac18\E_{xy}[\langle m_x,m_y\rangle]
    -\tfrac38\E_{xy}[a_{xy}d_{xy}]
 \le \tfrac3{16}p-\tfrac18 b_1 .
\]
Indeed the direct pairings use $-1/2$ on both legs; the crossed
ones use $q a_{xy}$ and $-q d_{xy}$. In particular the product
is not a single color expectation. We have
\[
 -4a_{xy}d_{xy}\le(a_{xy}-d_{xy})^2\le\|m_x-m_y\|^2,\qquad
 \E_{xy}[\langle m_x,m_y\rangle]=2b_1.
\]
The last equality follows from $\langle B_0,B_1\rangle=b_1$ in Lemma~\ref{lem:vertex_moments} and the signed row pairing $1/2$ on a hit, and the first estimate
uses $\|\xi_{xy}\|=1$ on a hit.

To estimate $\|PB\|^2$, put
\[
 D_{xy}=(S_{xy}\otimes S_{xy})C_y,\qquad
 D_x=\E_y[D_{xy}],\qquad d=\E[\|D_x\|^2] .
\]
Using $I_y=-I_x/2-qN_x S_{xy}$ and orthogonality gives
\[
 \|PB\|^2=\tfrac1{16}(U-\delta)+\tfrac9{16}d+
 \tfrac38\E_x[\|\E_y[(1\otimes S_{xy})D_{xy}]\|^2] .
\]
In the last term replace $D_{xy}$ by $(D_{xy}-D_x)+D_x$.
The field from the first term has squared norm at most $U-d$
by Jensen and the sign isometry. For the second, $D_x$ is
$q^2$ times a convex average of $L\otimes L$ with
$L=\xi_{xy'}\xi_{y'z}$ for two successive moves from $x$.
Each such term after averaging $S_{xy}$ becomes
$L\otimes(Lm_x/q)$, of norm $\|m_x\|/q$ by the same isometry.
Thus the second field has squared norm at most $q^2p$. Using
$(a+b)^2\le3a^2/2+3b^2$ we obtain
\[
 U-\|PB\|^2\ge3U/8+\delta/16-27p/32.
\]

In the seminorm from $1-P^2$,
$\|B+T\|_{1-P^2}^2\ge (1-r)\|B\|_{1-P^2}^2-
(1/r-1)\|T\|_{1-P^2}^2$, where the last squared norm is at
most $p/2$. Expanding the spectral polynomial gives
\[
 t_s-1/256=\tfrac{19}{16}\|R\|^2+
 \tfrac12\langle R,PR\rangle-\|R\|_{1-P^2}^2.
\]
Substitute the preceding bounds and use
$(q/2)\sqrt{\delta p}-(2-r)\delta/16\le3p/(4(2-r))$.
Therefore $U\ge J_*$, as required.
\end{proof}

\begin{lemma}[The three mean estimates]\label{lem:tensor_means}
Let $M,N,u_*,m,C_e$ be fields with $b:=\|M\|^2$,
$g:=\langle M,N\rangle$ and $\|m\|_{C_e}^2=(b+g)/2$,
where $C_e$ is positive semidefinite. Define
\[
 \mathcal A_i=\frac{q_i}2\|u_*+2p_i m\|_{C_e}^2+
 d_i\|N+j_iM\|^2+c_i b,
 \qquad i=1,2,3 .
\]
In the order of the two height estimates and the weighted
estimate, suppose the following entries are lower bounds;
for each of the last two columns assume also the corresponding
upper bound obtained by adding $0.00001$:
\[
\begin{array}{rrrrr}
 q_i & d_i & c_i & p_i & j_i\\
 0.58454&5.39473&0.00032&1.76272&0.07689\\
 0.54387&5.1090 &0.00124&1.81474&0.05985\\
 1.77072&4.43639&0.00033&0.85502&0.15761
\end{array}
\]
Take $\rho=0.11$ and $e=(1-\rho,\rho,2\rho)$. Write $Q_i,D_i,C_i$ for $e_i$ times the first three columns of this array and $P_i,J_i$ for the last two columns. Put $Q_d:=\sum_i Q_i$, $P:=\sum_i Q_i p_i/Q_d$. We have $Q_d=0.9696247$, $1.40125022<P<1.40126023$ and
\[
 \sum_i e_i\mathcal A_i\ge
 \frac{Q_d}2\|u_*+2Pm\|_{C_e}^2+0.18200 b+6.339\|N+j_*M\|^2
\]
for some $0.10313<j_*<0.10319$.
\end{lemma}
\begin{proof}
Put $\delta:=0.00001$ and
\begin{align*}
 R&:=\frac{\sum_{i<j}Q_i Q_j(|P_i-P_j|-\delta)^2}{\sum_i Q_i},
 &D_*&:=\sum_iD_i,\\
 k&:= R+\sum_i(C_i+D_iJ_i^2)
 -\frac{(R/2+\sum_iD_i(J_i+\delta))^2}{D_*},
 &j_*&:=\frac{R/2+\sum_iD_i j_i}{D_*}.
\end{align*}
Replace $e_iq_i,e_i d_i,e_i c_i$ by $Q_i,D_i,C_i$
in the nonnegative terms. Completing the first three squares
leaves the displayed square in $u_*$ plus the weighted variance
of the $p_i$ times $2\|m\|_{C_e}^2$, at least $R(b+g)$.
Next complete in $N$ with the additional term $Rg$. This gives
$D_*\|N+j_*M\|^2$ and a coefficient of $b$ at least $k$,
since $j_*$ lies in the interval with lower endpoint
$(R/2+\sum_i D_iJ_i)/D_*$ and length $\delta$.
Direct substitution gives $D_*=6.3393055$, $k>0.18211$ and
$0.1031424<j_*<0.1031525$.
\end{proof}

\begin{lemma}[Coordinates of the labeled edge]\label{lem:tensor_coordinates}
Let $F_i:=P^i f$ for the labeled walk of Lemma~\ref{lem:labels},
with stationary edge $XY$ over $xy$. Use $s,c$ from Lemma~\ref{lem:count}.
Write $M(X)$ for the conditional mean of the outgoing edge sign,
$N(X):=\E[M(Y)\mid X]$, $q:=\sqrt3/2$, $m_X:=qM(X)$,
$n_X:=qN(X)$, $u_X:=\|n_X\|^2$, and
\[
 r=\|m_X\|^2,\qquad z=\|m_Y\|^2,\qquad g=\langle m_X,m_Y\rangle .
\]
These coordinates are determined by either endpoint up to vanishing
mean square error. In the limit, $g=\langle m_X,n_X\rangle$,
$g^2/r\le u_X\le z$, $r+z-|g|\le3/4$, and with
$s_Y:=s(Y)$, $c_Y:=c(Y)$, $a:=1/4+r$, $H':=1/8+(r+z+g)/2$,
\[
 s_Y\ge a^2+\frac{(z+g)^2}{4z},\qquad
 c_Y\ge\frac{s_Y^3}{a^2}+\frac{2s_Y}{ra^2}(aH'-s_Y/2)^2.
\]
Take zero for a quotient with both numerator and denominator zero.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:labels}, the covariance of $F_i(Y)$ given $X$ has operator norm tending to zero in stationary mean for $i=0,\ldots,7$. In particular, pairing against any bounded vector known given $X$ incurs vanishing mean square error on replacing $F_i(Y)$ by $F_{i+1}(X)$. Also use the reverse operation. Thus
\begin{gather*}
 \tfrac14+z=\|F_1(Y)\|^2
 =\langle f(X),F_1(Y)\rangle
 =\langle f(X),F_2(X)\rangle,
 \\
 -\tfrac18-\tfrac12(r+z+g)
 =\langle F_1(X),F_1(Y)\rangle
 =\langle F_1(X),F_2(X)\rangle .
\end{gather*}
Indeed $F_1(X)=-f(X)/2+I_x m_X$ and $I_x^*I_y=-{\rm Id}/2$ on the sign space. In the expansion of the middle pairing the mixed terms are $-r/2,-z/2$, by testing against the opposite vertex and using the first displayed identity in both directions. Thus $r,z,g$ are known given either endpoint up to vanishing mean square error. This also shows $g=\langle m_X,n_X\rangle$, so $g^2/r\le u_X\le z$, with value zero for the quotient when $r=0$. The predicted triples on consecutive stationary steps agree up to interchanging $r,z$, in mean square, since both are predicted by the shared state. This persists for any fixed number of consecutive steps, in particular one and two. No assumption of exact measurability at finite size is needed.

Below we may test identities against bounded continuous functions of $(r,z,g)$ before taking limits, since replacing their arguments by either endpoint prediction costs $o(1)$ in mean square. Terms involving drift or Gaussian means linearly have bounded second moment. Equivalently take weak limits of the bounded coordinates, first using linear tangents to the retained squares, and condition on the limiting triple. The resulting lower bounds hold simultaneously almost everywhere for the finitely many choices of tangent.
With $\xi:=\xi_{xy}$, $m_X$ and $m_Y$ are $q$ times convex averages of edge
signs (with zero allowed for loops). Thus
$(q-\xi m_X)(q+\xi m_Y)$ has nonnegative color expectation:
expand as a convex combination of products on at most four
vertices with nonnegative values in each local law. Since
$\langle \xi,m_X\rangle=r/q$ and
$\langle \xi,m_Y\rangle=-z/q$ by the two row identities, and
$\xi^2=1$ on hits, this expectation is $q^2-r-z-g$ in the limit.
It follows that $r+z-|g|\le3/4$.
Indeed $F_1(X)=-v_x/2+I_xm_X$, and likewise at $Y$. We have
\[
 \langle v_y,F_1(X)\rangle=\|F_1(X)\|^2
       =\langle v_y,F_2(Y)\rangle=1/4+r
\]
by the adjacent row identities, so
$\langle v_y,I_xm_X\rangle=r$. Reversing gives
$\langle v_x,I_y m_Y\rangle=z$. Using the cross identity
$I_x^*I_y=-1/2$ gives
\[
 M_{12}(Y)=\langle F_1(X),F_1(Y)\rangle
 =M_{12}(X)=-1/8-(r+z+g)/2.
\]
Here $M_{ij}$ denotes the row inner products. Projecting $F_2(Y)$
onto the two orthogonal vectors $v_y,I_y m_Y$ gives the first claim
since the second pairing is $-(z+g)/2$ and
$\|F_2(Y)\|^2=s_Y$. For $z=0$ use just the first projection.
Put $s:=s_Y$. The row identities give
$\langle f(X),F_3(X)\rangle=-H'$ and
$\langle F_1(X),F_3(X)\rangle=s$.
Project $F_3(X)$ onto the orthogonal vectors $f(X)$ and
$F_1(X)+f(X)/2$. Thus
\[
 \ell:=\langle F_2(Y),F_4(Y)\rangle=\|F_3(X)\|^2
 \ge (H')^2+(s-H'/2)^2/r
 =s^2/a+(aH'-s/2)^2/(ra).
\]
At $r=0$, $F_1(X)=-f(X)/2$ forces $s=H'/2$, so both numerators
vanish. Use zero for the quotients then. Cauchy--Schwarz gives
$s c_Y\ge \ell^2$; square the estimate for $\ell$ and drop the last
nonnegative square to conclude.
\end{proof}

\begin{lemma}[The conditional score]\label{lem:tensor_score}
Suppose that every degree is below $2E^{H-1}$, $H\le7.3569$
and $\alpha\ge1$. Use Lemma~\ref{lem:tensor_coordinates},
the corrected input $K'$ in Lemma~\ref{lem:rows} and
$U_0:=\E[K'\mid X,Y]$, $t_0:=\alpha\sqrt{2\log E}$. Put
\[
 B_X=1-4r/3,\qquad \sigma_X=\E[\langle T,S\rangle\mid X],
 \qquad T=U_0/(\sqrt3 t_0),\quad S=S_0-M(X).
\]
Thus $\E[\|S\|^2\mid X]=B_X$ on nonloop classes. In the limiting law
\[
 r,z\le 0.6321,\qquad
 \sigma_X\le \min(1.245,\sqrt{2.119B_X}).
\]
\end{lemma}
\begin{proof}
Write $t'=\sqrt{2\log E}$, so $t_0=\alpha t'$. In the marked law, before changing the two rows, put $\bar h_x=\sum_j\Delta h_{xj}$ and similarly for $y$. The forced draw gives
\[
 \langle \sum_j g_j/t',v_x\rangle=\bar h_x+o(1)
\]
in mean absolute error: the noise projection is standard Gaussian before division by $t'$, and the marked density relative to the forced draw is at most $1+o(1)$. Reversal gives the same conclusion at $y$. The scalar row after changing the two rows is the sum of $I_x^*g_j+t'\Delta P_j$ on matches. Using $I_x S_0=(2v_y+v_x)/\sqrt3$ and centering the corrected input given $X$ gives
\[
 \alpha\sigma_X=\E[
 \frac{2\bar h_y+\bar h_x}{3}
 +\sum_j\Delta\frac{\langle P_j,S_0\rangle}{\sqrt3}
  |  X]+o(1)
\]
in mean absolute error. To see that the row correction preserves this assertion, pair its two prescribed displacements with the unit edge sign and use the mean square displacement $o((t')^2)$. The attenuation tends to one and the independent standard noise has zero conditional mean given the edge. The displayed uncorrected score is bounded in mean absolute value by the same forced-draw estimates. Conditioning the error on $X$ therefore costs $o(1)$; loop classes have vanishing mass.

Using $h\ge\sqrt3/2$ and $\|P\|\le1/2$ gives $\alpha\sigma_X\ge1/\sqrt3$ in the limit. For the upper bound,
\[
 \sqrt{1-u^2}/3+u/\sqrt3\le 1/\sqrt3,\qquad 0\le u\le1/2,
\]
since the left side increases up to $1/2$. Thus $\sigma_X\le2/3+1/\sqrt3<1.245$. For each nonloop $X$, the possible labeled neighbors number at most $2E^{H-1+o(1)}$. The corrected input $K'$ is standard conditional on $X$. The Gaussian mean inequality conditional on $X,Y$ then gives
\[
 \E[\|U_0\|^2\mid X]/2
 \le I(K';Y\mid X=x_{\rm lab})\le (H-1+o(1))\log E,
\]
where the middle quantity is evaluated at the fixed value $x_{\rm lab}$ of $X$. Equivalently this follows by taking the entropy of the neighbor conditional on that value. By Cauchy--Schwarz, $\alpha^2\sigma_X^2\le (H-1)B_X/3$ in the limit, proving both the stated bound on $\sigma_X$ and $r\le(3/4)(1-1/6.3569)<0.6321$. Reverse for $z$.
\end{proof}

\begin{lemma}[The linear part of a sign]\label{lem:tensor_hermite}
Let a state be fixed. From a standard Gaussian input $G$ draw a path of one or two steps by any kernel. On its last edge let its sign take values in $\{-1,1\}$ under the local color laws. Loops can use independent fair signs. Assume the order of the consistent local laws tends to infinity in the usual diagonal limit. Write $M$ for the Gaussian mean of the conditional sign predictor and $a_i$ for the squared norms of its Hermite components of degree $i$, including the color inner product. We claim
\[
 a_1\le (2/\pi)(1-\|M\|^2)+o(1).
\]
The estimate only uses local laws; orders go to infinity after the accuracy is fixed.
\end{lemma}
\begin{proof}
Fix $d$ and a weighted quadrature on the unit sphere $S^{d-1}$ with nodes $u$ and positive weights $w_u$ summing to one. Draw $d$ independent copies $G_i$ of the full Gaussian vector. At every node draw one path independently conditional on the input $\sum_i u_i G_i$, and use the colors on this finite set and the initial state to obtain signs $b_u$. For any deterministic signs put $m=\sum w_u b_u$, $L=\sum w_u b_u u$. The key estimate is
\[
 d\|L\|^2\le (2/\pi)(1-m^2)+o_d(1)+o_{\rm mesh}(1).
\]
Here the mesh limit is taken first. Replace the sphere by small cells of the prescribed area with representative $u$. Extend the sign to the entire cell. The mean remains $m$, and the change in $L$ is at most the cell diameter. In the direction of $L$ the cap of area $(1+m)/2$ maximizes the signed integral since swapping any inverted signs increases that integral. For a uniform spherical point $U$, $\sqrt d U_1$ tends to a standard normal and has second moment 1. Thus the cap bound on $\sqrt d\|L\|$ tends uniformly in the area to $2\phi(\Phi^{-1}((1+m)/2))$: on compact subintervals use convergence of quantiles and uniform integrability, and at either endpoint use Cauchy--Schwarz on the smaller cap. By writing $\Phi(t)$ and $\Phi(-t)$ as half-line integrals and applying Cauchy--Schwarz,
\[
 \Phi(t)\Phi(-t)=\phi(t)^2\int_0^\infty e^{-x^2/2-tx} \d x
 \int_0^\infty e^{-x^2/2+tx} \d x\ge(\pi/2)\phi(t)^2.
\]
This proves the key estimate uniformly in all sign assignments.

Take averages. The diagonal discrepancies in the two quadratic averages cost at most $(d+1)\sum w_u^2$ times a bounded constant, since on distinct nodes conditional sampling is independent with consistent colors. The off-diagonal covariance kernel is precisely $\|M\|^2+\sum_{i\ge1}a_i(u\cdot v)^i$ by Gaussian regression. Every power kernel is positive semidefinite, being the inner product of tensor powers. Therefore $\E[m^2]\ge\|M\|^2$ up to vanishing errors and
\[
 d \E[\|L\|^2]\ge d a_1\sum_{u,v}w_u w_v(u\cdot v)^2
 \ge a_1
\]
up to the same errors, using the trace-one second moment matrix. For the approximate moment Gram, first compress to the sampled path indices. The error from making this finite Gram positive semidefinite is exponentially small under the original Gram error bound: for fixed graph, the sum of squared coefficient norms of the path probabilities over all Hermite degrees is at most one by Parseval applied to the probability vector. Thus no uniform bound on the number of Hermite coefficients is needed. Take the graph limit with fixed quadrature, then the mesh limit at fixed $d$, then let $d$ tend to infinity. This proves the asserted first-degree bound.
\end{proof}

\subsection{The conditional estimates on a labeled edge}

\begin{lemma}[Two estimates for each orientation]\label{lem:tensor_orientation}
Under the hypotheses of Lemma~\ref{lem:tensor_score}, use
$M,N,r,z,g,B_X,S,T$ as there and put $D:=M(Y)-N(X)$,
$W:=LU_0$, with $L$ the linear Hermite coefficient of the
conditional sign predictor. Write
\[
 m_0:=I_xM(X),\quad m_1:=I_yM(Y),\quad m:=m_0+m_1,\qquad
 C_e:=3{\rm Id}/2-Q_x-Q_y.
\]
Use $Q_d,P$ of Lemma~\ref{lem:tensor_means} and let
$h:=1.1837$, $0.01231<x'<0.01232$, $P':=P-hx'/(\sqrt3 Q_d)$.
Put $\gamma:=0.291$, $\delta:=0.00685/(2\gamma)$,
$Z:=x_cT-(y_c-\delta)S+W+z_cD$ with
$0.9044<x_c<0.90442$, $0.97381<y_c<0.97382$,
$2.3332<z_c<2.3333$. Define
\[
 \mathcal B:=\frac{Q_d}2\|u_*+2P'm\|_{C_e}^2+\gamma\|Z\|^2
\]
on the edge, where $u_*$ is from Lemma~\ref{lem:rows}.
Conditional on $(r,z,g)$, its limiting mean is at least the
larger of
\begin{align*}
 A_S&:=\frac{\gamma}{B_X}
 (3.1109(z-|g|)-0.90442\min(1.245,\sqrt{2.119B_X})+0.325B_X)_+^2,\\
 A_\tau&:=H_\tau(z-\bar u)+2\tau(0.234w+0.001\min(0,w)-0.637\sqrt{B_X})
             -0.563\tau^2(4z/3),
\end{align*}
for each $\tau\in\{0.23,0.32,0.40,0.45\}$, where
\[
 \bar u:=\E[u_X\mid r,z,g],\qquad w:=4(z-|g|)/3,\qquad
 H_\tau:=4(4.666\tau-\tau^2/\gamma)/3.
\]
\end{lemma}
\begin{proof}
Conditional on $X$, the corrected input is standard. Its joint law with the next state gives a kernel. Apply Lemma~\ref{lem:tensor_hermite} first to the sign $S_0$, then to the sign of an independent outgoing step from $Y$ given $Y$ (the initial edge is drawn by the first kernel). The mean of the second sign given $X,Y$ is $M(Y)$, and given $X$ it is $N(X)$. For a fixed spherical mesh the second application needs at most two further vertices per sampled point, so it uses the same finite local laws. The first Hermite coefficient of the first predictor is $L$, and that of the second is the cross moment of $M(Y)$ with the input. Their Hilbert--Schmidt pairing is $\E[\langle W,D\rangle\mid X]$, since $U_0$ is the input mean given the edge and the input is centered given $X$. The spherical inequality and Cauchy--Schwarz give
\[
 \E[\langle W,S\rangle\mid X]\le 0.637 B_X,\qquad
 \E[\langle W,D\rangle\mid X]\ge-0.637\sqrt{B_X}.
\]
For the latter bound we used $1-\|N(X)\|^2\le1$.
By the bounds on $P$ we have $1.39256685<P'<1.39258391$.
We have $\|m_1\|_{C_e}^2=z/3$, $\langle C_e m,m_1\rangle=(z+g)/3$ and, conditionally on the triple,
\[
 \E[\langle T,D\rangle\mid r,z,g]
 =\frac2{\sqrt3}\E[\langle C_eu_*,m_1\rangle\mid r,z,g].
\]
Indeed $2\langle C_eu_*,m_1\rangle=\langle Q_yu_*,m_1\rangle-2\langle Q_xu_*,m_1\rangle$. The first term averages to $-\sqrt3(4z/3)$ by centering at $Y$. In the second term use $Q_xu_*=\sqrt3 I_x(T-S_0)$, the identity $I_x^*I_y=-{\rm Id}/2$, and $\E[\langle S_0,M(Y)\rangle\mid Y]=-4z/3$. The two multiples of $z$ cancel. Finally $\langle T,N(X)\rangle$ averages to zero by centering at $X$. The same identities give $\E[\langle S,D\rangle\mid r,z,g]=-4(z+g)/3$.

First, pairing against $-S$ and using Lemma~\ref{lem:tensor_score} pays
\[
 \frac{\gamma}{B_X}(3.1109(z-|g|)
 -0.90442\min(1.245,\sqrt{2.119B_X})+0.325B_X)_+^2 .
\]
Here $y_c-\delta-0.637>0.325$. For $z-|g|<0$ the right side is zero.

Second, take the tangent $2\tau\langle Z,D\rangle-\tau^2\|D\|^2/\gamma$. Use the drift identity, completing the retained drift square against
$4\tau x_c\langle C_e(u_*+2P'm),m_1\rangle/\sqrt3$.
This costs $8\tau^2 x_c^2 z/(9 Q_d)\le 0.563\tau^2(4z/3)$. Also
$0.234<y_c-\delta-x_c P'/\sqrt3<0.235$.
Write $w=4(z-|g|)/3$ and $H_\tau=4(4.666\tau-\tau^2/\gamma)/3$. Since
$\E[\|D\|^2\mid X]=4(z-u_X)/3$, the resulting payment is at least
\[
 H_\tau(z-u_X)
 +2\tau(0.234w+0.001\min(0,w)-0.637\sqrt{B_X})
 -0.563\tau^2(4z/3).
\]
When conditioning only on the triple use the conditional mean of $u_X$ throughout.
In particular $0.637>2/\pi$. Apply the argument of Lemma~\ref{lem:tensor_coordinates} to pass
to the limiting conditional inequalities. For the first estimate
use bounded continuous scalar tangents against $S$ before optimizing;
$B_X$ is bounded away from zero. For the second use the stated finite
set of tangents. This yields both lower bounds simultaneously.
\end{proof}

\begin{lemma}[A lower bound for the additional deduction]\label{lem:tensor_box}
Use Lemmas~\ref{lem:count} and~\ref{lem:tensor_coordinates}.
Consider a box in $(r,z,h)$, where $h:=|g|$; subscripts $-,+$
indicate the lower and upper endpoints, with $r_+,z_+>0$.
To bound $\mathcal E(s_Y,c_Y)$ from below put
\[
 u=(1/4+r_-)^2+
 \max(0,z_--h_+,h_--z_+)^2/(4z_+),\qquad
 v=(1/4+r_+)^2,\qquad S=\max(u,v).
\]
If $u>1$ the box is empty of admissible points.
If $u<0.135$ use zero. Otherwise put
\begin{gather*}
 \pi^+=\min(0.54,
 4.65243517(S-1/16)-Z^2(\max(u^2,u^3/v)-1/256)),
 \\ t^+=10^{-8}(1+\lfloor10^8\sqrt S\rfloor)-1/4.
\end{gather*}
When $S<0.251001$ use instead $t^+=0.252$ and add
$\max(0,4.65243517-3Z^2S)(0.251001-S)$ to the second entry
of the minimum defining $\pi^+$. Put $a_*=0.99$ if $u\ge0.251001$
and $a_*=0.61$ otherwise. Then a lower bound is
\[
 \max(0,a_*-L_0-\pi^+-R(\pi^+)-W(t^+)^2)
\]
where $R$ is as in Lemma~\ref{lem:count}. This bound holds
also with the following refinement. Set
$H_- =1/8+(r_-+z_--h_+)/2$, where $h=|g|$. If $u\ge0.135$,
$H_->0$, put
\[
 \begin{split}
 C&=4.65243517,\qquad
 j=\max(0,H_-(r_-+1/4)-S/2),\\
 A_0&=2u Z^2/(r_+ v),\qquad
 Q_0=3Z^2 S^2/v-C-3W/4 .
 \end{split}
\]
For $Q_0>0$ take the minimum of the displayed $\pi^+$ and
\[
 C(S-1/16)-Z^2(u^3/v-1/256)-A_0j^2+
              \max(0,A_0j-Q_0)^2/A_0 .
\]
\end{lemma}
\begin{proof}
The first inequality in Lemma~\ref{lem:tensor_coordinates} gives
$s_Y\ge u$, also on the face $z=0$. For $s_Y\le S$
use $s_Y\ge u$, $c_Y\ge\max(u^2,u^3/v)$ and the global upper
bound $\pi<0.54$ from $c_Y\ge s_Y^2$. For $s_Y>S$, replace
$c_Y$ by $s_Y^3/v$ to upper bound $L$. This upper bound decreases
on $s_Y\ge\max(S,0.251001)$. In fact the derivative of the linear part in
$\pi$ is at most $4.65243517-3Z^2 s_Y<0$, and the correction
$R$ is nondecreasing in $\pi$. Even after adding
$W(1-1/(4\sqrt{s_Y}))$ the derivative is negative: use
$s_Y\ge0.251$, $\sqrt{s_Y}\le0.52$ through $0.27$, and
$s_Y\ge0.27$, $\sqrt{s_Y}\le1$ thereafter. When $S<0.251001$ the
derivative of the substituted $\pi$ from $S$ to $0.251001$ is at
most $4.65243517-3Z^2 S$ and $\sqrt{0.251001}-1/4<0.252$.
Thus evaluation through $\max(S,0.251001)$ gives the stated
upper bound. Throughout $s_Y\ge u$ the cutoff corresponding to
the stated $a_*$ equals one. Reverse $r,z$ for the other
saving.
This use of the minimum bounds the whole expression $L$ at the
unchanged $t^+$, not necessarily $\pi$ by itself for $s>S$.
Indeed for $s\le S$ use the second inequality in Lemma~\ref{lem:tensor_coordinates} directly.
For $s=S+x$, $x>0$, the term $C(s-1/16)-Z^2(s^3/v-1/256)$
decreases by at least $(Q_0+3W/4)x$ from its value at $S$.
The improvement from the square is at least
$A_0\max(0,j-x/2)^2$. The elementary inequality
\[
 -Q_0 x-A_0\max(0,j-x/2)^2
 \le -A_0j^2+\max(0,A_0j-Q_0)^2/A_0
\]
follows by completing on $0\le x\le 2j$ and monotonicity
thereafter. The resulting upper bound on $\pi$ retains the extra
$-3Wx/4$, which pays the possible increase in
$W(\sqrt s-1/4)^2$ since its derivative is at most $3W/4$.
The restitution function is nondecreasing. This proves the second
upper bound on $L$, hence permits using the smaller estimate.
Apply the same rule at $X$ with $r,z$ exchanged.
\end{proof}

\begin{lemma}[Payment on the two orientations]\label{lem:tensor_payment}
Use Lemma~\ref{lem:tensor_orientation}. For $\rho:=0.11$,
$k_0:=1.33632$, $0.1268\le j'\le0.1269$ define
\[
 \mathcal A:=k_0\E[\|M(X)\|^2]+5.155\E[\|N(X)+j'M(X)\|^2]
               +\E[\mathcal B].
\]
Write $V:=\E[r^2]$, $N_0:=\E[zu_X]$.
Use $u,\mathcal S$ from Lemma~\ref{lem:neighborhood}. For $a\ge1$ and
$\lambda,\mathcal E$ from Lemma~\ref{lem:count},
\[
 a\mathcal A+1.22\mathcal S+2\rho\lambda\E[\mathcal E(s,c)]\ge 7.45V+5.1N_0 .
\]
\end{lemma}
\begin{proof}
Decrease $a$ to one. Set $D_0:=4\cdot5.155/3$ and $C_0:=5.1$.
The second summand of $\mathcal A$ is the mean of
$D_0\|n_X+j'm_X\|^2$.
Subtract $C_0 z u_X$, complete the square in $n_X$, and
project onto $m_X$. We have
\[
 D_0\|n_X+j'm_X\|^2-C_0 z u_X
 \ge(D_0-C_0z)\frac{(g+D_0j'r/(D_0-C_0z))^2}{r}
 -\frac{D_0 C_0(j')^2 rz}{D_0-C_0z}.
\]
Keep the last term separately at the two ends. Put
\[
 \mathcal P(r,z,g):=4k_0r/3-7.45r^2+
 (D_0-C_0z)\frac{(g+D_0j'r/(D_0-C_0z))^2}{r}
 -\frac{D_0C_0(j')^2rz}{D_0-C_0z}.
\]
We can use this projection also in the presence of $A_\tau$:
for every indicated $\tau$,
$0\le H_\tau<D_0-C_0z$ since $z\le0.6321$.
Thus the combined expression is minimized over $\bar u\ge g^2/r$
at $\bar u=g^2/r$. This choice also works for $A_S$.
Use the zero convention of Lemma~\ref{lem:tensor_coordinates};
the inequalities at zero follow directly or by first replacing
$r$ by $r+\epsilon$ in the lower projection bound and applying
monotone convergence. Put $\mathcal D(r,z,g)$ equal to the maximum
of $A_S$ and the four $A_\tau$ at this choice of $\bar u$.
It suffices to show
\begin{align*}
 &\mathcal P(r,z,g)+\mathcal P(z,r,g)+\mathcal D(r,z,g)+\mathcal D(z,r,g)\\
 &\qquad +1.22(u(r)+u(z))+2\rho\lambda(\mathcal E(s_Y,c_Y)+\mathcal E(s_X,c_X))\ge0.
\end{align*}
Indeed, apply Lemma~\ref{lem:tensor_orientation} conditional on
the ordered triple, and to its reversal. Take expectations and
divide by two. Stationarity and reversibility use each square
only once, including the symmetric drift square.

By symmetry take $r\ge z$ and for the lower bounds replace $g$
by $-|g|$: this can only decrease the two projection squares and both
lower bounds on $s$. Start with $r,z,h:=|g|$ each in $[0,0.6321]$.
Discard a box if the lower endpoint of $z$ exceeds the upper endpoint
of $r$, or if the lower endpoint of $h$ squared exceeds the product
of the upper endpoints of $r,z$. Raise the lower endpoint of $r$
to at least that of $z$ and lower the upper endpoint of $z$ to at
most that of $r$. Denote endpoints by subscripts $-,+$.
Discard also if $r_-+z_--h_+>3/4$ by Lemma~\ref{lem:tensor_coordinates}.
The part of $\mathcal P(r,z,g)+\mathcal P(z,r,g)$ outside the
two projection squares is bounded below by
\[
 4k_0(r+z)/3-7.45(r^2+z^2)-
 D_0C_0(0.1269)^2rz
 (\frac1{D_0-C_0z}+\frac1{D_0-C_0r}).
\]
Use $r_+,z_+$ in the denominators and minimize the resulting
separately concave quadratic on the four corners of the rectangle.
Add $1.22(u(r_-)+u(z_-))$ by monotonicity.
For the projection at the first end use
\[
 \frac{D_0-C_0z_+}{r_+}
 \max(0,\frac{D_0\cdot0.1268r_-}{D_0-C_0z_-}-h_+,
 h_--\frac{D_0\cdot0.1269r_+}{D_0-C_0z_+})^2.
\]
Denote this bound by $E_0$. For the second end exchange $r,z$.
For each orientation add a lower bound for $\mathcal D$. In $A_S$
use $z_--h_+$ for $z-|g|$, replace $B_X$ in the denominator and
square root by $1-4r_-/3$ and in the positive term by $1-4r_+/3$.
In $A_\tau$ use $w:=4(z_--h_+)/3$, use the same upper endpoint
for $B_X$ and put $z_+$ in the last negative term. Round each
square root up by the rule $10^{-8}(1+\lfloor10^8\sqrt x\rfloor)$.
For $H_\tau(z-g^2/r)$ take the larger of
\[
 H_\tau(z_--\min(z_+,h_+^2/r_-)),\qquad
 H_\tau z_-+(D_0-C_0z_+-H_\tau)h_-^2/r_+
 -2D_0(0.1269)h_+-E_0,
\]
where $E_0$ is the box lower bound already added for this orientation's projection square, and the minimum is $z_+$ if $r_-=0$. The second expression follows by expanding this square together with the $H_\tau$ term and discarding the nonnegative constant of the square.
Take the maximum of the five bounds. Finally add the two savings
using the refined bound of Lemma~\ref{lem:tensor_box}.
Accept as soon as the combined lower bound is nonnegative.
Otherwise bisect the longest remaining interval, breaking ties
in the order $r,z,h$. Starting at depth zero gives $10963$ boxes,
including the internal nodes, of maximum depth $29$.
\end{proof}

\begin{lemma}[The conditional tensor fields]\label{lem:tensor_fields}
Use Lemmas~\ref{lem:tensor_coordinates} and~\ref{lem:tensor_comparison}.
Write $\xi:=\xi_{xy}$ and $S:=S_{xy}$.
In particular $m_X=q M(X)$ is the scaled sign mean and $m_x$ is its
conditional expectation given $x$. Write
\[
\begin{gathered}
 L_X:=m_X\otimes m_X,\quad n_X:=\E[m_Y\mid X],\quad k_X:=\E[S m_Y\mid X],\\
 u_X:=\|n_X\|^2,\quad V:=\E[r^2],\quad d:=V-U,\quad N_0:=\E[z u_X].
\end{gathered}
\]
We have $d\ge0$ and
\begin{align*}
 \|\E[(1\otimes S)C_y\mid x]\|&\le\sqrt d+\sqrt{N_0},\\
 4\langle B,PB\rangle&\le(\sqrt d+\sqrt{N_0})^2 .
\end{align*}
Here the field norm includes the stationary average.
\end{lemma}
\begin{proof}
In limiting identities we suppress terms vanishing in the relevant
mean square norms. The projection onto the underlying vertex gives
$\E[L_X\mid x]=C_x$ and
$\E[\|L_X-C_x\|^2]=d$ by the conditional covariance estimate
used in the tensor comparison. The row identities imply that $z$
is known given $X$ and $r$ given $Y$ up to vanishing error.
Thus $u_X,\|k_X\|^2\le z$ by Jensen. Moreover
\[
 \E[L_Y\mid X]=n_X\otimes n_X,\qquad
 \E[(1\otimes S)L_Y\mid X]=n_X\otimes k_X .
\]
Indeed the refinement in Lemma~\ref{lem:labels} tests the fields $F_i$ for $0\le i<8$ on the same labeled pair. In particular $I_y m_Y=F_1(Y)+v_y/2$ has conditional covariance given $X$
of vanishing operator norm in stationary average, by the covariance
estimates for $F_1$ and $f$ in the label construction and
Cauchy--Schwarz. Its trace is bounded, so its expected squared
Frobenius norm tends to zero. Expand its conditional covariance using
$I_y m_Y=-I_x m_Y/2-q N_x S m_Y$. The four tensor components
obtained by choosing $I_x$ or $N_x$ on each leg are pairwise
orthogonal and each component map is an isometry. The first and mixed
components give precisely the two claims. Only the same bounded
local color identities as in the tensor comparison are used.

The fields $\E[C_y\mid x]$ and
$\E[(1\otimes S)C_y\mid x]$ therefore have norm at most
$\sqrt d+\sqrt{N_0}$. To see this replace $C_y$ by $L_Y$ with
error at most $\sqrt d$ by Jensen and the sign isometry, and condition
first on $X$ before averaging over its labels.
Expanding $C_x=L_X+(C_x-L_X)$ at both ends gives
\[
 4\langle B,PB\rangle
 \le\E[g^2]+d+2\sqrt{d N_0}.
\]
Indeed the mixed terms are estimated by conditioning $L_Y$ on $X$
or conversely. Also
$\E[g^2]\le N_0$: indeed $g=\langle m_X,n_X\rangle=\langle m_Y,n_Y\rangle$
by the conditional row identities, so
$g^2\le\sqrt{rzu_Xu_Y}\le(z u_X+r u_Y)/2$.
Hence $4\langle B,PB\rangle\le(\sqrt d+\sqrt{N_0})^2$.
\end{proof}

\begin{lemma}[Transfer of the mean estimates]\label{lem:tensor_transfer}
With $\mathcal A,\rho$ from Lemma~\ref{lem:tensor_payment} and
$p:=m_2-1/4$, $b_1:=m_3-m_2+1/8$, for $a\ge1$ we have
\[
 a\mathcal A+1.22\mathcal S+2\rho\lambda\E[\mathcal E(s,c)]
 \ge7.022(t_s-1/256-0.985p+0.098b_1).
\]
\end{lemma}
\begin{proof}
We use Lemma~\ref{lem:tensor_fields}. It suffices by
Lemma~\ref{lem:tensor_payment} to bound the right hand side
by $7.45V+5.1N_0$.
To refine the estimate for $\|PR\|^2$, retain $R=B+T$ from Lemma~\ref{lem:tensor_comparison}. Use the notation
\[
 [v,u]=(v\otimes u+u\otimes v)/2,\qquad
 l=\E[\langle\xi,m_x\rangle^2]=\E[\langle\xi,m_y\rangle^2],\qquad
 e=\E[\langle\xi,m_x\rangle\langle\xi,m_y\rangle].
\]
Here $\xi=\xi_{xy}$, $S=S_{xy}$, and by conditioning at $y$ we have $\E[\langle C_y,m_y\otimes m_y\rangle]=q^2l$.

Decompose both $B_y,T_y$ into three orthogonal
blocks relative to $x$: tangent on both legs ($i=1$), tangent
on one and radial on the other ($i=2$), radial on both ($i=3$).
Write these blocks as $B_i,T_i$ and use the identifications of the
tangent and radial rows with scalar functions by $I_x,N_x$.
Substitute $v_y=-v_x/2+qI_x\xi$ and $I_y=-I_x/2-qN_x S$.
The three blocks of $B_y$ in order are
\[
 C_y/4,\qquad (q/2)(1\otimes S)C_y,\qquad q^2(S\otimes S)C_y .
\]
In the middle block list only the tangent-radial part; include also
its transpose in all norms and pairings. The blocks of $T_y$ are
\[
 (q/2)[\xi,m_y],\qquad
 -(m_y\otimes 1)/8+3\xi\otimes(Sm_y)/8,\qquad
 -(q/2)[1,Sm_y].
\]
Consequently the triples $(\|B_i\|^2,\|T_i\|^2,\langle B_i,T_i\rangle)$,
including the stationary edge average, are
\[
 (U/16,3(p+l)/32,-3l/32),\quad
 (3U/8,5p/16-3l/16,-3l/16),\quad
 (9U/16,3(p+l)/32,9l/32).
\]
Indeed $S$ preserves inner products, $S1=\xi$, $S\xi=1$, and
$\E[\langle C_y,[\xi,m_y]\rangle]=-q l$ by conditioning
at $y$. In particular $\langle 1,Sm_y\rangle^2$ contributes $l$
in the last norm, not $p$.

Denote averaging over $y$ given $x$ by $A_x$. For $\lambda_i>\mu_i^2$ split off $\mu_i A_x B_i$ and apply weighted Cauchy--Schwarz followed by Jensen:
\[
 \|A_x(B_i+T_i)\|^2\le\lambda_i\|A_x B_i\|^2+
 \frac{\lambda_i}{\lambda_i-\mu_i^2}\|(1-\mu_i)B_i+T_i\|^2 .
\]
Set $d=V-U$, $h=\sqrt d+\sqrt{N_0}$ and
\[
 l=\E[\langle\xi,m_y\rangle^2],\quad
 e=\E[\langle\xi,m_x\rangle\langle\xi,m_y\rangle],\quad
 D=3(p+l)/8,\quad N=0.6321p .
\]
We claim
\[
 2\langle B,PT\rangle\le\sqrt{Dd}+\sqrt{NN_0}.
\]
Indeed $2\langle B,PT\rangle=q\E[\langle C_x,\xi\otimes m_y\rangle]$ with $q^2=3/4$. Write $C_x=(C_x-L_X)+L_X$ for the original one-move coupling, where $L_X=m_X\otimes m_X$. In the first term $C_x-L_X$ is symmetric. Replace $\xi\otimes m_y$ by $(\xi\otimes m_y+m_y\otimes\xi)/2$, whose squared norm has mean $(p+l)/2$. Since $\E[\|C_x-L_X\|^2]=d$, Cauchy--Schwarz bounds this contribution by $\sqrt{Dd}$. In the remaining term use $q\langle m_X,\xi\rangle=r$ and condition on $Y$. Up to vanishing errors $r$ is known given $Y$, so the contribution is $\E[r\langle n_Y,m_y\rangle]$. Its upper bound follows from $\E[r\|n_Y\|^2]=N_0$ and $\E[r\|m_y\|^2]\le 0.6321p$ by Lemma~\ref{lem:tensor_score}. The use of the labeled edge here requires only the agreement of the one-move law.

In this calculation only, $\lambda,L_0$ denote local block coefficients. In the three orthogonal blocks take Jensen on the first and third blocks, and
\[
 \mu=0.28,\quad \lambda=0.362,\quad G_2=\lambda/(\lambda-\mu^2)
\]
on the middle block. Write
\[
 Q=13/16+3G_2(1-\mu)^2/8,\quad P_0=9/32+5G_2/16,\quad
 L_0=3/4-3G_2(3-2\mu)/16,\quad Y_0=1/8+3\lambda/8 .
\]
Put $S_*:=t_s-1/256$. The spectral expansion of Lemma~\ref{lem:tensor_comparison} gives $S_*=3(U+p/2)/16+\langle R,PR\rangle/2+\|PR\|^2$. Using $\langle T,PT\rangle/2=b_1/8-3e/16$ and the bound on $\langle B,PB\rangle$ in Lemma~\ref{lem:tensor_fields} gives
\[
 S_*\le QU+P_0p+b_1/8+(L_0-3/16)l-3e/16
       +Y_0h^2+(\sqrt{Dd}+\sqrt{NN_0})/2.
\]
Put $A=7.022$, $c=7.45/A-Y_0$ and $Z=5.1/A-Y_0-Y_0^2/c$. We have $AQ<7.45$ and $c,Z>0$. Completing first in $\sqrt d$, then in $\sqrt{N_0}$, gives
\[
 Y_0h^2+(\sqrt{Dd}+\sqrt{NN_0})/2-(7.45d+5.1 N_0)/A
 \le \frac{D}{16c}+\frac{(\sqrt N+(Y_0/c)\sqrt D)^2}{16Z}
 \le t_DD+t_NN,
\]
where, by $2\sqrt{ND}\le K D+N/K$, $K=1.053$,
\[
 t_D=\frac1{16c}+\frac{(Y_0/c)^2+K Y_0/c}{16Z},\qquad
 t_N=\frac{1+Y_0/(Kc)}{16Z}.
\]
Set $L=L_0+3t_D/8$. We have $0<L<3/8$. Since $l+e\ge0$ and $l-e\le p-2b_1$,
\[
 (L-3/16)l-3e/16=(L/2)(l-e)+(L/2-3/16)(l+e)
 \le (L/2)(p-2b_1).
\]
Finally $|b_1|\le p/2$ and rational substitution gives
\[
 P_0+3t_D/8+0.6321t_N+L/2+|0.223-L|/2<0.985 .
\]
Substitution and $U+d=V$ prove the claim.
\end{proof}

\begin{lemma}[Restoring the original units]\label{lem:tensor_restore}
Suppose the bounds of Lemmas~\ref{lem:neighborhood} and~\ref{lem:count}
hold in the negligible loop case, with $\mathcal S$ as in
Lemma~\ref{lem:neighborhood}. Use $G:=A\kappa+B\Psi$,
$a:=\alpha^2$, $\beta:=\alpha-1$, $\kappa:=a-1$, $B:=1+\lambda$,
$\xi:=A\kappa/B$ as in Lemma~\ref{lem:two_means}, with
$\sigma:=H_1-a(3+d)$ and $\mathcal H_i:=(H_i-\sigma)/a$.
Take $C,D,W,\Pi,L_0$ from Lemma~\ref{lem:count} and $J_*$
from Lemma~\ref{lem:tensor_comparison}. Put
\begin{align*}
 T&:=1+H_2+\lambda(H_4+\Pi),&
 T_0&:=1+\mathcal H_2+\lambda(\mathcal H_4+\Pi),\\
 \Delta_0&:=H+\lambda(H-L_0)-C,&
 \widehat G&:=G+0.16506956\kappa-D(\kappa-2\beta)+\lambda W J_* .
\end{align*}
Assume $T_0\ge C$. Then $G\le\Delta_0<0.231085$. For $\alpha\ge1$
we also have $\widehat G\le\Delta_0$ and
\begin{align*}
 a(T_{0,b}-C_b)&\le\Delta_0-\widehat G-\mathcal S-\lambda\E[\mathcal E(s,c)]
 -0.23025a+0.03132458 \mathcal U,\\
 \mathcal U&:=H-L_0-\kappa-\Psi+(D/\lambda)(\kappa-2\beta),
\end{align*}
where $\lambda_b:=\lambda+0.03132458$, $C_b:=9.44860$ and
$T_{0,b}:=1+\mathcal H_2+\lambda_b(\mathcal H_4+\Pi)$.
\end{lemma}
\begin{proof}
We have $H_2\le H-1-\mathcal S$ by Lemma~\ref{lem:neighborhood}, so
\[
 T\le C+\Delta_0-\mathcal S-\lambda\mathfrak r-\lambda\E[\mathcal E(s,c)] .
\]
By Lemmas~\ref{lem:rows} and~\ref{lem:directions},
\begin{align*}
 T-C-a(T_0-C)&=(C-1-\lambda\Pi)\kappa+B\sigma\\
 &\ge G+(C+\lambda-A-\lambda\Pi)\kappa\ge G.
\end{align*}
Indeed $-Z^2\le\Pi\le(4.65243517-Z^2/8)^2/(4Z^2)$ by $c\ge s^2$,
so $9.35\le C+\lambda-\lambda\Pi\le11.55$, and
$(C+\lambda-\lambda\Pi-A)\kappa\ge0$ by the choice of $A$.
This proves the first bound. For $\alpha\ge1$ we have
$A\kappa=9.35\kappa$ and, pointwise,
\[
 D(\kappa-2\beta)+\lambda R(\pi)-\lambda\pi\kappa
 \ge (D-\lambda\pi_+)
 (\beta-\lambda\pi_+/(D-\lambda\pi_+))^2\ge0.
\]
This follows by substituting $\kappa=2\beta+\beta^2$.
Averaging and applying Lemma~\ref{lem:tensor_comparison} gives
$T-C-a(T_0-C)\ge\widehat G-\lambda\mathfrak r$.
Hence
\[
 0\le a(T_0-C)\le\Delta_0-\widehat G-\mathcal S-\lambda\E[\mathcal E(s,c)].
\]
For the last assertion use
$a(T_{0,b}-T_0)=(\lambda_b-\lambda)(H_4-\sigma+a\Pi)$.
By $\sigma\ge\kappa+\Psi$ and the same pointwise inequality,
\[
 H_4-\sigma+a\Pi
 \le H-L_0-\kappa-\Psi+\kappa\Pi-\mathfrak r
 \le\mathcal U.
\]
Now use $C_b-C=0.23025$. No lower bound on $T_{0,b}-C_b$
is required.
\end{proof}

\begin{lemma}[The combined upper bound]\label{lem:tensor_blend}
Under the assumptions of Lemma~\ref{lem:tensor_restore},
suppose $T_0\ge C$, $\alpha\ge1$, and the maximum degree is below
$2E^{H-1}$. Define
\begin{align*}
 h(u,t,d')&:=3+(H-1-u+d')/t-(1/t-1)G/B\\
           &\qquad +(4-(u+1)/t)\kappa+(1/t-1)\xi,\\
 h_s&:=h(5.83878603,\tau_1,0),&
 h_j&:=h(5.82725028,\tau_2,2(\Delta_0-\widehat G)),
\end{align*}
where $\tau_1:=0.56158974$, $\tau_2:=0.59190882$.
The three inequalities involving $h_*$ in Lemma~\ref{lem:two_means}
hold with $h_*$ replaced by
\begin{align*}
 h_*^{\rm joint}&:=\frac{0.89\tau_1 h_s+0.11\tau_2 h_j-\mathcal D}
                            {0.89\tau_1+0.11\tau_2},\\
 \mathcal D&:=(0.89\cdot0.00572397+0.22\cdot0.23025+0.000435)a
              -0.22\cdot0.03132458\mathcal U\\
 &\qquad +7.022(t_s-1/256-0.985(m_2-1/4)+0.098b_1).
\end{align*}
\end{lemma}
\begin{proof}
Set $\tau:=0.89\tau_1+0.11\tau_2$.
Apply Lemma~\ref{lem:height_combined} with the same first input
and row correction in the three tests. In the original units this gives
\begin{align*}
 H_2+0.22a(T_{0,b}-C_b)
 &\ge (0.89\cdot5.84451+0.11\cdot5.82725028+0.000435)a\\
 &\qquad+\tau ad+\sigma+a\mathcal A ,
\end{align*}
where $\mathcal A$ is as in Lemma~\ref{lem:tensor_payment}.
By Lemma~\ref{lem:neighborhood}, $H_2\le H-1-\mathcal S$.
The estimate for $a(T_{0,b}-C_b)$ in Lemma~\ref{lem:tensor_restore}
contributes a further $0.22\mathcal S$ after transposition. Apply
Lemma~\ref{lem:tensor_transfer} to the sum of $a\mathcal A$,
$1.22\mathcal S$ and $0.22\lambda\E[\mathcal E(s,c)]$.
Since $5.84451-5.83878603=0.00572397$, this gives
\begin{align*}
 H-1+0.22(\Delta_0-\widehat G)
 &\ge(0.89\cdot5.83878603+0.11\cdot5.82725028)a\\
 &\qquad+\tau ad+\sigma+\mathcal D.
\end{align*}
Substitute $ad=H_1-3a-\sigma$ and use
$\sigma\ge\kappa+G/B-\xi$ since $\tau<1$.
Solving for $H_1$ gives $H_1\le h_*^{\rm joint}$.
The three assertions now follow by the same substitutions
as in Lemma~\ref{lem:two_means}.
\end{proof}

\section{The joint entropy estimate and the Gaussian walk}
\label{sec:joint_entropy}

\subsection{The joint entropy estimate}

\begin{theorem}[Information in the endpoint]\label{thm:lower}
In the negligible loop case of Lemma~\ref{lem:directions}, suppose
the maximum degree is below $2E^{H-1}$ and the size bounds of
Lemmas~\ref{lem:balls}, \ref{lem:count} and~\ref{lem:neighborhood}
hold, as do the list size bounds of Theorem~\ref{thm:list_gain}.
In the notation of Lemma~\ref{lem:count}, in the limit we have
\[
 1+H_2+0.29671956(H_4-2.61250457^2V+4.65243517\eta+\mathfrak r)
 > 9.21835+0.231085 .
\]
\end{theorem}
\begin{proof}
Set $C:=9.21835$, $Z:=2.61250457$, $\Pi:=-Z^2V+4.65243517\eta$
and use $A,\alpha,\lambda,B$ of Lemma~\ref{lem:directions}.
Write $a:=\alpha^2$. Denote the action at the other end by $Q$.
Define
\begin{align*}
 \Psi&:=4\langle hP,S\rangle/\sqrt3-8\langle P,\mathcal N\rangle/3
                    +2\|P-Q\|^2/3,\qquad
 G:=A(a-1)+B\Psi .
\end{align*}
Use the corrected input of Lemma~\ref{lem:rows}. In units
$D_\alpha:=a\log E$ let $d$ be its centered divergence and put
$\sigma:=H_1-a(3+d)$, $\mathcal H_i:=(H_i-\sigma)/a$.
In particular $\mathcal H_1=3+d$. In the notation of
Lemma~\ref{lem:tensor_restore}, Theorem~\ref{thm:test} gives $T_0\ge C$.
Thus the uncorrected estimate in Lemma~\ref{lem:tensor_restore} gives
\[
 G\le 1+H_2+\lambda(H_4+\Pi)-C
 \le H+\lambda(H-0.301554)-C=\Delta_0<0.231085 .
\]
We may now apply Lemma~\ref{lem:finite_comparison}. Its first
test gives $\alpha>1$, so the corrected estimate applies. We have
\begin{align*}
 1+H_2+\lambda(H_4+\Pi+\mathfrak r)
 &\ge C+a(T_0-C)+\widehat G\\
 &\ge C+\widehat G\\
 &>9.21835+0.231085,
\end{align*}
where the first step follows from the proof of Lemma~\ref{lem:tensor_restore},
the second step uses $T_0\ge C$ and the last step follows from
the second test in Lemma~\ref{lem:finite_comparison}.
\end{proof}

\subsection{The two representations of a move}

\begin{lemma}[The change of the two rows]\label{lem:row_change}
Use Lemma~\ref{lem:directions} and the isometries constructed
in Lemma~\ref{lem:rows}. Write $D:=\log E$, $t_0:=\sqrt{2D}$,
$v:=\sqrt3/2$ and $L_j:=I_y^*g_j+t_0\Delta Q_j$. Replace the
two row coordinates of $g_j$ by $K_j,L_j$, leaving their common
orthogonal complement unchanged. Denote the result by $g'_j$.
On a loop change just one row. Put $v_*:=2(v_x+v_y)$ on
matches and zero otherwise. Let $d_*$ be the expected divergence
of the array $g'_j-t_0\Delta\alpha v_*$ from the centered Gaussian
array, conditional on the ordered pair and all tapes, in units $D$.
The tapes include the experiment and round, but not the final mark
coins. We have, up to vanishing errors,
\[
 \E[\langle\sum_j K_j,S\rangle]/t_0=\sqrt3\alpha,\qquad
 H_1\ge4a-1+\Psi+d_* .
\]
\end{lemma}
\begin{proof}
The row identities give $I_xS=(2v_y+v_x)/\sqrt3$ on a match,
up to exponentially small error. The score of $\sum_jg_j/t_0$
against $v_x$ has mean $\E[\sum_j\Delta h_j]+o(1)$ by the forced
law. Reversal gives the same score against $v_y$. This proves
the first identity. In particular $\alpha\ge\sqrt{1-u^2}-u/\sqrt3>0$.
On matches $v_*=(2/\sqrt3)(I_x S-I_y S)$ up to the same error,
so the score of $\sum_jg'_j/t_0$ against $v_*$ is $4\alpha+o(1)$.

The divergence of the original array given the vertex and tapes
is at most $D+o(D)$ by the reciprocal mark probability. Revealing
the partner adds at most $DH_1+o(D)$ by the entropy chain rule
since labels cost $o(D)$. The row change preserves volume since
it is a translation at each block given the past. The inverse
row Gram matrix has diagonal $4/3$ and off-diagonal $2/3$
times the identity up to exponentially small errors. Thus the
change of divergence in units $D$ is
\[
 \tfrac43(-2\|P\|^2-\langle P,Q\rangle+
 \langle P+Q,(K+L)/(t_0\Delta)\rangle)+o(1).
\]
Indeed expand the difference of squared norms against this
inverse, using final coordinates. The other linear products
$\langle P,K/(t_0\Delta)\rangle$ and
$\langle Q,L/(t_0\Delta)\rangle$ vanish by predictability
and reversal. On loops the quadratic terms have vanishing mass
and the linear terms vanish by Cauchy--Schwarz.

By reversal the last pairing is twice the pairing with $P$.
On matches the opposite coordinate satisfies
\[
 L_j/(t_0\Delta)=-K_j/(2t_0\Delta)+P_j/2+Q_j-v h_j S+\mathcal N_j
\]
up to negligible error, by resolving $N_j$ along the first row
and its orthogonal complement. Substitution makes the change
$-\Psi+o(1)$. Centering subtracts $4a+o(1)$ by the score.
This gives the second assertion. All errors here may first be
taken for fixed $m$: row errors are exponentially small against
polynomial Gaussian norms, and any selected unit score divided
by $t_0$ has bounded second moment by the Gaussian maximum bound.
\end{proof}

\begin{lemma}[Common sign coordinates]
\label{lem:rows}
Write $r,y$ for the underlying vertices of $X_0,X_1$ in
Lemma~\ref{lem:count}, $S_i:=\xi_{r_i r_{i+1}}$,
$M_i:=\E[S_i\mid X_i]$ and $t:=\sqrt{2D_\alpha}$.
There are isometries $I_r$ from a common scalar sign space
$\mathcal S$ into the planar moment space, with range orthogonal
to $v_r$, satisfying on edges
\[
 I_r^* I_y=-{\rm Id}/2+o(1),\qquad
 I_r P_{\mathcal S}\xi_{ry}=(2v_y+v_r)/\sqrt3+o(1)
\]
with exponentially small operator and vector errors.
Put $Q_r:=I_r I_r^*$. There is a random planar input $g'$ coupled to the pair,
symmetric under reversal, such that $Q_r g'$ is standard
in its row given $X_0$. Let $K$ be its scalar image completed
by independent standard coordinates in the scalar moment space. Write
\[
 p:=I(K;X_1\mid X_0)/D_\alpha-3,\qquad
 H_*:=g'-t v_*,\qquad u_*:=\E[H_*/t\mid X_0,X_1],
\]
where $v_*:=2(v_r+v_y)$ on matches and zero on misses.
Denote divergence from standard Gaussian measure by
$\mathcal D$, taken conditionally on the ordered pair.
Put $d:=\E[\mathcal D(H_*)]/D_\alpha$. Then
$\sigma\ge a-1+\Psi-o(1)$ and
\begin{align*}
 \E[\mathcal D(H_*)]&\le(d+o(1))D_\alpha,\qquad
 \E[\mathcal D(Q_r H_*)]=(p+o(1))D_\alpha,\\
 \E[\langle K,S_0\rangle]/t&=\sqrt3+o(1),\qquad
 \E[-Q_yu_*\mid X_1]=\sqrt3 m_1+o(1)
\end{align*}
with the last error in mean square and $m_1$ the unsigned
planar image of $M_1$ at $y$ defined by $m_1:=I_y P_{\mathcal S}M_1$.
\end{lemma}
\begin{proof}
First consider exact moments. Take the span of all edge
signs, one orientation per edge, and set $I_r L:=LJv_r$
with $J$ the quarter turn. The identities
\[
 Jv_r\cdot v_r=0,\qquad Jv_r\cdot Jv_r=1,\qquad
 Jv_r\cdot Jv_y=-1/2
\]
hold pointwise, the last on an edge. Multiplying by two
linear combinations of signs and taking the color expectation
proves the isometry and the cross identity. In particular
the map is well defined modulo zero norm. The second formula
follows from the pointwise expression for $\xi_{ry}Jv_r$.
None of these products requires a global coloring law.

For perturbed moments take the scalar matrix with columns
the edge signs in a Gram realization. Retain the left
singular space $\mathcal S$ at singular values at least
the cutoff of Lemma~\ref{lem:directions}, with orthogonal projection $P_{\mathcal S}$.
Use its truncated inverse to write each $L\in\mathcal S$
with coefficient norm at most $2^n\|L\|$. Use this same
representation to form $LJv_r$ at every vertex. Its Gram
and cross identities have operator errors
$O(n^2 2^{2n}2^{-90n})$ by the entrywise estimate of
Lemma~\ref{lem:local_laws} and Cauchy--Schwarz on the
coefficient lists. Project off the normalized $v_r$ and
multiply on the right by the inverse square root of the
resulting Gram operator. Both changes have exponentially
small operator norm. Each sign loses at most $2^{1-n}$ in
scalar norm. Its discarded component, represented by the
discarded right singular projection of a coordinate vector,
has coefficient norm at most one. Thus its planar norm is
$O(2^{-n})$ by the same Gram estimate. This proves both
formulas, also allowing the normalization of the vertex vectors.

Write $g:=\sum_j g'_j$ with the increments from
Lemma~\ref{lem:row_change}. The preceding construction of
the isometries is independent of that lemma and precedes marking.
Given $X_0$, correct $Q_rg$ to a standard row Gaussian by
Lemma~\ref{lem:gaussian_transport}. Before labeling the divergence
is $o(1)$ by Lemma~\ref{lem:predictable_mark} since its scalar
coordinate is the sum of the innovations. The mean squared displacement is $o(t^2)$ since the extra
label has entropy $o(D_\alpha)$. Apply the same kernel at the
other end given $X_1$, using independent auxiliary randomness
given the pair and $g$. On loops use the same correction twice.
Let $D_0$ be the minimum norm vector with these two prescribed
displacements as projections. On matches the map
$x\mapsto(Q_rx,Q_yx)$ times its adjoint has identity diagonal
blocks and off-diagonal norms at most $1/2+o(1)$ by the cross identity.
Its least eigenvalue exceeds $1/3$, so $D_0$ exists and
$\E[\|D_0\|^2]=o(t^2)$, also including loops.

Choose $\epsilon\downarrow0$ sufficiently slowly that
$\E[\|D_0\|^2]=o(\epsilon t^2)$. For an independent
standard Gaussian $N$ put
\[
 g':=\sqrt{1-\epsilon}(g+D_0)+\sqrt\epsilon N .
\]
Both row marginals are as required. Given the ordered pair,
compare $(g,D_0,N+\sqrt{(1-\epsilon)/\epsilon}D_0)$ with
a standard Gaussian, the same conditional kernel for $D_0$
given that Gaussian, and an independent standard Gaussian.
By the chain rule and applying the linear combination of
the first and third coordinates,
\[
 \E[\mathcal D(g')]\le
 \E[\mathcal D(g)]+(1-\epsilon)\E[\|D_0\|^2]/(2\epsilon)
 \le(4a+d_*+o(1))\log E .
\]
The last step follows by summation and convexity from
Lemma~\ref{lem:row_change} before centering. The conditional means
of $g/t$ and $g'/t$ differ by $o(1)$ in mean square by the
displacement bound and the Gaussian mean inequality. Thus the two
score identities of that lemma still hold with $g'$ and normalization
$t$, giving scores $4$ and $\sqrt3$, respectively, up to $o(1)$.
Translation subtracts $4D_\alpha+o(\log E)$ since
$\E[\|v_*\|^2]=4+o(1)$. Hence $ad\le d_*+o(1)$, giving the
asserted bound on $\sigma$. The projected shift
$Q_rv_*$ has scalar image $\sqrt3 S_0$ up to exponentially
small error by the residual identity. As the corrected row is standard given the start, its expected
divergence given both endpoints is $I(K;X_1\mid X_0)$.
Translation subtracts $3D_\alpha+o(\log E)$ by the scalar score.
On the separate loop class the original divergence contributes
$o(\log E)$ in expectation: at conditional miss probability $q$
the extra cost weighted by that probability is at most $q\log(1/q)$.
The bounded translations there cost $o(\log E)$ by the Gaussian
mean inequality and Cauchy--Schwarz, and the correction has the
same bound as above. Finally the corrected row at $y$ has zero
mean given $X_1$. Subtracting the reverse shift gives the stated
projected identity. No assertion about its perpendicular component
is needed.
\end{proof}

\begin{lemma}[The two couplings]
\label{lem:couple}
At the first move use Lemma~\ref{lem:increments} for $K$ of
Lemma~\ref{lem:rows}, with scalar error and predictor
\[
 T_j:=\E[A_j\mid X_0,X_1,A_{<j}]/(t\Delta)-\sqrt3 S_0,\qquad
 F_j:=\E[S_0\mid X_0,A_{<j}].
\]
Write $F'_j:=F_j-M_0$, $T'_j:=T_j+\sqrt3 M_0$,
$b:=\|M_0\|^2$, $N:=\E[M_1\mid X_0]$, $u:=\|N\|^2$,
$g:=\langle M_0,N\rangle$, $p_j:=\|T_j\|^2$ and
$w'_j:=\|F'_j\|^2$. Norms and pairings include expectation,
and for arrays also the average over increments. Thus $g^2\le bu$,
$u\le b$. For a rational step function $r$ on rational blocks
with values in $(0,1)$, set
$\rho:=\int_0^1r$, $\beta:=\int_0^1r^2$. Refresh the first output
with weights $r(v_j)$ as in Lemma~\ref{lem:hermite} and put
$P_{r,j}:=\E[S_1\mid X_1,B_{<j}]-M_1$ for that move. Then
\[
 \E[\langle K,S_0+S_1\rangle]/t
 =\sqrt3(1+\rho-b)+\langle T,M_1+P_r\rangle+o(1).
\]
In the planar space use $U_i:=(-1)^iv_{r_i}$,
$v:=\sqrt3/2$, $e_i:=(U_{i+1}-U_i/2)/v$ on matches, zero on loops.
Write $\widehat T_i,\widehat F_i,m_i$ for the signed images of
the scalar error, prediction and mean by $(-1)^{i+1}I_{r_i}$
at step $i$, with $\widehat F'_i:=\widehat F_i-m_i$.
There is a coupling without refresh with first planar input $K_0$
such that, for $c_j:=\E[\langle U_0,U_j\rangle]$,
\begin{align*}
 \E[\langle K_0,U_4\rangle]/t
 &=2+c_1+c_2+c_3-c_4\\
 &\quad+v\langle\widehat T_0,7\widehat F_1/4+
                 3\widehat F_2/2+\widehat F_3\rangle+o(1).
\end{align*}
In pairings of $\widehat T_0,\widehat F'_0$ with
$m_1,\widehat F'_1$ one may use the scalar pairings with
$M_1,P_{1/2}$ respectively, multiplied by $1/2$.
\end{lemma}
\begin{proof}
Use the same first coupling for all refreshes, passing unused
coordinates unchanged. Gaussian regression against the refreshed
sum gives the factor $\rho$ for the score of $\sum B_j$ against
$S_1$. By reversibility $\langle S_0,S_1\rangle=-b$. For the
pairing with $T_j$, future output increments are independent of
both prefixes given the edge, so $S_1$ can be replaced by
$M_1+P_{r,j}$. Use Lemma~\ref{lem:increments} to obtain the
first identity.

For the planar version use the signed isometry on the scalar row
at every move and pass independent orthogonal coordinates unchanged.
Draw transitions from the row input alone. By Lemma~\ref{lem:rows}
the scalar sign maps to $e_i$ up to exponentially small error.
Choose the increment kernels the same at every step up to
reflection of both arrays for alternating signs. The pairings
are stationary since both entries change sign together.
We have in root mean square
\[
 K_i-K_{i+1}=\sqrt3 t e_i+t\sum_j\Delta \widehat T_{i,j}+o(t).
\]
The array average of $\widehat T_i$ has pairing $o(1)$ with
$U_{i+1}$: the conditional increment means sum in this
pairing to the score on the new vertex divided by $t$,
which is $v\sqrt3+o(1)$, as is the shift's pairing.
Expand $U_4$ from $U_{i+1}$ by the recurrence for $e_l$.
Summing the error pairings over $i$ gives the coefficients
$1+1/2+1/4,1+1/2,1$. The shifts telescope to
$2U_4+U_1+U_2+U_3-U_0$ after division by $t$, up to $o(1)$
in root mean square. Since $K_4$ is centered given the path,
this proves the formula. Misses throughout have probability
$o(1)$ and cost $o(1)$ by the second moment bounds.

For clarity, given the full next input and current edge, the
conditional law of the previous input prefix depends only on
the next prefix, by Lemma~\ref{lem:increments}. Iterating this
backwards proves that, given all previous prefixes and vertices
through the current step and the current prefix, the remaining
current input is fresh. This permits replacing each later $e_l$
by $\widehat F_l$ in the earlier pairings and gives conditional
centering of $\widehat T_l+\sqrt3\widehat F_l$.

Finally the signed maps on two adjacent rows have cross
operator $\mathrm{Id}/2+o(1)$ on the retained space. Given the
first output prefix in that space, the projected input to the
next row thus has the conditional law for refresh $1/2$ up to
negligible error. Indeed the passed orthogonal coordinates are
independent of the coupling. Only the normalized sum of the prefix
is needed, by Gaussian regression. Its conditional covariance
is identity minus the cross operator times its adjoint, hence at
least $\mathrm{Id}/2$. By the Gaussian divergence formula the error
in mean divergence is bounded by a constant times the squared
Frobenius error of the cross operator, exponentially small in
polynomial dimension. Use Pinsker's inequality, bounded predictors
and Cauchy--Schwarz. Pairing the values uses the same cross
operator again, giving the factor $1/2$.
\end{proof}

\subsection{The drift of the conditional input}

\begin{lemma}[Sharing the drift]
\label{lem:drift}
Use Lemmas~\ref{lem:rows} and~\ref{lem:couple}, and put
$\mathcal X:=(X_0,X_1)$,
$h:=3d/4-p$, $h_0:=3\E[\|u_*\|^2]/4-\E[\|Q_ru_*\|^2]$.
We have $\sum_j\Delta p_j=p+o(1)$ and $h_0\ge-o(1)$.
For a nonnegative step function $\chi$ with rational breakpoints
let $\chi_j:=\chi((j-1)\Delta)$ and write
\[
 p_j:=\E[\|T_j\|^2],\qquad
 v_j^*:=\E[\|T_j-\E[T_j\mid\mathcal X,K]\|^2] .
\]
Then
\begin{align*}
 \langle T,M_1\rangle&\ge\sqrt3 b-\sqrt{(h_0)_+(b+g)}-o(1),\\
 h-h_0&\ge\sum_j\Delta\{(1+\chi_j)^2v_j^*/6
               -\chi_j^2(p_j-3b)\}-o(1).
\end{align*}
\end{lemma}
\begin{proof}
Use the unsigned planar images $m_i:=M_iJv_{r_i}$
and put $C:=3I/2-Q_r-Q_y$, $m:=m_0+m_1$. With
$u_*$ of Lemma~\ref{lem:rows} we have
\begin{align*}
 \langle T,M_1\rangle
 &=-2\E[\langle Q_ru_*,m_1\rangle]+o(1)\\
 &=\sqrt3 b+2\E[\langle Cu_*,m_1\rangle]+o(1)
 =\sqrt3 b+\E[\langle Cu_*,m\rangle]+o(1).
\end{align*}
The first step is the mean identity in
the definition of $T$ and Lemma~\ref{lem:rows}. The second uses $Q_y m_1=m_1$
up to negligible error and the conditional mean given $X_1$.
The last uses reversal. Here and below one may take the means
in the retained spans, since the change is exponentially small
on matches. Loop labels have zero means and negligible energy.

We have $\E[\langle m_0,m_1\rangle]=-g/2+o(1)$.
Consequently, by symmetry and Cauchy--Schwarz,
\begin{align*}
 \E[\langle Cm,m\rangle]
 &=3(2b-g)/2-2(b-g+\E[\|Q_r m_1\|^2])+o(1)\\
 &=(b+g)/2+o(1).
\end{align*}
Indeed $Q_r m_1=-I_rP_{\mathcal S}M_1/2+o(1)$ on matches
and $\E[\|Q_r m_1\|^2]=b/4+o(1)$ since the means are
averages of incident signs. The first bound follows since
$\E[\langle Cu_*,u_*\rangle]=2h_0+o(1)$ and $C$ is
positive semidefinite on matches up to the vanishing operator
error in Lemma~\ref{lem:rows}.

Here is the energy identity used for the remaining part.
Condition on $\mathcal X$ and let $H$ denote $H_*$ or
either row projection. For $0\le s<1$ put
\[
 Z_s:=sH+\sqrt{s(1-s)}N,\qquad
 R_s:=\frac{\E[H\mid\mathcal X,Z_s]-Z_s}{t(1-s)}
\]
with independent standard $N$ in the corresponding space.
Then
\[
 \int_0^1\E[\|R_s\|^2\mid\mathcal X]\d s
 =\mathcal D(H)/D_\alpha .
\]
In fact, for $s>0$ the gradient of the log density of
$Z_s/\sqrt s$ relative to standard Gaussian measure is
$t\sqrt s R_s$, by differentiating its Gaussian mixture.
For time $u:=-(\log s)/2$ the relative density $f$
satisfies $\partial_u f=\nabla^2 f-x\cdot\nabla f$ with
$\nabla^2$ denoting the Laplacian, by differentiating the kernel.
Integrating by parts against $1+\log f$ under Gaussian measure
gives derivative of divergence $-\E[\|\nabla\log f\|^2]$. For fixed $n$ each conditional
law here has a finite exponential moment of a sufficiently
small multiple of its squared norm. This follows from
the Gaussian tails of $g$ and both corrected rows before
conditioning on a particular pair of positive mass, and
the bound on the linear lift of their displacements.
On compact subintervals of $(0,1)$ Gaussian convolution
therefore gives Gaussian upper bounds for the ordinary
density and its first two derivatives and a quadratic
bound on the absolute log density, the latter by restricting
the mixture to a fixed ball of positive mass. These bounds
justify differentiation and integration by parts, with
finite score energy also following by conditional Jensen.
At zero the divergence tends to zero by convexity over
the Gaussian mixture, and at one it tends to $\mathcal D(H)$
by lower semicontinuity and Gaussian contraction.

To pass to the arrays, realize increments by conditioning
independent Gaussian increments of covariance $\Delta I$
on having sum $H$. At $s=(j-1)\Delta$ their prefix sum has
law $Z_s$, and the prefix deviations give no further
information about $H$. The next conditional mean divided
by $t\Delta$ is $R_s$. These successive predictions form
a martingale by exchangeability of the remaining increments.
Their second moments are nondecreasing in $s$ by the same
argument for nested Gaussian observations. Hence the left
sums converge to the integral. In the row at $r$ this gives
exactly $T_j$ in scalar coordinates up to the exponentially
small shift error: subtract the known shift times $\Delta$
from each increment, and note that the unused independent
coordinates have zero drift. Thus the array energy is
$p+o(1)$ by Lemma~\ref{lem:rows}. We choose $m$ so
that the integration errors tend to zero with $n$.

Use the same full observation and its two projections at
each index. Center the full drift by $u_*$ and denote it
by $J$. Denote the two centered row drifts in the planar
space by $C_r,C_y$. Each is the conditional mean of the
corresponding projection of $J$ given $\mathcal X$ and
the projected observation. With the array inner product put
\[
 p_c:=p-\E[\|Q_ru_*\|^2],\qquad
 d_c:=d-\E[\|u_*\|^2] .
\]
We have $\|C_r\|^2=\|C_y\|^2=p_c+o(1)$,
$\|J\|^2\le d_c+o(1)$ and
$\langle J,C_r+C_y\rangle=2p_c+o(1)$.

Condition further on $H_*$. The conditional mean of $C_r$
uses only $\mathcal X,Q_r H_*$, so its remaining variance
averaged over the indices and all inputs is $\mathcal V:=\sum_j\Delta v_j^*$,
and likewise at $y$. On a match the two projected Gaussian
noises have cross covariance of operator norm at most
$1/2+o(1)$ in orthonormal coordinates. The conditional
pairing of centered functions of those noises thus costs
a factor $1/2+o(1)$ by the Hermite expansion: in singular
bases every multiplier of positive degree contains at least
one singular value. There is a second factor $1/2+o(1)$
from pairing the output vectors in the two row spaces.
For the conditional means only the latter factor applies.
Using Cauchy--Schwarz and the negligible loop energy gives
\[
 \langle C_r,C_y\rangle
 \le (p_c-\mathcal V)/2+\mathcal V/4+o(1).
\]
At index $j$ write $d_j^c$
and $p_j^c$ for the squared norms in expectation of the
full drift and either row prediction respectively. The
projection and Gaussian noise estimates there hold at each
index, giving
\[
 \E[\langle J,C_r+C_y\rangle]=2p_j^c,\qquad
 \E[\|C_r+C_y\|^2]\le3p_j^c-v_j^*/2
\]
up to errors vanishing in weighted absolute sum. In fact
conditioning on $H_*$ leaves precisely the projected Gaussian
noise at this index, and the unused scalar input coordinates
are independent. Expand the nonnegative squared norm of
$J-2(1+\chi_j)(C_r+C_y)/3$ and multiply by $3/4$. This gives
\[
 3d_j^c/4-p_j^c
 \ge (1+\chi_j)^2v_j^*/6-\chi_j^2p_j^c
\]
with the same error convention. Now $p_j^c\le p_j-3b$
up to negligible error, since the conditional mean of $T_j$
given $X_0$ is $-\sqrt3 M_0$. Summing gives the assertion
by the energy comparison above.

We record two nonnegative terms from this proof. Put
$C^*:={2(1+\lambda)(1+\chi)^2}/{9}$.
After multiplying the estimate for $h-h_0$ by $4(1+\lambda)/3$,
one may retain, in addition to its stated right hand side,
\[
 \overline{(1+\lambda)\|J-2(1+\chi)(C_r+C_y)/3\|^2+
 2C^*\|A^-\|^2}.
\]
Here $A$ is the matrix of the degree-one part of the first
row drift in the standardized Gaussian noise given the edge
and $H_*$, and $A^-:=(A-\mathcal J A)/2$, where $\mathcal J$
reverses the edge keeping $H_*$ fixed. The first term is the
square just expanded. For the second, the two row spaces have
cross operator $-{\rm Id}/2+o(1)$ on both arguments and values.
The degree-one cross pairing is therefore
$\langle A,\mathcal J A\rangle/4=\|A\|^2/4-\|A^-\|^2/2$
up to negligible errors. Distinct Gaussian degrees are orthogonal
also across the projections. This improves the upper bound on
$\|C_r+C_y\|^2$ by $\|A^-\|^2$, giving the second term.
\end{proof}

\subsection{Entropy tests}

\begin{lemma}[The scalar test]
\label{lem:scalar}
Use Lemma~\ref{lem:couple}. An overline denotes the integral on
$[0,1]$, or the average over $j$. In expressions under an overline
we suppress $j$ and take pairings in expectation at that index.
For $z>0$ use bounded step functions $K,\mu,s,\gamma$ with rational
breakpoints, $\overline\mu=1-\theta$, $1/3\le s+\gamma\le4/3$
and $\overline{s+\gamma}=4/3-\beta$. Here $K$ as coefficient is
distinct from the Gaussian input. Let $\vartheta$ be a positive
step function on the same blocks with $\overline\vartheta=1$.
Put $m_*:=\overline{\vartheta^2}$ and
\[
 W(t):=\int_t^1(4/3-s-\gamma)-(\beta-t)_+,\qquad
 \mathcal R:=\sum_{l<m}W(l\Delta)\|T_{l+1}-T_l\|^2.
\]
Then $W\ge0$ and, writing $D_T:=\langle T,M_1\rangle-\sqrt3 b$,
\begin{align*}
 \mathcal H_2&\ge3(1-\beta)+4h/3+\overline{(s+\gamma)p_j}+\mathcal R
 +6z(1+\overline{\vartheta r})-6z^2m_*\\
 &\quad+(9z^2m_*-6z+6z\theta)b+6z(zm_*-1+\theta)g+3z^2m_*u
 +2\sqrt3 z\theta D_T\\
 &\quad+\overline{3K(2z-K/\vartheta^2)w'_j+2\sqrt3 z\langle T',\vartheta P_r+\mu(M_1-N)\rangle}\\
 &\quad+6z\overline{K\langle F',P_r+M_1-N\rangle}-o(1).
\end{align*}
\end{lemma}
\begin{proof}
Given the first input array, condition further on $X_1$ and
$\sum r_j B_j/\sqrt\beta$. The second move now uses only these
two quantities and independent noise. The sum has correlation
$\sqrt\beta$ with its input, so by regression and stationarity
the information subtracted from $H(X_2\mid X_1)$ is exactly
$I(A_1,\ldots,A_{\beta m};X_1\mid X_0)$. Take $\beta m$ integral.
The entropy chain rule uses the one-step entropy once. In units
$D_\alpha$ it is $3+d+\sigma/a$; subtract $\sigma/a$ from
both sides. Write $e_j:=I(A_j;X_1\mid X_0,A_{<j})/(\Delta D_\alpha)$.
By the Gaussian mean bound and exchangeability,
$e_j\ge3+p_j-o(1)$ uniformly: the cross term uses
$\E[\langle A_j,S_0\rangle]=\Delta\E[\langle \sum_l A_l,S_0\rangle]$.
The average is $3+p$, so by Lemma~\ref{lem:drift} the replacement
costs $o(1)$ in weighted absolute sum. This leaves
\[
 3(1-\beta)+4h/3+\overline{(4/3-{\bf1}_{j\le\beta m})p_j}-o(1).
\]
Subtract the average with weights $s+\gamma$. The difference of
weights has mean zero and tail $W(l\Delta)$, nonnegative since
$4/3-s-\gamma$ lies between zero and one and has integral $\beta$.
Summation by parts for the martingale $T_j$ gives $\mathcal R$.

For the information term use Lemma~\ref{lem:increments}
with test $\sqrt3(z\vartheta(D-M_0-N)-KF'/\vartheta)$, $D:=-2\xi_{r_0 r_2}$.
On two edges $D=S_0+S_1$ by addition modulo three, also true on
the separate loop class. Thus $\|D\|^2=2-2b+o(1)$,
$\E[D\mid X_0]=M_0+N$ and
$\langle F',D\rangle=w'_j+\langle F',P_r+M_1-N\rangle$.
Only $D$ pairs with the current increment. By Gaussian regression
in Lemma~\ref{lem:couple}, the refreshed term has coefficient
$\overline{\vartheta r}$, whereas the exchangeable terms retain
their coefficients since $\overline\vartheta=1$. We have
$\|D-M_0-N\|^2=2-3b-2g-u+o(1)$. The two weights cancel in the
mixed term, so expanding the square gives the assertion, using
$\langle T',M_1-N\rangle=D_T+\sqrt3(b+g)$ at every index
by exchangeability and $\E[P_r\mid X_0,X_1]=0$.
\end{proof}

\begin{lemma}[The planar test]
\label{lem:planar}
In the plane let $T_i,F_i$ denote the hatted vectors of
Lemma~\ref{lem:couple}. For $Z>0$ and a bounded step function $y$
put $C_0:=T_0+yF'_0$, $C_1:=T_1+(y/3)F'_1$ and
\[
 \mathcal B:=yw'_j/8+\langle 7T_0/4+yF'_0/4,F_1\rangle+
 \langle C_0+3C_1/2,F_3\rangle .
\]
Then
\begin{align*}
 \mathcal H_4-Z^2V+2Z\eta
 &\ge (p+4h)/3-255Z^2/256-\overline{y^2w'_j}\\
 &\quad+2Z(45/16+3b/2+3g/8+v\overline{\mathcal B})-o(1).
\end{align*}
\end{lemma}
\begin{proof}
Given the initial array, condition further on the walk and all
inputs up to the start of the last move. Its remaining entropy
after subtracting $\sigma/a$ is at least
$3+d-(3+p)-o(1)$ in units $D_\alpha$, by stationarity
and the kernel of Lemma~\ref{lem:rows}. Test the information
against $Z(U_4-M)-yF'_0$ by Lemma~\ref{lem:increments}.
Here $M=P^4f(X_0)$ is known at the start. Both the input
score and the centered predictor $F'_0$ have zero pairing
with $M$ by conditioning on $X_0$. We have $\|U_4-M\|^2=255/256-V$.
The expansion of $U_4$ and the backward prefix argument
of Lemma~\ref{lem:couple} give
\[
 \langle F'_0,U_4\rangle
 =v(w'_j/8+\langle F'_0,F_1/4+F_2/2+F_3\rangle)+o(1).
\]
Indeed the predictor is centered given $X_0$, pairs with
$e_0$ to give $w'_j$, and is known from the first input prefix.
At each subsequent step, given the current state and the
input prefix, the remaining increments are fresh given all
earlier prefixes and moves. This permits replacing $e_i$
by $F_i$ in the pairing for $i>0$.

Combining the expansion with the score in
Lemma~\ref{lem:couple}, the terms involving
$F_2,F_3$ after division by $v$ are
$\langle (3/2)C_1+C_0,F_3\rangle$ by stationarity.
The remaining array term besides $yw'_j/8$ is
$\langle (7/4)T_0+(y/4)F'_0,F_1\rangle$.
For the part before division by $v$, write $P$ for the
labeled transition matrix, $L:=-P$ and $f(X_i):=v_{r_i}$.
Thus $c_j:=\langle f,L^j f\rangle$ is the signed correlation
at distance $j$, with the stationary weights. Put
$D:=(L-I/2)f$. Conditional expectation of the first residual
gives $D(X_0)=vm_0$ up to a negligible error in mean square,
and $D(X_1)=-vm_1$ with the same accuracy. Consequently
\[
 \|D\|^2=3b/4+o(1),\qquad
 \langle D,LD\rangle=v^2\langle m_0,m_1\rangle+o(1)
 =3g/8+o(1).
\]
The last step uses the factor $1/2$ between adjacent
row isometries in Lemma~\ref{lem:couple} and
$\langle M_0,M_1\rangle=g$ for the scalar row means.
Since $L$ is self-adjoint and $c_1=1/2+o(1)$, expansion
gives $c_2=1/4+3b/4+o(1)$ and
$c_3=c_2-c_1/4+3g/8+o(1)$. In particular
\[
 2+c_1+c_2+c_3-c_4+\eta
 =45/16+3b/2+3g/8+o(1).
\]

\end{proof}

\begin{lemma}[Averaging the tests]
\label{lem:average}
In the sum of Lemmas~\ref{lem:scalar} and~\ref{lem:planar}
with multipliers $1,\lambda>0$, write $w_i:=a_i/(i+1)$,
where $a_i$ are the first sign energies of Lemma~\ref{lem:hermite}.
For $(d,h)=(K,\vartheta)$ or $(y,1)$ put
\[
 B_d(t):=\int_t^1 d(v)^2/h(v)^2\d v
 -\frac{(\int_t^1 d(v)\d v)^2}{\int_t^1 h(v)^2\d v},\qquad B_d(1):=0.
\]
At degree $i\ge1$ one may add
\[
 J_i:=i(i+1)\int_0^1 t^{i-1}
 (3B_K(t)+\lambda B_y(t))\d t
\]
times $w_i$ to the lower bound, summing over all degrees. Each $B_d$ is nonnegative
and concave on each block.
\end{lemma}
\begin{proof}
Use the scalar or planar first input. Denote by $F'_j$ the
centered first sign prediction from the starting state and
the prefix before increment $j$, in the corresponding
coordinates. It is a martingale starting at zero. Write
$D_l:=F'_{l+1}-F'_l$ and $d_j:=d((j-1)/m)$, where $m$ is the
number of increments, divisible by the block denominators.
Set $h_j:=h((j-1)/m)$. In the test at $j$ replace $d_j F'_j/h_j$ by
\[
 Z_j:=h_j\sum_{l<j}c_lD_l,\qquad
 c_l:=\frac{\sum_{j>l}d_j}{\sum_{j>l}h_j^2} .
\]
Each $Z_j$ is known from the same prefix and has zero pairing
with the current input increment. Moreover,
\[
 \sum_j h_jZ_j=\sum_{l<m}D_l\sum_{j>l}d_j=\sum_j d_j F'_j .
\]
Thus all pairings with a common endpoint test vector are
unchanged after summation, without conditioning that vector
on the prefix. By orthogonality of the differences we have
\begin{align*}
 \frac1m\sum_j\E[\|d_jF'_j/h_j\|^2-\|Z_j\|^2]
 &=\sum_{l<m}\E[\|D_l\|^2]
          \frac1m\sum_{j>l}(d_j/h_j-h_jc_l)^2\\
 &=\sum_{l<m} B_d(l/m)\E[\|D_l\|^2] .
\end{align*}

Apply this change with $d=K$ to the scalar test
of Lemma~\ref{lem:scalar} and with $d=y$ to the
planar test of Lemma~\ref{lem:planar}, using the same first input in row coordinates.
The common vectors in the two tests are respectively
$z(D-M_0-N)$ and $Z(U_4-M)$ in the notation of those lemmas.
The scalar test has the additional factor $\sqrt3$ and
the planar entropy has multiplier $\lambda$. Therefore
the savings have factors $3$ and $\lambda$. In particular
one may expand every mixed term using the original $d_j F'_j/h_j$.
The change concerns only the two negative squared norms.

With $a_i$ the Hermite energies of Lemma~\ref{lem:hermite},
we have in either test
\[
 \E[\|D_l\|^2]=\sum_{i\ge1}a_i
 ((l/m)^i-((l-1)/m)^i)
\]
up to negligible errors in absolute sum. Indeed the squared
norms of the prefix predictions have multipliers $(l/m)^i$
at time $l/m$ and consecutive differences give the formula.
The planar first input has the same law in row coordinates
by Lemma~\ref{lem:couple}. Discarded sign components
have exponentially small squared norm, which also bounds the
sum of the squared martingale differences of their predictions.
The errors in the energy comparison thus vanish by
Cauchy--Schwarz. For the integral replacement, $B_d$ is the
minimum over real $c$ of $\int_t^1(d/h-ch)^2$. The minimizer
may be restricted to $|c|\le\max|d/h^2|$, so $B_d$ is Lipschitz
and is concave on a block as a minimum of affine functions.
The sum for each power differs from the integral against
$i t^{i-1}$ by $O(1/m)$ uniformly in $i$. Since
$\sum_i a_i\le1+o(1)$ and $w_i=a_i/(i+1)$, the savings are
$\sum_i J_i w_i+o(1)$, proving the assertion.
\end{proof}

\subsection{Estimates for the reversed walk}

\begin{lemma}[A bound for one sign]\label{lem:sign}
Let $F(v)$ be the squared sign prediction averaged over the
prefix of relative length $v$ at a nonloop state, and let $M$ be its row
mean. Define $S$ by linear interpolation at the points
$0,1/8,2/8,\ldots,7/8,15/16,1$, with successive values
\[
 (0,834,1672,2523,3406,4345,5405,6797,7900,10000)/10000 .
\]
Then $F(v)\le S(v)+(1-S(v))M^2$ in the local moment
comparisons below.
\end{lemma}
\begin{proof}
Write $F(v)=M^2+\sum_{i\ge1}a_i v^i$ and
$f_i(s):=2s^i-(2s^2-1)^i$. The coefficients are sums of squares before
color expectation, by Lemma~\ref{lem:hermite}.
For two standard Gaussian inputs with cross covariance $xI$,
draw the two moves independently given the inputs. The
expected product of their signs, before color expectation,
is $F(x)$ by the Hermite expansion. For $0<s<1$ take two
independent standard inputs $G,N$ and use the three inputs
\[
 sG+\sqrt{1-s^2}N,\qquad G,\qquad sG-\sqrt{1-s^2}N .
\]
Write $A,B,C$ for the resulting signs. Since
$1-AB-BC+AC=(1-AB)(1-BC)\ge0$,
\[
 2F(s)-F(2s^2-1)\le1 .
\]
Indeed the difference is four times the probability of
$A=C=-B$, averaging only over the inputs and transition
randomness. It is a nonnegative combination of indicators
on the state and its three neighbors.  In particular
\[
 \sum_{i\ge1}a_i f_i(s)\le1-M^2.
\]
For $v=j/8$, $1\le j\le7$, use successively the following
lists of pairs $(d,h)$:
\begin{align*}
 & (500,834);\\
 & (500,801),(560,871);\\
 & (560,1381),(600,1142);\\
 & (625,3389),(680,17);\\
 & (625,466),(680,3879);\\
 & (680,984),(700,2728),(800,1320),(840,373);\\
 & (680,1886),(700,633),(840,801),(895,3477).
\end{align*}
For $v=15/16$ use $(720,2500),(950,5400)$.
For each list, $\sum h/10000=S(v)$ and
\[
 \sum h f_i(d/1000)\ge10000 v^i\qquad(i\ge1).
\]
For the finite check initialize $X_d=Y_d=Z=1$ and at each
of $200$ steps multiply $X_d,Y_d,Z$ respectively by
$1000d,2d^2-10^6,10^6v$. At each step
$\sum h(2X_d-Y_d)>10001Z$ by integer arithmetic.
For $i\ge200$ all summands are nonnegative since
$|2s^2-1|\le s$ on $[1/2,1]$. For the last pair of each
list, $d/1000>v$ and $h(d/1000)^{200}>50000v^{200}$,
so this term alone suffices.

Weighting the three-input bounds by $h/10000$ proves the
claim on this grid, including the trivial bounds at zero
and one. Each $v^i$ is convex on $[0,1]$, giving the
intermediate values. The inequalities are preserved after
multiplication by the squares and indicators below:
the $a_i$ are sums of squares, and the three-input slack
is an average of nonnegative multiples of local color
indicators. The expansions converge coefficientwise in the finite
list of incident signs by Parseval and Cauchy--Schwarz.
\end{proof}

\begin{lemma}[The reversed quadratic form]
\label{lem:reverse}
Write $\E_{\mathrm{joint}}[Z]:=\E[\E_{\mathrm{col}}[Z]]$ for the walk and color average,
$\xi_{ij}:=\xi_{r_i r_j}$ and $u_i$ for the pointwise inner
product of the colors at $r_i,r_3$. In this and the next two
lemmas let $W$ be the scalar prediction at step three, at
increment $j$, before the signed map. Set
\[
 P:=\begin{pmatrix}c&d\\d&a\end{pmatrix}>0,\quad d_0:=ac-d^2,\quad
 Q:=(-u_0,3u_1/2)^{\mathsf T},
\]
where $a,c,d$ are block coefficients, distinct from the information
parameters. Define
\begin{align*}
 e&:=(9c/4-3d/2+a/4)/d_0,\quad f:=(9c/16-3d/8+5a/8)/d_0,\\
 L_0&:=(e+f)/2,\quad \alpha:=(e-f)/2,\quad
 \delta:=(3a-9d)/(8d_0).
\end{align*}
Suppose $\alpha,\delta\ge0$. For $\xi>0$ let
$b_0:=\bar\alpha^2+\bar\delta^2/4$ and
$R_0:=\overline{\alpha S}\alpha+\overline{\delta S}\delta/4$
with $S$ from Lemma~\ref{lem:sign}. Then
\[
 \overline{\E_{\mathrm{joint}}[W^2 Q^{\mathsf T}P^{-1}Q]}
 \le(\overline{L_0}+(\xi+b_0/\xi)/2)b+
 \overline{(L_0+R_0/(2\xi))w'_j}+o(1).
\]
\end{lemma}
\begin{proof}
The form equals $L_0+\alpha\xi_{21}\xi_{23}+\delta\xi_{10}\xi_{13}$
on proper paths. Indeed the values are $e$ if colors one and
three agree and $f+\delta,f-\delta$ otherwise, according as
zero and three agree or differ. We omit the negligible loops.
For either weight $h$ and a fixed nonloop state, let
$P_j$ be its squared prediction averaged over the input
prefix and $M$ its row mean. Define
\[
 D_h:=\sum_j\Delta h(v_j)P_j,\qquad
 N_h:=D_h-\bar h M^2 .
\]
Take the grid divisible by the block denominators. By
Lemma~\ref{lem:sign} and the nonnegative Hermite
squares at positive degrees,
\[
 0\le N_h\le\overline{h S}(1-M^2),\qquad 0\le D_h\le\bar h.
\]
Indeed $S$ is increasing and the sum uses left endpoints.
We have
\begin{align*}
 \bar h^2 M^2+\overline{h S}N_h-D_h^2
 &=(\bar h-\overline{h S})M^2(\bar h-D_h)\\
 &\quad+D_h(\overline{h S}(1-M^2)-N_h).
\end{align*}
Both terms have nonnegative color expectation since
$\bar h\ge\overline{h S}$ and the comparisons above hold
after multiplication by the squares in $M^2$ and $D_h$.

The input at $X_i$ is standard given the vertices through
that time, and the future uses only that state, input and
fresh randomness. Thus we may reverse preceding vertices even
given these later data. Averaging $W^2$ given the vertex
history and using stationarity, the two sign terms together give
\[
 \E_{\mathrm{joint}}[M_1(\xi_{12}D_\alpha(X_2)+\xi_{13}D_\delta(X_3))].
\]
At $X_2$ write $p_s,U_s,V_s$ for row averages of $1,D_\delta,
D_\delta^2$ on the next state multiplied by
$J_s:={\bf1}_{\xi_{23}=s}$, $s=\pm1$. Since
$\xi_{13}=-(\xi_{12}+\xi_{23})/2$, the last average becomes
$\E_{\mathrm{joint}}[M_1\xi_{12}(D_\alpha(X_2)-U_{\xi_{12}})]$.
The mixed term in the square of this difference is nonpositive.
Moreover
\[
 \E_{\mathrm{joint}}[U_{\xi_{12}}^2]=\E_{\mathrm{joint}}[\sum_s p_{-s}U_s^2]
 \le\E_{\mathrm{joint}}[\sum_s p_{-s}p_s V_s]\le\E_{\mathrm{joint}}[D_\delta^2]/4 .
\]
The first inequality averages squared differences on two
neighbors with the same sign; the second uses
$1/4-p_s p_{-s}=(p_s-p_{-s})^2/4$. These comparisons thus
hold inside the local color moments. Since $\E_{\mathrm{joint}}[M^2]=b$
and $\E_{\mathrm{joint}}[N_h]=\overline{h w'_j}$, the second moment
paired with $M_1$ is at most $b_0 b+\overline{R_0 w'_j}$.
Apply $2uv\le\xi u^2+v^2/\xi$ and include the $L_0$ term.
\end{proof}

\begin{lemma}[Two neighboring rows]
\label{lem:product}
Use Lemma~\ref{lem:reverse}. Let $L$ be the scalar centered
prediction at step two and $P_*:=\E_{\mathrm{joint}}[\xi_{23}M_2^2M_3]$.
For $0\le p'\le1$, $\kappa>0$, $D\ge0$, put $S:=S(v_j)$ as in
Lemma~\ref{lem:sign}. Then $P_*\le(b+g)/4+o(1)$ and
\begin{align*}
 &2\sqrt{\kappa D}|\E_{\mathrm{joint}}[LW(p'M_2\xi_{23}+2(1-p')M_1\xi_{13})]|\\
 &\quad\le\kappa(b-2p'(1-p')(b+g-P_*))+DSw'_j\\
 &\qquad+DS(1-S)(2b+2P_*+b/36)+o(1).
\end{align*}
\end{lemma}
\begin{proof}
At $X_2$ put $M:=M_2$ and average $J_s,J_s M_3,J_s M_3^2$
over the next state to form $p_s,U_s,V_s$, respectively,
using the indicators of Lemma~\ref{lem:reverse}. Set
$Z_s:=p'M-2(1-p')U_{-s}$. We omit loop classes.
Let $y$ be a neighbor from the row and write $N:=M_y$,
$t:=\xi_{2y}$. Omit the negligible loop classes and write
$\E_{\mathrm{joint}}[Z]:=\E[\E_{\mathrm{col}}[Z]]$ over the stationary
edge and the color moments. We have
$\E_{\mathrm{joint}}[M^2]=\E_{\mathrm{joint}}[N^2]=b$ and $\E_{\mathrm{joint}}[MN]=g$,
up to vanishing errors. Define $P:=\E_{\mathrm{joint}}[tM^2 N]$.
Since reversal exchanges $M,N$ and negates $t$, we have
\begin{align*}
 P+\E_{\mathrm{joint}}[M^4]
 &=\E_{\mathrm{joint}}[t(M+N)M^2]\\
 &=\E_{\mathrm{joint}}[t(M+N)(M^2-N^2)]/2\\
 &\le\E_{\mathrm{joint}}[(M+N)^2]/8+\E_{\mathrm{joint}}[(M^2-N^2)^2]/2\\
 &=(b+g)/4+\E_{\mathrm{joint}}[M^4]-\E_{\mathrm{joint}}[M^2N^2]+o(1).
\end{align*}
The first step averages $t$ at the initial vertex and
the inequality uses the square of $t(M+N)-2(M^2-N^2)$.
In particular $P\le(b+g)/4+o(1)$.

Since $p_s=(1+sM)/2$, we have
\[
 2\E_{\mathrm{joint}}[\sum_s p_s MU_{-s}]=g-P+o(1),\qquad
 2\E_{\mathrm{joint}}[\sum_s p_{-s}V_s]=b+P+o(1).
\]
Indeed the row weight in both averages is $1-tM$ after
doubling, and $\E_{\mathrm{joint}}[tMN^2]=-P$. Also
$4\E_{\mathrm{joint}}[\sum_s p_s U_{-s}^2]\le b+o(1)$ by
the two-copy inequality in Lemma~\ref{lem:reverse}. Writing $p:=p'$, $q':=1-p'$, expansion of $\E_{\mathrm{joint}}[\sum_s p_s Z_s^2]$
therefore gives at most
$(p^2+(q')^2)b-2pq'(g-P)+o(1)$.
Here $P=P_*$. With conditional averages over the inputs and moves
given $X_2$, write
\[
 B_s:=\E[J_s L^2\mid X_2],\quad C_s:=\E[J_s W^2\mid X_2],
 \quad Y_s:=\E[J_s LW\mid X_2].
\]
Reversing the preceding vertex replaces $M_1\xi_{13}$ by
$-\xi_{23}U_{-\xi_{23}}$, since $\xi_{13}=(\xi_{21}-\xi_{23})/2$.
Thus the pairing in the absolute value is $\E_{\mathrm{joint}}[\sum_s sZ_sY_s]$.
The input at $X_3$ given $X_2,X_3$ is standard. Consequently
by Lemma~\ref{lem:sign}, writing $B:=B_{+1}+B_{-1}$,
\[
 B\le S(1-M^2)=4S p_s p_{-s},\qquad
 C_s\le Sp_s+(1-S)V_s.
\]
Consequently $Y_s^2\le B_s C_s\le p_s X_s$, where
\[
 X_s:=S B_s+4S(1-S)p_{-s}V_s .
\]
To use this estimate without dividing by $p_s$, take
the Chebyshev polynomials defined by
$T_h(\cos t):=\cos(ht)$ and
$\mathsf U_{h-1}(\cos t):=\sin(ht)/\sin t$, extended by continuity.
Evaluate these polynomials at $M$ and put
\[
 R:=M^2 \mathsf U_5^2/36,\qquad
 d_s:=2(1-sM)\{1+M^2(1-\mathsf U_5^2/36)/(1-M^2)\}.
\]
Here $d_s$ is a polynomial and
\[
 p_s d_s=1-R,\qquad
 (1-M^2)R=M^2(1-T_6^2)/36.
\]
In particular $d_s$ is a sum of squares times local
indicators. Indeed $\mathsf U_5/6$ is the mean of $T_1,T_3,T_5$.
Thus $1-\mathsf U_5^2/36$ is the mean of $1-T_h^2$
plus the variance of the three polynomials. The first
terms divided by $1-M^2$ are $\mathsf U_{h-1}^2$. Each pairwise
difference vanishes at both endpoints, so its square
divided by $1-M^2$ is $1-M^2$ times a polynomial square.
Finally $1-sM=2p_{-s}$ and $1-M^2=4p_{+1}p_{-1}$.

For either sign of the mixed term, expand
$d_s(\sqrt\kappa p_s Z_s\mp s\sqrt D Y_s)^2$ and use
$Y_s^2\le p_s X_s$. This gives
\[
 \pm2\sqrt{\kappa D}sZ_sY_s(1-R)
 \le(1-R)(\kappa p_s Z_s^2+D X_s).
\]
For the remaining weight $R$ use just $W^2\le1$:
\[
 \pm2\sqrt{\kappa D}s Z_s Y_s R
 \le R(\kappa p_s Z_s^2+D B_s).
\]
This follows by averaging
$R J_s(\sqrt\kappa Z_s\mp s\sqrt D LW)^2$.
Adding, the cost beyond $\kappa p_s Z_s^2+D X_s$
is at most $D(1-S)R B_s$. Summing this excess over
the signs gives at most
$DS(1-S)M^2/36$ by the identities above.
Now average, use $\E_{\mathrm{joint}}[B]=w'_j+o(1)$ and
use $2\E_{\mathrm{joint}}[\sum_s p_{-s}V_s]=b+P$ before estimating $P$.

All inequalities with color variables are local moment
comparisons. For instance $B_s C_s-Y_s^2$ is half the average
of $(LW'-L'W)^2$ on two copies restricted by both indicators.
The additional polynomials use at most six powers of $M$ per
squared factor. With the path colors, the two copies of the
neighbor predictions and the row indicators this uses fewer
than $40$ vertices per factor. Lemma~\ref{lem:local_laws} thus
suffices, including its exponentially small perturbation.
\end{proof}

\begin{lemma}[The path moments]
\label{lem:path}
Use Lemmas~\ref{lem:planar}, \ref{lem:reverse} and~\ref{lem:product}.
There is $0\le w_*\le b+o(1)$ such that, up to $o(1)$,
\begin{align*}
 -\E_{\mathrm{joint}}[S_0 W u_0]&=3b/4+5g/8-2\eta/3,\\
 -\E_{\mathrm{joint}}[S_0 W u_1]&=4\eta/3-3b/4-g/2=(u+3w_*)/4,\\
 \E_{\mathrm{joint}}[S_1 W u_1]&=(3b-g)/4,\qquad
 \E_{\mathrm{joint}}[S_1 W(u_0+u_1/2)]=3(w_*-u)/8,\\
 \E_{\mathrm{joint}}[M_2 W(d u_0+3c u_1/2)]&=(3c-d)(g+3P_*)/8 .
\end{align*}
\end{lemma}
\begin{proof}
Given the vertices through $X_3$, replace $W$ in expectation by
$S_3$, or equivalently by $M_3$. Expanding the two differences
defining the signed residuals gives
\[
 \langle e_i,e_3\rangle=(5c_{3-i}-2c_{2-i}-2c_{4-i})/3+o(1)
 \quad(i=0,1).
\]
These are the first and third expressions by the signed row
maps and Lemma~\ref{lem:planar}. Reversing the first edge in
the second expression gives $\E_{\mathrm{joint}}[M_1 M_3 u_1]=\langle m_1,m_3\rangle$,
which is $(4c_4-4c_3+c_2)/3$ up to $o(1)$ by the operator
calculation in Lemma~\ref{lem:planar}.
At $X_2$ let
$K':=\E[\xi_{23}M_3\mid X_2]$ and put
$w_*:=\E_{\mathrm{joint}}[(K')^2]$. Conditional on $X_2$ the two
neighbors are independent samples from the same row.
Thus
\[
 \E_{\mathrm{joint}}[M_1 M_3]=u,\qquad
 \E_{\mathrm{joint}}[S_1 S_2 M_1 M_3]=-w_*,\qquad
 0\le w_*\le b+o(1).
\]
The minus sign is due to the incoming edge. The inequality
uses conditional Cauchy--Schwarz and stationarity.
On proper paths $u_1=1/4-3S_1 S_2/4$ and
$\xi_{13}=-(S_1+S_2)/2$. This gives
\[
 \E_{\mathrm{joint}}[M_1 M_3 u_1]=(u+3w_*)/4+o(1),\qquad
 \E_{\mathrm{joint}}[S_1\xi_{13}M_1 M_3]=(w_*-u)/2+o(1).
\]
Only the three vertices and one neighbor per row mean
are needed. The negligible loop classes contribute $o(1)$.

Averaging over $X_0$ replaces $u_0$ by
$-u_1/2+3M_1\xi_{13}/4$ by the formula for an adjacent
color vector. This gives the fourth expression. In the last
expression the term containing $M_1 M_2 M_3\xi_{13}$ vanishes
by interchanging the two neighbors of $X_2$. Averaging $u_1$
over the first of them gives $1/4+3M_2\xi_{23}/4$, proving
the last identity.
\end{proof}

\subsection{The entropy of one move}

\begin{lemma}[A second use of the scalar test]\label{lem:height}
Use the notation of Theorem~\ref{thm:lower} and the block values
listed in Lemma~\ref{lem:height_joint}. Then
\[
 \mathcal H_2\ge h_c+\tau d+\mathcal A+\mathcal B_h-o(1),
 \qquad h_c>5.82725028,\quad \tau>0.59190882,
\]
where $\mathcal A$ is the sum of the mean squares and
$\mathcal B_h$ is the sum of the degree terms in Lemma~\ref{lem:height_degrees},
the retained squares and the antisymmetric term.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:scalar} with $\vartheta:=1$, $z:=0.83354$
and take $\chi:=0.02144$ in Lemma~\ref{lem:drift}.
Here $r$ is the refresh profile of the scalar coupling. Put $\theta:=1-\int\mu>0$ and set
\[
 \rho=\int r,\quad A(v)=\int_0^v r(t)^2\d t,\quad \beta=A(1),
 \quad s=4/3-\beta-c,\qquad c=\int\gamma .
\]
Put $q:=4/3-s=\beta+c$, $C_*:=q(1+\chi)^2/6$. Then
$\tau=3(s-q\chi^2)/4$ and $h_c=3-3\beta+6z(1+\rho)-6z^2-3\overline{\gamma\psi^2}$.
By Lemmas~\ref{lem:couple} and~\ref{lem:scalar} the score uses $\rho$
and the entropy subtraction uses $\beta$. Put
$W(t)=(\beta+c)(1-t)-\int_t^1\gamma-(\beta-t)_+$.
Take the increment count divisible by sixteen and the denominator
of $\beta$; $1/3\le s+\gamma\le4/3$ holds on every block.

Use $J_0=\int\mu^2/\gamma$. All pairings include expectation.
An overline denotes the prefix average, with left sums for the
current prefix time $v$. Vanishing errors are suppressed. In the
following calculation let $Y$ be centered given the edge. Recall
$p_j=3b+\|T'_j\|^2$, $\langle T'_j,F'_j\rangle=-\sqrt3 w'_j$,
$w'_j=\|F'_j\|^2$.

Write $D:=M_1-N$, $P:=P_r$. Decompose the two relevant terms,
before the common factor $2\sqrt3 z$, as
\begin{align*}
 &\langle T',P+\mu D\rangle+\sqrt3 K\langle F',P+D\rangle\\
 &\quad=
 \langle T'+\sqrt3 kF',Y+\mu D\rangle+
 \langle T',P-Y\rangle\\
 &\qquad+
 \sqrt3\langle F',KP-kY\rangle+
 \sqrt3(K-k\mu)\langle F',D\rangle .
\end{align*}
Completing the square in $T'+\sqrt3 kF'$ with weight $\gamma$ gives
$3\gamma k(2-k)w'_j-3z^2\|Y\|^2/\gamma$
and the integrated term $-3z^2J_0(b-u)$ by orthogonality given the edge.
Keep also the nonnegative square
\[
 3\overline{\gamma\|Z\|^2},\qquad
 Z:=T'/\sqrt3+kF'+z(Y+\mu D)/\gamma .
\]
For the third pairing put $X:=KP-kY$. Use
\[
 6z\overline{\langle F',X\rangle}
 =3\overline{\|F'+z\omega X\|^2/\omega}
 -3\overline{\|F'\|^2/\omega}-3z^2\overline{\omega\|X\|^2}.
\]
With $S:=S_0-M_0$ write
\[
 3\gamma\|Z\|^2=3\gamma\|Z-\psi S\|^2
 +6\gamma\psi\langle Z,S\rangle-3\gamma\psi^2\|S\|^2.
\]
Use the same pairings as in Lemma~\ref{lem:collect}. Namely,
\[
 \langle T',S\rangle=\sqrt3 b+o(1),\quad
 \langle F',S\rangle=w'_j,\quad
 \langle Y,S\rangle=0,\quad
 \langle D,S\rangle=-b-g,\quad
 \|S\|^2=1-b+o(1).
\]
The first follows by conditioning on the edge and using exchangeability and the
scalar score. The second follows by conditional expectation at the prefix, the
third by centering given the edge, and the fourth by reversal and $\langle
N,M_0\rangle=g$. The last uses the unit norm of the sign on a match. Hence the
terms outside the new square contribute
\[
 6\gamma k\psi w'_j+6\psi(\gamma-z\mu)b-6z\psi\mu g
 -3\gamma\psi^2(1-b)-o(1)
\]
in the integrated estimate. No part of this expression uses the projection of the
remainder onto a linear output.
By Lemma~\ref{lem:drift} at zero, $h\ge h_0-o(1)\ge-o(1)$.
At the chosen $\chi$ use $p+h=3d/4$ to obtain
\[
 s(p+h)+qh\ge \tau d+q(h_0)_++3q\chi^2 b+C_*\overline{v_j^*}-o(1).
\]
In addition we retain $2C_*$ times the antisymmetric energy of that
lemma by scaling its last estimate by $3q/(4(1+\lambda))$.
Put
\begin{gather*}
 r_0:=3z^2\theta^2/(4/3-s),\quad
 V_0=-6z(1-z)+3z^2+3c+6z\theta-3z^2 J_0,\\
 V_1:=6z(z-1+\theta),\quad V_2=3z^2(1+J_0).
\end{gather*}
Write $\mathcal D:=3K(2z-K)+3\gamma k(2-k)-3/\omega$. The
coefficients after the preceding two expansions are
\begin{align*}
 \widetilde{\mathcal D}&=\mathcal D+6\gamma k\psi,\\
 \widetilde V_0&=V_0+3q\chi^2+6\overline{\psi(\gamma-z\mu)}
                       +3\overline{\gamma\psi^2},\qquad
 \widetilde V_1=V_1-6z\overline{\psi\mu},\\
 V'&=\widetilde V_0-r_0-(\widetilde V_1-r_0)^2/(4V_2).
\end{align*}
Let $x,y$ be the underlying vertices of $X_0,X_1$, and use
the unsigned maps of Lemma~\ref{lem:drift}. Put $M:=M_0$ and
\[
 m=I_x M+I_y M_1,\qquad C_e=3{\rm Id}/2-Q_x-Q_y,\qquad
 \|D\|_{C_e}^2=\E[\langle D,C_eD\rangle] .
\]
The scalar means may be projected onto the retained sign space as in
Lemma~\ref{lem:drift}. Use the matching event throughout; the errors from the loop
classes and perturbed isometries vanish as there. All formulas here are in the
limit. Write
\[
 q=4/3-s,\qquad p_m=\sqrt3 z\theta/q,\qquad
 j_m=(\widetilde V_1-r_0)/(2V_2).
\]
Define
\[
 \mathcal A=\frac q2\|u_*+2p_m m\|_{C_e}^2
                    + V_2\|N+j_mM\|^2 .
\]
Indeed, $\langle C_eu_*,m\rangle=D_T$, $\|u_*\|_{C_e}^2=2h_0$ and
$\|m\|_{C_e}^2=(b+g)/2$ by Lemma~\ref{lem:drift}, in the averaged inner product.
Hence
\[
 qh_0+2\sqrt3z\theta D_T=
 -r_0(b+g)+\frac q2\|u_*+2p_m m\|_{C_e}^2 .
\]
Also
\[
 (\widetilde V_0-r_0)b+(\widetilde V_1-r_0)g+V_2u
 =V'b+V_2\|N+j_mM\|^2 .
\]
Use Lemma~\ref{lem:prefix_charge} for the terms with $Y$ and $P-Y$
and the cost of $X$. For degrees above fifteen take $Y=P$.
The two squares
\[
 3\overline{\gamma\|Z-\psi S\|^2},\qquad
 3\overline{\|F'+z\omega X\|^2/\omega}
\]
remain, as do the rate and bridge squares in that lemma and the
antisymmetric term above. Together with the remaining degree terms
of Lemma~\ref{lem:height_degrees} these give $\mathcal B_h$.
Substitution in the formulas for $h_c$ and $\tau$ gives the stated
bounds.
\end{proof}

\begin{lemma}[The cost of the output coefficients]\label{lem:prefix_charge}
In Lemma~\ref{lem:height} one can choose $Y$ centered given the
edge and $X$ with $\overline{\langle F',X\rangle}
=\overline{\langle F',KP-kY\rangle}$ so that
\begin{align*}
 &\mathcal R+C_*\overline{v_j^*}+2\sqrt3 z\overline{\langle T',P-Y\rangle}
 -3z^2(\overline{\|Y\|^2/\gamma}+\overline{\omega\|X\|^2})\\
 &\qquad\ge-3z^2\sum_{i=1}^{15}\mathcal L_i w_i-o(1)
\end{align*}
when $P,X,Y$ are restricted to degrees one through fifteen.
Write $a_i$ for the degree $i$ energy of the sign predictor,
$w_i:=a_i/(i+1)$. The rate and bridge squares in the proof
can be retained in addition to the stated lower bound.
\end{lemma}
\begin{proof}
In degrees one through fifteen expand $P$ on the independent output
increments conditional on the edge, exactly as in Lemma~\ref{lem:loss}. A term
ending at time $t=j\Delta$ means a Hermite product
with distinct increment times $t_1<\cdots<t_i=t$ and
edge-measurable coefficient, before multiplication by
$d_r:=\prod_{\nu=1}^i r(t_\nu)$ (use left values).
Call it $Z$. Its coefficient in $P$ is $d_r$ for prefix
times $v\ge t$ and zero before that. Different terms in this
expansion are orthogonal even when evaluated at distinct prefix
times: the random vector for each fixed set of indices is the same
wherever used. Terms with repeated indices have total energy
$O(\Delta)$ in the finitely many degrees; there put $Y=P$
and $X=KP-kY$, at vanishing cost.

For $v\ge t$ give $Y$ the coefficient $d_r f(v,t)$, and zero
for $v<t$. Throughout take $X:=KP-kY$. Put
\begin{gather*}
 d:=1+\omega\gamma k^2,\qquad P_i(t):={\bf1}_{i=1}C_*t(1-t),\\
 I:=\int_t^1\gamma/d,\quad J:=\int_t^1(1-\omega\gamma kK/d),
 \quad T:=\int_t^1\omega K^2/d,\\
 b_t:=J/(I+W+P_i),\qquad
 f(v,t):=\gamma(v)(\omega(v)k(v)K(v)+b_t)/d(v).
\end{gather*}
For $t<1$, $I$ dominates a positive multiple of $1-t$ and $W,P_i$
are nonnegative. Thus $b_t$ is bounded; set it to zero at $t=1$.
Substitution gives $\int_t^1(1-f)=b_t(W+P_i)$.
All these tail integrals for mesh times are exact sums.

The term left over from $\langle T',P-Y\rangle$ is therefore
$d_r b_t(W+P_i)\langle T_{j+1}-T_j,Z\rangle$ before
the common multiplier. Indeed, for a later prefix condition
the martingale $T$ back to the end of increment $j$; the output
history gives no additional information about future input given
the edge and past input, by the sequential coupling. The earlier
value $T_j$ has zero pairing by freshness. For each $j$ combine
the terms $d_r b_t Z$ ending there and complete the square against
$\mathcal R$. Orthogonality gives the charge $d_r^2 b_t^2 W$
in units of $3z^2\|Z\|^2$. Only degree one has another term.

Here write $\mathcal X=(X_0,X_1)$, $D'_j=T_{j+1}-T_j$,
$P_*=P_1(t)$, $b_*=r(t)b_t$ and let $L_1$ be the linear
sign coefficient at the next state.
Use the bridge identity from Lemma~\ref{lem:loss}:
\[
 \sum_{j<m} b_* P_*\langle D'_j,L_1 B_j\rangle
 =\sum_{j<m}\Delta b_* C_*
   \langle T_{j+1}-\E[T_{j+1}\mid\mathcal X,K'],
            L_1(\sum_{l\le j} A_l-tK')\rangle+o(1).
\]
Here $K'$ is the complete first input; this identity concerns
only its first output array, not the subsequent refresh.
$L_1$ has bounded operator and mean square Hilbert--Schmidt norm by
the unit sign bound and Bessel's inequality. The bridge in parentheses
has covariance $t(1-t)I$ given the edge and $K'$. Against
$C_*\overline{v_j^*}$ the cost is thus at most
$3z^2a_1\sum_{j<m}\Delta b_*^2P_*$, with the term before the
first increment unused.
The first completion leaves
$W(t)\|D'_j+\sqrt3 z\sum_Z d_r b_t Z\|^2$
at each $j$, summing over terms ending there. The second leaves
\[
 C_*\sum_{j<m}\Delta\|T_j^\circ+\sqrt3 z b_* L_1 V_j\|^2,\qquad
 T_j^\circ:=T_{j+1}-\E[T_{j+1}\mid\mathcal X,K'],\qquad
 V_j:=\sum_{l\le j}A_l-tK'.
\]
The charge, including $Y$ and $X$, per $3z^2d_r^2\|Z\|^2$ is
\[
 B_i(t):=\int_t^1(f^2/\gamma+\omega(K-kf)^2)+b_t^2(W+P_i)
 =T+J^2/(I+W+P_i).
\]
The equality follows by completing the square in $f$.
For a degree $i$ the resulting charge is $3z^2\mathcal L_i$ per $w_i$,
where
\[
 \mathcal L_i:=i(i+1)\int_0^1 r(t)^2 A(t)^{i-1}B_i(t)\d t.
\]
Indeed each ordered set of distinct times contributes
$i!\Delta^i a_i$ before weighting, and integrating the squared
refreshes on the earlier ordered simplex gives
$A(t)^{i-1}/(i-1)!$. The finite degree limits hold by boundedness
and piecewise continuity; $B_i(1)$ is set to zero by continuity.
Within a block cut at $\beta$, $B_i$ is convex since
it is the supremum over real $b$ of
$T+2Jb-(I+W+P_i)b^2$, convex in $t$ for fixed $b$.
Indeed $I,J,T,W$ are affine and $P_i$ is concave. Thus secants give upper bounds.
\end{proof}

\begin{lemma}[The degree terms in the two-step estimate]\label{lem:height_degrees}
In Lemma~\ref{lem:height}, apart from $h_c+\tau d+\mathcal A$
and the retained squares, the contribution is at least
\[
 \frac{D_1-C_{\rm lin}}2a_1+\overline{\eta_0(v)\|Y_v^*\|^2}
 -3z^2 a_1\int_0^1 r(t)^2 B_1(t)\d t-o(1),
\]
where $D_1-C_{\rm lin}>1.88447$ and $B_1$ is from Lemma~\ref{lem:prefix_charge}. Let $L$ be
the first linear sign coefficient at the initial state.
Write $I_v=L\sum_{l<j}A_l$ for $v=(j-1)\Delta$ and $R_v=F'(v)-I_v$. At each fixed
prefix, $I_v$ is the degree-one part and $R_v$ has degrees at least two. Put
\[
 a_v(s)=\begin{cases}
 \delta_0(v)+\theta_0(v)(2s-v),&s<v,\\
 \zeta_0(v),&s\ge v,
 \end{cases}\qquad
 Y_v^*=R_v+L\sum_l a_v((l-1/2)\Delta) A_l.
\]
\end{lemma}
\begin{proof}
Write $[f]_i:=(i+1)\int_0^1 v^i f(v)\d v$ and $q_i:=[K-k\mu]_i$.

Let $D^{(i)}$ denote the Hermite component of degree $i$ of the
conditional mean of $D$ given the initial state and complete input.
Then $\sum_i\|D^{(i)}\|^2\le b-u\le b$ by contraction. The input
sign component of degree $i$ has squared norm $a_i$; after joint
averaging with $D$ the prefix projection has multiplier $v^i$ by
Gaussian regression. Thus the final pairing in the decomposition
costs at most
\[
 6z\sum_{i\ge1}|q_i|\sqrt{a_i}\|D^{(i)}\|/(i+1).
\]
Here using $D$ directly in the regression requires care. Given
the complete input, the prefix is a Gaussian bridge independent
of the move; hence one first averages $F'_j$ over that bridge
and only then pairs with the mean of $D$. The left sums have
vanishing error uniformly in degree by monotonicity of the powers
on each block and the bounded total energies.
For each degree this costs at most
$(6zq_i)^2 w_i/(4(i+1)V')+V'\|D^{(i)}\|^2$ by completing the
square. The second terms sum to at most $V'b$.
Use the scalar part of Lemma~\ref{lem:average} with $K$ at each
degree through fifteen. It changes only the negative squared norm
of the test and saves $3J_i$ per $w_i$, where
\[
 J_i=i(i+1)\int_0^1 v^{i-1}B_K(v)\d v.
\]
Here $B_K(v):=\int_v^1 K^2-(\int_v^1 K)^2/(1-v)$,
with $B_K(1):=0$. Using Lemma~\ref{lem:prefix_charge} we obtain,
before subtracting $3z^2\mathcal L_1 w_1$, the following coefficients of $w_i$:
\[
 D_i=[\widetilde{\mathcal D}]_i+3J_i-3z^2{\bf1}_{i\ge2}\mathcal L_i
       -\frac{(6zq_i)^2}{4(i+1)V'},\qquad 1\le i\le15.
\]
Put
\[
 C_{\rm lin}=2\int_0^1\eta_0(v)
 (v\delta_0(v)^2+\tfrac13 v^3\theta_0(v)^2+(1-v)\zeta_0(v)^2)\d v.
\]
Use the grid $j/512$ augmented by $\beta$.
For $\mathcal L_i$ integrate the secants of $B_i$ against
$i(i+1)A^{i-1}\d A$, rounding each interval charge up to a
multiple of $10^{-13}$. For $J_i$ on $[u,v]$ take
$i(i+1)u^{i-1}(v-u)(B_K(u)+B_K(v))/2$ with $0^0=1$,
by nonnegativity and blockwise concavity. Rational substitution
gives $V'>0.32496$ and
\[
 D_1-C_{\rm lin}>1.88447,\qquad
 D_i-[\eta_0]_i>0.0091 \quad(2\le i\le15).
\]
For $i\ge16$, use $A(v)^i\le(\max r)^{32}v^i$ and $4(i+1)\ge68$. The integral of
\[
 \widetilde{\mathcal D}-3z^2(\max r)^{32}(1/\gamma+\omega(K-k)^2)
 -(6z(K-k\mu))^2/(68V')-\eta_0
\]
against $17v^{16}$ on each nonempty suffix of whole blocks is positive. Within a
block the expression is constant, so all suffix integrals are nonnegative.
Multiply the density by $v^{i-16}$ and integrate by parts, then apply Jensen to
$q_i^2$.
Here $Y=P$ and $X=(K-k)P$ at these degrees, and the degree $i$
energy of the refreshed predictor is $A(v)^i a_i$ by regression.

The shift defining $Y_v^*$ is applied only to the squared norm in the proof, never
as a test that must be measurable at time $v$. In the original input law,
conditional on the start, all added terms are linear and hence orthogonal to
$R_v$. The variance of their sum before averaging over the start is $\tr[LL^*]$
times the sum of their squared scalar coefficients with weights $\Delta$.
Integrating $(2s-v)$ and its square from zero to $v$ gives zero and $v^3/3$,
respectively. Since $a_1=2w_1$, Lemma~\ref{lem:hermite} gives
\[
 \overline{\eta_0(v)\|Y_v^*\|^2}
 =C_{\rm lin} w_1+\sum_{i\ge2}[\eta_0]_i w_i+o(1).
\]
The errors in the left sums are uniform by monotonicity of $v^i$
on each block and bounded total energy. Using $w_1=a_1/2$ gives
the assertion.
\end{proof}

\begin{lemma}[The two linear directions]\label{lem:height_tangents}
Use the retained rate and bridge squares of Lemma~\ref{lem:prefix_charge}
and the antisymmetric term of Lemma~\ref{lem:height}. Suppose $a_1$
stays bounded below. At $t=i\Delta\le63/64$ let $F$ be the matrix
of the projection of $(T_{i+1}-T_i)/\sqrt{3\Delta}$ as in
Lemma~\ref{lem:matrix_test}. Write $L,L_1$ for the linear sign
matrices at the two ends, $L_\pm:=(L\pm L_1)/2$ and
$P(t):=P_1(t)=C_*t(1-t)$. For $\sigma=\pm1$ let $d_\sigma$
be the coordinate of $F$ in units of $L_\sigma$.
The three terms dominate the time average of the affine tangents in
$d_\sigma$ to
\[
 \sum_{\sigma=\pm1}\|L_\sigma\|^2
 \{3(W+P)(d_\sigma+\sigma zr(t)b_t)^2+
 6{\bf1}_{\sigma=-1}P d_\sigma^2\}
\]
up to $o(1)$, at any bounded deterministic piecewise continuous
choices of the two coordinates. Omit a zero direction.
\end{lemma}
\begin{proof}
By reversal, $\|L\|^2=\|L_1\|^2=a_1$, the two directions are orthogonal
in the averaged matrix inner product and
$\|L_+\|^2+\|L_-\|^2=a_1$. Put $B(t):=zr(t)b_t$. Projection
of the rate square gives $3W(t)\|F+B(t)L_1\|^2$ with weight
$\Delta$. Only the linear term ending at $i$ survives: all other
terms have earlier centered factors or different Hermite degrees.

For the bridge square in Lemma~\ref{lem:prefix_charge} use the
tangent at $\sqrt3 U(t)V_i$, where
$U(t):=u_+(t)L_++u_-(t)L_-$ for bounded deterministic piecewise
continuous multipliers. The conditional bridge covariance and
the bridge identity of Lemma~\ref{lem:loss} give, in the time average,
\[
 3P(t)\{2\langle F+B(t)L_1,U(t)\rangle-\|U(t)\|^2\}.
\]
In particular this uses only deterministic multiples of the two
sign matrices in that identity. The bridge square is the remainder
after the charge for $C_*\overline{v_j^*}$ has been deducted.

Finally the additional $2C_*\overline{\|A^-\|^2}$ in
Lemma~\ref{lem:height} concerns the linear part of the drift in
the standardized bridge noise, as in Lemma~\ref{lem:drift}.
Since $L_-$ is antisymmetric, its pairing with this linear part
equals its pairing with $A^-$. Test against
$\sqrt{3t(1-t)}u(t)L_-$ before the bridge shift. Indeed $V_i$
is the bridge noise times $\sqrt{t(1-t)}$; the same bridge identity
gives the time average of
\[
 6P(t)(2u(t)\langle F,L_-\rangle-u(t)^2\|L_-\|^2).
\]
Use $u_\sigma$ equal to the chosen coordinate plus $\sigma B(t)$
and $u$ equal to the chosen minus coordinate. Adding the tangents
proves the assertion.
\end{proof}

\begin{lemma}[The contribution at each output time]\label{lem:height_arrival}
Let $\mathcal B_h$ be as in Lemma~\ref{lem:height}.
If $a_1=o(1)$, then $\mathcal B_h\ge-o(1)$. Otherwise suppose
$a_1$ stays bounded away from zero. For each sign take the affine
tangent $T_\sigma(t,x,d)$ to the quadratic $R_\sigma(t,x,d)$ below
at any bounded piecewise continuous choice of the two coordinates.
Then, in the time average of Lemma~\ref{lem:height_tangents},
\[
 \mathcal B_h\ge\frac{D_1-C_{\rm lin}}2a_1
 +\sum_{\sigma=\pm1}\|L_\sigma\|^2
 \int_0^{63/64}T_\sigma(t,x,d)\d t
 -3z^2a_1\int_{63/64}^1 r(t)^2B_1(t)\d t-o(1).
\]
Here $x,d$ are the arrival coordinates for the given time and sign.
\end{lemma}
\begin{proof}
If $a_1=o(1)$, discard the squares in Lemma~\ref{lem:height_degrees}.
The charge is $o(1)$ since $B_1$ is bounded. Otherwise, passing to
a subsequence, suppose $a_1$ stays bounded away from zero.
At each prefix take the two squares in the last display of
Lemma~\ref{lem:height} and the squared norm of $Y_v^*$ in
Lemma~\ref{lem:height_degrees}. Project onto the linear spaces
of Lemma~\ref{lem:prefix_output} with arrival times $t\le63/64$.
Use only $t<v$ in the first two squares and also $v<t$ for
$Y_v^*$. Conditional on the edge the output increments are
independent Gaussians, so the spaces are mutually orthogonal.
Within each project onto $L_\pm$ of Lemma~\ref{lem:height_tangents},
omitting zero directions. This uses Bessel's inequality.
The shift by $\psi S$ projects to zero since $S$ is known given
the edge.

For $\sigma=+1,-1$ write $x$ for the coordinate of $X_i^*$ along $L_\sigma$ in
units of $L_\sigma$ and $d$ for that of $F$ itself. In particular $d$ does not
include the bridge shift. On this direction $L_1$ has coordinate $\sigma$. At
$t<v$ the coordinate of $I_v$ in units of $\sqrt\Delta$ is $1-u+ux$ with
$u=(v-t)/(1-t)$ by Lemma~\ref{lem:prefix_output}. The coordinate of $T'_j/\sqrt3$
is $d$ in the same units by martingale orthogonality and freshness, and $D$ has
zero projection since it depends only on the edge. All projection errors below are
vanishing in weighted mean square before division by the squared norm of the
direction.

Let $y$ be the projected coordinate of $Y_v^*$ in these units. When $v<t$, all
terms preceding $v$ project to zero by freshness, so $y=\zeta_0(v)x$. This
contributes $x^2\int_0^t \eta_0(v)\zeta_0(v)^2\d v$ to the arrival bound. For
$t<v$, the contribution of the centered linear weights $2s-v$ in the added vector,
omitting $\theta_0(v)$, is
\[
 (2t-v)+\frac{x-1}{1-t}\int_t^v(2s-v)\d s
 =t(1-u+ux)-(v-t).
\]
Indeed the arrival increment contributes $2t-v$ up to mesh error, earlier
increments contribute zero, and by exchangeability later increments have identical
projections with total $x-1$. The terms at $s\ge v$ without the factor
$\zeta_0(v)$ give $x-(1-u+ux)$. Hence the projected coordinate of $F'(v)$ is
$U+y$, where
\[
 \begin{gathered}
 \ell_0(v,t)=1-\delta_0(v)+\zeta_0(v)-\theta_0(v)t,\\
 U=\ell_0(v,t)(1-u+ux)+\theta_0(v)(v-t)-\zeta_0(v)x.
 \end{gathered}
\]
The omitted case $v=t$ costs $o(1)$ in the deterministic coefficient integrals;
the corresponding nonnegative squares are discarded.

Fix $t\le63/64$. Put $a=\sigma zr(t)$ locally, and abbreviate $f=f(v,t)$ from
Lemma~\ref{lem:prefix_charge}. In the projection at this arrival, $Y$ has
coefficient $\sigma r(t) f$ and $X$ has coefficient $\sigma r(t)(K-kf)$. Indeed
only the linear term at that arrival survives by Gaussian orthogonality. Both
coefficients are zero before the arrival. Per unit of $\|L_\sigma\|^2$, write the
last term of Lemma~\ref{lem:height_degrees} at this time as
\[
 -3a^2((W+P)b_t^2+\int_t^1
 (f^2/\gamma+\omega(K-kf)^2)\d v).
\]
This follows from the expression for $B_1$ in Lemma~\ref{lem:prefix_charge}. Add
it to the projected squares before estimating them. The rate and bridge part gives
$3(W+P)(d+a b_t)^2$, in the tangent sense, and the first term of the charge
cancels its constant. In the two prefix squares the integrand is
\[
 3\gamma(d+k(U+y)+a f/\gamma)^2+
 (3/\omega)(U+y+a\omega(K-kf))^2+\eta_0y^2.
\]
Expansion cancels the other two constants. The remaining mixed terms are $6a f
d+6aK(U+y)$. Since $\int_t^1 f+(W+P)b_t=1-t$, the terms linear in $d$ coming from
the two shifts sum to $6a(1-t)d$. The $6P d^2$ term for the minus direction of
Lemma~\ref{lem:height_tangents} is unchanged.

To minimize in $y$ put $T=3aK$, $\nu=3/\omega$, $R=\eta_0+\nu+3\gamma k^2$ and
\[
 A=3\gamma(\eta_0+\nu)/R,\qquad C=3\gamma k\eta_0/R,\qquad
 D_*=\eta_0(\nu+3\gamma k^2)/R.
\]
We have
\[
 \begin{aligned}
 \Phi(v,d,U)&:=\min_y\{3\gamma(d+k(U+y))^2+\nu(U+y)^2+
        2T(U+y)+\eta_0 y^2\}\\
 &=A d^2+2C d U+D_* U^2+
 \frac{T}{R}(2\eta_0 U-6\gamma k d-T).
 \end{aligned}
\]
Indeed the square subtracted in the minimization is
$(3\gamma k d+(\nu+3\gamma k^2)U+T)^2/R$. The same $y$ occurs in both squares and
is paid for only once. Thus the quadratic for this arrival is
\begin{align*}
 R_\sigma(t,x,d)&:=3(W+P)d^2+6{\bf1}_{\sigma=-1}P d^2+6a(1-t)d\\
 &+x^2\int_0^t\eta_0(v)\zeta_0(v)^2\d v+\int_t^1\Phi(v,d,U)\d v.
\end{align*}

At the chosen $x,d$, take the bridge tangents at $d+a b_t$ and the
antisymmetric tangent at $d$ as in Lemma~\ref{lem:height_tangents}.
The two bridge tangents combine to form a single test. Take the
tangents to the remaining squares at $x,d$ and the minimizing $y$.
The coefficient of $y$ vanishes by stationarity. The resulting
affine function agrees with $R_\sigma$ in value and gradient there.
Thus one may add tests sharing $x,d$ before choosing the tangency
point. For the passage to the limit, the discrete sums for the
quadratic differ from the integrals by $O(\Delta)$ in each of the
zeroth, first and second moment coefficients uniformly on this interval since
$1-t\ge1/64$. These bounds apply to the projections before normalizing the
directions: the integrated squared norms of $X_i^*$ are bounded by
Lemma~\ref{lem:prefix_output} with weight one, and the projection errors vanish in
weighted mean square. This avoids any boundedness
requirement on the normalized coordinates of a vanishing direction.
\end{proof}

\begin{lemma}[The integral comparison]\label{lem:height_integral}
In Lemma~\ref{lem:height_arrival} the charge on $[63/64,1]$
is less than $0.000305$ per unit of $a_1$. On the other cells
the following rule bounds the integral of a quadratic minimized
in $x,d$. Suppose that in normalized coordinates $q\in[0,1]$
its matrix is $C(q)/D(q)$, with numerator and scalar denominator
of degree at most five. If the elevated denominators are positive
and the corresponding principal blocks on $x,d$ are positive
definite, the cell average of the minimum is at least the average
of its endpoint values plus the least of the seven errors below.
\end{lemma}
\begin{proof}
For $j=\lfloor16t\rfloor,\ldots,15$, take $v$ from $\max(t,j/16)$ to $(j+1)/16$.
If the length is $\ell$, the average of $U$ is its midpoint value, and that of
$U^2$ is the square of that value plus $\ell^2(\theta_0+\ell_0(x-1)/(1-t))^2/12$.
Multiply by $\ell$ for the contribution of that block; terms of length zero
vanish.

Cut at the block endpoints and at $\beta$. Write the
quadratic $R_\sigma(t,x,d)$ as a symmetric form on $(1,x,d)$, and multiply its
matrix by $(1-t)^2$, keeping that multiplier as denominator. On each cell the
numerator entries have degree at most five: the block lengths and endpoints are
affine, $W$ is affine, $P$ is quadratic, and the two factors of $1-t$ clear all
denominators in the block averages. The function $(1-t)U$ at the midpoint has
degree at most two, so its square times a block length has degree at most five.
The variance term likewise has degree at most five after multiplication by the
length and $(1-t)^2$, since $(1-t)\theta_0+\ell_0(x-1)$ is affine in $t$. Use the
coefficients valid on the interior of the cell at both endpoints. In normalized
coordinates $q\in[0,1]$ compute degree-five Bernstein coefficients $C_j,D_j$ for
numerator and denominator by interpolation at the six equally spaced points and
conversion from powers.

Write $m(C,D)=\min_{x,d}(1,x,d) C (1,x,d)^{\mathsf T}/D$, evaluated by the Schur
complement of the last two coordinates. Set $l=m(C_0,D_0)$ and $h=m(C_{5},D_{5})$.
To compare with the affine interpolant of these endpoint values, form for $0\le
j\le6$
\[
 A_j=(6-j)C_j+jC_{j-1},\quad B_j=(6-j)D_j+jD_{j-1},\quad
 e_j=(6-j)lD_j+jhD_{j-1},
\]
omitting zero-weight terms. Here $B_j>0$ and the lower two-by-two
block of every $A_j$ is positive definite by hypothesis. In particular
the minimizers are bounded on every closed cell. The quantities
$A_j,B_j,e_j$ are six times the degree-six coefficients of the numerator,
denominator and denominator times $(1-q)l+qh$, respectively. For each fixed
$(1,x,d)$ the quotient after subtracting this line is a convex combination with
weights proportional to $B_j\binom{6}j q^j(1-q)^{6-j}$. Consequently the cell
average of the minimum is at least
\[
 \frac{l+h}{2}+\min_{0\le j\le6}\{m(A_j,B_j)-e_j/B_j\}.
\]

On $63/64<t<1$ keep the negative charge in Lemma~\ref{lem:height_degrees} but
discard the arrival squares. All suffix coefficients now come from the last block.
To bound $B_1$, one may use the trial coefficient $f=K/k$ instead of the
minimizer. Indeed the formula of Lemma~\ref{lem:prefix_charge} is the minimum of
\[
 \int_t^1 (f^2/\gamma+\omega(K-kf)^2)\d v+
 (\int_t^1(1-f)\d v)^2/(W+P)
\]
since the first variation gives exactly the stated coefficient and the functional
is convex. On this interval $W=(\beta+c-\gamma)(1-t)>0$. It follows that
\[
 3z^2\int_{63/64}^1 r(t)^2 B_1(t)\d t
 \le\frac{3z^2r^2}{8192}
 (\frac{K^2}{\gamma k^2}+
 \frac{(1-K/k)^2}{\beta+c-\gamma})<0.000305
\]
using the last block entries in Lemma~\ref{lem:height_joint}.
\end{proof}

\begin{lemma}[The cost of changing direction]\label{lem:edge_cost}
Use the notation of Theorem~\ref{thm:lower}. In this and the
following tests use the original units $D:=\log E$, the marking
increments of Lemma~\ref{lem:predictable_mark}, and limits.
Set $v:=\sqrt3/2$, $\beta:=\alpha-1$, $g:=G+4.75\beta$ and
\begin{align*}
 M_j&:=\E[S\mid x,K_{<j}],\qquad
 w:=\|M\|^2,\quad z:=\langle M,\mathcal N\rangle,\quad m_0:=\langle M,P\rangle,\\
 T_j&:=v(1-h_j)S,\qquad s_P:=\langle P,T\rangle,\quad s:=\langle M,T\rangle,\qquad
 \ell:=\E[\sum_j\Delta(1-h_j)],\\
 p_0&:=\|P\|^2,\qquad d_0:=\|P-Q\|^2 .
\end{align*}
The predictor $M$ excludes the tapes. Put $\kappa:=a-1$,
$\xi:=A\kappa/B$ and $g_*:=g-9.35(\kappa-2\beta)$. Then
\[
 9.35\kappa/B\ge\xi,\qquad
 \begin{pmatrix}1&\beta\\\beta&\kappa-2\beta\end{pmatrix}\succeq0 .
\]
We have $g\ge0$,
$p_0/2\le\ell\le0.53589839p_0$ and
\[
 g_*+23.45\ell+(e-7)s_P-18.90p_0-2Bd_0/3
 \ge\max\{0,0.5(16.53350936w-ez-18.90m_0-7s)\}.
\]
\end{lemma}
\begin{proof}
Take $A'=9.35$ in Lemma~\ref{lem:directions} and use
$\kappa-2\beta=\beta^2$. The bounds on $\ell$ follow from $1-h_j=\|P_j\|^2/(1+h_j)$ and
$h_j\ge\sqrt{1-u^2}>0.866025403$. By the definition of $\alpha$,
$\langle P,S\rangle=\sqrt3(\beta+\ell)$. Thus
\[
 g=A\beta^2+\langle P,d_AS-e\mathcal N-7T\rangle
       -(2A+\delta)\ell-(e-7)s_P+2Bd_0/3 .
\]
Apply Lemma~\ref{lem:directions} with comparator $U=0$ or $U=uM$.
In the latter case use the predictor for the mixture, the same
function of the prefix in both experiments. We obtain
\[
 g_*+(e-7)s_P-2Bd_0/3\ge R_Ap_0-(2A+\delta)\ell
          +\langle U,d_AS-e\mathcal N-7T-R_AP\rangle .
\]
Here we used $A\beta^2\ge9.35\beta^2$. With the law held fixed the right
side is affine in $A$. Its slope is $2(p_0-\ell)$ for $U=0$.
For $U=uM$ the slope is
\[
 2(p_0-\ell)+2u(w/\sqrt3-m_0)
 \ge2(1-0.53589839-u\sqrt3/4)p_0\ge0,
\]
where we used $\langle M,S\rangle=w$, $m_0\le\sqrt{wp_0}$ and
completed the square in $\sqrt w$. We may therefore substitute
$A=9.35$ in this lower bound. Now $R_{9.35}=18.90$ and
$d_{9.35}>16.53350936$ by squaring. This proves the displayed
inequality. Finally $|s_P|\le vu\ell$ and
$(23.45+|e-7|vu)0.53589839<18.90$, so the zero comparator gives $g\ge0$.
\end{proof}

\begin{lemma}[The two conditional means]\label{lem:two_means}
In this lemma take $h_c:=5.83878603$, $\tau:=0.56158974$
and the corresponding mean correction of Lemma~\ref{lem:height_separate}.
Let $I:=I(K;x_1\mid x_0)/D$ for the full marking array at
$x_0=x$, $x_1=y$ and $J:=H(y\mid x,K,r)/D$, where $r$ comprises
all tapes as in Lemma~\ref{lem:row_change}. Use the variables
of Lemma~\ref{lem:edge_cost}. Let $X_j,Y_j,V_j$ be the conditional
means of
\[
 K_j/(t_0\Delta)-\sqrt3 S,\qquad
 L_j/(t_0\Delta)+\sqrt3 S,\qquad \mathcal N_j
\]
given $x,y,r,g'_{<j}$, with the arrays of Lemma~\ref{lem:row_change}.
Set them to zero on loops. Put $p:=\|X\|^2=\|Y\|^2$,
$c:=\langle X,Y\rangle$ and
\[
 h_*:=3+(H-1-h_c)/\tau-(1/\tau-1)G/B+
       (4-(h_c+1)/\tau)\kappa+(1/\tau-1)\xi .
\]
Then
\begin{align*}
 I+J&\le h_*,\qquad \|V\|^2\le3J/4,\\
 4(2p+c)/3&\le h_*-3-G/B+\xi-8\beta,\\
 4(I+p+c)/3&\le h_*+1-G/B+\xi .
\end{align*}
For $\alpha\ge1$ the three bounds involving $h_*$ also hold
with $h_*-\mathcal G_m/\tau$ in its place, where $\mathcal G_m$
is given in Lemma~\ref{lem:height_separate}.
\end{lemma}
\begin{proof}
First $I+J\le H_1$ by conditioning and the label bound.
Lemmas~\ref{lem:balls} and~\ref{lem:height_separate} give
$H-1\ge h_c a+\tau ad+\sigma$.
Substitute $ad=H_1-3a-\sigma$ and
$\sigma\ge(1-A/B)(a-1)+G/B$ to get
\[
 H_1\le h+q(A)(a-1),\qquad
 q(A):=3-h_c/\tau+(1/\tau-1)(A/B-1).
\]
Here $h:=3+(H-1-h_c)/\tau-(1/\tau-1)G/B$. The right side
equals $h_*$ since $a-1=\kappa$ and $\xi=A\kappa/B$.

Given $x,r$ the coordinates $K$ and $Z_j:=(I-I_xI_x^*)N_j$
have product Gaussian law under the forced draw. Under marking
their divergence from this law is $o(1)$. Revealing $y$ after
the entire $K$ therefore gives conditional divergence at most
$DJ+o(1)$ for $Z$. Use the chain rule over $j$ and the Gaussian
mean bound. Divided by $t_0\Delta$ the conditional means of
$Z_j$ given $x,r,K,y,Z_{<j}$ have integrated squared norm at
most $J$. On matches applying $I_y^*$ costs a factor at most
$3/4+o(1)$ in squared norm by Lemma~\ref{lem:rows}.
The information used includes the transformed past by triangularity.
Conditioning back proves the assertion about $V$.

Let $D_0$ be the divergence defining $d_*$ but with shift
$t_0\Delta v_*$, in units $D$. By the score and
Lemma~\ref{lem:row_change},
\[
 D_0=d_*+4\beta^2\le H_1-3-8\beta-\Psi .
\]
At each increment the mean part of this divergence pays for both
rows by the inverse row Gram matrix. Thus $D_0\ge4(2p+c)/3$.
For the same shifted array let $D_x,D_y$ denote the projected
divergences given the edge and tapes, before conditioning on the
past. We also have
\[
 D_0\ge\tfrac43((D_x+D_y)/2+p+c).
\]
Indeed conditioning each projected increment on the full past
instead of its own only increases the sum by convexity.
For centered residuals the sum of the two projected divergences
is at most $3/2$ times the full divergence on matches. To see
this, use the Gaussian interpolation identity in
Lemma~\ref{lem:drift} after scaling the covariance to one.
Each projected score is the conditional mean of the corresponding
projected full score. Apply Jensen and
$I_xI_x^*+I_yI_y^*\preceq(3/2+o(1)){\rm Id}$ and integrate.
Equivalently one can smooth first and pass to the limit by
lower semicontinuity and contraction. The average projected
mean cost is $p$, leaving $4(p+c)/3$ after subtraction from the
full mean bound. The loop costs vanish as in Lemma~\ref{lem:rows}.

Before shifting, the first projected divergence is at least
$I$ by averaging over the tapes and using the information
chain rule. Hence $D_x=D_y\ge I+3-6\alpha$ by the score.
Substitute $\Psi=G/B-\xi$ and $H_1\le h_*$ in the two bounds.
In the second bound $4(3-6\alpha)/3=-4-8\beta$ cancels the
term in $\beta$ and gives the last inequality.
For $\alpha\ge1$, Lemma~\ref{lem:height_separate}
gives $H-1\ge h_c a+\tau ad+\sigma+\mathcal G_m$. The same
substitution for $ad$ decreases the upper bound for $H_1$ by
$\mathcal G_m/\tau$, as claimed.
\end{proof}

\begin{lemma}[Products on the marked edge]\label{lem:edge_products}
Use Lemma~\ref{lem:two_means} and write $N$ for the reverse
predictor of $-S$ given $y,L_{<j}$. Set
\begin{align*}
 r_0&:=\langle M,N\rangle,\quad m':=\langle M,Q\rangle,\quad
 s:=\langle M,T\rangle,\quad \xi:=A(a-1)/B,\quad \Psi=G/B-\xi,\\
 s_T&:=3(2\ell-p_0)/4,\qquad
 v_P:=-3\Psi/8+3(\beta+\ell)/2+d_0/4-s_P,\\
 v_V&:=5p/4+c-3p_0/4+3\Psi/4+3(\beta+\ell)/2-s_T .
\end{align*}
Then $v_V\le3J/4$ and the matrix
\[
 \mathcal V:=\begin{pmatrix}
 w&z&s&w&m_0\\
 z&v_V&0&0&v_P\\
 s&0&s_T&v\ell&s_P\\
 w&0&v\ell&1&\sqrt3(\beta+\ell)\\
 m_0&v_P&s_P&\sqrt3(\beta+\ell)&p_0
 \end{pmatrix}
\]
is positive semidefinite. Put $x_*:=-\sqrt3 w$,
$y_*:=z+vw+m'+m_0/2+s$, $a_x:=-3(\beta+\ell)$,
$a_+:=3p_0/2-d_0/4-3\Psi/8$.
The following two matrices are also positive semidefinite:
\begin{align*}
 D_+&:=\begin{pmatrix}
 w+r_0&x_*+y_*&m_0+m'\\
 x_*+y_*&p+c&a_+\\
 m_0+m'&a_+&2p_0-d_0/2
 \end{pmatrix},\\
 D_-&:=\begin{pmatrix}
 w-r_0&x_*-y_*&m_0-m'&\sqrt3 w\\
 x_*-y_*&p-c&2a_x-a_+&3\beta\\
 m_0-m'&2a_x-a_+&d_0/2&3(\beta+\ell)\\
 \sqrt3 w&3\beta&3(\beta+\ell)&3/2
 \end{pmatrix}.
\end{align*}
\end{lemma}
\begin{proof}
We first show that $\langle V,S\rangle=\langle V,T\rangle=0$.
On a match Lemma~\ref{lem:rows} and reversal give
\[
 (I-I_xI_x^*)I_y S=I_y S+I_x S/2+o(1)=-v v_x+o(1).
\]
The errors are exponentially small. Thus the pairing of
$\mathcal N_j$ with $S$ equals $-v\langle N_j,v_x\rangle/(t_0\Delta)$
up to negligible error, independently of which neighbor is chosen.
Under the forced draw this scalar has mean zero even after
multiplication by the predictable $1-h_j$. For fixed $m$ its
second moment is at most $1/(t_0^2\Delta)$. The density bound of
Lemma~\ref{lem:predictable_mark} and Cauchy--Schwarz therefore
give vanishing pairings under marking, also on deleting the loops.
The row errors remain negligible since the dimension is polynomial.
Given the edge, tapes and transformed past, both $S$ and $T_j$
are known by the triangular change of Lemma~\ref{lem:row_change}.
We may thus replace $\mathcal N$ by its conditional mean $V$.

Since $M,P$ are predictable, both pair to zero with the next
normalized $K$ increment in the limit. Thus
$\langle M,X\rangle=x_*$ and $\langle P,X\rangle=a_x$ since
$\langle M,S\rangle=w$, $\langle P,S\rangle=\sqrt3(\beta+\ell)$.
The opposite row identity gives
\[
 Y+X/2-Q-P/2=V+T .
\]
Pair with $M$ to obtain $\langle M,Y\rangle=y_*$. Pair with $P$
using $\langle P,Q\rangle=p_0-d_0/2$ and
$-v\langle hP,S\rangle+\langle P,V\rangle=-3\Psi/8+d_0/4$
to obtain $\langle P,X+Y\rangle=a_+$. The same identity gives
$\langle P,V\rangle=v_P$. Since $(1-h_j)^2=2(1-h_j)-\|P_j\|^2$,
we have $\|T\|^2=s_T$. Expanding the squared norm gives
\[
 \|V\|^2+s_T=5p/4+c+9p_0/4-d_0/2-2a_+-a_x/2=v_V+s_T.
\]
The Gaussian mean bound in the proof of Lemma~\ref{lem:two_means}
gives $v_V\le3J/4$ without using the estimate for $H_1$. The matrix $\mathcal V$
is the Gram matrix of $(M,V,T,S,P)$ since $\langle M,V\rangle=z$.
Finally take half the Gram matrices of $(M+N,X+Y,P+Q)$ and
$(M-N,X-Y,P-Q,\sqrt3 S)$. Reversal exchanges each pair and
negates the sign, and $\langle X,S\rangle=\sqrt3\beta$.
\end{proof}

\begin{lemma}[The fourth moment of the sign prediction]\label{lem:fourth}
In Lemma~\ref{lem:edge_products}, average also over an independent
uniform increment index $j$. Put $f:=\E[\|M_j\|^4]$ and
$d:=p_0-0.72m_0+0.36^2w=\E[\|P_j-0.36M_j\|^2]$. Then
\[
 1.86602540^2(2\ell-p_0)\le(3/2)0.36^4 f+3(0.86)^2 d .
\]
Also $\E[|\langle V_j,S\rangle|^2]=o(1)$ and $z^2\le(w-f)v_V$.
\end{lemma}
\begin{proof}
On a matched edge, as in Lemma~\ref{lem:edge_products},
\[
 \langle\mathcal N_j,S\rangle
 =-v\langle N_j,v_x\rangle/(t_0\Delta)+o_{L^2}(1)
\]
with the error taken at fixed mesh as the
graph order grows. This is zero on loops if the right side is
multiplied by the match indicator. By domination by the forced
law the expectation of the squared leading term is at most
$(1+o(1))v^2/(t_0^2\Delta)$, tending to zero for every fixed mesh.
The diagonal choice of graph orders in Theorem~\ref{thm:main_formal} can enforce this
also as the mesh is refined. Conditioning on the edge, tapes and
transformed past and applying Jensen yields
$\E[|\langle V_j,S\rangle|^2]=o(1)$.
Consequently $M'_j:=M_j-\langle M_j,S\rangle S$ has pairing $z$
with $V_j$ in the limit. Since $\|S\|\le1+o(1)$, its squared norm
is at most $w-\E[\langle M_j,S\rangle^2]+o(1)\le w-f+o(1)$
by Jensen given $x,K_{<j}$. Use Cauchy--Schwarz and $\|V\|^2=v_V$.

For the fourth moment estimate,
\[
 1.86602540(1-h_j)\le \|P_j\|^2
 \le 0.36^2\|M_j\|^2+0.86\|P_j-0.36M_j\|+o(1).
\]
Use $1+h_j>1.86602540$ and the difference of squared norms with
$\|P_j\|\le0.5$ and $\|M_j\|\le1+o(1)$. Squaring uses
$(a+b)^2\le 3a^2/2+3b^2$. Average and use
$\E[(1-h_j)^2]=2\ell-p_0$. Neither step requires the
predictor to include the action tapes.
\end{proof}

\begin{lemma}[Splitting according to the length of the predictor]\label{lem:split_score}
Use Lemmas~\ref{lem:edge_cost}--\ref{lem:fourth}. The restricted
moments below satisfy the stated scalar and matrix inequalities, and
\[
 g_*+23.45\ell+(e-7)s_P-18.90p_0-2Bd_0/3\ge\sum_i G_i^+ .
\]
\end{lemma}
\begin{proof}
Consider the original marked move. Set $v:=\sqrt3/2$, $a:=1-h_j$ and
$\tilde a:=1-\sqrt{1-\|Q_j\|^2}$ throughout this comparison. At each fixed
mesh we have on hits, in mean square as the graph size grows,
\[
 \langle P_j-X_j,S\rangle
   =(a+2\tilde a)/\sqrt3+o_{L^2}(1).
\]
Indeed on a hit, pair $K_j/(t_0\Delta)$ with $S$ using
$I_x S=(2v_y+v_x)/\sqrt3+o(1)$. The normalized score of $g_j$
against $v_x$ is $h_j$ up to an error with second moment at most
$(1+o(1))/(t_0^2\Delta)$ by the forced law, since $I_x P_j$
is orthogonal to $v_x$. The score against $v_y$ is $1-\tilde a$
with the same error by reversal. The row errors are exponentially
small against polynomial norms. Subtract $\sqrt3$ and condition
on the edge, tapes and transformed past; both actions and the sign
are measurable there. Apply conditional Jensen. The loops have negligible mass.

Partition the ordered move and increment index by $\|M_j\|$ using
successive upper endpoints
\begin{gather*}
 0.06,0.12,0.18,0.23,0.28,0.30,0.35,0.38,0.43,\\
 0.45,0.50,0.55,0.57,0.60,0.62,0.65,0.73,0.76,\\
 0.80,0.82,0.86,0.90,0.94,0.98,1.
\end{gather*}
Use the previous endpoint as the lower endpoint, starting at zero.
Include ties in the earlier interval. If necessary include the
vanishing excess above one in the last interval. Take simultaneous
subsequential limits of the restricted pairings. We need no
continuity at any cut, since the restrictions are made before
taking limits. A subscript $i$ indicates insertion of the interval
indicator in the expectation, without renormalization. The
endpoints of the current interval are $l,r$ and its mass is $\nu_i$.
Only here write $[U,V]_i$ for a restricted pairing. Define
\[
 s_i:=[S,P]_i,\quad x_i:=[S,X]_i,\quad
 y_i:=[X,T]_i,\quad t_i:=[T,T]_i,\quad
 m_i^T:=[M,T]_i,\quad e_i^P:=[P,T]_i .
\]
Use $p_{0i},w_i,m_{0i},z_i,f_i,\ell_i$ for the restricted
versions of $p_0,w,m_0,z,f,\ell$. Thus $z_i=[M,V]_i$ by
conditioning, since the restriction is known from the prefix.
By the score identity and $T_j=vaS$,
\[
 0\le s_i-x_i\le 0.23205081\nu_i,\quad
 v(s_i-x_i)\ge\ell_i/2,\quad e_i^P-y_i\ge2t_i/3.
\]
Summing $v(s_i-x_i)$ in fact gives $3\ell/2$.
Also $t_i=3(2\ell_i-p_{0i})/4$, and
\[
 p_{0i}/2\le\ell_i\le 0.53589839p_{0i},\quad
 e_i^P\le 0.43301271\ell_i,\quad |m_i^T|\le vr\ell_i,
 \quad \ell_i^2\le\nu_i(2\ell_i-p_{0i}).
\]
These follow by the radius bound, the norm of the predictor and
Cauchy--Schwarz, respectively.

Take the restricted Gram matrix of $(M,P,V,S,X,T)$. Its $S$
column is $(w_i,s_i,0,\nu_i,x_i,v\ell_i)^\top$ because $M$
is the conditional sign predictor, the restriction depends on the
same prefix, and $V$ is orthogonal to $S$ in the sense above.
Its $X$ entries against $M,P$ are $-\sqrt3 w_i,-\sqrt3 s_i$:
the next centered input increment has vanishing pairing with either
of these predictable vectors multiplied by the restriction. In
detail the pairing vanishes under the forced draw and the squared
normalized projection has expectation $O(1/(t_0^2\Delta))$ at
fixed mesh. Conditioning back and deleting loops are harmless.
Also $[V,T]_i=0$. Except for the restricted moments already specified,
leave the other entries free and impose the global sums. In particular
if $y_*^T:=\sum_i y_i$ then
\[
 [X,V]=c+p/2-a_++a_x/2-y_*^T .
\]
Indeed use $V=Y+X/2-Q-P/2-T$ and $[X,Q]=a_+-a_x$ by reversal
of the unrestricted law. We have $(y_*^T)^2\le p s_T$ and
$y_*^T\ge s_P-2s_T$, the latter by the bound
$s_P-y_*^T=\E[a(a+2\tilde a)]/2\le3\E[a^2]/2$
by Cauchy--Schwarz and reversal. In this identity $a,\tilde a$
have the temporary meanings in the score identity.

The remaining moment restrictions are
\begin{gather*}
 w_i^2\le\nu_i f_i,\quad f_i\le(l^2+r^2)w_i-l^2r^2\nu_i,\quad
 p_{0i}\le u^2\nu_i,\\
 z_i^2\le(w_i-f_i)[V,V]_i,\quad w_i-f_i\ge0.
\end{gather*}
The second follows by integrating
$(\|M_j\|^2-l^2)(r^2-\|M_j\|^2)\ge0$ in the limit.
The last two follow by the same orthogonal subtraction as for
Lemma~\ref{lem:fourth}, since the restriction is prefix measurable.
For each
$(d,b)\in\{(0.48,0.7),(0.46,0.3),(0.5,1),(0.4,1)\}$ use
\[
 1.86602540^2(2\ell_i-p_{0i})\le
 (1+b)d^4 f_i+
 (1+1/b)(dr+u)^2(p_{0i}-2dm_{0i}+d^2w_i).
\]
This is the global difference-of-squares proof with comparison
$dM$ and $(A+B)^2\le(1+b)A^2+(1+1/b)B^2$.

Finally define the lower comparison on this interval by
\[
 c_i:=\min\{1.07169,u/r\},\qquad
 G_i^+:=\max\{0,c_i(16.53350936 w_i-e z_i-18.90m_{0i}-7m_i^T)\}.
\]
We may use $\sum_i G_i^+$ on the right of the direction comparison.
In fact choose one comparator, $c_iM$ on intervals with
positive bracket and zero elsewhere. Clip to the radius $u$ to
remove any $o(1)$ excess, which costs $o(1)$ by Cauchy--Schwarz.
This choice is allowed since $M$ excludes the tapes and the
decisions are constants on the intervals. No restriction of a
regret comparison to a random choice of tape is used. Each active
interval contributes to the slope in $A$ the quantity
\[
 2(p_{0i}-\ell_i)+2c_i(w_i/\sqrt3-m_{0i})
 \ge 2(1-0.53589839-1.07169\sqrt3/4)p_{0i}\ge0.
\]
For an inactive interval use $c_i=0$ in this slope calculation.
Thus we can use $A=9.35$ as in Lemma~\ref{lem:edge_cost}.
\end{proof}

\begin{lemma}[A comparison on each predictor interval]\label{lem:interval_comparison}
If $\alpha>1$, the restricted comparisons in Lemma~\ref{lem:split_score} hold separately on all twenty-five intervals with $A=9.35$.
\end{lemma}
\begin{proof}
Since $\alpha>1$, the crossing inequality forces $A=9.35$. In fact on any subsequence converging to this limit, eventually only the experiment at the left endpoint is used, since the mixture has $\alpha=1$ and the right endpoint is used only for $\alpha\le1$.

Use the same twenty-five intervals and restricted pairings as for Lemma~\ref{lem:split_score}, without dividing by their masses. Write $s_i=[P,S]_i$, $e_i^P=[P,T]_i$. We have
\[
 d_{9.35}s_i-e[P,V]_i-7e_i^P-18.90p_{0i}\ge G_i^+ .
\]
Indeed, at each finite order determine the interval from the conditional sign predictor $M_j$ of the final marked law, averaging out the tapes and round index. For fixed $x,j,K_{<j}$ take the same predictor, indicator and comparator in all the projected updates of Lemma~\ref{lem:directions}. Multiply the squared-distance estimate by the indicator before integrating. The sum still telescopes at that prefix. The bounds on the empirical error and on the change from forced to marked expectation still hold, since the indicator is bounded by one and does not select a tape. This argument only chooses a test of the iterates afterwards; the algorithm does not compute the predictor. Make the restrictions before taking a simultaneous subsequential limit, assigning ties as in Lemma~\ref{lem:split_score}.

On the indicated interval use zero and $c_iM$ as comparators, clipping as before. Replace $\mathcal N$ by its conditional mean $V$ in the restricted pairings with $P$ and $M$ since the indicator and both vectors are known under the conditioning. The two right sides are zero and $c_i(d_{9.35}w_i-ez_i-18.90m_{0i}-7m_i^T)$. This proves the claim since $w_i\ge0$. By squaring,
\[
 16.53350936<d_{9.35}<16.53350937.
\]
Since $|s_i|\le1/2$, the second test may use the following twenty-five scalar blocks in interval order:
\[
 16.53350937s_i-e[P,V]_i-7e_i^P-18.90p_{0i}-G_i^++10^{-8}.
\]
In the first test use twenty-five unit scalars instead.
\end{proof}

\subsection{The two ends of a marked edge}

\begin{lemma}[Pairing the length intervals]\label{lem:paired_lengths}
Use the notation of Lemmas~\ref{lem:edge_products} and~\ref{lem:split_score}
and a uniform increment index. Put
\[
 a=1-\sqrt{1-\|P\|^2},\quad a'=1-\sqrt{1-\|Q\|^2},\qquad
 T=vaS,\quad T'=-va'S,\qquad v=\sqrt3/2 .
\]
Group the $25$ intervals in order into twelve groups with endpoints
\[
 0,0.06,0.12,0.18,0.23,0.28,0.35,0.43,0.50,0.57,0.62,0.73,1.
\]
Use the tie convention of Lemma~\ref{lem:split_score}. For each pair of groups
$i,j$, form the unnormalized Gram matrix $C^{ij}$ of
\[
 (S,M,P,X,T,N,Q,Y,T')
\]
restricted to $\|M\|$ in group $i$ and $\|N\|$ in group $j$.
The matrices are positive semidefinite. Interchanging $i,j$
interchanges the two quadruples and negates $S$.
Work in the limit. Number the coordinates from zero. In a fixed cell abbreviate
$C=C^{ij}$, $d=C_{00}$, $a_0=C_{04}$ and $a_1=-C_{08}$. With $[l,r]$ the interval
of group $i$, we have
\[
 \begin{gathered}
 l^2d\le C_{11}\le r^2d,\quad C_{44}\le0.134v a_0,\quad
 C_{24}\le a_0/2,\quad -C_{48}\le0.134v a_0,\\
 v^2 C_{22}=2v a_0-C_{44},\\
 3(C_{02}-C_{03})=2a_0+4a_1,\qquad
 3(C_{42}-C_{43})=2C_{44}-4C_{48}.
 \end{gathered}
\]
\end{lemma}
\begin{proof}
The marked law with its tapes is invariant under reversal.
The prefixes interchange by Lemma~\ref{lem:row_change}.
Off loops $S$ has unit norm up to vanishing errors, so $a_0,a_1$ are the
restricted integrals of $va,va'$. Since $0\le a,a'\le1-v<0.134$, this gives the
first line using $\|P\|\le1/2$, and $\|P\|^2=2a-a^2$ gives the second. For the
third, Lemma~\ref{lem:split_score} gives the mean-square identity
\[
 3\langle P-X,S\rangle=2va+4va'+o_{L^2}(1).
\]
Integrate it both directly and after multiplying by $va$. The residual tends to
zero even after restricting to the cell. Loops contribute negligibly by the order
of limits of Lemma~\ref{lem:split_score}. No centering identity for a single
endpoint is conditioned on a two-sided event.

For each $i$ sum the matrices in $j$, and apply the linear transformation taking the nine entries to
\[
 (M,P,Y+X/2-Q-P/2-T,S,X,T).
\]
By the opposite row identity the third vector is $V$. Thus the $21$ upper
triangular entries of this Gram matrix are the sums of the corresponding
six-vector products from the original intervals in group $i$. This step sums over
the reverse endpoint before invoking predictability. Finally, summing all cells,
the entries in positions
$(1,5),(1,6),(2,6),(3,7)$ are respectively $r_0,m',p_0-d_0/2,c$ by the definitions
of these global quantities.
\end{proof}

\begin{lemma}[The two predictable projections on each ordered pair]\label{lem:predictable_pairs}
For each ordered pair of groups in Lemma~\ref{lem:paired_lengths}, the pairings of $X$ with $M$ and $P$ are determined by those of $S$ with the same two vectors.
\end{lemma}
\begin{proof}
Use the same conditional means and insert the following additional equalities, on each ordered pair of groups:
\[
 C^{ij}_{13}+\sqrt3 C^{ij}_{01}=0,\qquad
 C^{ij}_{23}+\sqrt3 C^{ij}_{02}=0 .
\]
Here, as above, the coordinate numbers start at zero. These are not conditional centering assumptions on the law after revealing the opposite group.

Indeed fix the marking mesh first. Write $r$ for all tapes and $b$ for the increment index. For either $D_b=M_b$ or $D_b=P_b$ the direction is known given $x,r,K_{<b}$ and has norm at most $1+o(1)$. Under the forced law the innovation $K_b$ is an independent Gaussian of covariance $\Delta I$ given this information. Under the actual marked law, by the density bound,
\[
 \E[|\langle D_b,K_b/(t_0\Delta)\rangle|^2]
 \le \frac{1+o(1)}{t_0^2\Delta}=o(1).
\]
For $M_b$ we use its version as a bounded function of $x,K_{<b}$ also on null sets. This estimate averages over the whole marked experiment: the matching and its reverse group have not yet been conditioned on.

Given $x,y,r,g'_{<b}$, the entire scalar prefix at $x$ is known by the triangular change of rows, so $D_b$ and the hit event are measurable. On hits the conditional mean of $K_b/(t_0\Delta)$ equals $X_b+\sqrt3 S$. This last expression is zero on loops by convention. Conditional Jensen therefore gives
\[
 \E[|\langle D_b,X_b+\sqrt3 S\rangle|^2]=o(1).
\]
Inserting any cell indicator in this last nonnegative expectation can only decrease it. Cauchy--Schwarz gives the two unnormalized equalities after passing to the limits, graph order first and mesh second. In particular no maximum over the partner is needed. In the affine test use $1.732050808$ for $\sqrt3$ and tolerance $10^{-8}$ in either direction, sufficient since $|C^{ij}_{01}|,|C^{ij}_{02}|\le1$. This adds $4\cdot144=576$ scalar blocks and no variables.
\end{proof}

\begin{lemma}[Projection onto the sign]\label{lem:group_sign}
Use the groups of Lemma~\ref{lem:paired_lengths}.
On a hit let $\Pi$ be orthogonal projection onto the line spanned by $S$, and on a
loop put $\Pi=0$. Use the actual projection at each finite order. It is the same
in both orientations of the move. Write
\[
 V=Y+X/2-Q-P/2-T,\qquad V'=X+Y/2-P-Q/2-T'.
\]
Here and below identities with the conditional noise means are up to the vanishing
errors of Lemma~\ref{lem:row_change}. For each ordered cell take the restricted
Gram matrix $R^{ij}$ of
\[
 (S,\Pi M,\Pi P,T,\Pi N,\Pi Q,T').
\]
All entries involving $S,T,T'$ coincide with those of $C^{ij}$ at the
corresponding positions, since these three vectors lie in the projection line.
Denote its remaining four-by-four principal submatrix by $K^{ij}$, in the order
$M,P,N,Q$. In addition to $R^{ij}\succeq0$ we have
\[
 {\mathrm{Gram}}_{ij}(M,P,N,Q,V,V')-
 \begin{pmatrix}K^{ij}&0\\0&0_{2\times2}\end{pmatrix}\succeq0 .
\]
Put $f_k=\E[{\bf1}_k\|M\|^4]$ for the length intervals. For each forward group we have
\[
 \sum_j K^{ij}_{MM}\ge\sum_{k\text{ in }i} f_k.
\]
\end{lemma}
\begin{proof}
The six-vector Gram matrix is obtained by linear combinations in $C^{ij}$. Indeed
Lemma~\ref{lem:fourth} and reversal give
$\E[\|\Pi V\|^2+\|\Pi V'\|^2]=o(1)$, since on hits $\|S\|=1+o(1)$ uniformly. The
same holds on every cell with no renormalization. By Cauchy--Schwarz all pairings
of the two projected noise means with bounded-second-moment vectors vanish in the
limit. The difference is therefore the limiting restricted Gram matrix of the six
vectors projected by $I-\Pi$. Reversal only swaps the two pairs in $K^{ij}$; the
sign of $S$ has no effect on $\Pi$.
For the last inequality, sum out the reverse group first. Given the forward prefix
and vertex, the mean of $\langle M,S\rangle$ is $\|M\|^2$. The forward group is
measurable in this field, which does not include action tapes. Apply conditional
Jensen and $\langle M,S\rangle^2\le(1+o(1))\|\Pi M\|^2$. No such identity is
imposed separately within an ordered cell.
\end{proof}

\begin{lemma}[The squared length of the predictor]\label{lem:group_squared}
Use Lemma~\ref{lem:group_sign}.
For an ordered pair of groups $i,j$ write $[Z]_{ij}$ for the unnormalized
expectation on this pair, averaged also over the increment index. Let
\[
 q=\|M\|^2,\qquad m=\langle M,S\rangle,\qquad
 d=C^{ij}_{00},\quad w=C^{ij}_{11},\quad s=C^{ij}_{01},
 \quad k=K^{ij}_{MM}.
\]
In particular $[1]_{ij}=d$, $[q]_{ij}=w$, $[m]_{ij}=s$ and $[m^2]_{ij}=k$ in the
limit. The last assertion uses that $S$ has norm $1+o(1)$ uniformly on matches,
that $M$ is bounded and that the loop probability vanishes. Write
\[
 t_{ij}=[qm]_{ij},\qquad u_{ij}=[q^2]_{ij}.
\]
If $[l,r]$ is group $i$, we have the following four blocks, abbreviating $t=t_{ij}, u=u_{ij}$:
\[
 \begin{pmatrix}d&s&w\\s&k&t\\w&t&u\end{pmatrix}\succeq0,\qquad
 (l^2+r^2)w-l^2r^2d-u\ge0,
\]
\[
 \begin{pmatrix}r^2d-w&r^2s-t\\r^2s-t&r^2w-u\end{pmatrix}\succeq0,\qquad
 \begin{pmatrix}w-l^2d&t-l^2s\\t-l^2s&u-l^2w\end{pmatrix}\succeq0 .
\]
The additional equalities are
\[
 {\sum_j t_{ij}=\sum_j u_{ij}=\sum_{k\text{ in }i} f_k.}
\]
\end{lemma}
\begin{proof}
Indeed the first block is the Gram matrix of $(1,m,q)$ and the scalar is
$[(q-l^2)(r^2-q)]_{ij}$. For the last two use the Gram matrix of $(1,m)$ with
respective weights $r^2-q$ and $q-l^2$. Increase the second diagonal by replacing
$m^2$ with $q$, which is valid since $m^2\le q+o(1)$. As before a vanishing excess
above one has no effect.
The vertex, increment index and scalar prefix determine $M$, $q$ and the forward
group, and the conditional expectation of $m$ given this information is $q$.
Multiply by $q$ times the indicator of the forward group and take expectations. We
have summed over the reverse group before conditioning; the identity need not hold
on a single ordered pair. The argument uses neither the action tape nor a
comparison that sees the reverse predictor. The interval boundaries may be atoms
because all these identities hold before taking limits.
\end{proof}

\begin{lemma}[A tangent estimate in each cell]\label{lem:cell_tangent}
On each ordered cell of Lemma~\ref{lem:group_squared}, the fourth moment and the action loss satisfy the Gram and tangent inequalities below.
\end{lemma}
\begin{proof}
Use the notation of Lemma~\ref{lem:group_squared}. Write $z=va$, where $a=1-\sqrt{1-\|P\|^2}$ as in Lemma~\ref{lem:paired_lengths}. In each ordered cell introduce the single extra variable $b_{ij}=[qz]_{ij}$. Then
\[
 \begin{pmatrix}
 d&s&C_{04}&w\\
 s&k&C_{14}&t\\
 C_{04}&C_{14}&C_{44}&b_{ij}\\
 w&t&b_{ij}&u
 \end{pmatrix}\succeq0,\qquad -C_{48}\ge0.
\]
Indeed this is the Gram matrix of $(1,m,z,q)$, and $-C_{48}=[v^2aa']_{ij}$. Only one copy of the scalar constraint per unordered pair is needed.

For each $\rho$ in $\{0.60,0.615,0.63\}$, put $Q=(l^2+r^2)/2$, $v_+=0.866025404$, $v_-=0.866025403$ and
\[
 R(y)=10^{-12}\lfloor10^{12}\sqrt{1-\rho^2 y}\rfloor,\quad
 b=v_+(1-R(Q)),\quad J=\frac{v_+\rho^2}{2R(Q)},\qquad e=b-JQ.
\]
With $L=v_+(1/2+\rho r)/(v_-+R(r^2))$ and
$\epsilon_0=v_+\rho^4(r^2-Q)^2/(8R(r^2)^3)+10^{-9}$ impose
\[
 C_{44}-2e C_{04}-2J b_{ij}+e^2d+2eJw+J^2u
 \le \frac{101}{100}L^2(C_{22}-2\rho C_{12}+\rho^2w)+101\epsilon_0^2 d .
\]
To see this, let $f(y)=v(1-\sqrt{1-\rho^2y})$. Rationalizing the two square roots gives
\[
 |z-f(q)|\le\frac{v(\|P\|+\rho\|M\|)}
  {\sqrt{1-\|P\|^2}+\sqrt{1-\rho^2q}}\|P-\rho M\|
 \le L\|P-\rho M\|.
\]
On $[l^2,r^2]$ we have $0\le f''\le v_+\rho^4/(4R(r^2)^3)$. Since $R(r^2)>0.77$ and $0<v_+-v<3\cdot10^{-10}$, the errors in $b$ and $J$ relative to $f(Q)$ and $f'(Q)$ are below $3.1\cdot10^{-10}$ and $9\cdot10^{-11}$ respectively. Taylor's formula therefore gives $|f(q)-e-Jq|\le\epsilon_0$. Squaring the sum of the two bounds with weights $101/100$ and $101$ and integrating proves the inequality. As in Lemma~\ref{lem:group_squared}, all vanishing norm errors are taken to zero. This adds 144 variables of magnitude at most one, 144 blocks of order four and $78+3\cdot144$ scalar blocks.
\end{proof}

\begin{lemma}[A restriction using the forward predictor]\label{lem:forward_cell}
In each ordered cell of Lemma~\ref{lem:cell_tangent} the forward predictor gives the following positive semidefinite matrix of order three.
\end{lemma}
\begin{proof}
In every ordered cell also use
\[
 r^2 (C_{ab})_{a,b\in(0,3,1)}
 -
 \begin{pmatrix}
  k&-\sqrt3 k&t\\
  -\sqrt3 k&3k&-\sqrt3 t\\
  t&-\sqrt3 t&u
 \end{pmatrix}\succeq0 .
\]
Indeed for any fixed linear combination $Z$ of $(S,X,M)$, the squared scalar product with $M$ is at most $r^2\|Z\|^2$ up to vanishing errors. The pairings of $M$ with the three vectors are $m,-\sqrt3 m+o_{L^2}(1),q$, by Lemma~\ref{lem:predictable_pairs}. Integrate on the cell to get the claim. In the finite test use $1.732050808$ for $\sqrt3$ and add $10^{-8}$ to each diagonal. The operator norm error is less than $10^{-9}$ by the maximum absolute row sum, since $k,|t|\le1$. This adds 144 blocks of order three and no variables.
\end{proof}

\subsection{The walk on vertices}

\begin{definition}[The vertex transition]\label{def:vertex_transition}
The vertex transition draws $y$ given $x$ in the marked law
after averaging over the Gaussian input, tapes and coins. Write
$T$ for its negative on vector fields with the stationary inner
product, and $f(x):=v_x$. The vertex walk has no labels.
In particular its later transitions need not agree with those
of the labeled walk after forgetting the labels.
\end{definition}

\begin{lemma}[The two outputs of a marked edge]\label{lem:common_innovations}
Use the marking increments of Lemma~\ref{lem:predictable_mark},
the two rows of Lemma~\ref{lem:row_change} and the conditional
means $X_j,Y_j$ of Lemma~\ref{lem:two_means}. Assume the loop
probability tends to zero. There is a coupling, invariant under
reversing the ordered edge, with arrays $\bar K,\bar L,O,O'$.
The array $\bar K$ is product Gaussian of increment covariance
$\Delta {\rm Id}$ given $x$, and $\bar L$ has the analogous law
given $y$. The correction from $K$ to $\bar K$ uses $x,K$ and
independent randomness only and is causal, that is, its prefix
uses only the corresponding input prefix. The probability of
any change is $o(1)$ at each fixed mesh.

Given the edge and tapes, $(O,O')$ has the law of the projections
of a product Gaussian array onto the two rows, in the unsigned
coordinates $I_x,I_y$. Its suffix is fresh given also the two
input and output prefixes, the transformed past and the correction
prefixes. Writing $D_j:=X_j+\sqrt3S$ we have
\begin{align*}
 \E\left[\left\|\sum_j(K_j-O_j-t_0\Delta D_j)\right\|^2\right]/t_0^2
 &\le O(\Delta)+o(1),\\
 \E[\|\E[D_j\mid x,\bar K_{<j}]\|^2]&=o(1),\qquad
 \|D\|^2=p+3+6\beta+o(1)\le H+o(1).
\end{align*}
Here take the graph limit first for each fixed mesh, and $\|D\|^2$
includes the average over the increments.
\end{lemma}
\begin{proof}
Given $x$ the law of $K$ has divergence $o(1)$ from its Gaussian
law by Lemma~\ref{lem:predictable_mark}. At each $j$, couple
the law given $x,K_{<j}$ to the Gaussian by maximal coupling,
using a fresh random variable to sample the second coordinate
given the first. The second marginal is Gaussian even given
the preceding two prefixes and $x$. By the chain rule and
Pinsker's inequality the probability of a change is $o(1)$
for fixed mesh. Use the same rule at the other end. This construction
does not condition the marginal correction on the opposite vertex.

Condition now on the ordered edge, the tapes and the past of $g'$.
Generate the next transformed increment from its conditional law,
subtract its conditional mean, and couple this centered increment
to a Gaussian increment by Lemma~\ref{lem:gaussian_transport}.
Use the resulting Gaussian row projections as $O_j,O'_j$.
The two row means on a hit, before centering and in units
$t_0\Delta$, are exactly $D_j$ and $Y_j-\sqrt3 S$. On a loop
use the single row; ignoring its conditional mean costs $o(1)$
in normalized mean square at fixed mesh, as justified below.
Use the same coupling in the two orders of each edge, since
$g'$ is unchanged on reversal. Conditional on the edge and tapes
the Gaussian array is fresh at each step. One may equivalently
sample the outputs from the given transformed array using fresh
randomness up through each current increment. Thus the past outputs
do not change the next conditional law given the transformed past.
The same holds for the correction prefixes by triangularity.
This proves the suffix assertion.

The centered errors in this coupling are martingale differences.
Centering can only decrease divergence from a centered Gaussian,
so the sum of their squared norms in expectation is at most
$2\Delta$ times the conditional divergence of the transformed
array before centering. This divergence is $O(\log E)$ in
expectation by Lemma~\ref{lem:row_change} and the score there.
Projection onto a fixed row given the edge gives the first bound.

For fixed mesh the conditional means of the normalized row
increments have bounded fourth moment, including on loops.
Indeed take the direction of each conditional mean, using zero
when it vanishes. For fixed $x$, tapes and original past,
there are at most $n$ such directions by triangularity.
Conditional Jensen and the Gaussian maximum bound under the
forced draw give $O_\Delta(1)$ by the density estimate in
Lemma~\ref{lem:predictable_mark}. Thus the loop terms vanish.
Given $x,K_{<j}$, the conditional mean of $D_j$ is the normalized
mean of $K_j$ up to this loop error. Its mean squared norm tends
to zero by the Gaussian mean bound and the chain rule.
Conditional on $x,K_{<j}$ the correction prefix uses only
independent coins, so conditioning back gives the assertion
for $\bar K_{<j}$.

Finally the chain rule in the original forced coordinates, with
$x$ and the tapes given, shows that revealing $y$ costs at most
$H\log E+o(\log E)$. The unconditioned divergence in these
coordinates is $o(1)$. The original past is equivalent to the
transformed past given the edge and tapes. The Gaussian mean
bound for the $K_j$ row therefore gives $\|D\|^2\le H+o(1)$.
Expanding the square using $\langle X,S\rangle=\sqrt3\beta$
proves the identity.
\end{proof}

\begin{lemma}[Moments of the vertex walk]\label{lem:vertex_moments}
Use the ordered move of Lemma~\ref{lem:directions} without labels.
Put $W:=3w/4$, $I_*:=p+3+6\beta$. There are real numbers $m_j$ through $j=10$,
$u_j,l_j$ through $j=9$ and $f_j,q_j$ through $j=8$ with
\begin{gather*}
 m_0=1,\quad m_1=1/2,\quad u_1=W,\quad l_1=3\alpha/2,\\
 h_j:=m_{j+1}-m_j/2,\quad b_j:=h_{j+1}-h_j/2,\quad b:=b_0\le W .
\end{gather*}
Here $m_0$ as a moment is distinct from the action pairing of
Lemma~\ref{lem:edge_cost}. The matrix $\mathcal M$ below is
positive semidefinite. Its indices are the triples $(U_i,F_i,L_i)$,
$0\le i\le8$, omitting $L_8$, followed by $B_0,\ldots,B_8$.
Diagonal blocks on the triples are $\operatorname{diag}(1,W,I_*)$.
For $i<j$ and $k:=j-i$ the three rows of the block are
\[
 (a_k,a_{k+1}-a_k/2,0),\qquad a=m,u,l,
\]
omitting the final column at $j=8$. For $k:=|i-j|$ the entries
against $B_j$ are
\[
 \langle U_i,B_j\rangle=h_k,\quad \langle B_i,B_j\rangle=b_k,\qquad
 (\langle F_i,B_j\rangle,\langle L_i,B_j\rangle)=
 \begin{cases}(b_k,0)&i\ge j,\\(f_k,q_k)&i<j.\end{cases}
\]
The moment matrix $(m_{i+j})_{0\le i,j\le4}$ is positive semidefinite.
\end{lemma}
\begin{proof}
Given $x$ use the conditional joint law of
Lemma~\ref{lem:common_innovations} given the entire $\bar K$
as a transition rule. Since the input is product Gaussian,
the transition on the vertices is unchanged. Replacing $K$ by
$\bar K$ preserves $w$ up to $o(1)$ by the variational formula
$\sup_T\E[2\langle T,S\rangle-\|T\|^2]$ over unit-ball predictors
at each prefix. In fact on the coupling the two predictors differ
by $o(1)$ in mean square. For either law the loss in the formula is
the mean squared distance to its optimal predictor. Testing one
optimal predictor under both laws costs $o(1)$ by boundedness.

Start in stationarity. At move $i$ take the signed row
$R_i:=(-1)^{i+1}I_{x_i}$ of the current planar input array $A_i$
and use $R_i^* A_i$ as $\bar K$ in this transition with fresh
randomness. With $D$ local to Lemma~\ref{lem:common_innovations} put
\begin{align*}
 U_i&:=(-1)^i v_{x_i},\quad S_i:=P_{\mathcal S}\xi_{x_ix_{i+1}},\\
 F_{ij}&:=vR_i\E[S_i\mid x_i,R_i^* A_{i,<j}],\qquad
 L_{ij}:=R_iD_j .
\end{align*}
Pass $O$ to the next planar array in this signed row, leaving
perpendicular coordinates unchanged. Each planar input is standard
given the vertex history, in the sense of increment covariance
$\Delta {\rm Id}$. Only the scalar row is used in the transition.
In particular the perpendicular array is independent of all the
transition variables given the vertex history through $i$.

At a fixed increment index retain all preceding vertices and
planar input prefixes. For each completed move retain also its
tapes, transformed past, output and correction prefixes.
The current suffix is product Gaussian given this history.
Indeed at the initial vertex this is immediate. At a move,
conditional on the current vertex and planar prefix, the preceding
history does not affect the input suffix or the transition using it.
The perpendicular suffix is passed independently. For the new
scalar suffix use Lemma~\ref{lem:common_innovations}, proving the
induction. Thus $U_{i+1}-U_i/2$ has conditional mean $F_{ij}$
up to vanishing errors, and $L_{ij}$ has conditional mean tending
to zero in mean square, while both are known in the enlarged
history after the move. From Lemma~\ref{lem:common_innovations},
$\|L_i\|^2=I_*$. Use the same rule at all steps in signed coordinates.

Pairings are stationary. Put $m_k,u_k,l_k$ equal to the pairings
of $U_0,F_0,L_0$ respectively with $U_k$. The row identity and
the score give $u_1=W$ and $l_1=3\alpha/2$. Conditioning as above
gives all the triple blocks.
For $T,f$ of Definition~\ref{def:vertex_transition},
we have $m_k=\langle f,T^kf\rangle$ in stationary measure. Since
$T$ is self-adjoint, the moment matrix is a Gram matrix. Also
$B_i:=\E[F_i\mid x_i]=(-1)^i((T-1/2)f)(x_i)$. This gives the
entries against $B_j$ by reversibility and freshness when $i\ge j$;
for $i<j$ name the two remaining entries $f_k,q_k$. This proves
the assertions including $b\le W$ by projection.
\end{proof}

\begin{lemma}[Two tests of the same endpoint]\label{lem:terminal_test}
In the notation of Lemma~\ref{lem:vertex_moments} put $d:=b_1$.
The following matrix is positive semidefinite, with the omitted
entries given by symmetry:
\[
 \mathcal R:=\begin{pmatrix}
 W&0&W&u_2-W/2&b&f_1\\
 &I_*&l_1&l_2-l_1/2&0&q_1\\
 &&3/4&-b/2&b&-b/2\\
 &&&(W+3b)/16&d&b/4\\
 &&&&b&d\\
 &&&&&b/4
 \end{pmatrix}.
\]
For $k=4,5,6,7,8$ put $i:=8-k$. Retain in $\mathcal M$ the
triples strictly before $i$, then $U_i,F_i$, then
$B_0,\ldots,B_i,U_8,B_8$ in this order. Append a column with final entries
$\sum_{j=1}^k l_j$ and $\sum_{j=1}^k q_j$ and zeros elsewhere,
the corresponding row and diagonal $H-J$. Each resulting matrix
$\mathcal T_k$ is positive semidefinite.
\end{lemma}
\begin{proof}
Take $F_0,L_0,U_1-U_0/2,Y,B_0$ and the first row projection
of $B_1$. Here $Y$ is the projection of $F_1$ onto that row
in value space, conditioned on the first edge and the first
scalar input and output prefixes, together with the tapes and
transformed past of that move. This retains $L_0$.
The additional information does not change the conditional
mean of $F_1$ since only fresh perpendicular noise and the
first output prefix enter its input prefix. Thus the projection
preserves the required pairings. The component from $B_1$ has squared norm
$b/4$ by the cross identity of Lemma~\ref{lem:rows}. Conditional
on the edge, the next scalar prefix is the first output prefix
times $R_1^*R_0$ plus independent noise from the perpendicular
coordinates. The output prefix is standard. For the centered
part $F_1-B_1$, Gaussian conditional expectation therefore costs
a factor $1/2$ in norm by the positive-degree Hermite expansion.
The value projection costs another $1/2$. The parts are orthogonal
by conditioning on the edge. Thus $\|Y\|^2\le b/4+(W-b)/16$.
The remaining entries follow from Lemma~\ref{lem:vertex_moments};
the bounded sign predictions make loop errors negligible.

Given $x_i,A_i$, condition further on the evolution up to $x_7,A_7$.
The remaining entropy of $x_8$ in units $D=\log E$ is at least
$J$. Indeed the input to this last scalar transition is obtained
from the original $K$ and independent coins given $x_7$.
Hence the entropy given $x_7,A_7$ is at least the entropy given
$x_7,K$ and the tapes. Consequently
$I(A_i;x_8\mid x_i)/D\le H-J$. Append the vector with entries
$Z_j:=\E[A_{ij}\mid x_i,x_8,A_{i,<j}]/(t_0\Delta)$.
Its squared norm is at most this information by the mean bound.
It averages to zero given the prefix history of
Lemma~\ref{lem:vertex_moments} at $i$, since the future uses only
the current input and vertex with fresh randomness.

For the last two pairings telescope the passed input sums
against $U_8,B_8$. At a fixed move use the first estimate of
Lemma~\ref{lem:common_innovations}. It gives an error
$O(\sqrt\Delta)+o(1)$ after normalization. The replacement of
$K$ by $\bar K$ in these two pairings costs $o(1)$: given the
current vertex, each scalar test is one of at most $n$ fixed
vectors of norm at most two. For both arrays the maximum absolute
score of the sum against these tests divided by $t_0$ has bounded
second moment, by Gaussian tails and the density bound. The
arrays differ with probability $o(1)$ for fixed mesh. The final
input is centered given the vertex path, proving both sums
by stationarity.
\end{proof}

\begin{lemma}[The two rows of the first move]\label{lem:first_move}
In Lemmas~\ref{lem:vertex_moments} and~\ref{lem:terminal_test}
we have $I_*:=\|L_0\|^2=p+3+6\beta\le H$. The conditional
means defining $L_0$ have bounded fourth moment for each
fixed marking mesh. Moreover $D_\pm$ of Lemma~\ref{lem:edge_products}
remain positive semidefinite on adjoining the rows and columns below.
\end{lemma}
\begin{proof}
The first assertions follow from
Lemma~\ref{lem:common_innovations}. The vertex walk keeps the
original ordered pair and both row variables. It changes only
the Gaussian input used to generate this transition, so pairings
against $L_0$ may use the conditional mean $X+\sqrt3 S$ directly.

For the other two rows put $B_x^s=\E[S\mid x]$ and
$B_y^s=\E[-S\mid y]$. In the notation of Lemma~\ref{lem:vertex_moments}
write $b_0=4(m_2-1/4)/3$, $d_1=8(m_3-m_2+1/8)/3$,
$f_*=8f_1/3$ and $q_*=4q_1/\sqrt3$, with
$f_1=\langle F_0,B_1\rangle$ and $q_1=\langle L_0,B_1\rangle$.
Then
\[
 \|B_x^s\|^2=b_0,\quad \langle B_x^s,B_y^s\rangle=d_1,\quad
 \langle M,B_y^s\rangle=f_*,\quad
 \langle X,B_y^s\rangle=q_*+\sqrt3 b_0.
\]
Indeed $B_0=v R_0 B_x^s$, $B_1=v R_1 B_y^s$, where the
two signed row maps have cross operator $1/2$ on matches.
Thus their pairing is $3d_1/8$. In the second mixed pairing
the raw prefix predictor $M$ may replace its corrected version:
conditionally averaging bounded signs is stable in integrated
norm under total variation, by testing against any bounded vector
function of the vertex and prefix. Pairing against the other
endpoint mean is then allowed by boundedness and the coupling.
Finally $q_1=(v/2)\langle X+\sqrt3 S,B_y^s\rangle$ since
the vertex mean depends only on the endpoint and $L_0$ uses the full conditional mean.
Use $\langle S,B_y^s\rangle=-b_0$.

Put $b_c:=\langle P,B_x^s\rangle$, $b_d:=\langle P,B_y^s\rangle$.
Append $B_x^s\pm B_y^s$ to the half Gram matrices $D_\pm$.
Their new last rows, including the new diagonals, are
\[
 (b_0+f_*,q_*,b_c+b_d,b_0+d_1),
\]
\[
 (b_0-f_*,-2\sqrt3 b_0-q_*,b_c-b_d,\sqrt3 b_0,b_0-d_1).
\]
This uses reversal, $\langle M,B_x^s\rangle=b_0$ and
$\langle X,B_x^s\rangle=-\sqrt3 b_0$ by centering.
\end{proof}

\begin{lemma}[A joint test of the two mean errors]\label{lem:joint_means}
Use the notation of Lemmas~\ref{lem:height} and~\ref{lem:first_move}.
In the two mean squares defining $\mathcal A$ take any $q,V_2>0$
and $p_m,j_m\in\mathbb R$. For $a=\alpha^2$ and $r\ge0$, we have
\[
 a\mathcal A\ge
 2r\{q_*+\alpha p_m(1-j_m)b_0\}
 -r^2\{\frac{b_0+d_1}{q}+\frac{p_m^2 b_0}{V_2}\}.
\]
\end{lemma}
\begin{proof}
Let $S:=\xi_{xy}$ for the first move, and use the unsigned maps
$I_x,I_y$ and $M=M_0$, $N=\E[M_1\mid X_0]$ of Lemma~\ref{lem:height}.
Let $B_x^s=\E[S\mid x]$, $B_y^s=\E[-S\mid y]$, without the labels. Use the moment
notation of Lemma~\ref{lem:first_move}
\[
 b_0=\|B_x^s\|^2=\frac43(m_2-1/4),\quad
 d_1=\langle B_x^s,B_y^s\rangle=\frac83(m_3-m_2+1/8),\quad
 q_*=\frac4{\sqrt3}q_1 .
\]
Here $q_1=\langle L_0,B_1\rangle$ in Lemma~\ref{lem:vertex_moments}. For $\bar
m=I_x B_x^s+I_y B_y^s$ we have
\[
 \|\bar m\|_{C_e}^2=(b_0+d_1)/2,\qquad
 2\langle C_e m,\bar m\rangle=b_0+\langle N,B_x^s\rangle .
\]
In fact $C_e I_x D=(I_xD+I_yD)/2$ for each retained scalar $D$, and likewise at the other
end. Thus the mixed pairing is one fourth the scalar pairing of $M+M_1$ with
$B_x^s+B_y^s$. Use reversal and $\E[M\mid x]=B_x^s$.

The coupling of Lemma~\ref{lem:rows} gives
\[
 \alpha\langle C_e u_*,\bar m\rangle=q_* .
\]
To verify the normalization, put $U_x=I_x^*u_*$. By reversal and the row formula,
$\langle C_eu_*,\bar m\rangle=\langle U_x,B_x^s+B_y^s\rangle$. The first pairing
is $-\sqrt3 b_0$ by conditional centering. For the second, $\alpha U_x$ paired
with $B_y^s$ can be replaced by the uncorrected scalar sum divided by
$t_0=\sqrt{2\log E}$ minus $\alpha\sqrt3 S$, by the vanishing normalized
displacement in Lemma~\ref{lem:rows}. Its pairing is $q_*+\alpha\sqrt3 b_0$ by
Lemma~\ref{lem:first_move} and $\langle S,B_y^s\rangle=-b_0$. The labels do not
change this calculation: the two tests depend only on the underlying vertices.

Subtracting the pairing of the second error against $p_m B_x^s$ eliminates the unknown mixed term:
\[
 \alpha\langle C_e(u_*+2p_m m),\bar m\rangle
 -\alpha p_m\langle N+j_mM,B_x^s\rangle
 =q_*+\alpha p_m(1-j_m)b_0 .
\]
Test the first square against $r\bar m$ and the second against
$-rp_m B_x^s$, with the respective weights. Completing the squares
costs $2r^2\|\bar m\|_{C_e}^2/q$ and $r^2p_m^2\|B_x^s\|^2/V_2$,
respectively. Substitution gives the assertion.
\end{proof}

\begin{lemma}[Projections along the vertex walk]\label{lem:project_walk}
Use $I_*$ from Lemma~\ref{lem:first_move}. For the list
$\mathcal I$ below the matrices $C-D$ and
$\left(\begin{smallmatrix}K&N\\N^\top&D\end{smallmatrix}\right)$
are positive semidefinite. The unknown entries of $D$ satisfy the
recursion and the two positive semidefinite tests below at each
$j=1,\ldots,7$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:vertex_moments}, with one
common prefix index averaged at the end. Write
$b:=m_2-1/4$, $h_i:=m_{i+1}-m_i/2$,
$b_i:=h_{i+1}-h_i/2$ and $g_i:=u_{i+1}-u_i/2$. Here $b_0=b$
is distinct from the sign energy of Lemma~\ref{lem:first_move}.
Write $v:=\sqrt3/2$ and use the three types of vectors
\[
 V_{i0}:=F_i,\qquad V_{i1}:=L_i,\qquad
 V_{i2}:=U_{i+1}-U_i/2-F_i .
\]
Their raw Gram matrix $C$ has diagonal blocks
\[
 \begin{pmatrix}W&0&0\\0&I_*&l_1\\0&l_1&3/4-W\end{pmatrix}.
\]
In the block from $i$ to $j>i$, with $k:=j-i$, the first column is
\[
 (g_k,l_{k+1}-l_k/2,h_{k-1}-h_k/2-g_k)^\top
\]
and the other columns vanish. Indeed the last two types are
centered given the history through the current vertex and all
prefixes, by the freshness property. The remaining entries follow
by expanding the pairings in Lemma~\ref{lem:vertex_moments}.

Use planar color functions before taking their color inner
product. Let $P_i$ be pointwise orthogonal projection onto
$Jv_{x_i}$. All three types at $i$ lie in this line up to vanishing
errors. In particular
$F_i=(-1)^{i+1}vZ_iJv_{x_i}$ with $Z_i$ a convex average of actual
signs given the vertex and scalar prefix, zero sign on loops.
Write $D_{it,jr}:=\langle P_0 V_{it},P_0 V_{jr}\rangle$.
Thus $D_{0t,jr}=C_{0t,jr}$. In each diagonal block the last
two entries against $F_i$ still vanish. For $j>i$ the two columns
$r=1,2$ are again zero, because $P_0$ uses the initial vertex.
The diagonal block at $i=1$ is the raw block divided by four.
For $i>1$ leave $D_{i1,i1}$ and $D_{i2,i1}$ free, but use
\[
 D_{i2,i2}=3(1+(-1)^i m_i)/8-D_{i0,i0}.
\]
Indeed pointwise $q:=v_{x_0}\cdot v_{x_i}$ is $1$ or $-1/2$,
so $q^2=(1+q)/2$. On hits $U_{i+1}-U_i/2$ has squared length
$3/4$ along $Jv_{x_i}$, and after projection the two summands
$F_i,V_{i2}$ remain orthogonal.

Use in order the list $\mathcal I$ of $F_1,\ldots,F_7$ followed
by $(L_i,V_{i2})$ at $1\le i\le6$ in increasing order. We have
$C-D\succeq0$ on this list, by complementary projection. Also
append $P_0 V_{it}$ in list order to $F_0,L_0,U_1-U_0/2,B_0$.
The resulting positive matrix has blocks
\[
 \begin{pmatrix}K&N\\N^\top&D\end{pmatrix},\qquad
 K=\begin{pmatrix}W&0&W&b\\0&I_*&l_1&0\\W&l_1&3/4&b\\b&0&b&b\end{pmatrix}.
\]
The column $N_{j0}$ is $(g_j,l_{j+1}-l_j/2,h_{j-1}-h_j/2,b_j)^\top$
and the other columns vanish. This follows since the first four
vectors are already in the initial pointwise row.

Here $J$ denotes the quarter turn and $\xi_{10}:=\xi_{x_1x_0}$. Put $a:=Jv_{x_1}$, $c:=Ja$, $T:=ac^\top+ca^\top$ and
$M^s:=\E[\xi_{10}\mid x_1]$ with the expectation over
the preceding vertex. On a hit $Jv_{x_0}=-a/2+v\xi_{10}c$, so
\[
 P_0=3{\rm Id}/4-P_1/2-(v/2)\xi_{10}T.
\]
The Gaussian input at time one is standard given $x_0,x_1$.
Everything from time one on uses only that input, the new vertex
and fresh randomness. Thus in pairings between vectors in
$\mathcal I$ we may average $\xi_{10}$ to $M^s$, equal to the
outgoing sign mean by reversibility.

Define $Y_j:=-(4v/3)M^s T F_j$ and
$E_{it,j}:=\langle V_{it},Y_j\rangle$. The prediction entries
$E_{i0,j}$ are symmetric with $E_{10,1}=0$,
whereas $E_{it,j}=0$ for $t=1,2$ and $i\ge j$ by centering.
For $1\le i\le j$ we have
\[
 D_{it,j0}=\tfrac34 C_{it,j0}-\tfrac12 D_{(i-1)t,(j-1)0}
                     +\tfrac38 E_{it,j}
\]
by the preceding identity and stationarity. This supplies all
remaining entries. Write $A_{it,j}:=\langle P_1 V_{it},Y_j\rangle$.
Since $T$ exchanges the directions in and perpendicular to this
row,
\[
 A_{1t,j}=E_{1t,j},\qquad A_{it,1}=0,\qquad
 A_{i0,j}+A_{j0,i}=E_{i0,j}.
\]
For $t=1,2$ and $i\ge j$ we also have $A_{it,j}=0$:
the projection $P_1$, the multiplier $M^s T$ and the predictor
$F_j$ are known before the centered innovation at $i$, just as
in the argument for $E$. Leave the other entries of $A$ free.

Let $R_{it,jr}:=D_{(i-1)t,(j-1)r}$ and $Q:=C-R$. These are the
two Gram matrices obtained by projecting onto the row at time one
and its orthogonal complement. For each $1\le j\le7$ there is
$s_j\in[0,4b/3]$ with $s_1=4b/3$, $s_2=b/3$ and
\[
 \begin{pmatrix}Q&E_j-A_j\\(E_j-A_j)^\top&s_j\end{pmatrix}\succeq0,
 \qquad
 \begin{pmatrix}R&A_j\\ A_j^\top&4b/3-s_j\end{pmatrix}\succeq0.
\]

Indeed append the corresponding components of $Y_j$. Their
squared norms sum to at most $4b/3$ since
\[
 \|Y_j\|^2=\E_{\mathrm{joint}}[(M^s)^2 Z_j^2]
 \le\E_{\mathrm{joint}}[(M^s)^2]=4b/3.
\]
Increase the diagonals to use this total. For $j=1,2$ the
fraction of the norm squared in the complement is respectively
one and one quarter, since $T$ exchanges the axes and the
adjacent cosine is $-1/2$. For $Q$ drop the zero rows and
columns at $i=1$; the $R$ test for $j=1$ is redundant.

All Gram calculations use bounded-degree local moments. Here
$1-Z_j^2$ is the variance of the chosen sign under the prefix
weights plus the weight of loops. Expanding the variance as
squared differences proves positivity also after multiplying by
$(M^s)^2$. Each monomial uses fewer than 20 vertices. Write each
$L_i$ by the truncated inverse of Lemma~\ref{lem:rows} with coefficient norm at most $2^n$ times its scalar norm.
The mean squared norms are bounded by $I_*\le H$ and all convex averages
of actual signs have absolute coefficient sum at most one. Thus
the errors from the color moments are at most
$\operatorname{poly}(n)2^{2n}2^{-90n}=o(1)$ in mean, with
$o(1)$ row normalization and truncation errors by the same lemma.
On loops the squared norms of the Gaussian predictors have
vanishing integral by the fourth moment bound in Lemma~\ref{lem:first_move}
and Cauchy--Schwarz. This holds also on a loop at a different
time. Pass to the limit at fixed mesh first. No joint distribution
on all colors is required. All the additional entries are bounded by Cauchy--Schwarz
since $I_*\le H<8$.
\end{proof}

\subsection{Joint projections along the walk}

\begin{lemma}[Joint projections of the walk and the residuals]\label{lem:joint_projections}
In Lemma~\ref{lem:project_walk}, the projections of all three types admit common positive semidefinite extensions of order $35$. The two complementary diagonal blocks satisfy the three inequalities and the sign identity below.
\end{lemma}
\begin{proof}
Use the notation of Lemma~\ref{lem:project_walk}. In particular $P=P_1$ is the pointwise row projection at time one, $P^\perp=I-P$, $T$ exchanges its two axes, $m=M^s$ is the conditional incoming sign mean, and $v=\sqrt3/2$. For all nineteen indices $a=(i,t)$ of $\mathcal I$ put
\[
 Y_a=-\frac{4v}{3}m T V_a,\qquad
 A_{ab}=\langle P V_a,Y_b\rangle,\qquad
 D^+_{ab}=\langle P^\perp Y_a,P^\perp Y_b\rangle,\quad
 D^-_{ab}=\langle P Y_a,P Y_b\rangle .
\]
Type zero gives the previous $Y_i$. These operators and names are local to this calculation. Since $T$ is symmetric and $P T=T P^\perp$, we have $\langle P^\perp V_a,Y_b\rangle=A_{ba}$. With $R,Q$ the two Grams from projection onto $P,P^\perp$, respectively, impose
\[
 \begin{pmatrix}Q&A^\top\\ A&D^+\end{pmatrix}\succeq0,\qquad
 \begin{pmatrix}R&A\\ A^\top&D^-\end{pmatrix}\succeq0 .
\]
In the first matrix delete the three rows and columns of $P^\perp V_{1t}$, and in the second delete the three of $P Y_{1t}$. They vanish since the vectors $V_{1t}$ belong to the row at one. Each remaining matrix is a Gram matrix of order 35.

For $a=(i,t),b'=(j,r)$ retain the original $A_{ab'}$ when $r=0$. For $r\ne0$ this entry vanishes if $i<j$ or $i=j,t=0$; it also vanishes if $i>j,t\ne0$. Indeed the later centered vector has conditional mean zero given the vertex and prefix history; the multiplier $mT$ and $P$ depend only on the vertex at time one. If $i>j,t=0$, use $E_{jr,i}-A_{b'a}$ by the two complementary projections. At the same time $i=j$ with $tr\ne0$ use
\[
 A_{ab'}=\frac43\left(D_{it,ir}-\frac34 C_{it,ir}
                 +\frac12 D_{(i-1)t,(i-1)r}\right).
\]
In fact apply the pointwise identity for $P_0$ from Lemma~\ref{lem:project_walk}. Averaging the previous sign given the time-one vertex is valid also for the same-time products since the remaining walk is independent of the preceding vertex given this vertex. Thus the parentheses equal $3(A_{ab'}+A_{b'a})/8$. The two terms are equal since both untransformed vectors are multiples of the same pointwise color direction. This argument does not center a product of innovations.

For each $D^\pm$, set the entries with $i<j,r\ne0$ and those with $i=j$ and just one nonzero type equal to zero by the same conditional centering. Use symmetry. For each $i\le6$ impose
\[
 D^+_{i0,i0}+D^+_{i2,i2}=s_i,\qquad
 D^-_{i0,i0}+D^-_{i2,i2}=4b/3-s_i.
\]
Here we choose the previously allowed $s_i$ to be the first sum. Indeed the two terms of $V_{i0}+V_{i2}=U_{i+1}-U_i/2$ are orthogonal even after the common transformation and either projection. The untransformed sum has length $v$ pointwise on hits. Thus the sum of the four entries is $(4v/3)^2v^2\E_{\rm joint}[m^2]=4b/3$. At time one all this energy is in $D^+$. At time two the squared cosine with the time-one row is exactly $1/4$, so $s_2=b/3$. At time seven define $s_7$ using the residual too, without adjoining the residual to the matrices. This gives all previously required upper bounds. The rest of the two new diagonal blocks are free.

There are three more positive semidefinite tests. With $\mathcal I_2$ the three indices at time two, we have
\[
 (3D^+-D^-)_{\mathcal I_2,\mathcal I_2}\succeq0,\qquad
 \tfrac43 R-D^+\succeq0,\qquad
 \tfrac43 Q-D^-\succeq0.
\]
In the last matrix omit the three zero coordinates at time one. The first matrix is actually zero. Indeed a linear combination of the three vectors at time two lies in a line whose squared projection onto the preceding row is one quarter of its squared norm. After applying $T$ the parallel and perpendicular parts exchange places, and both receive the same scalar multiplier. For the second test put $V=\sum c_aV_a$. Its quadratic form is
\[
 \frac43\E_{\rm joint}[(1-m^2)\|P V\|^2]\ge0.
\]
For the third replace $P$ by $P^\perp$. For each vertex at time one the factor $1-m^2$ is the conditional variance of a sign plus any loop probability. It is a convex average of nonnegative multiples of squared differences of two possible incoming signs, plus the loop term. Multiplying by the squared norm therefore requires only the local positive semidefinite moment condition. All entries use only a bounded increase in the degree of these moments. Apply the same truncated inverse and loop estimates as in Lemma~\ref{lem:project_walk}; the sign averages have coefficient sum at most one, and the second moments of the linear row predictions are bounded. This also gives the uniform bound $|\langle P Y_a,P Y_{b'}\rangle|,|\langle P^\perp Y_a,P^\perp Y_{b'}\rangle|\le4H/3<10$ by the last two tests and Cauchy--Schwarz.

Finally there is an exact identity involving the next prediction:
\[
 A_{10,20}+A_{12,20}=2b_1,\qquad b_1=m_3-m_2+1/8.
\]
Indeed write $a=Jv_{x_1}$, $c=Ja$, $a_2=Jv_{x_2}$ and $\xi=\xi_{x_1x_2}$. On a hit we have
\[
 V_{10}+V_{12}=U_2-U_1/2=v\xi a,\qquad
 a_2=-a/2+v\xi c,\qquad B_1=vma.
\]
The last formula uses reversibility. Write $F_2=f a_2$ with its signed scalar coefficient $f$. Since $Ta=c$ and $\xi^2=1$, we have pointwise
\[
 P(V_{10}+V_{12})\cdot Y_{20}
 =-\tfrac{4v^2}{3}m\xi f(c\cdot a_2)
 =-\tfrac{4v^3}{3}mf=-vmf=2B_1\cdot F_2.
\]
No independence between $\xi$ and $f$ is used. The same bounded-sign and loop estimates apply. The time-two input is standard conditional on the vertex history, so averaging the right side gives $2\langle B_1,B_2\rangle=2b_1$. Add the scalar blocks $z,-z$ in that order, where $z=A_{10,20}+A_{12,20}-2b_1$.
\end{proof}

\begin{lemma}[Conditioning the preceding prediction on the middle vertex]\label{lem:middle}
Use the notation of Lemma~\ref{lem:joint_projections}. The projection of the conditional mean of $B_1$ at time two has squared norm at most $b/4$. The row and complementary Gram matrices extend to orders $22$ and $19$, respectively.
\end{lemma}
\begin{proof}
The same two-row calculation determines a squared norm from the predictions one step further on. Let $P_2$ denote the row projection at time two and write
\[
 D_*=\E[B_1\mid x_2],\qquad
 p_j=\langle P_2D_*,F_{j+1}\rangle\quad (1\le j\le6).
\]
Here the conditional mean averages the walk, retaining the color functions. We have
\[
 p_1=b_1,\qquad
 p_j=\tfrac38(A_{10,(j+1)0}+A_{12,(j+1)0})+\tfrac14 b_j\quad (2\le j\le6).
\]
Indeed $P_2 B_1=-vm a_2/2$ on a hit. Thus
\[
 -m\xi c=-\frac m v(a_2+a/2)=\tfrac83 P_2B_1-\tfrac23 B_1 .
\]
The left side paired with $F_{j+1}$ gives exactly the sum of the two $A$ entries by the definition of $Y$. The input at time two given the vertex history is standard, and the future uses only this input, $x_2$ and fresh randomness. Hence the expectation of $P_2B_1$ given $x_2$ may be taken before pairing with $F_{j+1}$. The unprojected pairing is $b_j$ by Lemma~\ref{lem:vertex_moments}. For $j=1$ the prediction is already in the second row, giving the first identity.

In particular
\[
 \|D_*\|^2=b_2,\qquad \|P_2D_*\|^2=p_2,\qquad p_2\le b/4.
\]
To see the first two assertions, put $g=(T_{\rm v}-1/2)f$ with $T_{\rm v}$ the negative vertex transition of Lemma~\ref{lem:vertex_moments}, not the exchange of axes. Then $B_i=(-1)^i g(x_i)$. By reversibility and freshness,
\[
 D_*=(T_{\rm v}g)(x_2)=\E[B_3\mid x_2]=\E[F_3\mid x_2].
\]
Consequently $\|D_*\|^2=\langle B_1,B_3\rangle$ and $p_2=\langle P_2D_*,D_*\rangle$. The last bound follows by conditional projection from $\|P_2 B_1\|^2=b/4$. These arguments use only averages of vertex fields with the local color inner product. The conditional projection inequalities follow by averaging squared differences; all new factors involve only a bounded number of vertices, with the same negligible loop and truncation errors as above.

The same conditioning yields a larger family of constraints. Work at time one and set
\[
 G_i=-(T_{\rm v}^i g)(x_1),\quad
 c_{ik}=\langle P_1G_i,P_1G_k\rangle\quad (0\le i,k\le6,\ i+k\le8).
\]
The conditional mean of $F_{k+1}$ given $x_1$ is $G_k$, since after conditioning on the vertex history the current input is standard and each vertex step averages by $-T_{\rm v}$. Both other types average to zero. By self-adjointness,
\[
 \langle G_i,G_k\rangle=b_{i+k},\qquad
 \langle U_1,G_i\rangle=h_i .
\]
Consequently $c_{ik}=c_{ki}$, $c_{0k}=b_k$ since $G_0=B_1$, and $c_{1k}=p_{k+1}$ for $0\le k\le5$ by the preceding calculation with time two as origin. In that comparison $G_1$ and the predictions acquire the same alternating sign under a one-step translation. The entry $c_{16}$ and the five entries $c_{2k}$, $2\le k\le6$, are left free. All six have absolute value at most $b$ by contraction and Cauchy--Schwarz.

Append three tests, in this order.

Append $P_1G_i$, $i=0,1,2$, to the vectors of $R$. The new diagonal block has entries $c_{ik}$ and the column for $i$ against $V_{jt}$ projected onto the row is $c_{i,j-1}$ for $t=0$ and zero otherwise.

Append $U_1,(I-P_1)G_1,(I-P_1)G_2$ to the vectors of $Q$. The first new column has entries $h_{j-1}$ at type zero and zero otherwise. Its diagonal is one and the entries against the other new columns are $h_i$. The two remaining columns against the old rows have entries $b_{i+j-1}-c_{i,j-1}$ at type zero and zero otherwise. Their own block has entries $b_{i+k}-c_{ik}$.

Take the scalar $b/4-c_{11}$.

The first two tests are Gram matrices by the conditional mean identity, and the last is the bound on $p_2$. Their orders are $22,19,1$.
\end{proof}

\begin{lemma}[The same sign mean in two projections]\label{lem:sign_column}
In Lemma~\ref{lem:middle} the same seven pairings with $B_1$ determine extensions of the two Gram matrices below to orders $24$ and $36$.
\end{lemma}
\begin{proof}
In the notation of Lemmas~\ref{lem:joint_projections} and~\ref{lem:middle} put $e_j=\langle B_1,Y_{j0}\rangle$ for $1\le j\le7$. We have $e_1=0$ since $T$ sends the row to its orthogonal complement. Initially leave the other six entries free, subject to the weighted vertex identities below. They have absolute value at most $\sqrt{4bW/3}<10$ by Cauchy--Schwarz and the two contraction inequalities.

First append $P_0B_1$ to the vectors $F_0,L_0,U_1-U_0/2,B_0$ followed by the nineteen $P_0V_{jt}$ of Lemma~\ref{lem:project_walk}. The new diagonal is $b/4$, and the first four entries are
\[
 (f_1,q_1,-b/2,b_1).
\]
Indeed the first four vectors are already in the initial row, $\langle U_1,B_1\rangle=0$, $\langle U_0,B_1\rangle=h_1=b$, and the two adjacent rows have squared cosine $1/4$. The remaining entries are zero for $t\ne0$, and at type zero we have
\[
 \langle P_0B_1,P_0 F_j\rangle=b_{j-1}/4+3e_j/8.
\]
To see this, use $P_0=3I/4-P_1/2-(v/2)\xi_{10}T$ and $P_1B_1=B_1$. Conditional on the vertex at time one, the fresh standard input and subsequent choices do not depend on the preceding vertex. Thus we may replace $\xi_{10}$ by $m$, and $\langle B_1,F_j\rangle=b_{j-1}$ gives the formula.

Next append $B_1$ itself to the second matrix of order 35, with diagonal blocks $R,D^-$. The new diagonal is $b$. The entries against $P_1V_{jt}$ are $b_{j-1}$ at type zero and zero otherwise. Against the remaining $P_1Y_{jt}$ they are $e_j$ at type zero and zero otherwise. All zero entries for the other two types in both tests follow by centering at time $j$, since the additional factors only use the first two vertices. The two matrices are therefore Gram matrices of orders 24 and 36, with the same negligible errors as in Lemma~\ref{lem:project_walk}.
\end{proof}

\begin{lemma}[A joint test across time lags]\label{lem:lag}
The projected matrix of order $24$ in Lemma~\ref{lem:sign_column} extends to order $26$. The nineteen walk vectors and their seventy products with earlier sign means have the positive semidefinite Gram matrix specified below.
\end{lemma}
\begin{proof}
Use the notation of Lemma~\ref{lem:joint_projections}. First extend the
order-24 Gram matrix with $P_0B_1$ by the two fields $P_0G^0_k$,
$k=1,2$, where $G^0_k=(T_{\rm v}^kg)(x_0)$. The new column for
$k$ against its first four rows is $(b_k,0,b_k,b_k)^\top$, against
$P_0V_{it}$ is $c_{ki}$ for $t=0$ and zero otherwise, and against
$P_0 B_1$ is $c_{k1}$. The new two-by-two block has entries $c_{kj}$.
Extend $c_{ki}$ to $i=7$ by the same definition, with two additional
free entries $c_{17},c_{27}$. These formulas follow by taking
conditional means given $x_0$ exactly as at $x_1$; all alternating
signs change together. The two new entries have magnitude at most $b$.

Let $a_h=Jv_{x_h}$, $c_h=Ja_h$, and $m_h$ be the mean of
$\xi_{x_hy}$ over one move from $x_h$, retaining the color functions.
Thus $B_h=(-1)^{h+1}v m_h a_h$ by reversibility, with $v=\sqrt3/2$.
For each $1\le h\le d$ with $d=7$, take the additional vectors
\[
 W_{h,it}=(4v/3)m_h J V_{it},\qquad i\ge h,
\]
with types $t$ in $\{0,1,2\}$, $i\le6$ for
nonzero types and $i\le7$ for type zero. All operations here are
pointwise, before the local color inner product. Impose the joint Gram
matrix of the original nineteen $V_{it}$ in their original order,
followed by the new vectors in lexicographic order $(h,i,t)$.

Here are its entries. In expressions with the common starting vertex
$h$, translate each time index by $1-h$ in the previously defined
matrices $A,D^\pm$. This is valid by stationarity since both vector
factors acquire the same alternating sign. For $i\ge h$,
\[
 \langle V_{it},W_{h,jr}\rangle=A_{it,jr}-A_{jr,it}.
\]
Indeed relative to $(a_h,c_h)$ the quarter turn takes coordinates
$(x,y)$ to $(-y,x)$, whereas the exchange in the definition of $A$
takes them to $(y,x)$ and has the opposite multiplier. If $i<h$,
this entry is zero for $r\ne0$ by centering at time $j$; otherwise
leave it free depending on $(h-i,t,j-h)$. For equal multipliers
the new Gram entries are $D^+_{it,jr}+D^-_{it,jr}$, since $J$ and
the exchange are both isometries.

For $h<l$ the entry is
\[
 \langle W_{h,it},W_{l,jr}\rangle=
 \tfrac43\E_{\rm joint}[m_hm_l(V_{it}\cdot V_{jr})].
\]
It depends only on $l-h$ and the unordered pair
$\{(i-h,t),(j-h,r)\}$. Indeed both multipliers have already been
included in this product, and the dot product is symmetric. This
entry vanishes if the strictly later vector has nonzero type, or
if both times agree and exactly one type is nonzero. In both cases
the two multipliers are known by the time of that centered vector.
At a common time $i\ge l$ the sum of the entries for $t=r=0$ and
$t=r=2$ is $z_{l-h}:=\E_{\rm joint}[m_hm_l]$. This uses
$\|V_{i0}+V_{i2}\|^2=3/4$ on a hit and the mixed entries just shown
to vanish. We have
\[
 z_0=4b/3,\qquad z_1=8b_1/3,\qquad z_2=16c_{11}/3.
\]
The first two identities follow by pairing $B_h$ with itself and
$B_{h+1}$, since adjacent color vectors have dot product $-1/2$.
For the third, on hits $P_2B_1=-v m_1 a_2/2$. Its conditional
mean given $x_2$ has squared norm $c_{11}$ after averaging. Given
$x_2$, the preceding and following vertices are independent draws
from the same transition, by reversibility and the standard input
given the vertex history. Hence
$c_{11}=(3/16)\E_{\rm joint}[m_1 m_3]$. Only the walk is
averaged here, before taking the color inner product. Leave the
remaining entries and any further $z_k$ free subject to these rules. At equal times we retain separate free entries for the two orders of types 1 and 2 with different multipliers, a relaxation of their equality.

All new vector norms squared are at most $4H/3<10$ by the same
variance argument as for the two projected sign-mean Grams; thus the
new mixed entries have magnitude less than ten. Each $|z_k|\le1$.
The mean sign is a convex average, and every additional product
requires at most two extra neighboring vertices. The fixed-mesh
loop and truncation estimates of Lemma~\ref{lem:project_walk} therefore
apply. No law of colors on the whole graph is invoked.
\end{proof}

\begin{lemma}[Projection before the common multiplier]\label{lem:before_multiplier}
In Lemma~\ref{lem:lag}, projecting the products with the first sign mean onto the two initial axes gives positive semidefinite matrices of orders $45$ and $38$.
\end{lemma}
\begin{proof}
Use all three types, in the original order of the list of nineteen
vectors. Write $W_a=W_{1,it}$ at $a=(i,t)$, and set $K=D^++D^-$.
Enlarge the order-26 Gram matrix from the previous argument by
adjoining the nineteen $P_0 W_a$. Also impose the Gram matrix of
the nineteen $(I-P_0)V_a$ followed by the nineteen $(I-P_0)W_a$.
The two resulting orders are $45$ and $38$. We have
\[
 M_{ab}:=\langle P_0V_a,P_0W_b\rangle
 =\tfrac14(A_{ab}-3A_{ba})-\tfrac38(D^+_{ab}-D^-_{ab}).
\]
Indeed given the time-one vertex the input and remaining evolution
do not depend on the preceding vertex. In the frame $(a_1,c_1)$ the
conditional mean of $P_0$ is
\[
 \begin{pmatrix}1/4&-vm_1/2\\-vm_1/2&3/4\end{pmatrix}.
\]
For coordinates $(x_b,y_b)$ of $V_b$, the coordinates of $W_b$ are
$(4v/3)m_1(-y_b,x_b)$. Multiplying out gives the formula, using
$A_{ab}=-(4v/3)\E_{\rm joint}[m_1 x_a y_b]$ and
$(4v/3)^2=4/3$.

Write $N$ for the Gram matrix of $P_0 W_a$. Its entries vanish
when the strictly later vector has nonzero type or when the times
coincide and exactly one type is nonzero, by conditional centering.
At time one use $N_{1t,1r}=3K_{1t,1r}/4$, since $W_{1,1t}$
is perpendicular to the time-one row and adjacent rows have squared
cosine $1/4$. Leave the other entries free. The order-38 matrix is
thus
\[
 \begin{pmatrix}
 C-D&A-A^\top-M\\
 (A-A^\top-M)^\top&K-N
 \end{pmatrix}.
\]
For the order-45 matrix the remaining pairings against $P_0W_{1,jr}$
are zero if $r\ne0$, by centering. For $r=0$ the first two are the
same pairings of $F_0,L_0$ with $W_{1,j0}$ as in the unprojected
lag test, using stationarity to translate both times by one.
Where a translated time would exceed the list, introduce the
corresponding free entry by the same rule. The third is
\[
 \langle U_1-U_0/2,W_{1,j0}\rangle=b_{j-1}-e_j/2.
\]
Indeed $\E[U_0\mid x_1]=U_1/2+B_1$,
$\langle U_1,W_{1,j0}\rangle=4b_{j-1}/3$ since $c_1=U_1$, and
$\langle B_1,W_{1,j0}\rangle=e_j$ since $B_1$ lies in the first
axis. Leave the four other pairings, with $B_0,P_0B_1,P_0G^0_1,P_0G^0_2$,
free. Each additional coordinate has magnitude less than ten by
the same norm bounds; all products use only the local moments used
in the preceding calculation.
\end{proof}

\begin{lemma}[Two adjacent multipliers in the same projections]\label{lem:adjacent_means}
The two order-$35$ matrices in Lemma~\ref{lem:joint_projections} each extend to a positive semidefinite matrix of order $51$ using the next sign mean.
\end{lemma}
\begin{proof}
For a type-time index $a=(i,t)$ with $i\ge2$ put $a^-=(i-1,t)$.
Use both order-35 matrices in the joint projection argument, first
the one with $R,D^-$, then that with $Q,D^+$. Append respectively
the vectors $P_1W_{2,a}$ and $(I-P_1)W_{2,a}$ for the sixteen such
indices in list order. Include both enlarged Gram matrices, of order
51 each.

Here are their entries in terms of $M,N,K$ from the preceding test.
The new diagonal blocks have entries $N_{a^- b^-}$ and
$(K-N)_{a^- b^-}$ respectively, by translating one time step.
The entries with the old projected $V_a$ are $M_{a^- b^-}$ and
$(A-A^\top-M)_{a^- b^-}$ respectively when $i\ge2$. For $i=1$
use the unprojected lag entry $\langle V_{1t},W_{2,b}\rangle$ in
the first matrix; that row is absent in the second.

The lag matrix determines $Z_{ab}:=\langle W_{1,a},W_{2,b}\rangle$. Put
$O_{ab}=\langle P_1W_{1,a},P_1W_{2,b}\rangle$.
Since $P_1Y_a=P_1W_{1,a}$ and
$(I-P_1)Y_a=-(I-P_1)W_{1,a}$, the entries against the old projected
$Y_a$ are $O_{ab}$ and $O_{ab}-Z_{ab}$ respectively.
Here $O_{ab}=0$ for $i=1$; otherwise it is symmetric in $a,b$
since both multipliers are scalar factors on the same projected
quarter turns. It vanishes when the strictly later vector has nonzero
type, or at equal times with exactly one nonzero type, by centering.
At $i=j=2$ use $O_{ab}=3Z_{ab}/4$ since the two vectors are
perpendicular to the row at two, which has squared cosine $1/4$
with the row at one. Leave the other entries free. All coordinates
obey the same norm bounds as before.
\end{proof}

\begin{lemma}[The delayed sign moments and the weighted vertex field]\label{lem:delayed}
The delayed sign moments of Lemma~\ref{lem:lag} satisfy the five identities below. The two moment matrices and the extension by the weighted vertex field are positive semidefinite.
\end{lemma}
\begin{proof}
In this paragraph write $m(x)$ for the conditional mean of the
outgoing sign at $x$, and $m_i$ for the scalar moments of the
signed vertex walk. Keep $z_i=\E_{\rm joint}[m(x_1)m(x_{i+1})]$
as in Lemma~\ref{lem:lag}. We have, for $2\le i\le6$,
\[
 \sum_{t=0,2}(A_{it,(i+1)0}-A_{(i+1)0,it})=3z_i/4 .
\]
Indeed pair $U_{i+1}-U_i/2$ with $W_{1,(i+1)0}$. Given the vertex
history through $i+1$ the conditional mean of $F_{i+1}$ is
$B_{i+1}$, and $(4v/3)JB_{i+1}=m(x_{i+1})U_{i+1}$. On a hit the
scalar product of the first vector with $U_{i+1}$ is $3/4$.
Use each identity in both directions. The unsigned vertex walk
$P_{\rm v}$ is a self-adjoint contraction and
$z_i=\langle m,P_{\rm v}^i m\rangle$, with the stationary vertex
average and the color inner product. Hence impose also
$(z_{i+j})_{0\le i,j\le3}\succeq0$ and
$(z_{i+j}-z_{i+j+2})_{0\le i,j\le2}\succeq0$.

There is a further constraint on the diagonal sums $s_j$ of the
projected sign-mean Gram matrices. Adjoin to
$(m_{i+j})_{0\le i,j\le5}$ the column and diagonal (here $h_i$ is local to the weighted test)
\[
 h_i=(-1)^i(2s_{i+1}-4b/3),\qquad D^+_{10,10}.
\]
To see this, work at time one and take the signed-transition powers
of the field $U_1$ together with $m(x_1)^2 U_1$. For
$q=v_{x_1}\cdot v_{x_{i+1}}$ before taking the color average,
the definition gives
$s_{i+1}=\E_{\rm joint}[m(x_1)^2 q^2]$: add the predictor
and its residual before squaring, using conditional centering and
the projection onto the time-one row. Now $q^2=(1+q)/2$, giving
the claimed column. The last squared norm is at most
$D^+_{10,10}=\E_{\rm joint}[m(x_1)^2 Z_1^2]$
since $Z_1$ is the scalar sign predictor given the vertex and
prefix, whose conditional mean given the vertex is $m(x_1)$.
For this Jensen step average squared differences of the predictors
multiplied by $m(x_1)$; each product is a bounded combination of
products of two signs. All Gram identities therefore use only
bounded-degree local moments, with the same negligible errors on
loops and under normalization as before.
\end{proof}

\begin{lemma}[Equality for the sign-mean column]\label{lem:sign_identity}
The column of Lemma~\ref{lem:sign_column} is determined by the diagonal sums $s_i$ of Lemma~\ref{lem:joint_projections}.
\end{lemma}
\begin{proof}
Use the notation $h_i=(-1)^i(2s_{i+1}-4b/3)$ of the weighted vertex
test also at $i=6$. For $2\le j\le6$ impose in both directions
\[
 e_j=\tfrac12 h_{j-1}-h_j.
\]
Indeed $a=Jv_{x_1}$, $c=Ja=U_1$ and $B_1=v m(x_1)a$. Hence
\[
 \begin{aligned}
 e_j&=\langle B_1,Y_{j0}\rangle
   =-\E_{\rm joint}[m(x_1)^2 U_1\cdot F_j]\\
    &=-\E_{\rm joint}
      [m(x_1)^2 U_1\cdot(U_{j+1}-U_j/2)]
    =-h_j+\tfrac12 h_{j-1}.
 \end{aligned}
\]
The second equality uses $Ta=c$ for the exchange of axes and
$4v^2/3=1$. The third uses freshness at $j$ since the weighted
factor is known given the vertex history, and the last uses the
weighted vertex calculation at the two lags. This involves the
square of a sign mean inside each color average, not the square
of a color average.
\end{proof}

\begin{lemma}[A telescoping identity for the projected powers]\label{lem:projected_powers}
The entries $e_j$ of Lemma~\ref{lem:sign_column} are weighted sums of entries of $D^+$ and $D^-$ in Lemma~\ref{lem:joint_projections}.
\end{lemma}
\begin{proof}
The same $e_j$ has another expression. For $2\le j\le7$ we have
\[
 e_j=\tfrac34\sum_{i=1}^{j-1}2^i
       \sum_{t\in\{0,2\}}(D^+_{it,j0}+D^-_{it,j0}).
\]
Indeed
\[
 2^{j-1}U_j=U_1+\sum_{i=1}^{j-1}2^i(V_{i0}+V_{i2}).
\]
Take the inner product with $m(x_1)^2F_j$. The left side vanishes
since $F_j$ is in the row perpendicular to $U_j$. The first term
on the right gives $-e_j$, and the remaining terms give the displayed
sum by the isometry of the exchange of axes and $(4v/3)^2=4/3$.
All new products have the same bounded degree as the lag Gram entries.
Impose each identity by the two scalar tests in opposite directions.
\end{proof}

\begin{lemma}[The two coordinates of the telescoping identity]\label{lem:two_coordinates}
The diagonal sums in Lemma~\ref{lem:joint_projections} satisfy the following fifteen further identities with the projected products.
\end{lemma}
\begin{proof}
Take the frame $a=Jv_{x_1}$ and $c=Ja=U_1$. For $2\le j\le7$
put $k=j-1$ and write
\[
 U_j=2^{-k}U_1+\sum_{i=1}^k 2^{i-k}(V_{i0}+V_{i2}).
\]
Write $x,y$ for its coordinates in the frame, and $q=v_{x_1}\cdot
v_{x_j}$. Thus $y=(-1)^{j+1}q$, $y^2=q^2=(1+q)/2$ and
$s_j=\E_{\rm joint}[m(x_1)^2y^2]$. Put $z=U_{j+1}\cdot c-y/2$
for $j\le6$. Then
\[
 \begin{aligned}
 \tfrac43(s_{j+1}-s_j/4)
 &=4b/3-s_j-\tfrac43 2^{-k}e_j
 +\sum_{i=1}^k 2^{i-k}\sum_{t\in\{0,2\}}D^-_{it,j0}.
 \end{aligned}
\]
Indeed expand $(y/2+z)^2$. On a hit $z^2=3(1-y^2)/4$ since the
increment is perpendicular to $U_j$ and has length $v$. In the
mixed term the residual at $j$ averages to zero by conditional
centering. Expand $y$ by the telescoping identity, using
$\E_{\rm joint}[m(x_1)^2 c\cdot F_j]=-e_j$ for the
initial term. The other products use $D^-$ since exchange of
axes sends the $c$ component to the row at time one.

For $3\le j\le7$ put $p_j=(2/3)(-1)^j b_k$. We have
\[
 \begin{aligned}
 \sum_{i=1}^k2^{i-k}\sum_{t\in\{0,2\}} A_{it,j0}
   &=z_k/2+p_j,\\
 \sum_{i=1}^k2^{i-k}\sum_{t\in\{0,2\}} A_{j0,it}
   &=-z_k/2+p_j+\tfrac43 2^{-k} b_k .
 \end{aligned}
\]
Indeed each left side pairs one component of $U_j-2^{-k}U_1$
with the opposite component of $F_j$, multiplied by $-(4v/3)m(x_1)$.
Given the vertex history through $j$, replace $F_j$ by
$B_j=-v m(x_j)J U_j=v m(x_j)(ya-xc)$. Thus the two expressions
are the joint averages of $m(x_1)m(x_j)$ times $x^2$ and
$-y(y-2^{-k})$, respectively. Since
$B_1\cdot B_j=(3/4)m(x_1)m(x_j)y$ and
$\langle B_1,B_j\rangle=b_k$, substitution gives both identities.
The same negligible errors as before apply. Insert the first family
in order of increasing $j$, then the two remaining identities at
each successive $j$, always in both directions.
\end{proof}

\begin{lemma}[Conditioning before the second move]\label{lem:second_move}
The matrix $\mathcal R$ of Lemma~\ref{lem:terminal_test} extends to order eight. Conditioning the first multiplier in Lemma~\ref{lem:lag} gives two positive semidefinite matrices of orders $83$ and $16$.
\end{lemma}
\begin{proof}
In the order-six test $\mathcal R$ of Lemma~\ref{lem:terminal_test}, the
vectors in order are $F_0,L_0,U_1-U_0/2,Y,B_0,P_0B_1$. Append
$P_0G^0_i$, $i=1,2$, with columns
\[
 (b_i,0,b_i,c_{i1},b_i,c_{i1})^\top
\]
against the six original vectors, and bottom block $(c_{ij})$.
Indeed, these fields lie in the initial row and are known given
the edge, so the conditioning and projection defining $Y$
preserve their pairings with $F_1$. All other entries follow by
conditioning on $x_0$ as in the order-26 test. The same enlargement
of the diagonal of $Y$ is valid.

In the order-89 lag matrix delete all six entries of the vector
list with time index one. In this paragraph $m_h$ denotes the
sign mean at time $h$, not a scalar vertex moment. In the remaining
sixteen vectors with multiplier $m_1$ replace it by
$\bar m_1:=\E[m_1\mid x_2]$, averaging the preceding vertex
but retaining the color functions. Given $x_2$ the fresh input
has standard law independent of the preceding vertex history,
and the suffix uses just that input, the vertex and fresh randomness.
Thus every pairing involving at most one such factor is unchanged.
The order-83 matrix is a Gram matrix. Also impose the difference
of the original and new sixteen-by-sixteen principal blocks: it is
positive semidefinite by conditional Jensen, or by taking the Gram
matrix of the differences.

In the new sixteen-by-sixteen block set an entry to zero when
the strictly later type is nonzero or at equal times exactly one
type is nonzero. This follows by the same conditional centering as
in the lag matrix. At equal times where type two is present the
sum of the type-zero and type-two diagonals is
\[
 \E_{\rm joint}[\bar m_1^2]
 =\E_{\rm joint}[m_1m_3]=16c_{11}/3.
\]
The first equality uses the two independent moves from $x_2$
by reversibility; the diagonal sum uses the same identity as
for $z_0$. Keep the other upper triangular entries free, imposing
symmetry. The same bounds on the norms hold by contraction.
All the new averages are over a fixed number of moves and the
same local color estimates apply.
\end{proof}

\section{List rounding and the vertex walk}
\label{sec:list_rounding}

\subsection{The list rounding procedure}

\begin{theorem}[Lists from several vertices]\label{thm:list_gain}
Put $H:=7.356187$, $E:=n^{1/H}$ and $\zeta:=10^{-6}$.
Use the grids and rates $R(l)$ of Lemma~\ref{lem:list_binary},
together with the rates of Lemma~\ref{lem:list_projected} on
$\mathcal L_3$. Put
\[
 p_l:=l/(1+l)+\zeta,\qquad
 g_l:=1-(H-1+\zeta)/R(l).
\]
Use every ordered tuple of at most $L_0$ vertices and every assignment
of colors to it of probability at least $\eta>0$, for fixed constants
as in Lemma~\ref{lem:list_order}. Form a list for each color, consisting
of all vertices whose conditional probability of this color is at least
$p_l-\zeta/2$. If such a list for $g_l>0$ has more than $E^{H-g_l}$
vertices then we can obtain $E^{H-1-o(1)}$ independent vertices with
high probability in randomized polynomial time. The same conclusion
holds for lists of vertices of conditional probability above $1/2$
and size at least $E^{H-1}$ and for the additional tests of
Lemmas~\ref{lem:list_round} and~\ref{lem:list_adaptive}, including the additional points of
Lemma~\ref{lem:mixed_rates}.
By the list size bounds we mean the corresponding bounds for all these tests.
\end{theorem}
\begin{proof}
Allow repeated vertices. The lists above $1/2$ are independent by
exclusion. For each other ordinary list, thin its color indicators
to marginal $l/(1+l)$ and use Lemma~\ref{lem:list_binary}.
We have
\[
 (H-g_l)\frac{R(l)}{1+R(l)}=H-1+\frac{\zeta}{1+R(l)}.
\]
Thus a sufficiently small fixed exponent loss is admissible.
Conditioning costs at most $L_0$ in each factor of a moment
pairing and increases the perturbation by at most a constant
times a polynomial in $n$. Use one thinning coin per vertex, also
at repeated occurrences. The resulting quadratic forms are
averages of forms with the coins fixed. The additional tests use
only one more level of conditioning before the indicator procedure,
as proved in Lemmas~\ref{lem:list_round} and~\ref{lem:list_adaptive}.
At the additional binary and contrast points, the same arguments apply with the rates verified in Lemma~\ref{lem:mixed_rates}. All order requirements are fixed by Lemma~\ref{lem:list_order}. There
are $O(n^{L_0})$ tuples. Amplify each call and retain the largest
verified set.
\end{proof}

\subsection{Indicator estimates for the vertex walk}
\begin{lemma}[The odds for the vertex walk]\label{lem:list_binary}
Use the indicator assumptions of Lemma~\ref{lem:binary}.
Take
\[
  \mathcal L:=\{i/5000:2785\le i\le3174\}
 \cup\{i/1000:i\in[635,920]\cup[933,999]\},\qquad i\in\mathbb Z.
\]
Form $\mathcal L_1$ by adjoining $l=j/5000$ with
\[
 \begin{gathered}
 1000l\in(635,719)\cup(732,789)\cup(797,819)\cup(837,869),\\
 \lfloor1000l\rfloor\notin\{647,744,755,769,800,850\}.
 \end{gathered}
\]
Form $\mathcal L_2$ by adjoining to $\mathcal L_1$ the odds
$l=j/20000$ with
\[
 1000l\in(625,635)\cup(744,749)\cup(951,961).
\]
Form $\mathcal L_3$ by adjoining to $\mathcal L_2$ the odds
$l=j/20000$ with
\[
 1000l\in(587,592)\cup(676,680)\cup(688,690).
\]
Omit duplicates. The sizes are $743,1499,1918,2083$, respectively.
The indicator conclusion holds throughout $\mathcal L_3$ with the following rates $R(l)$.
Write $v:=1000l$. Use the following choices, with the parameters of
Lemmas~\ref{lem:list_four}--\ref{lem:list_high_b}.
\begin{enumerate}
\item For $v<674$ use the four-move estimate of Lemma~\ref{lem:short_rate},
with $R_4$ determined by Lemma~\ref{lem:list_four}.
\item For $674\le v\le719$ or $734\le v\le765$ except $744<v<745$,
use $R_6$ of Lemma~\ref{lem:list_six}.
\item At all remaining points through $v=769$ take $R_6$ of
Lemma~\ref{lem:joint_six} with Lemma~\ref{lem:six_data}.
For $v\ge770$ use the six-move estimates of
Lemmas~\ref{lem:list_high_a} and~\ref{lem:list_high_b}.
\end{enumerate}
For the selected length $k=4,6$ put $q:=(l+l^k)/(1+l)$.
For $q\ge0.50003$, use $R(l):=R_4$ at length four and
Lemma~\ref{lem:list_long} at length six.
At $l=0.720$ use the lower case of Lemma~\ref{lem:binary}
with the three-move auxiliary rate at $l_*=0.997$.
At every remaining point put
\[
 t_*:=q-0.00005,\qquad j:=\lfloor1000t_* /(1-t_*)\rfloor-1,\qquad
 l_*:=\begin{cases}0.920&920<j<933,\\j/1000&\text{otherwise},\end{cases}
\]
and use $R(l):=R_k R(l_*)/(1+R(l_*))$.
\end{lemma}
\begin{proof}
All cases with $v\ge721$ are upper cases at length six.
Direct rational substitution at the other points gives, whenever
the last rule applies,
\[
 0.721\le l_*<1,\qquad l_* /(1+l_*)<t_*,
 \qquad (l_*+l_*^6)/(1+l_*)>0.50003,\qquad R_k<1+R(l_*).
\]
Thus each auxiliary call is to an upper case. Put
$\beta_*:=R(l_*)/(1+R(l_*))$. For $1/(1+R(l))<h<1$ choose
\[
 (1-h)/\beta_*<b<\min\{1,hR_k\}.
\]
The first strict comparison follows from $R_k<1+R(l_*)$
and the second from $h>1/(1+R_k\beta_*)$.
Form $A_x$ of Lemma~\ref{lem:binary} at threshold $q-0.00002$.
If some $A_x$ has order $M\ge N^b$, condition on $I_x=1$ and
thin to the common marginal $l_* /(1+l_*)$. The upper case yields
at least $M^{\beta_*-\gamma}$ independent vertices with high probability
for every small fixed $\gamma>0$. Choose $\gamma$ so that
$b(\beta_*-\gamma)>1-h$. Otherwise the matching test at scale $N^h$
suffices, since negligible loop mass would imply
$H_k\le b/h+o(1)<R_k-o(1)$ by Lemma~\ref{lem:labels}.
The independent sets in the upper cases use the same argument as
Lemma~\ref{lem:binary}, with the endpoint length specified in
Lemma~\ref{lem:list_long} when $k=6$.
No auxiliary call uses the conclusion at a lower case. We can also
use the rates of Lemma~\ref{lem:list_projected} instead in the tests
specified there, by the same argument.
\end{proof}

\begin{lemma}[The four-move parameters]\label{lem:list_four}
The bound $H_4\ge R_4-o(1)$ in the negligible loop case holds
at every four-move point of Lemma~\ref{lem:list_binary} with the
following parameters. Throughout the next four lemmas a record
consists of nine rows in units of $10^{-7}$. Read the first as
\[
 (r,z,T,\theta,l+g_0,g_4,g_5,g_6,\beta)
\]
and each further row as $(h,y,\xi,p',t',k,\rho,\gamma,H')$ on
successive eighths. Use $P_1,P_2,P_3$ according as $v<600$,
$600\le v<635$ or $v\ge635$, except that $Q_1,\ldots,Q_7$
take precedence on the following closed ranges, respectively:
\[
 [585,592],\ [593,599],\ [601,608],\ [622,628],\
 [629,634],\ [635,644],\ [667,673].
\]
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:short_rate} with the following records.
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
P_{1}&962660&7656410&27288020&10756820&5811000&475240&0&0&7436560\\
&9357130&165168440&9679250&1360180&-426510&4654890&2341510&3305490&85655490\\
&9400000&150541260&7592650&539820&141010&6042480&2598910&5669960&75709540\\
&9400000&97592470&7850330&1014770&898140&6869020&2907950&8788820&68774060\\
&9322580&66112610&8589200&1446480&638440&7068930&3273840&10000000&18650090\\
&9335220&58700490&9181630&1860730&-4710&7106710&3715320&10000000&15160400\\
&9330470&48540060&10000000&2281560&-1360820&7131480&4268860&10000000&10943450\\
&9375700&47898930&10000000&2759240&-1762190&7296180&4959370&10000000&9793200\\
&9364550&42910020&10000000&3251470&-2269170&7442710&5857990&10000000&7239850
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
P_{2}&1031850&7784120&27994580&10655410&6198490&683030&0&0&7597670\\
&9309280&170782430&9653690&1386980&-379090&4932590&2391820&3323200&126156000\\
&9400000&172973450&7148130&591270&254650&6433200&2606430&5784900&68369330\\
&9391130&107767460&7356080&1054790&937390&7165080&2876360&8772850&20561460\\
&9321490&79495930&8049610&1523110&1251160&7468540&3210270&10000000&26450270\\
&9343270&73730380&8504590&1981900&1052870&7564370&3644350&10000000&23438020\\
&9340570&61074780&9391540&2419020&-430000&7570650&4220020&10000000&17662360\\
&9333970&50869210&10000000&2878960&-1783840&7624150&4942990&10000000&10611520\\
&9336160&46342230&10000000&3393320&-2331610&7789460&5879270&10000000&7835660
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
P_{3}&1165750&7882030&27683550&10877570&6601550&892210&0&0&7829980\\
&9166150&165778210&9647670&1389110&-561440&5344780&2463040&3386710&148795220\\
&9315270&178178160&6691720&636380&327360&6864420&2639690&5869900&64331980\\
&9307280&114302250&6812390&1092120&1173780&7485390&2861550&8772020&20821890\\
&9249110&88572020&7325590&1569420&1768530&7794070&3166440&10000000&25266890\\
&9191810&73133010&8107520&2037870&1349430&7871080&3590130&10000000&22366590\\
&9192190&62623320&8917750&2508140&313360&7926490&4159330&10000000&17518960\\
&9189150&51689170&9702540&2957860&-1254950&7929110&4898170&10000000&10829040\\
&9197460&45647410&10000000&3470080&-2293600&8060370&5854510&10000000&8160500
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q_{1}&816854&7692337&30246879&9698646&5863486&631761&0&0&7233859\\
&9560171&197992679&9516090&1483945&-537618&4593111&2438696&3336092&211159595\\
&9767820&331928055&7383948&558305&243608&6129093&2621512&5801686&105120948\\
&9698766&170522371&7744252&1004427&1121511&6930240&2891998&8526627&32476181\\
&9599874&100384885&8374051&1495868&1314305&7283811&3247363&10000000&21438577\\
&9572095&81852798&8935121&1920603&601293&7323123&3691329&10000000&16052975\\
&9542896&65338366&9448763&2359562&-467835&7378721&4261137&10000000&9212979\\
&9548253&56278189&10000000&2818322&-1868267&7482780&4982609&10000000&8129115\\
&9530012&49563313&10000000&3365818&-2513150&7700951&5910819&10000000&5955772
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q_{2}&880556&7719705&30929790&9708085&5938290&638850&0&0&7475960\\
&9482631&185531014&9529073&1413398&-495194&4667909&2428217&3353485&173956293\\
&9692033&272981959&7263349&547051&273031&6200159&2617495&5818801&95742268\\
&9623063&149362589&7643815&1017044&1081136&6982320&2889315&8527988&39185883\\
&9533367&94161523&8250842&1490704&1163074&7323816&3241380&10000000&21612321\\
&9504178&77279422&8867774&1930353&515657&7393292&3684841&10000000&16651702\\
&9483158&62679754&9501308&2380658&-696186&7424671&4253181&10000000&10375689\\
&9492240&54768391&10000000&2831516&-1964630&7536467&4973953&10000000&8505355\\
&9491067&50068575&10000000&3380769&-2506861&7756567&5908237&10000000&6456116
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q_{3}&883528&7747743&30805448&9794399&6026807&688992&0&0&7628045\\
&9486901&188254104&9532181&1417548&-497535&4845714&2440528&3367115&196621341\\
&9705495&289552393&7227134&577299&293744&6349590&2624321&5831064&82061571\\
&9634435&155168257&7581498&1058473&1046525&7070088&2883655&8529206&25668328\\
&9557620&102248075&8134846&1510181&1317846&7415755&3227288&10000000&24747948\\
&9527259&83979472&8739727&1977669&745819&7475875&3668835&10000000&20594590\\
&9508903&68264649&9412406&2406623&-444588&7511146&4243372&10000000&13352062\\
&9483927&54553763&10000000&2873091&-1987229&7603111&4971069&10000000&8199738\\
&9487777&50280847&10000000&3392381&-2565899&7808911&5907114&10000000&6440272
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q_{4}&995047&7808565&31416448&9598028&6225928&801193&0&0&7679636\\
&9376840&177864337&9502298&1405998&-526826&4884979&2479300&3389169&211962480\\
&9667282&297902425&6774845&588864&404538&6594568&2633871&5896561&80989573\\
&9568136&155297867&7170874&1061198&1285652&7252356&2870295&8523139&27709410\\
&9474012&102152469&7719138&1528412&1668026&7599449&3196712&10000000&23251840\\
&9413712&80715395&8436682&2011431&1104558&7673913&3632479&10000000&18941914\\
&9396891&67292746&9090163&2487101&106417&7746772&4206604&10000000&12566291\\
&9377484&54369689&9806830&2942278&-1582061&7813787&4947661&10000000&8208620\\
&9413141&51279177&10000000&3470161&-2502011&8004083&5909295&10000000&7209892
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q_{5}&1059685&7826638&31886627&9506252&6287855&845939&0&0&7625198\\
&9298613&170560125&9480533&1418163&-508233&4955271&2490072&3398884&198959034\\
&9615461&277109823&6573025&591307&407809&6646318&2639344&5914621&78413687\\
&9507451&146962546&6978072&1061340&1288653&7311523&2869158&8522265&26975585\\
&9396908&96372756&7571357&1540222&1721597&7662637&3189327&10000000&23135701\\
&9339313&77929853&8292687&2027868&1225861&7744688&3619639&10000000&19158224\\
&9324846&65451273&9005770&2504789&217339&7811851&4194090&10000000&13126126\\
&9322275&54564401&9736346&2965289&-1397914&7889099&4939297&10000000&8892053\\
&9366637&51394594&10000000&3495724&-2430198&8068525&5907876&10000000&7758132
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q_{6}&1070274&7846523&31058709&9687723&6374175&901486&0&0&7702732\\
&9293582&172957563&9460123&1437824&-472726&5173798&2498954&3396854&213296225\\
&9626368&291555800&6505483&572961&430449&6679643&2640869&5939381&74956196\\
&9529486&157791948&6871583&1081230&1260128&7360967&2864395&8517415&28365709\\
&9384559&96114308&7554267&1560683&1666742&7716235&3185720&10000000&23207085\\
&9329893&78487711&8244406&2050336&1286202&7799539&3613426&10000000&18744919\\
&9316862&66098920&8958333&2498182&248282&7856126&4187396&10000000&13387136\\
&9302261&54031141&9705114&2969125&-1395543&7928933&4933096&10000000&8677261\\
&9330979&49517293&10000000&3510387&-2437932&8114999&5906302&10000000&7239859
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q_{7}&1317912&7919041&32839100&9361839&6667718&1114315&0&0&7607856\\
&8977379&154376632&9398329&1445249&-498409&5487747&2565023&3425733&183102867\\
&9417913&238919568&5740064&623436&490061&7042757&2684797&5981990&66477646\\
&9273801&132449874&6147325&1101955&1434473&7661933&2878094&8516526&26565913\\
&9092978&85914319&6838897&1608063&2031388&8017189&3167882&10000000&22244452\\
&9013211&71200736&7641899&2076381&1746121&8099081&3574158&10000000&18750757\\
&9011895&61823801&8492180&2561692&852863&8175856&4138985&10000000&14750320\\
&9051554&54270280&9341585&3063033&-632794&8262390&4894264&10000000&10730244\\
&9134446&50127712&10000000&3590619&-2212941&8397316&5891647&10000000&9215197
\end{array}
\]
}
At every such $l$, substitution gives $0<h<1$, $0<\xi\le1$,
$\rho^8\le r$, $\overline{sH'}<1$, $S,D>0$, each denominator
in $-r\alpha$ above $0.85$, $c-\bar\gamma>10^{-6}$, both strict moment
comparisons with $C_1,C_2$, and $D_*>0.00004$.
Use the block sums in Lemma~\ref{lem:six_data} with $(i+1)E_i$
alone added. The first seven sums exceed $0.00003$.
The sum using ninth powers for the suffix minima of
$W_*-zry(\xi^{-2}-1)$ exceeds $0.00004+3C_1e/4096$.
On $[-1,1]$ the degree-ten Bernstein coefficients of
$\mathcal P-10^{-5}$ are positive after at most six bisections.
Indeed on a subinterval $[a,b]$ write
$\mathcal P(a+(b-a)y)-10^{-5}=\sum_{j=0}^{10}b_jy^j$ with
zero padding. Test
$\sum_{j=0}^i b_j\binom{i}{j}/\binom{10}{j}>0$ for $0\le i\le10$,
bisecting on failure. These tests give the claimed rate.
\end{proof}

\begin{lemma}[Intermediate odds]\label{lem:list_six}
For the odds in the second case of Lemma~\ref{lem:list_binary}
we have $H_6\ge R_6-o(1)$ in the negligible loop case. Use
Lemma~\ref{lem:joint_six} without the low-degree inequality.
Use $P_4$ for $699<v\le719$ and otherwise $Q'_1,\ldots,Q'_6$
according as $\lfloor v\rfloor$ belongs to
\[
 [673,679],\ [680,689],\ [690,699],\
 [734,744],\ [745,755],\ [756,765],
\]
respectively. Here $v=1000l$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:joint_six} omit the term
$-0.0021\cdot0.222/(l(1-l))$ in the parentheses of $R_6$,
the summand $0.0021u_i$ in the coefficient of $a_i$, and
$-88\cdot0.0021$ in $\mathcal P$. The remaining argument needs
only $0<l<1$ and the coefficient conditions. In particular
Lemma~\ref{lem:joint_predict} allows arbitrary $t'$ and we
charge $S(p')^2+R_*(t')^2$. The records are
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
P_{4}&1710800&7963940&31055540&10720230&7021030&1203700&482420&239540&7937590\\
&8392130&136020790&9750980&1421470&-524190&5825230&2569000&3367130&165682570\\
&8286790&115450240&5195820&637140&475020&7309230&2705040&5935330&61878090\\
&8301070&76827380&5371490&1131020&1464810&7904780&2891730&8755590&22377020\\
&8131200&58144260&6289170&1620220&2026630&8173300&3168720&10000000&21460820\\
&8158840&53341220&7243470&2095630&1839480&8263860&3559640&10000000&19911780\\
&8277820&49475060&8254530&2575240&1017450&8322600&4108840&10000000&16372200\\
&8442710&45950090&9297820&3065250&-341270&8385510&4850080&10000000&13013140\\
&8552940&41682190&10000000&3572320&-1780140&8474000&5832220&10000000&9204190
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q'_{1}&1598104&7934855&36062359&9267069&6728688&1149318&455400&220530&7778757\\
&8519410&135567082&9462863&1476165&-499222&5512649&2588970&3362370&185030513\\
&8964628&170310023&4917205&620866&504149&7096824&2701338&5882577&67785055\\
&8707997&91454259&5490371&1117108&1533170&7776147&2889765&8751598&26645732\\
&8493459&65345649&6332505&1608178&2076598&8081364&3167227&10000000&20985017\\
&8446876&57356692&7284145&2079596&1859661&8170049&3562779&10000000&17926612\\
&8511309&52119757&8290370&2580884&1041009&8253825&4118154&10000000&14413011\\
&8631804&47735820&9298404&3075141&-408116&8335506&4865816&10000000&10820743\\
&8806499&46192469&10000000&3597674&-1869138&8462761&5858168&10000000&10059991
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q'_{2}&1660454&7950330&35735816&9407555&6819089&1207882&486922&241829&7821555\\
&8432076&134369528&9494073&1460376&-502532&5593530&2604073&3364392&179734735\\
&8813582&156373200&4800907&632013&525332&7188247&2715206&5895649&64334956\\
&8577472&87495597&5340233&1125500&1562149&7849491&2897013&8749666&25932308\\
&8367482&63727203&6175015&1615479&2126123&8150604&3166809&10000000&21492499\\
&8326539&56443178&7136962&2092840&1960361&8241832&3555997&10000000&18710780\\
&8401928&51575742&8170588&2586363&1185043&8322679&4107770&10000000&15161995\\
&8537525&47466888&9200966&3084788&-231378&8402007&4855338&10000000&11323346\\
&8709546&45078332&10000000&3607530&-1824190&8523483&5850574&10000000&9648700
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q'_{3}&1760346&7968741&36051095&9366966&6917401&1287682&529743&272067&7756197\\
&8264935&131718136&9475984&1500359&-505387&5765543&2631402&3364067&171707540\\
&8608471&143927381&4542981&634669&542965&7290009&2736118&5893553&61593344\\
&8385175&83322950&5044543&1119991&1588503&7941095&2908275&8749976&25353585\\
&8139047&60624808&5947398&1622613&2175222&8239680&3170965&10000000&21151217\\
&8109267&54350873&6949848&2112362&2053711&8337197&3552181&10000000&18821776\\
&8211532&50297027&8019790&2595821&1339911&8419821&4097712&10000000&15618668\\
&8385656&47033795&9085111&3097304&-17788&8500889&4843826&10000000&12141385\\
&8584595&44560760&10000000&3617582&-1727707&8609612&5841477&10000000&9973884
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q'_{4}&1931178&8030387&37343505&9255814&7355593&1670072&755091&443444&6310991\\
&8058339&137637059&9397214&1493946&-505064&6280191&2726035&3317762&154540463\\
&8176271&126901363&4409891&644036&524408&7744522&2833966&5827455&58482586\\
&7984487&76057253&4913283&1128901&1567347&8346252&2997882&8739795&24264954\\
&7819254&58948742&5706983&1624687&2204774&8624092&3235494&10000000&19749973\\
&7830968&54613172&6611461&2110638&2222340&8727849&3582693&10000000&18240045\\
&7959737&51695835&7593516&2606677&1732147&8823218&4090986&10000000&16115277\\
&8166811&49497412&8594134&3112811&660651&8913479&4807550&10000000&13619950\\
&8406701&47654661&9542450&3633554&-929029&9011161&5791505&10000000&11460733
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q'_{5}&1948341&8041434&37528961&9245735&7463427&1775223&820238&497336&5860124\\
&8053013&141190192&9371596&1491054&-506807&6404972&2743515&3284056&152407233\\
&8091593&123789482&4516236&642147&506049&7851920&2858586&5794553&58191160\\
&7921810&74720101&5027360&1123192&1527267&8440641&3027027&8728317&24095954\\
&7792681&58765160&5792920&1615189&2147232&8712039&3263918&10000000&19434478\\
&7825592&55003891&6651502&2099010&2175054&8816205&3605764&10000000&18045586\\
&7960079&52398209&7578376&2593920&1731090&8913464&4104537&10000000&16116680\\
&8164849&50396243&8528928&3100002&735491&9006076&4809433&10000000&13836884\\
&8401968&48708678&9440731&3620985&-774706&9104199&5781980&10000000&11792435
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q'_{6}&1970578&8051060&37822268&9184585&7564278&1883438&888831&556012&5363239\\
&8038856&144628030&9345846&1489000&-508248&6526043&2763604&3245120&150475463\\
&8010970&121487700&4599088&638647&485120&7955532&2885181&5754312&58095821\\
&7856912&73529122&5124563&1115212&1485712&8533803&3058033&8714938&23981278\\
&7756830&58460231&5870141&1602980&2085579&8799336&3294650&10000000&19067852\\
&7808730&55209929&6692093&2084078&2120018&8903548&3631821&10000000&17794832\\
&7950073&52924908&7570900&2577177&1717211&9002375&4121429&10000000&16051885\\
&8154952&51165008&8474563&3082668&796117&9097483&4814047&10000000&14024413\\
&8392070&49706045&9350545&3603494&-631099&9196222&5773326&10000000&12185048
\end{array}
\]
}
Direct substitution gives the same comparisons as in
Lemma~\ref{lem:list_four}, now at length six with
$z_i=(l^{i-1}+l^i)(1+l)/((1-(-l)^i)(1-(-l)^{i+1}))$ for
$i=4,5,6$. For each point separately use seven degree tests,
the ninth-power comparison and degree-ten Bernstein coefficients
on $[-1,1]$ with at most six bisections. Thus every remaining
term after subtracting $R_6$ is nonnegative up to vanishing errors.
\end{proof}

\begin{lemma}[Six moves up to odds $0.920$]\label{lem:list_high_a}
At the odds of Lemma~\ref{lem:list_binary} with
$770\le v\le920$, the estimate of Lemma~\ref{lem:list_six}
holds with records $Q''_{1},\ldots,Q''_{6}$ for
$\lfloor v\rfloor$ in the respective ranges
\[
 [770,800],\ [801,825],\ [826,850],\ [851,875],\ [876,900],\ [901,920].
\]
\end{lemma}
\begin{proof}
Use the following parameters in the order of Lemma~\ref{lem:list_four}.
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q''_{1}&1999733&8048819&32895752&10027164&7836846&2031217&981534&638975&4526707\\
&8094683&150563088&9520425&1405834&-515260&6780287&2789783&3244985&146523612\\
&7842586&115741007&4870460&643383&450935&8201518&2924817&5735577&52809391\\
&7776604&72492046&5265845&1103999&1362789&8680017&3102075&8626531&22020835\\
&7716534&58055036&5973634&1578870&1966837&8916237&3338432&10000000&19492575\\
&7791930&55480951&6728087&2051202&2017784&9019363&3668071&10000000&18602556\\
&7935386&53443888&7538025&2534739&1669166&9114681&4143479&10000000&17009137\\
&8127335&51588368&8380959&3029306&834886&9202876&4815001&10000000&14787913\\
&8334092&49436428&9217824&3537649&-502906&9292138&5745488&10000000&12112749
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q''_{2}&2097236&8056385&32944612&9722939&8095625&2361139&1204338&850148&2827451\\
&8019388&155263233&9498608&1353829&-502600&7124916&2872074&3204736&141860597\\
&7634251&112702179&5000145&623069&390428&8488387&3019754&5626320&54292764\\
&7595188&72268903&5442833&1068079&1206986&8921525&3206904&8355784&23563550\\
&7571013&56727835&6114842&1527881&1778580&9154588&3446100&10000000&18336708\\
&7682632&55053295&6812137&1986846&1829679&9255175&3766714&10000000&17673113\\
&7844502&53734844&7535314&2459606&1557501&9352191&4220779&10000000&16478172\\
&8043854&52559298&8280240&2946881&889377&9447014&4858110&10000000&14877441\\
&8262294&51316933&9025425&3451691&-212325&9544760&5744048&10000000&13021558
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q''_{3}&2193224&8051935&30746936&9628188&8330726&2640029&1399647&1050063&1143612\\
&8000964&158806438&9656554&1254160&-496317&7411341&2957208&3186904&138154349\\
&7482886&112557661&5030961&598601&337033&8762288&3109693&5516096&53795840\\
&7489810&74522871&5394601&1025252&1079681&9136694&3299694&8065796&24585966\\
&7456053&56087000&6078320&1464733&1635947&9350533&3542205&10000000&17485003\\
&7577065&54632110&6789766&1905363&1678900&9445949&3858056&10000000&17216532\\
&7744853&53494488&7517297&2360665&1424722&9537251&4298445&10000000&16351228\\
&7946996&52536737&8250383&2834111&823678&9628132&4907795&10000000&15094445\\
&8166925&51589269&8972598&3331220&-157209&9724073&5745286&10000000&13603654
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q''_{4}&2267606&8040488&27840675&9558639&8562631&2921546&1603477&1272640&-534674\\
&8078730&163515976&9971081&1112343&-495683&7665726&3045857&3178610&134937466\\
&7380823&112337925&5325571&558134&245317&9033736&3211244&5379459&53557219\\
&7467218&78131029&5444286&968002&916030&9358755&3405612&7738539&25666884\\
&7419883&55846447&6100296&1383571&1441868&9535467&3652102&10000000&16421447\\
&7544482&54667095&6795416&1801777&1483847&9628149&3961582&10000000&16678702\\
&7706996&53676136&7504192&2234841&1259718&9714788&4385113&10000000&16224555\\
&7898878&52849536&8210213&2688153&735409&9801254&4961237&10000000&15338141\\
&8106927&52076652&8898920&3169098&-114148&9893689&5741580&10000000&14206244
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q''_{5}&2145384&8021269&24255415&9574103&8791098&3200633&1809296&1510685&-1996978\\
&8392525&175292235&10000000&988835&-455761&7994397&3132042&3218502&129163918\\
&7875115&123515437&6205579&511983&108634&9281418&3323330&5263737&54018490\\
&8000851&91048419&5935426&899633&658819&9581370&3526994&7452569&26401513\\
&7936880&62678637&6393815&1286935&1135923&9695923&3775489&9840977&15551274\\
&8006592&60075529&6952503&1685940&1192739&9790197&4076165&10000000&15967250\\
&8107364&58849354&7519060&2083394&1063222&9878196&4476807&10000000&16007561\\
&8228999&57728033&8099375&2516446&714503&9971517&5014573&10000000&15632483\\
&8373448&56733375&8715712&2947426&-67276&9990000&5734585&10000000&14991002
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q''_{6}&1939563&8001334&20621314&9661055&8989424&3475091&2014856&1761487&-3022116\\
&8757149&189883507&10000000&836578&-403676&8247324&3225697&3336558&117402471\\
&8448968&139939981&7143489&441913&-18302&9525366&3438774&5200739&54456766\\
&8573741&110060093&6517713&831731&504856&9819968&3648195&7263097&26698988\\
&8555530&78850227&6672220&1183065&855260&9869483&3895976&9403302&15777898\\
&8558737&70391671&7113952&1552079&997381&9937037&4192948&10000000&15558273\\
&8603300&68403534&7572087&1921097&881407&9990000&4574399&10000000&15949345\\
&8660674&66362979&8079232&2298930&521467&9990000&5077521&10000000&15873504\\
&8737908&64662058&8591147&2691016&-72966&9990000&5739899&10000000&15561294
\end{array}
\]
}
The coefficient comparisons of Lemma~\ref{lem:list_six} hold
at every indicated point by the same rational substitution.
For the last three moves the denominator at $\tau=1$ is
\[
 1-l^{2i}-(l+s_i)(1-s_i)/(1+l)
 =(1-s_i)(1+ls_i)/(1+l)>0,\qquad s_i=(-l)^i .
\]
Thus there is no singularity. Since $l\le0.999$ is chosen from
a fixed finite set, the errors are uniform. The endpoint threshold
$(l+l^6)/(1+l)-0.00002$ exceeds $1/2$, so the upper case always
applies.
\end{proof}

\begin{lemma}[Six moves above odds $0.920$]\label{lem:list_high_b}
At the odds of Lemma~\ref{lem:list_binary} with
$933\le v\le999$, the estimate of Lemma~\ref{lem:list_six}
holds with records $Q''_{7},\ldots,Q''_{11}$ for
$\lfloor v\rfloor$ in the respective ranges
\[
 [933,950],\ [951,970],\ [971,985],\ [986,995],\ [996,999].
\]
\end{lemma}
\begin{proof}
Use the following parameters in the order of Lemma~\ref{lem:list_four}.
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q''_{7}&1416542&7964134&16328704&9985896&9262474&3801282&2252519&2069687&-3943954\\
&9360709&238574898&10000000&565964&-331852&8681562&3347524&3591080&101777854\\
&9310310&205003702&8272231&324913&-209053&9842209&3588421&5078459&56569100\\
&9389241&176850675&7620952&665356&208452&9990000&3811398&6956200&28081170\\
&9400000&134653201&7532502&1005995&466891&9990000&4061674&8816416&16633477\\
&9393495&110296490&7691977&1327979&647258&9990000&4350799&10000000&14465558\\
&9396166&106327928&7975839&1642775&577625&9990000&4702120&10000000&15547281\\
&9397416&100890428&8293680&1968705&329042&9990000&5153290&10000000&16080799\\
&9400000&94861196&8637946&2310514&-130960&9990000&5732787&10000000&16091290
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q''_{8}&1428730&7935490&13984970&10214402&9424585&3944275&2347776&2207302&-4362815\\
&9345402&229170585&10000000&422991&-249264&9023217&3414964&3815181&85665028\\
&9309633&197467739&8669593&238981&-298337&9990000&3669275&5001233&59128155\\
&9348689&164615635&7999298&556083&15757&9990000&3901643&6763198&30651044\\
&9400000&138108936&7623637&876029&267000&9990000&4150955&8481888&17615365\\
&9378860&104245595&7719351&1185129&417584&9990000&4433316&10000000&13750367\\
&9398080&104419423&7946682&1467650&398240&9990000&4763214&10000000&15112126\\
&9400000&100307412&8232744&1760751&214092&9990000&5181031&10000000&15927681\\
&9400000&94948167&8547245&2067614&-150565&9990000&5710466&10000000&16219760
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q''_{9}&1445514&7909324&12397828&10465056&9574233&4093368&2453337&2362368&-4620412\\
&9324241&218990828&10000000&295085&-179279&9404834&3498987&4052152&68640416\\
&9320896&194238992&8979158&149610&-358115&9990000&3762076&4955207&61110709\\
&9329519&157909404&8310267&450843&-122654&9990000&4001494&6628045&32648521\\
&9386074&137047227&7757964&749861&105849&9990000&4249055&8244830&18599017\\
&9377714&105706304&7739873&1042421&206882&9990000&4525534&9686350&14016968\\
&9391161&100915830&7935754&1302320&231211&9990000&4841400&10000000&14714258\\
&9400000&99033645&8179573&1563944&103827&9990000&5227711&10000000&15701979\\
&9400000&94786997&8453058&1835861&-174778&9990000&5710678&10000000&16160776
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q''_{10}&1459368&7889157&11497147&10646696&9681251&4190800&2523129&2469982&-4765284\\
&9302042&211604973&10000000&208777&-135993&9729066&3564374&4226090&56244122\\
&9331465&193535461&9172283&82823&-386691&9990000&3832834&4917842&62298586\\
&9322527&155199399&8516369&373031&-202301&9990000&4076726&6527052&34097118\\
&9368383&134798198&7893647&657026&3777&9990000&4322998&8075032&19520298\\
&9377860&107991802&7761799&936313&82888&9990000&4594380&9437925&14450403\\
&9382106&97797379&7927443&1183997&123118&9990000&4899787&10000000&14401279\\
&9399999&98044455&8133779&1422715&34020&9990000&5262881&10000000&15467889\\
&9399999&94561287&8379334&1669771&-192354&9990000&5712430&10000000&16009160
\end{array}
\]
}
{\scriptsize
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{c*{9}{r}}
Q''_{11}&1470226&7879601&11093436&10759715&9741996&4250854&2570486&2543762&-4824090\\
&9285637&207664076&9999994&162733&-116359&9958059&3612620&4316186&49494504\\
&9337825&194014844&9267504&43843&-396741&9989998&3883510&4887138&62815754\\
&9321775&154928315&8618739&326245&-239912&9989998&4128944&6456730&34920128\\
&9360549&134476468&7973611&600476&-49489&9989999&4373762&7961069&20182542\\
&9382316&110618420&7767436&869945&22709&9989999&4641402&9283780&14777603\\
&9379700&96558149&7909058&1112184&69432&9989999&4939942&10000000&14196552\\
&9399886&97500513&8102586&1336963&-4803&9989999&5289776&10000000&15278707\\
&9399897&94398772&8338441&1570644&-204612&9989999&5718558&10000000&15890085
\end{array}
\]
}
The coefficient comparisons of Lemma~\ref{lem:list_six} hold
at every indicated point by the same rational substitution.
For the last three moves the denominator at $\tau=1$ is
\[
 1-l^{2i}-(l+s_i)(1-s_i)/(1+l)
 =(1-s_i)(1+ls_i)/(1+l)>0,\qquad s_i=(-l)^i .
\]
Thus there is no singularity. Since $l\le0.999$ is chosen from
a fixed finite set, the errors are uniform. The endpoint threshold
$(l+l^6)/(1+l)-0.00002$ exceeds $1/2$, so the upper case always
applies.
\end{proof}

\begin{lemma}[Longer walks]\label{lem:list_long}
Suppose the joint six-step test gives $H_6\ge R_6-o(1)$
in the negligible-loop case, and $(l+l^6)/(1+l)>0.50003$. Let $n_l$ be
the largest even $n\in[6,64]$ with $(l+l^n)/(1+l)>0.50003$.
Suppose $il^{i-1}+(i-1)l^i>1$ for all odd $7\le i<n_l$.
Then the upper case of Lemma~\ref{lem:binary} holds at rate
\[
 R(l)=R_6+\sum_{i=7}^{n_l}
 \frac1{10^9}\lfloor
 10^9\frac{(l^{i-1}+l^i)^2}{1-l^{2i}}\rfloor .
\]
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:labels} use $d=32$ in place of eight,
testing $Jf_{b,j}$ for $0\le j<32$ at every refinement. The same
potential sum with $32$ tests gives the splitting bound at depth
$\lceil1024/(\epsilon\delta^2)\rceil$. All inductions there are
of fixed length and the total depth is still $o(\log N)$.
This gives the endpoint conclusion for all even lengths through
$64$ simultaneously. Use the same labeled kernel for the
six-step proof and every subsequent entropy difference. The
six-step proof needs only the original conclusions of Lemma~\ref{lem:labels}; these persist since the new common refinement meets
all 32 conditions at once by the same telescoping argument.

Write $c_i=\int x^i\d\mu(x)$ as in Lemma~\ref{lem:last}. For each even $6\le i\le n_l$ we have $c_i\ge l^i-o(1)$
by convexity. For each odd $7\le i<n_l$ the tangent at $l$ lies
below $x^i$ on $[0,1]$; the same holds on $[-1,0]$ by concavity
of the difference and the assumed endpoint test at $-1$.
Integrate this affine lower bound using $c_0=1+o(1)$ and
$c_1=l+o(1)$.

For $i\ge7$ use the Gaussian first move of Lemma~\ref{lem:arrays},
with input $K$ standard given $X_0$, followed by independent
transitions. The joint state law is the same stationary Markov
chain. Conditioning on $X_1$ in addition to $X_0,K$ leaves
entropy $H_{i-1}\log E$ at $X_i$. Therefore the difference
$H_i-H_{i-1}$ dominates $I(K;X_i\mid X_0)/\log E$. Use the
conditional Gaussian mean bound with test $z_i Z_i$, where
\[
 Z_i=U_i-l^iU_0,\quad U_i=(-1)^iW_{X_i},\qquad
 z_i=(l^{i-1}+l^i)/(1-l^{2i}).
\]
The reverse Gaussian mean gives
$\E[\langle K/t,Z_i\rangle]=c_i+c_{i-1}+o(1)$.
Indeed $K/t=-g/t+U_0+o(1)$ in mean square in the arrays construction,
$\E[-g/t\mid X_1]=U_1+o(1)$, and the future after $X_1$
is drawn independently. The $-l^iU_0$ term pairs to zero since $K$
is centered given $X_0$. The sign in $U_i$ gives
$\E[\langle U_1,U_i\rangle]=c_{i-1}$, not its negative.
By stationarity
$\E[\|Z_i\|^2]=1+l^{2i}-2l^ic_i+o(1)$. Thus
\[
 H_i-H_{i-1}\ge
 2z_i(c_{i-1}+c_i)-z_i^2(1+l^{2i}-2l^ic_i)-o(1)
 \ge \frac{(l^{i-1}+l^i)^2}{1-l^{2i}}-o(1).
\]
The tests need not have the same coupling, since each bounds a
difference of entropies of the same Markov chain. No projection,
indicator loss or modified input after the first is used in
these differences. Summing and rounding down gives
$H_{n_l}\ge R(l)-o(1)$. Use the upper case of Lemma~\ref{lem:binary}
with $k=n_l$. Its endpoint set, at threshold
$(l+l^{n_l})/(1+l)-0.00002$, is independent by exclusion and
contains the endpoint with probability $1-o(1)$ by the extended
label conclusion and $p+(1-p)l^{n_l}=(l+l^{n_l})/(1+l)$.
If no such set has size at least $N^{1-h}$, recording the
endpoint and its label gives $H_{n_l}\le1/h-1+o(1)$, a contradiction
for $h>1/(1+R(l))$.

The odds grid is fixed independently of $N$ and $l\le0.999$.
Consequently $1-l^{2i}\ge 1-0.999^{14}>0.013$ in these extra tests
and $z_i<154$. For $l=0.999$ one has $n_l=64$ and
$(l+l^{64})/(1+l)>0.96$; in particular the endpoint slack
remains fixed even at this end of the grid. All error terms are
uniform over the finite tests by taking their maximum. The
vanishing loop probabilities are still negligible along a
fixed length of at most 64. The extra moves occur only in the
analysis, and the label entropy is still $o(\log E)$ since
$h$ is a fixed positive number. This proves the claim.
The required odd-degree tangent comparisons follow by direct
substitution at every upper six-move point of
Lemma~\ref{lem:list_binary}.
\end{proof}

\begin{lemma}[Projection in the additional moves]\label{lem:list_projected}
For the power-sum and ordered-branch tests on $\mathcal L_3$, including
the subordinate calls from the extremal contrast test, we strengthen
the list rates at $770\le1000l\le920$. Take the same $n_l$ as in Lemma~\ref{lem:list_long}. In order of
increasing first coordinate, take the first triple $(u,1000\tau,1000\beta)$
with $1000l\le u$ from
\[
 \begin{gathered}
 (800,1000,300),\ (830,900,150),\ (850,800,0),\ (875,760,-100),
 \\
 (890,710,-160),\ (910,655,-190),\ (920,600,-200).
 \end{gathered}
\]
For $4\le i\le n_l$ take $\tau_i=1$ if $i\le6$ and $\tau_i=\tau$
otherwise, and put
\[
 \begin{gathered}
 m_i=2\tau_i-\tau_i^2,\quad s_i=(-l)^i,\quad
 r_i=\frac{(l+s_i)(1-s_i)}{1+l},\quad
 \\
 b_i=\frac{(-1)^i(1-l)-2l^i}{1+l},\quad
 z_i=\frac{l^{i-1}+l^i}{1-l^{2i}-m_i r_i}.
 \end{gathered}
\]
Use the rate
\[
 \widehat R(l)=R_6+\sum_{i=7}^{n_l}
 10^{-9}\lfloor10^9z_i(l^{i-1}+l^i)\rfloor.
\]
Here $R_6$ uses the same high-odds profile as before. The denominator
of $z_i$ is at least $(1-s_i)(1+ls_i)/(1+l)>0$.
At the lower-case odds using $l_*$ in the strengthened range, use
$\widehat R(l_*)$ in the subordinate factor in place of $R(l_*)$.
This cannot weaken the previous rate. Take the running maximum of the
resulting savings on $\mathcal L_3$.
\end{lemma}
\begin{proof}
Use the same refined label and the same transition kernel
as in Lemma~\ref{lem:list_long}. Repeat the joint six-move proof, now
summing the differences $H_i-H_{i-1}$ from $4$ through $n_l$ with
the tests
\[
 z_i(Z_i-\tau_iY_i)-ag_i k F'_0,
 \qquad g_i=0\quad(i\ge7).
\]
Here $k$ is the block coefficient. The first six tests, including
their prefix law, do not change. At every additional move
the first Gaussian input and labeled edge have the same law,
and the remaining transitions are independent given the first
arrival. Thus the unprojected pairing is $c_i+c_{i-1}+o(1)$.
The test without $F'_0$ has squared norm in expectation
\[
 z_i^2(1+l^{2i}-2l^ic_i-m_i(r_i+b_i(c_i-l^i)))+o(1).
\]
All projected pairings may be summed before completing the square:
the conditional expectation of $Y_i$ given the first edge and input
uses $I_0(U_1-lU_0)=0$ and
$x^{i-1}-l^{i-1}=(x-l)q_{i-1}(x)$, exactly as in the six-move
calculation. With $P_j(x)=\sum_{a=0}^{j-2}(j-1-a)l^{j-2-a}x^a$,
the two polynomials in that calculation become
\[
 A=\sum_{i=4}^{n_l}\tau_i z_i q_{i-1},\qquad
 S_*=\sum_{i=4}^{n_l}
 (2z_iP_{i-1}+
 (2z_i(1+z_i l^i)+m_i z_i^2 b_i)P_i).
\]
Indeed $P_j$ is the second-order remainder of $x^j$ about $l$
divided by $(x-l)^2$. The constant contribution at move $i$
is $z_i(l^{i-1}+l^i)$, and the linear part integrates to $o(1)$.
Since $g_i=0$ for the additional moves,
$V_*,m_*,d_*,r_*$ remain unchanged.

In the common-edge remainder use the indicated $\beta$ and stop
after discarding the negative square, using
$\|\Pi B_h\|^2\le\|B_h\|^2$ directly. Thus replace $J$ by
\[
 J(x)=(1-x^2)(
 (\overline{1/S}+\frac{1}{8\delta S_0})r_*(x)^2+
 \frac{((1-\beta)r_*(x)+(1-l)A(x))^2}{\kappa(1-\beta^2)}
 ).
\]
No estimate on the complementary event is used. All degree and block
checks are unchanged, and we still omit the low-degree indicator
inequality. The remaining spectral polynomial $\mathcal P$
has degree at most $d=2n_l-2$. For all $435$ odds the Bernstein
coefficients of $\mathcal P-10^{-5}$ at degree $d$ are positive
after at most two bisections of $[-1,1]$. Explicitly, on an interval
$[a,b]$ expand $\mathcal P(a+(b-a)y)-10^{-5}=\sum_j f_j y^j$,
padding to degree $d$. Check
$\sum_{j\le k}f_j\binom{k}{j}/\binom{d}{j}>0$ for $0\le k\le d$,
bisecting on failure. The numbers of odds requiring maximum depths
zero, one and two are $213,132,90$, respectively. This proves
$H_{n_l}\ge\widehat R(l)-o(1)$; the same independent endpoint and
entropy comparison as in Lemma~\ref{lem:list_long} finishes the proof.
\end{proof}

\subsection{Lists with prescribed colors}
\begin{lemma}[A contrast of three colors]\label{lem:list_contrast}
Fix a conditioning event as in Theorem~\ref{thm:list_gain}, of probability
bounded below by a positive constant, and work with the resulting
proper local color laws. For each vertex sort its posterior as
$a\ge b\ge c$, with $a+b+c=1$. Split by the ordering permutation
before making any tests. Vertices with $a>1/2$ in such a class are
independent. When $a\le1/2$, define
\[
 L=\frac12(1+\sqrt{1-
 \frac{(1-2a)(1-2b)(1-2c)}{abc}})
\]
with $L=1$ at $c=0$. For $1/2<l<1$ test
\begin{equation}\label{eq:list_eligible}
 (1-2a)(1-2b)(1-2c)\le4l(1-l)abc.
\end{equation}
This is precisely $L\ge l$, including at $c=0$.
For $L\ge l$, write $I_i$ for the three indicators in this order.
There is $t\in[0,1]$ with $\mu:=a-tb$ and $V:=a+t^2b-\mu^2\ge1/12$
such that $(I_1-t I_2-\mu)/\sqrt V$ has edge inner product $-L$
when both marginals are $(a,b,c)$. Moreover, $L\ge(1-2c)/(1-c)$.
\end{lemma}
\begin{proof}
For the calculation first assume $a\le1/2$ and $c>0$. The
symmetrization of the two-color law on an edge whose two
marginal vectors both equal $(a,b,c)$ has zero diagonal and
off-diagonal elements $J_{12}=1/2-c$, $J_{13}=1/2-b$,
$J_{23}=1/2-a$. It has the prescribed row sums. Set
$P=\operatorname{diag}(a,b,c)^{-1}J$. This stochastic matrix
is self-adjoint in the weighted inner product. Its trace is zero;
its determinant is $(1-2a)(1-2b)(1-2c)/(4abc)$. Thus its
eigenvalues are $1,-L,-r$ for $r=1-L$, proving that the radical
is real and $1/2\le L\le1$. A centered color contrast has
minimum possible edge dot product $-L$ after normalization.
This symmetrization is used only to evaluate a quadratic form
with the same function on both ends, not to replace the law.

Put $s=1-c$, $x=a-b$,
\[
 X=c-rs,\qquad Y=Ls-c,\qquad Z=1-2c-rLc,\qquad D=1-(2-r)c.
\]
The centered color-three indicator has edge dot product $-c/s$
after normalization, so $r\le c/s\le L$. In particular $X\ge0$;
$Y>0$ since $c/s\le1/2<L$ in the eligible range. Also $Z>0$
since $c\le1/3$ and $rL\le1/4$. These identities imply
$L\ge1-c/s=(1-2c)/(1-c)$ and
\begin{equation}\label{eq:list_contrast_gap}
 x^2=\frac{cXY}Z,
\end{equation}
the latter by substituting $4ab=s^2-x^2$ and
$(1-2a)(1-2b)=c^2-x^2$ in the determinant formula.

Set $u=xD/(cY)$, $t=(1-u)/(1+u)$. Then $0\le u,t\le1$.
For the only nontrivial inequality let $w=(1-2b)/(2ac)-1$.
Direct expansion gives
\[
 w(1-w)-rL=\frac{(1-2a)(1-2c)(a-b)(b-c)}{4a^2bc^2}\ge0.
\]
Thus $w\in[r,L]$, and $cY-xD=2ac(L-w)\ge0$.
For $f=(1,-t,0)$ and $\mu=a-tb$, $f-\mu{\bf1}$ is the
eigenvector at $-L$. Indeed, up to a scalar, the uncentered
function is $(1+u,u-1,0)$. The third row of the centered
eigenvector equation says $x+uc=(1+L)c(x+us)$, exactly
$xD=ucY$. On the two-dimensional space of centered functions
this row imposes one nonzero linear condition because $cY>0$.
Its kernel is therefore the required eigenline. In particular,
writing $V=a+t^2 b-\mu^2$ gives
\[
 \frac{t(1-2c)+\mu^2}{V}=L,\qquad
 V=ab(1+t)^2+ac+bc t^2\ge ab\ge1/12 .
\]
Here $a\ge1/3$ and $b\ge1/4$. At $c=0$ take $t=0$; then
$a=b=1/2$ and the same two conclusions hold.
\end{proof}

\begin{lemma}[The endpoint probabilities]\label{lem:list_post}
Use Lemma~\ref{lem:list_contrast}, and put $k:=4$, $s:=1-c$,
\[
 q_l:=\frac12(\frac{1+(1-l)^{k+1}}{2-l}+l^k).
\]
Let $I_i$ denote the color-$i$ indicator and $W=(I_1-tI_2-\mu)/\sqrt V$.
Assume the two endpoint vertices have the same marginals as above
and
\[
 \langle W_x,W_y\rangle\ge l^k-o(1),\qquad
 d_3\ge c^2+cs(c/s)^k-o(1),
\]
where $d_i=\Pr[C_x=C_y=i]$. These endpoints need not be adjacent.
In particular $d_3\ge0$ suffices at $c=0$.
Then $\max\{d_1/a,d_2/b\}\ge q_l-o(1)$.
\end{lemma}
\begin{proof}
Use the notation in the proof of Lemma~\ref{lem:list_contrast}.
Here $H$ denotes a local coefficient, not the height.
The sum of the two
off-diagonal probabilities for colors $1,2$ is
$1-2c-d_1-d_2+d_3$. Substitution and rearrangement give
\begin{equation}\label{eq:list_contrast_bound}
 \begin{aligned}
 \max\{d_1/a,d_2/b\}
 &\ge\frac{d_1+t d_2}{a+tb}\\
 &\ge\frac{\mu^2+Vl^k+t(s^2+cs(c/s)^k)}{(1+t)(a+tb)}-o(1)\\
 &=H+(1-H-B)l^k+B(c/s)^k-o(1),
 \end{aligned}
\end{equation}
where
\[
 H=\frac{a^2+t b^2}{a+tb},\qquad B=\frac{tcs}{(1+t)(a+tb)}.
\]
The first line uses the two different events $C_x=1$ and $C_x=2$.
It is a bound on at least one of the two matching posteriors, not
a bound conditional on their union.

In fact
\[
 H\ge\frac1{2(1+r)},\qquad 0\le B\le\frac{r}{2(1+r)}.
\]
These hold immediately for $c=0$. Otherwise, multiplying the
two nontrivial differences by $2(s+xu)(1+r)$ gives respectively
\[
 \frac{2r(1-2c)X}Z,\qquad
 X(-s+\frac{rD}Z+\frac{(1+r)sD^2}{ZY}).
\]
For the first identity use $H=(s^2+x^2+2sxu)/(2(s+xu))$;
for the second use $B=cs(1-u^2)/(2(s+xu))$. Then substitute
Eq.~\eqref{eq:list_contrast_gap}. Both expressions are nonnegative since $D-Y=r$ and
$D-Z=r(2-r)c$.

Since $r\le c/s\le1/2\le l$, Eq.~\eqref{eq:list_contrast_bound} is at least
\[
 \frac{1+r^{k+1}}{2(1+r)}+\frac{l^k}2-o(1)
 \ \ge\ q_l-o(1).
\]
For the final inequality, $r\le1-l$ and
$(1+r^{k+1})/(1+r)$ decreases on $[0,1/2]$ for $k\ge4$,
since $(k+1)r^k+kr^{k+1}\le7/16<1$.
\end{proof}

\begin{lemma}[Four moves for a general contrast]\label{lem:list_contrast_rate}
Put $\zeta=10^{-6}$. For $l=j/10^4$,
$5637\le j\le6900$, take
\[
 c_l=\frac{1-l}{2-l},\quad q_l=\frac{1-c_l+c_l(1-l)^4+l^4}{2}.
 \]
In the negligible-loop case with the unit vectors of edge inner
product $-l+o(1)$ used in the mark, the entropy satisfies $H_4\ge R_4-o(1)$,
where
\[
 R_4=\frac{1+l}{1-l}
 (c-Tg_0^2-\bar L+2z(l^2+l+R(1))-z^2(1+l^2+l^4))
 +\frac{(l^3+l^4)^2}{1-l^8}.
\]
\end{lemma}
\begin{proof}
Take the records $P_1,P_2,P_3$ in Lemma~\ref{lem:list_four}
on $l<0.610$, $0.610\le l<0.650$ and $l\ge0.650$,
respectively. Subtract the actual $l$ from the recorded $l+g_0$.
For $l<0.570$ increase each of the eight $p'$ entries by $0.0009$.
We do not use $\beta$.
Choose the number of increments divisible by the block denominators and the denominator of $V(1)$.
Direct substitution gives $3l^2+2l^3>1$.
For the first three moves the normalized contrast used
in the mark has unit norm and uniform edge dot product
$-l+o(1)$. Thus $e_i=(U_{i+1}-lU_i)/\sqrt{1-l^2}$ has norm
$1+o(1)$ on nonloops, score $(1+l)/\sqrt{1-l^2}+o(1)$ in the
averaged pairing against the first Gaussian input divided by
$t$, and the reverse drift identity by symmetry of the same
mark and the label entropy bound. These are precisely the
input relations for Lemmas~\ref{lem:arrays}, \ref{lem:shift} and~\ref{lem:three};
the fourth move uses the same first prediction with $\tau=0$.

The array construction and the time and two-prediction
bounds only use the unit norm, edge inner product $-l+o(1)$,
Gaussian input and reversal properties of the marked walk. In
particular the last-input time bound uses the covariance of the
Gaussian conditional mean and no color-indicator identity. Use these
bounds for the first three moves as in the joint four-move test.
For the fourth move take $\tau=0$ and use the increment test
$z_4 Z_4-ag_4 k F'_0$ with $z_4=(l^3+l^4)/(1-l^8)$, keeping the
same first edge and prefix law. The drift $F'_0$ depends only
on the start and the prefix, so its fresh score is zero. Its
pairing with $Z_4$ is the same as in the joint argument: conditional
on the first labeled edge and input, the mean of $U_4$ is
$l^3 U_1+v L_{q_3}$ with $q_3(x)=l^2+lx+x^2$. Thus put
\[
 V_*=(1-l)g_4 z_4 q_3/z,\quad m_*=(1-l)g_4z_4 l^3/z,\quad
 d_*=g_4^2,\qquad r_*=-z(l-\theta+x+V_*).
\]
No support property of $F'_0$ is needed since $Y_4$ does not
occur. The spectral contribution of the fresh move now uses
\[
 S_*(x)=2z_4(2l+x)+2z_4(1+z_4l^4)(3l^2+2lx+x^2),
\]
by expanding $2z_4(c_3+c_4)-z_4^2(1+l^8-2l^4c_4)$ about
$c_3=l^3,c_4=l^4$.

In the common-edge remainder the pairing with $\Pi B_A$ is absent.
Complete the square directly at
$B_{r_*}-8C_1e{\bf1}_{s<1/8}B_*$, charging the first-block cross
term by the same Young inequality. This gives the same $E_i$ and
\[
 J(x)=(1-x^2)(\overline{1/S}+\frac{1}{8\delta S_0})r_*(x)^2
\]
since $\|B_{r_*}\|^2=\int(1-x^2)r_*^2\d\nu$. We use neither
the projection nor the bound on the complementary event.
Neither $I_i m_i=0$ nor the low-degree indicator estimate
is invoked. The remaining coefficients $D_*,W_*,B_*,\mathcal P$
are exactly those of the joint four-move computation with these
substitutions. The two information tests bound $H_3$ and $H_4-H_3$
under the same transition matrix.

For each of the indicated $1264$ values rational substitution gives
all the coefficient conditions of the joint four-move computation:
$\rho^8\le r$, $\overline{sH'}<1$, positive $S,D$, each denominator
in $-r\alpha$ greater than $0.85$, $c-\bar\gamma>10^{-6}$, both
strict moment comparisons and $D_*>0.00004$. The first seven degree
sums including $(i+1)E_i$ exceed $0.00003$, and the ninth-power
suffix-minimum sum exceeds $0.00004+3C_1e/4096$, giving the
same tail bound. On each of four equal subintervals of $[-1,1]$,
all degree-ten Bernstein coefficients of $\mathcal P-10^{-5}$
are positive by the same finite comparison. Hence every remaining
term in the joint lower estimate is nonnegative up to $o(1)$.
This proves the lemma.
\end{proof}

\begin{lemma}[Rounding the contrast lists]\label{lem:list_round}
Use the conditioning events in Theorem~\ref{thm:list_gain}.
Take $H_\circ:=7.31048$, $K:=H_\circ-1+\zeta$ and, for any rate
$R$, call $1-K/R$ its reference saving. In increasing order of
$l$ on each binary grid, take the running maximum $Y_i$ of zero
and the reference savings through index $i$ inclusive.
For the contrast at $l$ of Lemma~\ref{lem:list_contrast_rate}
take the largest binary index on $\mathcal L_3$ with
$p_i\le q_l-\zeta$, using $p_i:=p_{l_i}$ and the rates of
Lemma~\ref{lem:list_projected} where applicable.
Put $S_l:=K/(1-Y_i)$ and $D_l:=R_4 S_l/(1+S_l)$.
The conclusion of Theorem~\ref{thm:list_gain} holds for the list of
eligible vertices $a\le1/2$, $L\ge l$ of Lemma~\ref{lem:list_contrast},
with saving $1-(H-1+\zeta)/D_l$ if positive.
\end{lemma}
\begin{proof}
By direct rational substitution $0<Y_i<1$, $R_4<1+S_l$
and $D_l>K$ at all the indicated points. Use the actual odds
attaining $Y_i$. Write $k:=4$.
Split the eligible vertices by the permutation above and by
the two probabilities $a,b$ and contrast coefficient $t$ on a
mesh of width $1/\lceil\log_2 n\rceil$, with $n$ the full graph
order. This costs $n^{o(1)}$ bins. Work on any one bin of
polynomially growing order $N\ge n^\eta$ with fixed $\eta>0$.
One may also take the largest bin. Use the individual
probabilities, $t$, $\mu$ and $V$ in each vector. Adjacent
normalized contrasts have inner product $-L_x+o(1)$ uniformly:
replace both contrast functions by the first, noting that
the uncentered quadratic cross term is
$-t(1-c_x-c_y)$ by exclusion, and use the bound on $V$.
The same argument gives $L_x=L_y+o(1)$ inside a bin.
For the marking Gaussian use
\[
 W'_x=\sqrt{l/L_x}  W_x+\sqrt{1-l/L_x} e_x
\]
with mutually orthogonal private unit vectors perpendicular
to the original moment space. The edge inner product is then
$-l+o(1)$, as required by the general-vector walk estimate.
The marks are not required to arise from indicators.

Use the reversible label construction simultaneously on $W'$
and $(I_3-c)/\sqrt{cs}$ (use zero at $c=0$), testing both
families at each round and summing their potentials. This only
doubles the number of tests and the depth constant. The same
telescoping choice of a good refinement works simultaneously
by summing the finitely many changes. For $W'$ this gives the
even-lag endpoint inner product at least $l^k-o(1)$ with
probability $1-o(1)$ when the loop mass tends to zero. Hence
the same lower bound holds for $W$ by orthogonal dilution at
distinct vertices and unit norm at coinciding ones.
The auxiliary family needs only the labeling procedure, not
another Gaussian. For complete precision, when $c_x<1/\lceil\log_2 n\rceil$
one may use zero at $x$ for this family. Along any subsequence
of bins with limiting $c>0$, all auxiliary vectors eventually
have unit norm and edge dot product $-c/(1-c)+o(1)$; applying
Lemma~\ref{lem:labels} gives the asserted $d_3$ bound in the limit.
If the limit is zero, nonnegativity already suffices.
Passing to converging subsequences of bin parameters in
Lemma~\ref{lem:list_post} now proves the $q_l-o(1)$ bound
uniformly. The primary proof
uses only the selected common refinement and is unchanged.

For every vertex $x$ test two sets, indexed by $i=1,2$, of vertices
$y$ whose conditional probability of color $i$ given $C_x=i$
is at least $q_l-5\cdot10^{-7}$. Either set may be used in
the subordinate binary call; neither is assumed independent.
The conditioning probabilities within the original conditioned
law are at least $1/4$. If every such set is smaller than $N^{b_*}$,
the endpoint can be recorded by its set index, position, label,
and an exception flag with full index on exceptions, giving
$H_k\le b_*/h+o(1)$ at $E=N^h$.
Apply Lemma~\ref{lem:list_contrast_rate} with these marking vectors.
Thin the genuine color indicator in each subordinate list to
the corresponding common marginal. Exclusion persists, so the
entire binary procedure, including any auxiliary call, applies.
For $1/(1+D_l)<h<1$ choose $b_*$ strictly between
$(1-h)(1+S_l)/S_l$ and $\min(1,hR_4)$, possible since $R_4<1+S_l$.
A set of size at least $N^{b_*}$ suffices by
Lemma~\ref{lem:list_binary} with a small fixed exponent loss.
Otherwise the endpoint entropy upper bound contradicts
$H_4\ge R_4-o(1)$ in the negligible loop case. Thus the matching
test suffices. The loss of $n^{o(1)}$ in the number of bins is
absorbed by the strict exponent slack since
$(H-g)D_l/(1+D_l)=H-1+\zeta/(1+D_l)$ for $g=1-(H-1+\zeta)/D_l$.
Lemma~\ref{lem:list_precision} justifies the implementation.
\end{proof}

\begin{lemma}[Precision in the contrast test]\label{lem:list_precision}
The tests in Lemma~\ref{lem:list_round} use fixed-order local
laws, polynomial precision and randomized polynomial time,
also at the boundary of the posterior simplex.
\end{lemma}
\begin{proof}
Use the notation of Lemma~\ref{lem:list_contrast}. Here $L_0$ denotes a local order, not the saving in the labeled count. The local laws
satisfy nonnegativity, consistency, normalization and exclusion
exactly. Only the moment matrix has a negative-eigenvalue
allowance. Thus the probability comparisons, sorting, and the
edge identity with the same uncentered contrast on both vertices
use the original laws, not a perturbed inner product.

For an initial assignment $F$ of at
most $L_0$ vertices with probability at least $\eta>0$, use the
moment vectors of ${\bf1}_F f/\sqrt{\Pr[F]}$ for conditional
color functions $f$. In the Gram matrix repaired by $2^{-100n}I$,
the inner products differ from conditional expectations by at most
$2^{-100n}$ times the product of the two coefficient norms of
${\bf1}_F f$ divided by $\Pr[F]$. For the additional conditioning
on color one or two, $\Pr[F]$ is replaced by at least $\eta/4$
since $b\ge1/4$. Repetitions are interpreted as events on the union;
skip inconsistent assignments. Allow $L_0+1$ extra degrees per
factor in addition to the ordinary binary tests, including their
own conditioning and thinning. Independent thinning preserves
the bounds by averaging the corresponding squares over its coins.
All coefficient norms for fixed-order polynomial families here
are polynomially bounded. The primary contrast has $V\ge1/12$;
the optional centered third indicator is used only at
$c\ge1/\lceil\log_2 n\rceil$. Consequently all Gram changes,
including unit normalization, are $O(2^{-90n})$ for large $n$.
Append the private orthogonal directions after normalization.
Binning uses rational mesh $1/\lceil\log_2 n\rceil$ and the
individual bounded-degree algebraic coefficients by exact
comparison, before numerical sampling. Positive rational
probabilities have polynomial bit lengths; even division by
$cY$ when computing the algebraic number $u$ costs polynomial
precision, since $Y=Ls-c\ge(2l-1)/3$ and $c>0$ on this branch.
The eligibility and posterior tests themselves are rational.
The primary Gram entries can thus be supplied to the ordinary
matching test to any needed inverse-polynomial accuracy. For
example, approximate each entry symmetrically within $N^{-100}$
on a bin of order $N$. The operator error is at most $N^{-99}$.
Adding $N^{-80}I$ to this approximation therefore gives a
positive definite rational matrix equal to the ideal Gram
matrix plus positive noise of operator norm at most $2N^{-80}$.
Sample it as in Lemma~\ref{lem:mark}. The label refinements are
not implemented.

At $a>1/2$ handle each named-color class by independence; at
$a=1/2$ with $c>0$ the eigenvalues are $1,-1,0$ and the indicated
contrast still has $V>0$. At $c=0$ choose $t=0$. A sequence of
bins with limiting $c=0$ need not have $t\to0$. For any limit
$t\in[0,1]$ one has $a=b=1/2$, $\mu=(1-t)/2$,
$V=(1+t)^2/4$, $L=1$, $H=1/2$ and $B=0$ in Eq.~\eqref{eq:list_contrast_bound}, so the same
posterior bound follows from $d_3\ge0$. For limiting $c>0$ the
auxiliary vectors are eventually all normalized. Equal posterior
coordinates pose no tie issue because the ordering is fixed in
each bin. Coincident endpoints already meet the posterior test;
a negligible loop probability is used only for the walk estimates.
\end{proof}

\subsection{Information from several branches}
\begin{lemma}[A class of four-step endpoints]\label{lem:list_field}
Use $H:=7.356187$, $H_\circ:=7.31048$ and $\omega_*:=0.007244$.
In the vertex walk of Lemma~\ref{lem:vertex_moments} take $X:=x_4$ and $A:=x_8$.
Use the corrected unlabeled chain. Write $P$ for the four-step vertex
kernel without signs. It is symmetric, with uniform stationary law,
by reversibility of the ordered move. For a stationary pair $X,A$ put
\[
 s_{XA}=\langle v_X,v_A\rangle,\qquad
 h_{XA}=-\log_E P(X,A),\qquad w_{XA}=H-h_{XA}.
\]
Here $E^H=n$; asymptotically equivalent normalizations change the definitions by $o(1)$.
Write $\hat s:=s_{XA}$, $t_s:=\E[\hat s^2]$ and
$\sigma_*:=H-H(A\mid X)/\log E$. Let $J_0$ denote the following class.
In the four-step vertex kernel partition the ordered
stationary pairs $X,A$ by symmetric bins of $(s_{XA},h_{XA})$, including a single tail bin. Use bounded
ranges up to $h\le H+1/\sqrt{\log E}$ and widths tending to zero
slowly enough that there are $E^{o(1)}$ bins, for instance
$1/\sqrt{\log E}$. Given $X$ and the bin $J_0$ of $X,A$, let
$M_*=\E[v_A\mid X,J_0]$ as a planar color function. The average
here uses the four-step kernel alone, before inspecting colors. Put
\[
 b_*=(Jv_X)\cdot M_*,\qquad T_*=b_* Jv_X,\qquad
 \bar c_\perp=t_s+\E[\|T_*\|^2] ,
\]
where $J$ in these expressions is the quarter turn and the dot
product is pointwise on the local color functions. The expectations of squared norms include the stationary pair law.
In particular $J_0$ has $E^{o(1)}$ values. Choose any
sequence of nontail bins of masses $E^{-o(1)}$ converging in $(s,h)$
to $(s_*,h_*)$. Then $H-h_*\ge0$. Put
\[
 \begin{gathered}
 w_*:=(H-h_*+\omega_*)/(1+\omega_*),\qquad
 \Phi(s):=As-B-Ds^2,\\
 A:=5.86586,\quad B:=0.05146,\quad D:=9.25090 .
 \end{gathered}
\]
Here $A$ in the polynomial is a scalar. We call the class violating
on an interval $I$ with increment $e$ if some $w'\in I$ satisfies
$w_*\le w'\le\Phi(s_*)+e+10^{-7}$.
We have $\E[\hat s]=m_4$ and $\sigma_*=\E[w_{XA}]$.
\end{lemma}
\begin{proof}
The first identity in the last sentence follows by stationarity from the even length
of the walk, and the second follows from the entropy formula.
Each row has at most $E^H$ entries, so
$\Pr[h_{XA}>H+t]\le E^{-t}$ for $t>0$. This proves the assertion
about $h_*$ and bounds the expectation of $(h_{XA}-H)_+$ by
$1/\log E$. In particular the tail bin makes a vanishing contribution
to both identities.
\end{proof}

\begin{lemma}[Counting possible roots]\label{lem:list_anchor}
Use a class of Lemma~\ref{lem:list_field} with limits $s_*,h_*$.
Restrict the symmetric pair law to this bin, normalize, and call its
marginal $\pi$ and conditional transition $K$. We have
$\max_u\pi_u\le E^{-H+o(1)}$ and
$K(u,v)\le E^{-h_*+o(1)}$ on pairs except for rows with total stationary
mass $o(1)$. For the latter assertion, discard rows whose unnormalized
bin probability is less than the overall bin mass divided by $\log E$.
Stationarity permits ignoring such rows in any fixed finite sample.

Sample a stationary vertex $X$ and $k$ independent $K$-neighbors,
and from each of these any fixed finite rooted tree of additional
$K$-neighbors, independently before inspecting colors. Call all the
vertices other than $X$ the anchors. Given the identities of the first
$k$ neighbors, the descendant identities do not depend on $X$.
For $w>w_*$ define
\[
 b_k(w):=\max\{w,kw-(k-1)\delta\},\qquad
 \delta\in\{0.0059,0.00710\}.
\]
For any list depending only on the anchor identities and an assigned
color string, a reference saving $Y\ge b_k(w)$ implies that
the probability of membership of $X$ is $o(1)$, assuming the list
size bounds of Theorem~\ref{thm:list_gain}. Here the reference saving
of an independent list is one.
\end{lemma}
\begin{proof}
By a reference saving $Y$ we mean the saving at $H_\circ$;
use the rate attaining any running maximum. We have
$(H-H_\circ)/6.310481=0.045707/6.310481<\omega_*$. Thus for the actual saving
$\widetilde Y$ and the attaining rate $R$,
\[
 \widetilde Y\ge 1-\frac{H-1+\zeta}{R}
 =Y-\frac{H-H_\circ}{H_\circ-1+\zeta}(1-Y)
 \ge (1+\omega_*)Y-\omega_*.
\]
For zero saving use the full list, and for independent lists the
right side is one. Since $\omega_* /(1+\omega_*)>0.00710\ge\delta$,
\[
 \widetilde Y\ge k((1+\omega_*)w-\omega_*)>k(H-h_*).
\]
For a list depending on all anchor identities and an assigned color
string, of size at most $E^{H-\widetilde Y}$, the probability that $X$ is on
that list is at most
\[
 o(1)+E^{kH}E^{H-\widetilde Y}E^{-H-kh_*+o(1)}=o(1)
 \qquad\text{if }Y\ge b_k(w).
\]
Sum first over the first neighbors, and for each of these
average over the descendant identities before summing the at most
$E^{H-\widetilde Y}$ possible roots. Every root except for
rows of aggregate mass $o(1)$ has probability at most
$E^{-H-kh_*+o(1)}$ jointly with any prescribed first generation.
Descendants therefore do not increase the exponent.
\end{proof}

\begin{lemma}[The colored tree]\label{lem:list_tree}
Consider consistent laws on colored rooted trees, invariant under
re-rooting, color permutations and rooted isomorphisms, such that
$\Pr[C_X=C_A]=(1+2s_*)/3$ for a root and a neighbor.
For every event $F$ observed in $k$ branches and any named
color $c$, use the upper bound
\[
 \E[{\bf1}_F({\bf1}_{C_X=c}-p_i+\zeta/2)]\le0
\]
at every binary index with $Y_i\ge b_k(w)$, $w>w_*$.
Write $x,y,z$ for the empirical frequencies among the neighbors
of the root color, then the two other colors in decreasing
order of their frequencies. Then $\E[x]=(1+2s_*)/3$. For any
upper bound $p$ at $k=1$ we have $x,y,z\le p$ almost surely.
For an upper bound $q_k$ at $k$ branches we have
\[
 \E[F_k]\le0,\qquad F_k:=x^k-q_k(x^k+y^k+z^k).
\]
These assertions apply under the size bounds of Theorem~\ref{thm:list_gain} in every limiting tree as the order and
tuple-length bounds tend to infinity and the cutoff tends to zero.
\end{lemma}
\begin{proof}
For each fixed finite rooted tree, sample its vertices by $K$ and
its colors from the local laws on their union, permitting repetitions.
Use a diagonal subsequence, consistency, and extension on the countable
infinite tree with countably many children per vertex. The resulting
color law is invariant under all finite permutations of branches and
under re-rooting across an edge; this last fact follows on each finite
tree by detailed balance before assigning colors. Conditional on the
root color the sequence of colored branches is exchangeable. Empirical
frequencies of finitely many possible branch marks exist almost surely
by the exchangeable sequence theorem. In computing averages involving
a fixed number of branches and any permutation-invariant bounded root
statistic, they may be treated as independent samples from the empirical
frequencies: average over distinct indices among the first $N$ children
and let $N$ tend to infinity. This last assertion is simply sampling
without replacement followed by dominated convergence. Deleting or
adding one branch does not change a limiting frequency. The same facts
hold simultaneously at the countably many vertices.

At a vertex let $S$ be its own color, let $T$ be the more frequent
of the two remaining colors among its neighbors, and let $L$ be the
last color. Break ties by independent fair coins. The auxiliary coins
can be included independently in the upper tests, or averaged after conditioning.
At the root put $x,y,z$ equal to the frequencies of $S_A=S_X$, $S_A=T_X$ and $S_A=L_X$,
respectively, among its neighbors $A$. Thus $x+y+z=1$, $y\ge z$, and
\[
 \E[x]=(1+2s_*)/3.
\]
The marks at a neighbor are determined by the descendant branch,
since deleting one edge changes no empirical frequency.
For every finite color string on branches, Lemma~\ref{lem:list_anchor}
excludes the corresponding list except with probability $o(1)$.
The skipped contribution is bounded by the probability cutoff.
Outside these exceptions the posterior is at most $p_i-\zeta/2$.
Summation followed by approximation extends the upper test to
all observable events, including independent tie coins.
To see the pointwise bound, predict $A$ with $X$ as the anchor,
taking as signal that the frequency of color $c$ at $X$ exceeds
$p$. Re-root and average over choices of $A$. The positive part
of this excess has expectation zero. For the last assertion
prescribe all $k$ sampled neighbors to have one given color and
sum over that color. The empirical frequencies give the displayed
powers. No distribution on colorings of the whole graph is used.
\end{proof}

\begin{lemma}[Conditional averages of the contrast]\label{lem:list_posterior}
Use the rates $D_l$ of Lemma~\ref{lem:list_round} and let $w_l$
be the running maximum of $1-K/D_l$ in increasing order of $l$.
Use the first attaining index, so that the least index meeting
a prescribed saving always uses its own rate.
At any $w_l\ge b_k(w)$ every posterior triple $(x,y,z)$ on
a nonnull event observed in $k$ branches in Lemma~\ref{lem:list_tree}
satisfies
\begin{equation}\label{eq:list_contrast_region}
 (1-2x)(1-2y)(1-2z)\ge4l(1-l)xyz.
\end{equation}
More precisely the matrix condition
$M_l(p):=J(p)+l\operatorname{diag}(p)-(1+l)pp^\top\succeq0$
holds for $p=(x,y,z)^\top$ with $J(p)$ of Lemma~\ref{lem:list_contrast}.
In particular
\[
 \frac{1-l}{2-l}\le x,y,z\le\frac l{1+l},\qquad
 yz\ge\frac{(1-2x)^2}{4(1-2x-l(1-l)x)} .
\]
The same statements hold almost surely for the empirical
frequencies when $k=1$.
\end{lemma}
\begin{proof}
If the attaining index is smaller than $l$, use $M_{l'}$ there
and note that $M_l-M_{l'}$ is a nonnegative multiple of a covariance.

For $p=(x,y,z)$ with
$\max p_i\le1/2$ let $J(p)$ be as above. The condition
$L(p)\le l$ is equivalent, for positive coordinates, to
\[
 J(p)+l\operatorname{diag}(p)-(1+l)pp^\top\succeq0.
\]
Indeed this is the centered edge quadratic form plus $l$
times its variance. It is matrix concave in $p$ since $J$
is affine and $pp^\top$ is matrix convex. Hence the feasible
region in the closed simplex cut by $\max_i p_i\le1/2$ is convex
and closed with the matrix formulation. At zero coordinates
the only possibilities, up to permutation, are $(1/2,1/2,0)$;
there the form fails for $l<1$ and the vertex is already covered
by Eq.~\eqref{eq:list_eligible}. Thus one must retain the matrix condition or the
accompanying positive lower marginal bound when using Eq.~\eqref{eq:list_contrast_region}.
For finite anchor strings, Lemma~\ref{lem:list_anchor} excludes
membership in the eligible list with vanishing probability
and also excludes each $a>1/2$ list. Condition on the observed
branch event and average the remaining posterior triples using
convexity. Vanishing-mass exceptions do not affect the limiting
closed condition. Approximation then gives the assertion for
arbitrary branch events. In particular reversing a single
step and testing branch frequencies gives this restriction
almost surely on the root frequency triple.

Since Eq.~\eqref{eq:list_contrast_region} may be written
\[
 4yz(1-2x-l(1-l)x)\ge(1-2x)^2,
\]
one may use $yz\ge(1-2x)^2/(4(1-2x-l(1-l)x))$ for fixed $x$.
The denominator is positive since $x<1/2$ there. Each color
indicator's centered edge odds are bounded by $L$, hence
$x,y,z\le l/(1+l)$ and $x,y,z\ge(1-l)/(2-l)$.
The lower bound follows from $L\ge(1-2c)/(1-c)$ in
Lemma~\ref{lem:list_contrast} with $c$ the smallest coordinate.
\end{proof}

\subsection{Bounds on the root correlation}
\begin{lemma}[One-neighbor thresholds]\label{lem:list_menu}
On $\mathcal L_3$ with the rates of Lemma~\ref{lem:list_projected},
form pairs $((3p_i-1)/2,Y_i)$ in increasing order of $i$.
Start with $(0,0)$, keep only strict increases in the saving,
and append $(0.250001,1)$. The resulting $2074$ pairs satisfy
\[
 s_*\ge s_0\quad\Longrightarrow\quad w_*\ge w
 \qquad\text{for every pair }(s_0,w).
\]
\end{lemma}
\begin{proof}
The count follows by rational comparisons. If $w_*<Y_i$,
predict the color of the neighbor from the branch containing
the root in Lemma~\ref{lem:list_tree}. The operational threshold
gives $(1+2s_*)/3\le p_i-\zeta/2<p_i$.
For the last pair use the independent list of vertices of any
one color with posterior at least $1/2+10^{-7}$. If $w_*<1$ the
same argument gives $(1+2s_*)/3\le1/2+10^{-7}$,
which is impossible at $s_*\ge0.250001$.
\end{proof}

\begin{lemma}[A bound on each interval]\label{lem:list_interval}
Assume the restrictions in Lemmas~\ref{lem:list_tree} and
\ref{lem:list_posterior}, together with those in
Lemma~\ref{lem:list_adaptive} at the specified intervals.
For $w_*\le w'$ with $w'\in[a,w)$ the following finite test gives a rational
upper bound $u$ on $s_*$, with
\[
 u< A/(2D),\qquad Au-B-Du^2+0.000005\le a
\]
on every accepted interval. Bisection starting at
$[0,A^2/(4D)-B+0.000005)$ terminates.
The same holds when starting at $[j/1000,k/1000)$ and replacing
$B$ throughout the test by $B-e$ for each of the following triples
$(j,k,10^6e)$:
\[
 \begin{gathered}
 (180,250,1350),\ (250,260,1000),\ (260,280,1600),\\
 (280,440,2000),\ (440,460,850),\ (460,463,230).
 \end{gathered}
\]
\end{lemma}
\begin{proof}
Put $A=5.86586,B=0.05146,D=9.25090$.
Use $\delta=0.0059$ in Lemma~\ref{lem:list_anchor} on the original
interval and $\delta=0.00710$ on each of the six additional intervals.
First consider the original interval. For a violation we would have
\[
 w'\le As_*-B-Ds_*^2+10^{-7}.
\]
Negative $s_*$ is impossible in this inequality.
Start with $w'\in[0,W)$ where
$W=A^2/(4D)-B+0.000005<1$. At a node $[a,w)$ take $u$ to be
the threshold at the first entry of the $2074$-entry menu of Lemma~\ref{lem:list_menu} whose
saving is at least $w$. Thus $s_*\le u\le 0.250001<A/(2D)$.
Accept if $Au-B-Du^2+0.000005\le a$.

When $w>0.04$, take the first $l$ with $w_l\ge w$ if it exists.
Write $q_k'$ for the first padded posterior on $\mathcal L_3$
with saving at least $b_k(w)$ or $1/2$
if absent. By Lemmas~\ref{lem:list_tree} and~\ref{lem:list_posterior},
\[
 \begin{gathered}
 v:=c_l\le x,y,z\le p:=\min(q_1',l/(1+l)),\\
 yz\ge n(x)/d(x),\qquad
 n(x)=(1-2x)^2,\quad d(x)=4(1-2x-l(1-l)x).
 \end{gathered}
\]
Check $p\in(1/3,1/2)$ and $d(p)>0$.
Use $P_0(t)=2,P_1(t)=1-t$ and
$P_k(t)=(1-t)P_{k-1}(t)-n(t)P_{k-2}(t)/d(t)$.
For $t=x$ this is the sum of the two $k$th powers at fixed
sum $1-x$ and product $n(x)/d(x)$. Those numbers are
nonnegative since the actual product is at least this large;
the sum of powers can only increase when the product is
decreased. Thus Lemma~\ref{lem:list_tree} gives $\E[f_k(x)]\le0$, where
\[
 f_k(t)=(1-q_k')t^k-q_k' P_k(t).
\]
To bound $\E[x]$ start with $b=p$ and take
$k=2,\ldots,6$ in order. Use a degree only if
$q_k'<1/2$ and $f_k(b)>0$.
Bisect $[v,b]$ seventeen times, retaining the left half if
$f_k$ at the midpoint is positive and the right half
otherwise. Let $r$ be the final upper endpoint. When
$f_k'(r)>0$ verify
\[
 d(t)^{\lfloor k/2\rfloor}
 (f_k(t)-f_k'(r)(t-r))\ge0
 \qquad(v\le t\le p).
\]
This is a polynomial of degree at most nine. Check nonnegativity
of all degree-nine Bernstein coefficients; on failure bisect
and repeat in both children through depth fourteen. Use only
successful checks, which imply $\E[x]\le r$ by taking
expectations after division by the positive denominator.
Replace $b$ by the minimum of itself and
$(1+\lfloor10^8r\rfloor)/10^8$ on success.
At the end replace $u$ by $\min(u,(3b-1)/2)$.
If $w\le0.04$ or no such $l$ exists retain the original $u$.
Apply the same acceptance rule.

On failure try Lemma~\ref{lem:list_ordered} if $w\le0.079$ and
Lemma~\ref{lem:list_adaptive} if $0.2<w<0.48$ and $w-a<0.002$.
Otherwise or on failure of all applicable tests bisect the
interval at its midpoint and repeat on both children.
Rational substitution gives 493 nodes, including internal nodes, of maximum depth 14. The adaptive tests at degrees two and three accept 30 and 29 nodes respectively.
For the additional intervals start each bisection at the indicated
endpoints and use $B-e$ in both the acceptance rule and the
24 midpoint comparisons of Lemma~\ref{lem:list_adaptive}.
All savings use the same upper endpoints as before in the sense
that they are tested at the right endpoint of each current node.
This gives $400$ nodes in total of maximum depth eight, with
$35$ and $54$ acceptances by the two adaptive tests.
\end{proof}

\begin{lemma}[An ordered branch]\label{lem:list_ordered}
When the first comparison of Lemma~\ref{lem:list_interval}
fails and $w\le 0.079$, set
\[
 (k_1,k_2,k_3;\alpha_0,\alpha_1,\alpha_2,\alpha_3):=
 \begin{cases}
 (5,6,7;0.079,0.0284,0.1075,0.0516)&w\le0.052,\\
 (4,5,3;0.075,0.0163,0.1499,0.0594)&0.052<w\le0.079.
 \end{cases}
\]
Use $c_l$ and $c_{l'}$ at the first contrast indices with
savings at least $w$ and $b_{k_3}(w)$, respectively. Both exist,
as $b_{k_3}(w)\le w_{0.6900}$. Round these bounds down to
multiples of $10^{-8}$, obtaining $c,g$. Take $p,q,r$ from
$q_1',q_{k_1}',q_{k_2}'$ respectively, rounding up to the next
strictly larger multiple of $10^{-8}$. As before
$c\le x,y,z\le p$, $0<c<1/3<p<1/2$, $c<1-p-c<p$.
The following construction gives a further upper bound on $s_*$.
\end{lemma}
\begin{proof}
With $u=(x,y,z)$ let $r_\pi$ be the empirical frequency of
neighbors whose ordered colors $(S_A,T_A,L_A)$ have positions
$\pi(0),\pi(1),\pi(2)$ in the order $(S_X,T_X,L_X)$ of
Lemma~\ref{lem:list_tree}, starting from zero. For $\pi=(t,u',e)$ put
\[
\begin{aligned}
 C_\pi={}&\alpha_0({\bf1}_{\pi=(1,2,0)}-{\bf1}_{\pi=(2,0,1)})\\
 &+\alpha_1({\bf1}_{u'=0}-q)(3u_{u'})^{k_1-1}\\
 &+\alpha_2({\bf1}_{t=0}-r)(3u_t)^{k_2-1}\\
 &+\alpha_3(g-{\bf1}_{e=0})(9u_tu_{u'})^{(k_3-1)/2}.
\end{aligned}
\]
We have $\E[\sum_\pi r_\pi C_\pi]\le0$. The first term
has mean zero by edge reversal. For the next two terms observe the
order on one branch and predict its second or first tag at the root,
prescribing the predicted tag on the other $k_1-1$ or $k_2-1$ branches,
respectively. The last term prescribes the first tag on $(k_3-1)/2$
additional branches and the second tag on as many more. The third tag
then has posterior probability at least $g$ by the contrast restriction
on $k_3$ branches. In each case sum over the six absolute orders of
the first branch, with zero contribution on null events. The order is
observable in this branch because omitting its parent does not affect
empirical frequencies and tie coins are independent. Averaging over
distinct branches gives the stated products without observing the
root order.

For each $t$ one has $\sum_{\pi(0)=t}r_\pi=u_t$.
Consequently $s_*$ is at most the expected value of
\[
 \frac{3x-1}2-\frac32\sum_{t=0}^2u_t\min_{\pi(0)=t} C_\pi.
\]
Take the two intervals for $x$ with endpoints $c,1-p-c,p$.
On either interval $[b,d]$ set
\[
 x=b+(d-b)\alpha,\qquad
 y=(1-\beta)(1-x)/2+\beta\min(p,1-x-c),\qquad z=1-x-y .
\]
The square $0\le\alpha,\beta\le1$ covers all relevant
triples with $y\ge z$. On each square use the degree-$(7,7)$
Bernstein coefficients of $(3x-1)/2$ and the six polynomials
$3u_tC_\pi/2$. The degree bound follows since $x,y,z$ are
affine in each parameter and the largest total degree in
$x,y,z$ is seven. For each coefficient of the first polynomial,
subtract the sum over $t$ of the smaller of the corresponding
two coefficients. The largest result, over both squares and all
indices, bounds the displayed expression: it is the maximum of
eight polynomials, and each is bounded by its largest Bernstein
coefficient. For example the coefficients of any such polynomial
are $M^{-1}P(M^{-1})^\top$, with
$M_{ij}=\binom7j (i/7)^j(1-i/7)^{7-j}$ and $P_{ij}$ the value
at $(i/7,j/7)$, for $0\le i,j\le7$.

Decrease the current upper bound on $s_*$ to this bound if
smaller. Accept if $Au-B-Du^2+0.000005\le a$ with $u$ the resulting scalar upper bound.
\end{proof}

\subsection{Two colors in the same walk}
\begin{lemma}[A simultaneous test of two colors]\label{lem:list_pair}
In the marked walk of Lemma~\ref{lem:list_round} restrict the individual posterior
probabilities to $[v,p]$ with $v>0$. In particular all coordinates are bounded below by
$v>0$. Test every choice of two distinct named colors. In this estimate only, $a,b$
denote their probabilities and $c$ the third, without an ordering assumption; $p$ when
bold or used as a vector denotes the pair of probabilities, not the upper endpoint. Use
the same marked walk, including all three centered normalized indicators in the
simultaneous refinement. This requires only a fixed increase in the number of fields.
The extra conditioning in a posterior list uses a probability at least $v$, so one can
use $\eta\min(v,1/4)$ in place of $\eta/4$ in Lemma~\ref{lem:list_precision}. The
following calculations are for limiting probabilities in a bin, in the negligible-loop
case.

Write $V$ for the covariance matrix of the two indicators and $W$ for the negative cross Gram on a single edge. By exclusion and the two marginals,
\[
 V=\begin{pmatrix}a(1-a)&-ab\\-ab&b(1-b)\end{pmatrix},\qquad
 W(z)=\begin{pmatrix}a^2&ab+c-1/2+z\\ab+c-1/2-z&b^2\end{pmatrix}.
\]
Here $z$ can depend on the edge. In particular the sum of the two off-diagonal
probabilities for colors one and two on an edge is $1-2c$. We will allow every real
$z$. Set $R=V^{-1}$; the determinant of $V$ is $abc$.

For a typical four-step endpoint pair in the labeled walk, write $d_i$ for the
probability in the color law that both endpoints have color $i$. Up to errors vanishing
in probability, there are a real $z$ and a symmetric matrix $G$ with
\begin{equation}\label{eq:list_post_pair}
 \begin{gathered}
 W(z)^\top R W(z)\preceq G\preceq V,\\
 d_i/p_i\ge p_i+(GRG)_{ii}/p_i\quad (i=1,2),\quad (p_1,p_2)=(a,b).
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
Regard the two centered indicator vectors as columns of $F(x)$ at the state $x$ and put
$F_j=P^jF$ for the labeled transition $P$. At consecutive states $x=X_2,y=X_3$ put
$G=F_1(y)^\top F_1(y)$. Conditional on $y$ the covariance estimates in
Lemma~\ref{lem:labels} give
\[
 F(x)^\top F_1(y)=G+o(1).
\]
Conditional on $x$ they give $F(x)^\top F_1(y)=F(x)^\top F_2(x)+o(1)$. The same bounds
at $y$ give $F_1(y)^\top F(y)=F(x)^\top F(y)+o(1)=-W(z)^\top+o(1)$ for a choice of sign
of $z$. All these estimates are in probability; each uses only finitely many tests
against vectors fixed by the conditioning state, of norm at most one. The covariance
estimates for the union of the families follow by summing the finitely many refinement
potentials. Jensen gives $G\preceq V+o(1)$, and projection of $F_1(y)$ onto the columns
of $F(y)$ gives the lower bound on $G$. Projecting $F_2(x)$ onto the columns of $F(x)$
now gives $F_2(x)^\top F_2(x)\succeq GRG-o(1)$. Finally, conditional on $x$, the two
endpoints are independent draws from the two-step row. By the two-step covariance
estimate their centered cross Gram is $F_2(x)^\top F_2(x)+o(1)$ in probability. Its
diagonal is $d_i-p_i^2+o(1)$, proving Eq.~\eqref{eq:list_post_pair}. All projection
statements may equivalently be read on subsequential limiting Gram matrices, where all
perturbations vanish and $V$ is invertible.
\end{proof}

\begin{lemma}[An affine lower estimate]\label{lem:list_affine}
In Lemma~\ref{lem:list_pair}, write $p:=(x,y)^\top$ for the
two probabilities, without an ordering assumption.
Put $E_{12}=E_{21}=1$, $E_{11}=E_{22}=0$, $J_{12}=-J_{21}=1$, $J_{11}=J_{22}=0$, and
\[
 V(p)=\operatorname{diag}(p)-pp^\top,\qquad W(p)=pp^\top-(x+y-1/2)E.
\]
Take either of the following records in order $(10^3p_0,10^4u,10^4T)$, reading the matrix by rows:
\[
 (371,349;9843;3027,-471,-851,3671),\qquad
 (375,347;9874;3169,-361,-814,3935).
\]
Set $D=\operatorname{diag}(u/p_{01},(1-u)/p_{02})$, $H=TD+DT^\top$, $R=V(p_0)^{-1}$,
\[
 z_0=-\frac{\tr[H J^\top R W(p_0)]}{\tr[H J^\top R J]},\qquad
 X=R(W(p_0)+z_0J),\qquad U=TDT^\top+XHX^\top.
\]
Put $C=D+U+XH+HX^\top$, $h=\tr[XHE]$, $d=(D_{11},D_{22})^\top$,
\[
 e=h-p_0^\top C p_0,\qquad M=2Cp_0-(U_{11},U_{22})^\top-2h(1,1)^\top .
\]
For both records $H,C$ are positive definite and $M>d/2$ entrywise. We have
\[
 \max(d_1/x,d_2/y)\ge\frac{e+M^\top p}{d^\top p}-o(1).
\]
\end{lemma}
\begin{proof}
Positive definiteness and the strict coordinate comparisons follow by rational
substitution. First take $a=x,b=y$ and use the notation of Lemma~\ref{lem:list_pair}.
For $0\le u\le1$ put $D=\operatorname{diag}(u/a,(1-u)/b)$. Choose any real $2$ by $2$
matrix $T$ with $H=TD+DT^\top\succeq0$. Then
\begin{equation}\label{eq:list_post_tangent}
 \begin{aligned}
 \max(d_1/a,d_2/b)&\ge ua+(1-u)b-\tr[D T^\top V T]\\
 &\quad
 +\inf_{z\in\mathbb R}\tr[H W(z)^\top R W(z)]-o(1).
 \end{aligned}
\end{equation}
Indeed take the weighted average of the two inequalities in Eq.~\eqref{eq:list_post_pair} and use
$(G-VT)^\top R(G-VT)\succeq0$. After tracing against $D$, the linear term in $G$ is
$\tr[HG]$, to which the first bound in Eq.~\eqref{eq:list_post_pair} applies. There is
no assumption that $G$ commutes with $R$ or any other matrix. The scalar infimum is a
quadratic minimization.
Now take $D$ as in the statement, with its two fixed positive entries.
Multiply the left side of the claim by $d^\top p$ and lower-bound this product by the
corresponding sum with weights $D_{11}x,D_{22}y$. By Eq.~\eqref{eq:list_post_pair} the
result is at least $p^\top D p+\tr[DGV(p)^{-1}G]$ in the limit. The tangent at $T$ from
Eq.~\eqref{eq:list_post_tangent} and then completion of the square at $X$ give the
lower bound
\[
 p^\top Dp-\tr[U V(p)]+2\tr[H X^\top(W(p)+zJ)].
\]
The term in $z$ vanishes by the choice of $z_0$. Expanding and using $(p-p_0)^\top
C(p-p_0)\ge0$ proves the claim. This argument requires no averaging over the skew part
and holds in probability for all limiting triples. Truncating the rational lower bound
at $1/2$ gives a function nondecreasing in both coordinates, since $M>d/2$.
\end{proof}

\begin{lemma}[The two-color tangent]\label{lem:list_adaptive}
At an unresolved interval $[a,w)$ of Lemma~\ref{lem:list_interval}
with $0.2<w<0.48$ and $w-a<0.002$, the following additional test
is sufficient for acceptance. Use the $v,p$ and the contrast index
$l$ of that lemma. In particular we can require $v\le x,y,z\le p$
on individual posterior triples before averaging, outside a union
of exceptional lists. The extra lists have the size guarantee
of Theorem~\ref{thm:list_gain}.
\end{lemma}
\begin{proof}
In the sorted bins test the normalized indicator of the first color in the common label
construction. Its marginal $a$ is at least $1/3$ and at most $1/2$. If $a\ge t$, the
even-lag endpoint estimate for this family gives
\[
 d_1/a\ge a+a^4/(1-a)^3-o(1)\ge q(t)-o(1),\qquad q(t):=t+t^4/(1-t)^3.
\]
This uses the same marked walk, not a new Gaussian; the label argument does not require
the auxiliary family to be the marking family. At an unresolved node $[a,w)$ with
$0.2<w<0.48$ and $w-a<0.002$, take the current upper bound on $s_*$ and bisect from
zero to this bound 24 times, retaining a midpoint as lower endpoint if it meets the
node acceptance rule and as upper endpoint otherwise. Let $s$ be the final lower
endpoint and $b=(1+2s)/3$. For $k=2,3$ with $q=q'_k<1/2$ test the inequality
\[
 (1-q)x^k-q(y^k+z^k)\ge m(x-b).
\]
Use $10^4m$ equal to the following base plus one of $0,-200,200,-500,500,-850,850,-1500,1500$ in this order:
\[
 \begin{gathered}
 7800+\operatorname{trunc}(7000(w-0.25))+\lfloor35000(w-0.36)_+\rfloor,\\
 4500+\operatorname{trunc}(10000(w-0.25)),
 \end{gathered}
\]
respectively, with truncation towards zero.

First, the tested inequality on $v\le x\le p$ is equivalent to $|y-z|\le\sqrt{f/g}$ where
\[
 f=2^{k-1}((1-q)x^k-m(x-b))-q(1-x)^k,\qquad g=(2k-3)q(1-x)^{k-2}.
\]
Writing $N=f'g-fg'$, require $f\ge10^{-12}$ and $N^2+4Nfg'-2N'fg\ge0$ on this whole
interval by the degree-nine test through depth fourteen. This implies concavity of the
square root by differentiation. Thus the tested region is convex and the inequality
passes from raw posterior triples to arbitrary mixtures in the limiting colored tree
exactly as for the matrix condition.

Second, start at $[v,p]$, using $a,c$ below for the endpoints of the current
subinterval. For the adaptive tangent test on a subinterval $[a,c]$ use the following
calculation only on a putative raw triple violating the tested inequality. Designate
the two colors having coordinates $x$ and $y$, with $y\ge z$. Write $f_-$ for the
minimum degree-nine Bernstein coefficient of $f$ on this subinterval, $g_+$ for the
maximum Bernstein coefficient of $g$. Since $|y-z|>\sqrt{f/g}$,
\[
 y\ge y_0:=\frac{1-c+10^{-7}\lfloor 10^7\sqrt{\max(0,f_-)/g_+}\rfloor}{2}.
\]
Use at $(a,y_0)$ both truncated rational lower bounds of Lemma~\ref{lem:list_affine}
and the first-color lower bound $a+a^4/(1-a)^3$, taking their maximum before the
binary-grid lookup. The latter bound remains available on the largest color even if it
is different from the two designated colors; test all three colors. All thresholds
occur on a finite tree of subintervals. Call the maximum $q_0$. Use all three sets of
possible endpoints with conditional color probability at least $q_0-5\cdot10^{-7}$,
conditioning on the same color at the starting vertex. At least one set records the
endpoint except with vanishing probability: Eq.~\eqref{eq:list_post_pair} and the
first-color inequality give the lower bound $q_0-o(1)$ for the maximum conditional
probability. This holds uniformly by passage to convergent subsequences of bins on the
compact region with all three marginals at least $v$. The set index costs at most $\log
3$. Put $K=H_\circ-1+10^{-6}$. When $q_0>0.500002$ each set is independent and put
$Y=1$. Otherwise use the largest positive index on $\mathcal L_3$ with padded
threshold at most $q_0-10^{-6}$, taking $Y$ to be its running maximum saving. Skip this
test if no such index exists. For any contrast odds $j$ such that
\[
 R_4(j)\ge (K+1-Y)/(1-w),\qquad R_4(j)<1+K/(1-Y)
\]
(omit the upper test at $Y=1$), the list comparison now excludes raw posterior triples
with any specified coordinate $x\ge a$, $y\ge y_0$, all coordinates at least $v$ and
$L\ge j$. Indeed the adjusted rate is $R_4(j)K/(K+1-Y)$ for $Y<1$; for $Y=1$ use the
rate $R_4(j)$ directly. Include the lists for all permutations. Search the odds from
$0.5737$ through the original contrast odds $l$ by lower bisection with a sentinel one
beyond the last index, using the floor midpoint and replacing the right endpoint by
that midpoint if the lower rate comparison holds, or the left endpoint by its successor
otherwise. Verify both comparisons for an index returned; if the test is skipped or the
sentinel is returned use the original $l$ as $j$. This use of an individually verified
rate does not require monotonicity. Cut the right endpoint at $j/(1+j)$, discarding
empty intervals. Check all degree-nine Bernstein coefficients of
\[
 ((1-q)x^k-m(x-b)-q(1-x)^k)4(1-(2+j(1-j))x)
 +qk(1-x)^{k-2}(1-2x)^2
\]
are nonnegative and the linear denominator is positive at both ends. This suffices by
the raw product bound $yz\ge(1-2x)^2/[4(1-(2+j(1-j))x)]$. On failure, discard this
slope at depth twenty or if depth exceeds six and the constant coefficient is below
$-10^{-5}$; otherwise bisect and repeat on the retained interval. For a successful
test, take expectations in the tested inequality and apply Lemma~\ref{lem:list_tree};
since $m>0$ this gives $s_*\le s$. Set $u:=s$ on success and accept the node. In all
remaining cases continue the ordinary node bisection.

For clarity, take finite posterior triples outside the union of the exceptional lists
for a fixed branch string. On these triples the contrast and binary restrictions hold;
at any visited interval a violating triple would have $y\ge y_0$ and thus $L<j$.
Consequently it has $x\le j/(1+j)$, so cutting the interval never discards a violation.
The product inequality on the retained interval rules out the violation. Only after
this argument pass to conditional mixtures and the limit, using the closed convex
region just proved. No strict inequality is needed at a limiting threshold.
\end{proof}

\subsection{The finite order and the entropy estimate}
\begin{lemma}[A finite order of the local laws]\label{lem:list_order}
One can choose the tuple-length bound $L_0$, assignment cutoff
$\eta>0$ and the order in Lemma~\ref{lem:local_laws} independently
of $n$ so that no violating class in Lemma~\ref{lem:list_field}
is possible on the original and six additional intervals of
Lemma~\ref{lem:list_interval} when all list size bounds hold.
\end{lemma}
\begin{proof}
For a probability triple $p$ in the
original color order, put $J_{ii}=0$, $J_{ij}=1/2-p_k$ for distinct
$i,j,k$. For $v\in[-1,1]^3$ and $z\in[-1,1]$ put
\[
 T_{l,v,z}(p)=\frac1{10}(v^\top J(p)v+
 l\sum_i p_i v_i^2-(1+l)(2z v^\top p-z^2)).
\]
These affine functions have absolute value at most one throughout
the simplex: bound the three terms by $3,1,6$ respectively. Their
simultaneous nonnegativity is exactly
$M_l(p):=J(p)+l \operatorname{diag}(p)-(1+l)pp^\top\succeq0$,
by taking $z=v^\top p$ and scaling test directions. In particular
$M_{ii}\ge0$ implies $p_i\le l/(1+l)<1/2$, so no boundary point
with a zero coordinate is inadvertently admitted.

For each accepted interval $[a,w)$ of Lemma~\ref{lem:list_interval}, use the corresponding $B-e$ in place of $B$ and the final upper
bound $u$ on $s_*$. Use
a rational linear program at order $r\ge8$ with assignment
probabilities on every rooted tree with at most $r$ vertices,
consistency under deleting leaves, rooted isomorphism, re-rooting
and color symmetry. Include all applicable upper tests on $\mathcal L_3$ ($Y_i\ge b_k(w)$)
at their operational thresholds with slack $1/r$, including the
one-neighbor cap $1/2+10^{-7}$ for the independent list. These
include every upper test needed for the active menu entry. Do not
impose a lower bound on $s$ from that entry. For each
individual color string event $F$ on $k$ branches and each
$w_l\ge b_k(w)$ add
\[
 \sum_{i=1}^3 T_{l,v,z}(e_i)\Pr[F,C_{\rm root}=i]\ge-1/r
\]
for every $v,z$ on the dyadic mesh $2^{-r}$ in the indicated boxes.
Here $e_i$ are the three coordinate unit vectors. This is linear
even when $\Pr[F]=0$. For the one-neighbor eigenvalue cap use $k=1$.
At each node using the ordered branch comparison, retain the binary
tests at $k=k_1,k_2$ in the sense of Lemma~\ref{lem:list_tree} for all applicable colors,
and the $k=k_3$ posterior tests with $w_{l'}\ge b_{k_3}(w)$. Use orders
$r\ge8$ here, with arbitrary finite extensions of the indicated branches
as the order increases.

At a node certified by the adaptive test, add also the following affine tests for a
single branch, in every permutation of its colors. Put $R(x):=\sqrt{f(x)/g(x)}$ on
$[v,p]$. The function is differentiable and concave there. At each $t=v+(p-v)i/2^r$,
$0\le i\le2^r$, take both signs of
\[
 R(t)+R'(t)(x-t)\pm(y-z).
\]
Write the constant term using $x+y+z=1$. Round each of the three coefficients up to a
multiple of $2^{-r}$, then divide by the larger of one and their maximum absolute
value. All comparisons are rational after squaring with the signs fixed. The resulting
form has absolute value at most one and is nonnegative on the tested region. Use each
form just as $T_{l,v,z}$ above, with the same slack. For each fixed dyadic parameter
the normalized coefficients tend to those of the corresponding normalized tangent.
Since the dyadics are dense, nonnegativity of all limiting forms together with $v\le
x\le p$ implies $|y-z|\le R(x)$, by taking $t$ to $x$. Hence re-rooting gives precisely
the additional inequality needed on the frequencies. Conversely the subinterval proof
on the individual triples, outside a finite union of exceptional lists, justifies each
form with the same cutoff as before. This adds only finitely many constraints at every
order.

Finally put
$s=(3\Pr[S_X=S_A]-1)/2$ and impose
\[
 a\le Au-B-Du^2+(A-2Du)(s-u)+10^{-7}+1/r .
\]
This tangent covers every violating bin in $[a,w)$ up to vanishing
errors, including $s>u$. All bounds and tests are rational.

If orders tending to infinity were feasible, a diagonal subsequence
would give the consistent re-rootable tree law. For any fixed
finite branch string and fixed dyadic $v,z$ each test holds in the
limit without slack. By summation and approximation it holds for
arbitrary observable branch events. After re-rooting at a neighbor,
the empirical frequencies $p$ at the previous root can be read from
its branch excluding this one neighbor. For each dyadic test take
the event $T_{l,v,z}(p)<0$. Averaging over which neighbor is
excluded leaves $p$ and this event unchanged, and replaces its
color indicator by the empirical frequency in expectation.
Thus the negative part of $T_{l,v,z}(p)$ has expectation zero.
Countability and continuity give $M_l(p)\succeq0$ almost surely.
The upper tests give the other caps by Lemma~\ref{lem:list_tree}. For the ordered
branch test, the prescribed tag events are limits in probability of events depending on
finite subtrees and independent coins. Indeed, the empirical frequencies are measurable
on the countable tree, even at a tie, so finite cylinder events approximate each
ordering event in measure. The affine tests pass to the limit. Thus each nonnull event
satisfies the posterior restriction, and the ordered branch test follows by summing.
Hence the same
interval computation gives $s\le u$. Since $A-2Du>0$ and
$Au-B-Du^2+0.000005\le a$, the tangent inequality is impossible.
The search for an infeasible finite rational LP therefore terminates.

Conversely, at an infeasible order $r$ use initial assignment
cutoff at most $1/(2r)$ and all tuples up to that order. For a
fixed string the skipped contribution is at most $1/(2r)$, by
the uniform absolute bound. Outside skipped assignments the
probability of a posterior not satisfying $M_l\succeq0$ is $o(1)$
by the anchor count: it is in the eligible list or one of the
three independent lists, and $1>w_l\ge b_k(w)$, by Lemma~\ref{lem:list_anchor}. On all other
triples the affine test is nonnegative. This proves the required
inequalities with slack $1/r$ on the sampled finite tree of any
violating sequence, a contradiction. There are finitely many
intervals. Take $L_0$ to be the largest order needed, and $\eta\le1/(2L_0)$. Increase the order and tuple length
and decrease the cutoff also as required in Lemma~\ref{lem:mixed_sample}.
This fixes all
cutoffs and local orders independently of the input order.
Take the order of the local laws large enough for twice this
tuple length in addition to all the tests of
Theorem~\ref{thm:list_gain} and Lemma~\ref{lem:list_precision}.
The finite search uses only constants. To see that it covers
a sequence of violating bins, first choose a subsequence with
limiting $w_*$, then the half-open interval containing the
witness $w'$ of the violation. All its required savings dominate the actual
branch costs strictly by Lemma~\ref{lem:list_anchor}, including
when $w'$ equals the left endpoint. Thus the vanishing errors
in every constraint at the selected finite order are absorbed
by the prescribed slack.
\end{proof}

\begin{lemma}[Additional reference savings]\label{lem:mixed_rates}
For $0<w\le1$ let $p(w)$ be the first padded threshold $p_l$
on $\mathcal L_3$ whose reference saving is at least $w$, or $1/2$
if there is none. Use the projection of Lemma~\ref{lem:list_projected}.
Let $q(w)$ be the same bound after inserting $1000l=921,\ldots,932$
in increasing order for this test only. In the contrast test also
allow $l=j/10^4$ for $j=6920,6940,\ldots,7720$ with the original
subordinate grid. Write $c(w)$ for $(1-l)/(2-l)$ at the first of
these forty-one additional points with reference saving at least $w$,
or zero if absent. The twelve additional binary points satisfy the
coefficient and length tests below. At each additional contrast point,
in the notation of Lemma~\ref{lem:list_round}, we have $0<Y_i<1$,
$R_4<1+S_l$ and $D_l>K$. Moreover $c(0.66)>0.18$.
\end{lemma}
\begin{proof}
For the binary test put $v:=1000l$, $t:=(v-920)/13$ and take
the record $(1-t)Q''_6+tQ''_7$ of
Lemmas~\ref{lem:list_high_a} and~\ref{lem:list_high_b}. In the
units of Lemma~\ref{lem:list_four}, add
\[
 \frac{169t(1-t)}{42}
 (-15067,161351,71712,79727,76901,70004,58113)
\]
to $z,l+g_0$ and the five entries of $h$ on the fourth through
eighth blocks, respectively. Subtract $l$ after rescaling.
Use the six-move estimate with the extension in
Lemma~\ref{lem:list_projected}, taking $\tau=0.6$ and $\beta=-0.2$
for the projection. The twelve substitutions satisfy the coefficient
tests in Lemma~\ref{lem:list_six} and the even and odd length tests
of Lemma~\ref{lem:list_long}. In the projected test use the same
seven degree comparisons and ninth-power comparison; all the
Bernstein coefficients after subtracting $10^{-5}$ are positive
with at most two bisections. Thus the extended list bound follows
by the same proof. Taking the first successful threshold is
equivalent to using running maxima.

For the contrast take $P_3$ as in Lemma~\ref{lem:list_contrast_rate}.
Substitution gives the same strict moment, degree and polynomial
comparisons at each additional point. With the index in
Lemma~\ref{lem:list_round} we have $0<Y_i<1$, $R_4<1+S_l$ and
$D_l>K$ throughout. At $l=0.772$ the reference saving exceeds
$0.66322$. The conclusion follows from Lemmas~\ref{lem:list_post}
and~\ref{lem:list_round}, since $0.228/1.228>0.18$.
\end{proof}

\begin{lemma}[Comparison of two classes]\label{lem:mixed_parameters}
Put $a:=3/8$, $b:=0.579602$, $k:=1/(8b)$, $R:=2$,
$K:=10$, $\theta:=0.66$ and
\[
 \begin{gathered}
 s_0:=1/16,\qquad
 F(s):=0.28483+5.051(s-s_0)-12.12(s-s_0)^2,\\
 f(x):=F((3x-1)/2),\qquad D_i(x):=f(x)-a_i-k(x-a).
 \end{gathered}
\]
For $719\le i<66000$ take $a_i:=i/10^5$, $b_i:=(i+1)/10^5$.
We call $[a_i,b_i)$ a lower interval. Write $e_i$ for the increment
at $a_i$ in Lemma~\ref{lem:list_interval}, or zero outside the six
additional intervals. Put $p_i:=p(b_i)$ and let $l_i$ be the first
additional contrast index in Lemma~\ref{lem:mixed_rates} with
reference saving at least $b_i$. Put
\[
 \begin{gathered}
 U_i:=\min\{p_i,(1+(A-\sqrt{A^2-4D(b_i+B-e_i)})/D)/3\},\\
 r_i:=R(U_i-a)/U_i,\qquad
 h_i:=\frac{b+(f(U_i)-a_i)/2+r_i^2(p_i-U_i)(U_i-0.18)/(2b)}{U_i},
 \end{gathered}
\]
where the radical is rounded down to a multiple of $10^{-10}$
before forming $U_i$. We have
\[
 \begin{gathered}
 0.34<U_i\le p_i<0.43,\qquad 1\le h_i\le1.70,\qquad |r_i|<0.26,\\
 D_i(U_i)-0.18(U_i-a)<0.00451.
 \end{gathered}
\]
Write $P_i:=(x_i,y_i,z_i)$ for any probability triple with entries
at most $p_i$ satisfying $M_{l_i}(P_i)\succeq0$ as in
Lemma~\ref{lem:list_posterior}. Put $w_{ij}:=b_i+b_j-0.00719$.
For each pair of lower intervals at least one of the following holds:
\[
 \begin{aligned}
 &w_{ij}\le1,\qquad (h_i h_j-r_i r_j)q(w_{ij})\le1,\\
 &(h_i h_j-r_i r_j)x_i x_j\le P_i\cdot P_j
 \quad\text{for all such triples}.
 \end{aligned}
\]
\end{lemma}
\begin{proof}
For the second comparison put $c_*:=1.26$, $e:=l_i(1-l_i)$ and
$t_i:=(1-x_i)/x_i$. By Lemma~\ref{lem:list_posterior} all entries
are above $0.18$. We have $t_i\ge v_i:=1/p_i-1>c_*$ and
\[
 \frac{(y_i-z_i)^2}{x_i^2}\le
 t_i^2-\frac{(t_i-1)^2(t_i+1)}{t_i-1-e}
 =1-e(1+t_i)-e^2-\frac{(2+e)e^2}{t_i-1-e}=:A_i(t_i),
\]
where the first step uses the lower bound on $y_i z_i$ in that
lemma. If $J_i$ is a lower bound on $c_*t-A_i(t)/2$ for $t\ge v_i$,
then
\[
 \frac{P_i\cdot P_j}{x_i x_j}
 \ge 1+\frac12(t_i t_j-(A_i(t_i)+A_j(t_j))/2)
 \ge 1+(J_i+J_j-c_*^2)/2.
\]
Here the first step bounds the product of the two signed differences
by half the sum of their squares, and the second step uses
$(t_i-c_*)(t_j-c_*)\ge0$.

The convex function $c_*t-A_i(t)/2$ on $t>1+e$ has minimum at
$1+e+e\sqrt{(2+e)/(2c_*+e)}$. Round this square root down to a
multiple of $10^{-10}$ and call the resulting point $t_0$.
If $v_i>t_0+10^{-10}$, use the value at $v_i$ for $J_i$.
Otherwise use the value at $t_0$ minus $10^{-10}$. Indeed the
derivative at $t_0$ lies in $(-1,0]$ and the true minimum is
attained within $10^{-10}$ to its right.

For each square root take the integer square root of the floor
of $10^{20}$ times its radicand. Direct substitution at the
$65281$ indices gives the individual comparisons above, including
the derivative test when used. Let $M:=10^8$. Round $Mh_i$ up,
$MJ_i$ down and take the two consecutive integers starting at
$\lfloor Mr_i\rfloor$ for $Mr_i$. Start with the full square of
indices. On a rectangle take the product of the two maxima of
the rounded $Mh_i$ and subtract the least of the four products of
the extreme integer endpoints for the two ranges of $Mr_i$.
Denote the result by $L$ and the minima of the rounded $MJ_i$
in the two ranges by $u,v$. First, if the largest $w_{ij}$ is
at most one, accept if $L\lceil Mq(w_{ij})\rceil\le M^3$ at
that argument. This uses monotonicity of $q$. Next accept if
$2L\le M(2M+u+v-Mc_*^2)$. Otherwise bisect the longer range,
taking the first on a tie and the smaller half first for an odd
number of indices. Starting at depth zero gives $34441$ rectangles
of maximum depth $22$, with $16913$ and $308$ leaves accepted by
the first and second tests, respectively.
\end{proof}

\begin{lemma}[The upper intervals]\label{lem:mixed_upper}
Divide $[\theta,1)$ at the distinct interior binary reference
savings of Lemma~\ref{lem:mixed_rates} before adding the twelve
new binary indices. Call these the
upper intervals and adjoin $[1,\infty)$ as the last interval.
Use the notation $[a_i,b_i)$ and $D_i$ of
Lemma~\ref{lem:mixed_parameters}. Set $d_i:=1$ on the upper
intervals and $d_i:=2$ on the last interval. Let
$Q_i=(x_i,y_i,z_i)$ be a random probability vector with
$u_i:=\E[x_i]$ and $\gamma:=(a,5/16,5/16)$. On an upper interval
require each entry to be at most $p_i:=p(b_i)$.
There is no restriction on the last interval. Then
\[
 \begin{aligned}
 D_i(u_i)-0.18(u_i-a)&\le
 \begin{cases}-0.064&d_i=1,\\-0.24&d_i=2,\end{cases}\\
 2b d_i D_i(u_i)&\le
 -C_* T(u_i)-D_*(\E[\|Q_i-\gamma\|^2]-T(u_i)),
 \end{aligned}
\]
where $C_*:=3.3$, $D_*:=0.24$ and $T(x):=3(x-a)^2/2$.
\end{lemma}
\begin{proof}
For an upper interval $f'(p_i)\ge f'(1/2)>k+0.18$. The first
comparison follows by testing at $p_i$. For the second put
$p:=p_i$, $M:=2p^2+(1-2p)^2$ on an upper interval,
and $M:=1$ on the last interval. The maximal squared norm on the
simplex cut by the cap $p$ is attained at a permutation of
$(p,p,1-2p)$. Thus $\E[\|Q_i-\gamma\|^2]\le M-2(5/16+u_i/16)+43/128$.
It suffices to check
\[
 D_i(x)+
 \frac{(C_*-D_*)T(x)+D_*(M-2(5/16+x/16)+43/128)}{2bd_i}<0.
\]
On an upper interval this concave quadratic has positive derivative
at $p$ and negative value there. The indicated rational substitutions
give these comparisons on all $771$ upper intervals. On the last interval
both comparisons follow by maximizing the respective concave
quadratics on the real line.
\end{proof}

\begin{lemma}[Combining the intervals]\label{lem:mixed_combine}
Use the intervals and constants of Lemmas~\ref{lem:mixed_parameters}
and~\ref{lem:mixed_upper}. Give their indices weights $t_i\ge0$
summing to one and take random triples $Q_i=(x_i,y_i,z_i)$ on one
probability space. Use the conditions of Lemma~\ref{lem:mixed_upper}
and on each lower interval require a probability triple
satisfying the conditions on $P_i$ of Lemma~\ref{lem:mixed_parameters}
and $u_i:=\E[x_i]\le U_i$. Write $I$ for the lower indices,
$B$ for the ordered pairs in $I^2$ with $w_{ij}\le1$ and
$q_{ij}:=q(w_{ij})$ on $B$. Put
\[
 \epsilon_*:=\sum_{(i,j)\in B}t_i t_j
 (\E[x_i x_j]-q_{ij}\E[Q_i\cdot Q_j])_+,\qquad
 W:=\sum_i t_i(Q_i-\gamma).
\]
Then
\[
 \sum_i t_i D_i(u_i)\le K\E[\|W\|^2]/(2b)+6\epsilon_* .
\]
\end{lemma}
\begin{proof}
Put $t:=\sum_{i\in I}t_i$ and let $\rho$ be the weight of the last
interval. On lower intervals $f'(x)>4.57$ up to $0.43$, so
Lemma~\ref{lem:mixed_parameters} bounds $D_i(u_i)-0.18(u_i-a)$ by
$0.00451$. If $1-t+\rho\ge0.08$, combine this with the
first comparison in Lemma~\ref{lem:mixed_upper}. Indeed
\[
 \begin{aligned}
 \sum_i t_i D_i(u_i)
 &\le0.18\E[W_1]+0.00451-(1-t+\rho)(0.00451+0.064)\\
 &\le K\E[\|W\|^2]/(2b),
 \end{aligned}
\]
where the first step uses $0.24+0.00451>2(0.064+0.00451)$
and the second step follows by completing the square, since
$\E[\|W\|^2]\ge T(a+\E[W_1])$ and
$0.00451+b(0.18)^2/(3K)<0.08(0.00451+0.064)$.

Suppose $1-t+\rho<0.08$. Write $W_0$ for the sum over $I$
in $W$. In the next three displays all sums are over $I$.
On each pair use the first available comparison in
Lemma~\ref{lem:mixed_parameters}. In the first case multiply the
inequality defining the corresponding error by
$t_i t_j(h_i h_j-r_i r_j)$, and in the second case take
expectations and multiply by $t_i t_j$. We have
\[
 \begin{aligned}
 (\sum_i t_i h_i u_i)^2
 &\le \E[\|\sum_i t_i Q_i\|^2]+\E[(\sum_i t_i r_i x_i)^2]+3\epsilon_*\\
 &\le b^2t^2+btk\sum_i t_i(u_i-a)+\E[\|W_0\|^2]\\
 &\quad +(\sum_i t_i r_i u_i)^2+
 t\sum_i t_i r_i^2(p_i-u_i)(u_i-0.18)+3\epsilon_* ,
 \end{aligned}
\]
where the first step follows by addition and Jensen's inequality,
using $0<h_i h_j-r_i r_j<3$. The second step uses
$\|\gamma\|^2=43/128\le b^2$, $\gamma\cdot(Q_i-\gamma)=(x_i-a)/16$
and Cauchy--Schwarz on the centered variables. For the variance bound
take expectations in $(p_i-x_i)(x_i-0.18)\ge0$.

Put $\delta_i:=U_i-u_i$ and $m:=\E[(W_0)_1]$.
We have $0\le r_i u_i-R(u_i-a)=2a\delta_i/U_i\le2.25\delta_i$.
Both $r_i u_i$ and $R(u_i-a)$ are at most $0.11$. Thus
\[
 (\sum_i t_i r_i u_i)^2\le R^2m^2+0.495t\sum_i t_i\delta_i .
\]
Replacing $u_i$ by $U_i$ in the variance terms costs at most
$0.02t\sum_i t_i\delta_i$ since $r_i^2<0.26^2$ and $p_i-0.18<0.25$.
By $f'\ge4.57$ and $h_i\le1.70$,
\[
 h_i u_i\ge b+(f(u_i)-a_i)/2+
 r_i^2(p_i-U_i)(U_i-0.18)/(2b)+0.58\delta_i .
\]
On the left take the lower tangent to the square at $bt$.
Since $2b(0.58)>0.495+0.02$, cancellation gives
\[
 2b\sum_{i\in I}t_i D_i(u_i)\le
 2(\E[\|W_0\|^2]+R^2m^2+3\epsilon_*)/t .
\]

In the Hilbert space of square-integrable triples of coordinate
sum zero, project onto the line of constant multiples of
$(1,-1/2,-1/2)$. For $Q_i-\gamma$ the squared norm of this
projection is $T(u_i)$. Thus the two coefficients in the
numerator are $H'=2+4R^2/3$ on this line and $H'=2$ on its
orthogonal complement. In either space let $V$ and $U$ be the
components of $W_0$ and $W-W_0$, respectively, and let $U_i'$
be the component of $Q_i-\gamma$. Completing the square gives
\[
 \frac{H'}{t}\|V\|^2
 \le K\|V+U\|^2+\frac{KH'}{Kt-H'}\|U\|^2,\qquad
 \|U\|^2\le0.08\sum_{i\notin I}t_i\|U_i'\|^2/d_i ,
\]
where the second step uses $\sum_{i\notin I}t_i d_i=1-t+\rho<0.08$.
Here $0.08KH'/(0.92K-H')$ is less than $3.3$ and $0.24$,
respectively. Add the second comparison of Lemma~\ref{lem:mixed_upper}
with weights $t_i/d_i$ outside $I$ and use $3/(bt)<6$.
\end{proof}

\begin{lemma}[Sampling at the common root]\label{lem:mixed_sample}
In Lemma~\ref{lem:list_field} assign the pair $X,A$ to the interval
of Lemmas~\ref{lem:mixed_parameters} and~\ref{lem:mixed_upper} containing
\[
 w^\dagger:=\frac{\max\{w_{XA},0\}+\omega_*}{1+\omega_*}+10^{-10}.
\]
Write $t_i$ for the row probability at $X$ of interval $i$.
Under the list size bounds there are, for each root, random triples
as in Lemma~\ref{lem:mixed_combine} such that
\[
 \begin{aligned}
 \E_X[\epsilon_*]&\le 10^{-13}+o(1),\\
 \E_X[\sum_i t_i|u_i-u_i^0|]&\le 10^{-13}+o(1),\\
 \E_X[\E[\|W\|^2]]&\le
 \frac23(m_8-m_4/8+1/256)+10^{-13}+o(1),
 \end{aligned}
\]
where $u_i^0$ is the conditional probability of equal colors given
the root vertex and the interval. Indices of weight zero may be
omitted. Take $N:=10^{36}$, tuple length at least $N+1$, cutoff
at most $10^{-32}3^{-N-2}$ and local order sufficient for $2N$
samples per interval together with their root, in addition to
the requirements in Lemma~\ref{lem:list_order}.
\end{lemma}
\begin{proof}
For a lower interval all but vanishing stationary mass satisfies
$(1+2s_{XA})/3\le U_i+o(1)$. Indeed the binary bound $p_i$ holds
for the limiting equality probability of any nontail bin of mass
$E^{-o(1)}$ in the interval by Lemmas~\ref{lem:list_anchor}
and~\ref{lem:list_tree}, or directly by conditioning on the one
neighbor. For this last test its color has probability $1/3$.
Here and below one can subdivide the symmetric bins also by
the finitely many intervals. In the limit $w_*\le b_i-10^{-10}$.
If $e_i>0$, use the additional interval containing $[a_i,b_i)$;
otherwise use the original interval of Lemma~\ref{lem:list_interval}.
In either case take $w':=\max\{a_i,w_*\}<b_i$.
Lemma~\ref{lem:list_order} gives $\Phi(s_*)+e_i\le b_i$.
The binary bound implies $s_*<0.145<A/(2D)$, so the smaller
quadratic root gives the other bound in $U_i$. If a fixed
excess persisted on positive mass, one of the $E^{o(1)}$ bins
would contradict this conclusion on a subsequence. It follows that
$\E_X[\sum_{i\in I} t_i(u_i^0-U_i)_+]=o(1)$.

Given the root vertex, sample independently in each interval $2N$
neighbors from the row restricted to that interval and normalized.
Assign colors on the union by one local law. Put the color of the
root first and follow in cyclic order. Let $P_i$ be the empirical
triple of the first $N$ samples. Predict the color of the next
sample given the root and the first $N$ in that interval, observing
vertices and colors, but not the next vertex. The prediction $P_i'$
is the conditional expectation of the empirical triple of the
second $N$ samples. By exchangeability and Jensen's inequality
\[
 \E[\|P_i-P_i'\|^2]\le 2/N .
\]
Indeed the expected squared distance between the two empirical
triples is $2(1-\Pr[C_1=C_2])/N$ for distinct sample positions.

On every interval below one the prediction lies, up to small
expected error, in the probability simplex with the stated entry
bounds. To see this, first reveal also the vertex to be predicted.
For each fixed assignment to the root and first samples use the
binary test at $p_i$, or the independent list at $1/2$. On lower
intervals use Lemma~\ref{lem:list_contrast} at the first
additional contrast saving reaching $b_i$.
Outside the exceptional lists the cap and lower bound hold:
$L\le l$ implies the least entry is at least $(1-l)/(2-l)$.
For a lower interval this exceeds $0.18$, and the matrix condition
of Lemma~\ref{lem:list_posterior} holds at $l_i$.
In expectation with weight $t_i$, the mass of the exceptional
lists is $o(1)$. In fact the factor $t_i$ cancels the row
normalization, and every entry of the row in this interval satisfies
\[
 P(X,A)\le E^{-H+(1+\omega_*)(b_i-10^{-10})-\omega_*}.
\]
The list size is at most $E^{H-(1+\omega_*)b_i+\omega_*}$ by
the saving comparison of Lemma~\ref{lem:list_anchor}. The number
of assignments is fixed. Before revealing the next color the
total probability of skipped strings is at most $3^{N+1}\eta$
for every tuple of vertices, by consistency.

On exceptional or skipped strings replace the posterior by the
uniform vector before averaging out the predicted vertex. By convexity of the matrix condition in
Lemma~\ref{lem:list_posterior}, the resulting triples satisfy all
the individual bounds and have total expected weighted distance
from $P_i$ at most $\sqrt{2/N}+2\cdot3^{N+1}\eta+o(1)$.
Keep $P_i$ on the last interval. If the first mean $u$ on a lower
interval still exceeds $U_i$, mix every triple in that interval
with the uniform vector with weight $(u-U_i)/(u-1/3)$.
This preserves all the individual bounds and reduces the first
mean to $U_i$. Since $U_i>0.34$, the norm cost is at most
$300(u-U_i)$. Write $Q_i$ for the resulting triples.
By the estimate on the initial mean excess and the triangle
inequality, we have
$\E_X[\sum_i t_i\E[\|P_i-Q_i\|]]<10^{-15}+o(1)$,
which gives the second claim.

For the first claim take $(i,j)\in B$ and start with $P_i,P_j$.
With two independent
neighbors require both colors to be the same named color and
test that color at the root with bound $q_{ij}$. The probability
of the two assigned colors may be small; skipping costs at most
$3\eta$ after summing over colors. The joint law of root and
two specified vertices, with the weights $t_i t_j$ included,
is at most
\[
 E^{-3H+(1+\omega_*)(b_i+b_j-2\cdot10^{-10})-2\omega_*}.
\]
There are at most $E^{2H}$ ordered vertex pairs. For each pair
the list size is at most
\[
 E^{H-(1+\omega_*)(b_i+b_j-0.00719)+\omega_*}.
\]
The product tends to zero since $0.00719<\omega_* /(1+\omega_*)$.
The same bounds hold with the sum restricted to roots where the
corresponding conditional difference is positive, since on all
other than exceptional or skipped assignments the bound holds
for each root. This proves the positive-part comparison after
averaging sample positions. For $i=j$ identical sample positions
cost at most $1/N$. Replacing $P_i$ by $Q_i$ costs at most four
times the total expected weighted distance by the triangle
inequality. These bounds imply the first claim.

Finally two independent four-step neighbors of a stationary root
give an eight-step pair by reversibility. Thus the expected squared
norm of $\sum_i t_i P_i$ is at most $(1+2m_8)/3+1/N+o(1)$,
and its mean first coordinate is $(1+2m_4)/3+o(1)$.
Subtract $\gamma$, using its inner product with a probability
triple of first coordinate $x$, namely $5/16+x/16$. The error in
the squared norm on replacing the triples by $Q_i$ is at most
four times the total expected weighted distance. This proves the
last claim.
\end{proof}

\begin{lemma}[The four-step entropy without labels]\label{lem:class_entropy}
Assume the size bounds of Theorem~\ref{thm:list_gain}.
With $\hat s,t_s,\bar c_\perp,T_*$ and $\sigma_*$ of
Lemma~\ref{lem:list_field}, we have in the limit
\[
 \sigma_*\ge(1+\omega_*)
 (7.14110728m_4-0.09168038-12.12t_s-5.75107287m_8)-\omega_* .
\]
In Lemma~\ref{lem:terminal_test} we may take the last diagonal
of $\mathcal T_4$ to be $H-J-\sigma_*$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:mixed_combine} at each root with the samples of
Lemma~\ref{lem:mixed_sample}. Since $|f'|<40$ on $[0,1]$, the
error on replacing $u_i$ in $D_i$ by $u_i^0$ is at most
$41\cdot10^{-13}+o(1)$ in the average. By concavity,
$f(u_i^0)\ge\E[F(\hat s)\mid X,i]$. Also $w^\dagger\ge a_i$ and
clipping the negative part of $w_{XA}$ costs $o(1)$ by
Lemma~\ref{lem:list_field}. Therefore, in the limit we have
\[
 \begin{aligned}
 \frac{\sigma_*+\omega_*}{1+\omega_*}
 &\ge \E[F(\hat s)]-\frac{2k}{3}(m_4-1/16)
 -\frac{K}{3b}(m_8-m_4/8+1/256)-10^{-9}\\
 &\ge 7.14110728m_4-0.09168038-12.12t_s-5.75107287m_8,
 \end{aligned}
\]
where the first step uses the three error bounds and
$\E_X[\sum_i t_i u_i^0]=(1+2m_4)/3$, and the second step
expands the quadratic and uses $m_4,m_8\ge0$.
Finally the conditional entropy $H(A\mid X,A_4)/\log E$ is at
least $J-o(1)$ by Lemma~\ref{lem:terminal_test}, so
$\|Z\|^2\le H-J-\sigma_*$ in the limit. Increase this diagonal
if necessary.
\end{proof}

\begin{lemma}[The incoming edge]\label{lem:incoming}
With the notation of Lemmas~\ref{lem:first_move}
and~\ref{lem:class_entropy}, the enlarged $\mathcal T_4$ and the
two by two matrix below are positive semidefinite.
\end{lemma}
\begin{proof}
Append $Y:=\hat s U_4$ to the matrix of Lemma~\ref{lem:class_entropy},
using the same vector at each increment. Its squared norm is $t_s$.
The pairings against
$U_3,U_4,F_4,B_4,U_8,Z$ are
\[
 m_4/2,\quad m_4,\quad0,\quad0,\quad t_s,\quad0,
\]
respectively. The first uses adjacency off a negligible loop event;
$F_4,B_4$ belong to the sign row orthogonal to $U_4$.
For the last, the scalar product of $A_{4j}$ with $U_4$ has second
moment $\Delta$ before conditioning on the endpoint, since the input
is standard given $x_4$. The conditional mean in $Z_j$ can be
removed in the pairing since $Y$ is endpoint measurable given
$x_4$. Hence the absolute pairing is at most $1/(t_0\sqrt\Delta)$
at fixed mesh and vanishes. Leave the remaining pairings free,
subject to the following constraint on $y:=\langle L_3,Y\rangle$.

Set
\[
 \mathcal D=\frac34\sum_{i,j}\|\Pi P-2T/3+4T'/3\|_{ij}^2
\]
using the quadratic forms of Lemma~\ref{lem:group_sign} and
summing over all ordered pairs. With $x_0:=0.011$, $y_0:=0.063$
and $\beta:=\alpha-1$ we have
\[
 \begin{pmatrix}
 \mathcal D-3x_0\beta+x_0^2&
 y-3(m_4+\beta y_0)/2-x_0(m_4-y_0)\\
 y-3(m_4+\beta y_0)/2-x_0(m_4-y_0)&
 t_s-2y_0m_4+y_0^2
 \end{pmatrix}\succeq0 .
\]
To see this, let $d_j$ be the pointwise pairing of $L_{3j}$ with
$U_4$ minus $3/2$. We claim that the mean of $d_j^2$, including
uniform averaging over the blocks, is at most $\mathcal D$.
The sign row identity $U_4=U_3/2+vR_3 S_3+o(1)$ gives
on a hit
\[
 d_j=v\langle X_j,S_3\rangle
 =v\langle P_j,S_3\rangle-(a+2\tilde a)/2+o_{L^2}(1)
\]
by Lemma~\ref{lem:split_score}, with $a,\tilde a$ as there. Indeed the uncentered prediction there is
$X_j+\sqrt3 S_3$ and $S_3$ has unit norm up to a vanishing error.
Writing $S=S_3$ and $a'=\tilde a$ on hits, the square of the centered score has
the same expectation up to $o(1)$ as
\[
 \frac34\|\Pi P-2T/3+4T'/3\|^2 .
\]
Indeed the latter is the square of
$v\langle P,S\rangle/\|S\|-(a+2\tilde a)\|S\|/2$.
Sum over the cells. Loops contribute $o(1)$ by the fixed-mesh fourth moment bound of Lemma~\ref{lem:first_move}.

Finally $\E[d_j]=3\beta/2$, $\E[\hat s]=m_4$ and
$\E[d_j\hat s]=y-3m_4/2$. Take the Gram matrix of
$d_j-x_0,\hat s-y_0$ and increase only the first diagonal.
This argument does not require the endpoint $x_8$ to be measurable
in the conditional law used for the incoming edge.
\end{proof}

\begin{lemma}[Projection at the incoming edge]\label{lem:class_projection}
Append $T_*:=b_*Jv_X$, constant over the increments, to the
matrix $\mathcal T_4$ of Lemma~\ref{lem:incoming}. In the notation
of Lemma~\ref{lem:list_field} its entries satisfy
\begin{align*}
 \|T_*\|^2&=\langle T_*,U_8\rangle=\bar c_\perp-t_s,\\
 \langle T_*,U_4\rangle&=\langle T_*,Y\rangle=\langle T_*,Z\rangle=0 .
\end{align*}
Leave the other entries free. Put
\[
 D_*:=L_3-2(U_4-U_3/2),\qquad
 \mathcal B:=(T_*,F_4,B_4,U_3-U_4/2,D_*).
\]
Both the enlarged matrix and the Gram matrix of $\mathcal B$
with only its last diagonal divided by four are positive semidefinite.
\end{lemma}
\begin{proof}
Use the original walk, without drawing a second endpoint.
Given $X,J_0$ the mean of $U_8$ is $M_*$. Its pointwise
projection onto $Jv_X$ is $T_*$. This gives the first line
by Lemma~\ref{lem:list_field}. Both $U_4$ and $Y$ are
pointwise perpendicular to $T_*$. Since $T_*$ is determined
by $X,A$, we can remove the conditional expectation defining $Z$
in Lemma~\ref{lem:terminal_test}. Thus
\[
 \langle T_*,Z\rangle=
 t_0^{-1}\E[\langle T_*,\sum_j A_{4j}\rangle]=o(1),
\]
where the last step follows from the Gaussian maximum bound.
Indeed given $X$ the sum is standard Gaussian, and $T_*$ is one
of at most $K=n^{o(1)}$ fixed vectors of norm at most $1+o(1)$.
The absolute pairing is at most
$(1+o(1))\sqrt{2\log(2K)}/t_0$ since $t_0^2=2\log E$.
This proves the first matrix assertion.

Off loops the first four vectors of $\mathcal B$ are in the
pointwise line of $Jv_X$. For $F_4,B_4$ this is the sign
row identity, and for the fourth vector use $U_3\cdot U_4=1/2$.
Both terms of $D_*$ are in the pointwise line of $Jv_{x_3}$.
Projecting $D_*$ onto $Jv_X$ preserves the four pairings
and multiplies its squared norm by $1/4$ since
$v_{x_3}\cdot v_X=-1/2$. Thus its new diagonal is
\[
 \|D_*\|^2/4=(I_*-4l_1+3)/4=(I_*-6\alpha+3)/4 .
\]
These projections use bounded-degree color moments. In particular
$b_*$ need not be in the retained sign space. Write the scalar
coefficient of $L_3$ by the truncated inverse in Lemma~\ref{lem:rows}.
Its coefficient norm is at most $2^n$ times its scalar norm,
whose mean square is bounded by Lemma~\ref{lem:first_move}.
The pointwise products above increase the degree by a constant
and the coefficient norms by at most polynomial factors.
Hence even after squaring, the perturbation in
Lemma~\ref{lem:local_laws} costs $o(1)$. The contribution of loops
vanishes by the fourth-moment bound at fixed mesh in
Lemma~\ref{lem:first_move}. This proves the second matrix assertion.
\end{proof}

\begin{lemma}[Joint test of the incoming score and prediction]\label{lem:score_joint}
In Lemma~\ref{lem:incoming} the incoming score, the prediction and the terminal correlation satisfy the joint matrix inequality below.
\end{lemma}
\begin{proof}
There is a further restriction on this same $Y$. Put
\[
 u_j=\langle F_{3j},U_4\rangle,\qquad x_F=\langle F_3,Y\rangle,\qquad
 Z_*=\Pi P-2T/3+4T'/3 .
\]
The first inner product is the scalar Gram pairing at the realized vertices and prefix, before averaging over the walk. Here $u_j$ is local notation. Write $A_*=(9/16)\E[\|\Pi M\|^2]$ and $B_*=(3v/4)\E[\langle\Pi M,Z_*\rangle]$, summing over all ordered cells as for $\mathcal D$. We have
\[
 \begin{pmatrix}
 1&W&3\beta/2&m_4\\
 W&A_*&B_*&x_F\\
 3\beta/2&B_*&\mathcal D&y-3m_4/2\\
 m_4&x_F&y-3m_4/2&t_s
 \end{pmatrix}\succeq0 .
\]
Take the Gram matrix of $(1,u_j,d_j,\hat s)$. Its entries
against $1,\hat s$ follow from the definitions and
Lemma~\ref{lem:incoming}. The two sign predictors in
Lemma~\ref{lem:vertex_moments} differ by $o(1)$ in mean square.
Consequently $u_j=(3/4)\langle M_j,S\rangle+o_{L^2}(1)$.
The score formula of Lemma~\ref{lem:incoming} gives
$d_j=v\langle S,Z_*\rangle+o_{L^2}(1)$.
Thus their second moments and product give $A_*,\mathcal D,B_*$
respectively. No conditioning on the fourth endpoint is used.

Insert this block after the twelve group tests for the sign projection and before Lemma~\ref{lem:group_squared}. Use $W$ in the form $3\sum_i w_i/4$ and replace $3v/4$ by $0.649519052838329$, adding $10^{-8}$ to all four diagonal entries. The change in the multiplier is less than $10^{-15}$ by squaring and the absolute pairing before this multiplier is less than two by the action bounds. The new block introduces no variables.
\end{proof}

\subsection{Projections of the terminal score}

\begin{lemma}[Splitting the terminal test into the two color axes]\label{lem:split_terminal}
Lemma~\ref{lem:class_projection} gives the following three positive semidefinite tests of orders $3,9,7$. The diagonal entries are those of Lemma~\ref{lem:project_walk}.
\end{lemma}
\begin{proof}
We continue to use the corrected unlabeled walk. In this argument use the pointwise projections $P_i$ onto $Jv_{x_i}$ and $Q_i=1-P_i$ onto $v_{x_i}$. In particular these are projections of local color functions, not onto a one-dimensional subspace in the Gram norm. Write $h=1/2$ and $v^2=3/4$. In the notation of Lemma~\ref{lem:project_walk} put, for $0\le i\le j\le3$,
\[
 d_{ij}=\langle P_0L_i,P_0(U_{j+1}-hU_j)\rangle
 =\begin{cases}D_{i1,i2}&i=j,\\D_{i1,j0}&i<j.\end{cases}
\]
The formulas extend the indexing to zero in the natural way. They follow by conditional centering: for $i<j$ the conditional expectation of $U_{j+1}-hU_j$ at its prefix is $F_j$, and the projection uses only the initial vertex. Thus $d_{ii}$ for $i=0,1,2,3$ are $l_1,l_1/4,s_{212},s_{312}$ and
\[
 d_{0j}=l_{j+1}-hl_j\quad(j>0),\qquad
 d_{ij}=\tfrac34(l_{j-i+1}-hl_{j-i})-\tfrac12d_{i-1,j-1}+\tfrac38 E_{i1,j}\quad(0<i<j).
\]

A restriction on the two diagonal entries.

For $i=2,3$ let $R_i$ be the pointwise dot product of $v_x$ with $(T_{\rm v}^if)(x)$ at a stationary vertex $x$. This is the radial coordinate of the conditional mean of $U_i$ given $x_0=x$; hence its color and vertex average is $m_i$. For this calculation put $G^0_j=(T_{\rm v}^j(T_{\rm v}-h)f)(x)$. Expanding the telescoping sum $T_{\rm v}^if=h^if+\sum_{t<i}h^{i-1-t}G^0_t$ and subtracting the projected Gram on $P_0$ gives
\[
 S_{ij}:=\frac3{16}\E_{\rm joint}[(R_i-h^i)(R_j-h^j)]
 =\frac3{16}\left(m_{i+j}-h^im_j-h^jm_i+h^{i+j}
 -\sum_{t<i,\ u<j}h^{i-1-t+j-1-u}c_{tu}\right).
\]
Here $c_{tu}=\langle P_0G^0_t,P_0G^0_u\rangle$ is the submatrix at positions $4,6,7$ (zero based) in the order-eight test. Indeed $Q_0$ is projection onto the radial axis.

Pointwise, write $\delta_i=U_{i+1}-hU_i$. On hits this has length $v$ and lies in the axis of $L_i$. The squared cosine between this axis and the initial one is $(1+v_{x_0}\cdot v_{x_i})/2$, because the two possible cosines are $1,-1/2$ before squaring. In computing $d_{ii}$, condition on $x_i$ and the subsequent walk with its input. By reversibility and the fresh input at $i$, the mean of $v_{x_0}\cdot v_{x_i}$ given this information, keeping the color variables, is $(-1)^i R_i(x_i)$. By stationarity, using the actual diagonal $I_*=\|L_0\|^2$,
\[
 a_i:=(-1)^i\left(d_{ii}-\frac{1+(-h)^i}{2}l_1\right)-\tfrac34(m_i-h^i)
 =\tfrac12\E_{\rm joint}[(R_i-h^i)(L_0-2\delta_0)\cdot\delta_0].
\]
Consequently the order-three matrix with upper block $S$, last column $a_i$ and final diagonal $I_*-4l_1+3$ is positive semidefinite. It is the Gram of the two fields $(R_i-h^i)\delta_0/2$ and $L_0-2\delta_0$.

The terminal pairing.

Take $Z$ of the terminal test at time four. We claim
\[
 \langle Z,P_4U_8\rangle=A:=\sum_{0\le i\le j\le3} h^{3-j}d_{ij}.
\]
Indeed $P_4U_8$ is known given $x_4,x_8$, so remove the conditioning from the mean defining $Z$. Telescope the normalized passed input sums against this vector, exactly as in the terminal test. It has bounded norm and the normalized transport errors vanish. The final fresh array has zero pairing. The answer is therefore $\sum_{i=0}^3\langle L_{4+i},P_4U_8\rangle$. Expand $U_8=h^4U_4+\sum_{j=0}^3 h^{3-j}\delta_{4+j}$. The first summand is killed by the projection. The terms $j<i$ vanish by conditional centering of $L_{4+i}$ given the vertex history and prefixes. Stationarity proves the formula. In particular no conditional independence of the endpoint and earlier inputs has been used. The complementary pairing is $\langle Z,Q_4U_8\rangle=\sum_{j=1}^4 l_j-A$.

Set
\[
 V=(F_4,B_4,U_3-hU_4,F_3,L_3,B_3),\qquad W=(F_3,L_3,B_3).
\]
All projected fields $P_4 V,Q_4 W$ have zero pairing with $Z$: the conditioning in $Z$ only uses the future, $x_4$ and the current input prefix. Given the vertex and prefix history the current suffix is fresh; the future then has the same conditional law as given just $x_4$ and the current input prefix. Thus $Z$ averages to zero against the stated fields. Also $Z$ is orthogonal to $T_*,Y,U_4$ as in Lemma~\ref{lem:class_projection}.

Use the two orthogonal lists
\[
 (P_4V,T_*,P_4U_8),\qquad (Q_4 W,Y,Q_4U_8,U_4).
\]
The first three members of $V$ and $T_*$ are already transverse at time four. The last three members of $V$ lie on the transverse axis at time three. Therefore the Gram of $P_4V$ is that of $V$ with just the last three-by-three principal block divided by four. The Gram of $Q_4W$ is three quarters of the Gram of $W$. The projections of $U_8$ have squared norms $(1-m_4)/2$ and $(1+m_4)/2$, respectively, by the same squared cosine identity. Set three free variables $p_j=\langle W_j,P_4U_8\rangle$, so their complementary pairings are $\langle W_j,U_8\rangle-p_j$. All remaining entries follow from the terminal Gram matrix by the axis memberships, including $\langle T_*,P_4U_8\rangle=\bar c_\perp-t_s$ and $\langle Y,Q_4U_8\rangle=t_s$.

Append a row and column to each Gram with the stated pairings against $Z$, allowing diagonals $z$ and $H-J-\sigma_*-z$, respectively. Place the new member just before $U_4$ in the second list. These two enlarged matrices of orders nine and seven are simultaneously positive semidefinite for some $z$: in the limiting joint Gram project $Z$ orthogonally onto the spans of the two lists and add any unused diagonal budget to the second norm. This argument does not require a polynomial representation or a pointwise projection of $Z$.

For perturbed local laws all finite-list fields are ordinary bounded-degree polynomials, allowing the truncated inverse representation of $L_i$ with the usual exponentially small Gram errors. The pointwise projections add only two local factors, and the averages for $R_i$ are convex combinations with bounded coefficient sums. Include the projected endpoint fields in the common planar realization when making the row construction, retaining the original rows. This is possible by the positive semidefinite color moment Gram on this fixed degree, with exponentially small errors for the identities as in Lemma~\ref{lem:rows}. Only $P_4U_8$ is used to test the input telescope. All other projected fields against $Z$ use exact prefix centering or the endpoint pairing argument. Loops are negligible in second-moment calculations by the fixed-mesh fourth-moment estimate of Lemma~\ref{lem:first_move}. Use graph order first, then mesh refinement. The four new variables have magnitude at most $8$ by Cauchy--Schwarz and the terminal budget.
\end{proof}

\begin{lemma}[A common diagonal test with the first prediction]\label{lem:common_diagonal}
The first six entries of the matrix in Lemma~\ref{lem:second_move} and the two radial fields in Lemma~\ref{lem:split_terminal} admit the following joint Gram matrix.
\end{lemma}
\begin{proof}
Use $S,a_i,R_i,\delta_0,h$ from the splitting argument at the terminal test. Put $D_i=(R_i-h^i)\delta_0/2$ for $i=2,3$. Before the three final joint height tests, after the two terminal score tests, insert the Gram matrix of
\[
 (D_2,D_3,F_0,L_0,\delta_0,Y,B_0,P_0B_1),
\]
where $Y$ in this list is the compressed first prediction in the order-eight first-move test, not the terminal field. Use that test's first six rows and columns for the lower right block and $S$ for the upper left block. Put
\[
 d_i=\tfrac38(m_i-h^i),\qquad
 c_i=(-1)^i(D_{i0,i0}-(1+(-h)^i)W/2),\qquad
 p_i=(-1)^i(3s_{i+1}/4-(1+(-h)^i)b/2).
\]
Here $D_{i0,i0}$ denotes the projected squared norm of $F_i$ onto the initial row (not the vector $D_i$), and $s_{i+1}$ is the weighted sign-mean diagonal sum from the joint projections. The cross row at $i$ is
\[
 (c_i,\ a_i+2d_i,\ d_i,\ -4S_{i2}/3,\ p_i,\ -4S_{i2}/3).
\]

Indeed $\|\delta_0\|^2=3/4$ and the score pairing follows from the definition of $a_i$. Conditional on the initial vertex and prefix, $\delta_0$ has mean $F_0$. Thus the first entry is half the joint average of $(R_i-h^i)\|F_0\|^2$. By the same reversed-walk calculation as in the diagonal test, the projection $D_{i0,i0}$ averages $\|F_0\|^2(1+(-1)^iR_i)/2$. This gives $c_i$. For the pairing with $B_0$, average $\delta_0$ given $x_0$. The field $B_0$ has squared length three quarters of the squared sign mean. By the squared cosine identity in the two-coordinate calculation, $3s_{i+1}/4$ averages $\|B_0\|^2(1+(-1)^i R_i)/2$. This gives $p_i$.

Finally the vector $D_i$ is in the initial row, known given the first edge. Hence the conditioning and row projection defining $Y$ preserve its pairing with $F_1$. The latter averages to $B_1$ given the vertex history at time one. On hits,
\[
 \delta_0\cdot B_1=-hU_0\cdot B_1,\qquad
 \E[U_0\cdot B_1\mid x_0]=R_2-h^2
\]
as local color functions, using $B_1=\E[U_2-hU_1\mid x_1]$ and $U_0\cdot U_1=h$. Thus both pairings are $-(h/2)\E_{\rm joint}[(R_i-h^i)(R_2-h^2)]=-4S_{i2}/3$. This uses no scalar replacement of the color field by its average. The original upper bound on the diagonal of $Y$ is unchanged. The same finite-order color estimates and loop errors apply. No new variables are needed.
\end{proof}

\begin{lemma}[A joint first-edge test with the conditional predictions]\label{lem:first_edge}
The Gram matrix of Lemma~\ref{lem:common_diagonal} extends to order $18$. The complementary Gram matrix of the five conditional predictions is positive semidefinite.
\end{lemma}
\begin{proof}
Extend the last order-eight test in the preceding argument. Work in the same walk and let $V$ be the order-45 projected Gram from Lemma~\ref{lem:lag}, with indices starting at zero. Write $E_j=P_0F_{1+j}$, so its index in $V$ is $4+j$. Append the following vectors in order:
\[
 P_0G_1^0,\ P_0G_2^0,\ H_1,\ldots,H_4,\ E_1,\ldots,E_4,
 \qquad H_j=P_0\E[F_{1+j}\mid x_0,x_1].
\]
Put $H_0=P_0B_1$. The expectation averages only the walk. Conditional on the edge, the time-one input is fresh, and therefore the field inside $P_0$ is the signed vertex field $-(T_{\rm v}^jg)(x_1)$ with $g=(T_{\rm v}-1/2)f$. In particular it depends only on $x_1$.

For the first two appends use the order-eight first-move matrix, leaving the four pairings with $D_i$ free. Against the eight vectors following the two $D_i$, use for $E_j$ column $4+j$ of $V$ on rows $0,1,2,*,3,23,24,25$, where the star denotes a free pairing with the compressed prediction $Y$. Use their submatrix in $V$ for their own block. For $H_j$ keep the same eight entries except that the first two are free and the star is replaced by row 23. Indeed all unchanged fields are known given the edge, and the edge mean of $Y$ is $P_0B_1$. Give $H_j$ and $E_j$ the same two free pairings against $D_i$, also known given the edge.

Let $K_{ij}=\langle H_i,H_j\rangle$ for $0\le i,j\le4$, with ten free entries for positive indices. We have $\langle H_i,E_j\rangle=K_{ij}$ by conditional expectation. The enlarged block thus has order eighteen. Immediately following it impose the order-five matrix
\[
 (b_{i+j}-K_{ij})_{0\le i,j\le4}\succeq0.
\]
Indeed the unprojected signed vertex fields have Gram entries $b_{i+j}$ by self-adjointness; take their pointwise complementary projections at the initial vertex. The same bounded-degree argument applies since the new averages are convex combinations of the original fields and all projected products have fixed degree. This uses 34 further entries, each bounded by eight by Cauchy--Schwarz.
\end{proof}

\begin{lemma}[Centered innovations]\label{lem:innovations}
Let $Y$ be as in Lemma~\ref{lem:terminal_test}. For some $0\le y\le (W+3b)/16$, the extension of Lemma~\ref{lem:first_edge} with diagonal $y$ at $Y$ admits a positive semidefinite extension of order $31$.
\end{lemma}
\begin{proof}
In the order-eighteen test just given, use the actual diagonal $y=\|Y\|^2$ of the compressed prediction, where $0\le y\le (W+3b)/16$ by Lemma~\ref{lem:terminal_test}. Keep the earlier enlarged diagonals in their own tests. Append to this list, in order,
\[
 E_0=P_0F_1,\qquad P_0 V_{it}\quad(1\le i\le6,\ t=1,2)
\]
with the twelve pairs ordered first by $i$ then by $t$. In the block on $E_1,\ldots,E_4,E_0$ and these twelve vectors, use the corresponding principal submatrix of $V$, on indices $5,6,7,8,4,11,\ldots,22$ with numbering starting at zero. Against the first fourteen vectors, $E_0$ has the same pairings as $Y$ (in particular its pairing with $Y$ is $y$), while the twelve new vectors have zero pairings.

Indeed all fourteen entries are known given the first edge and the first scalar input and output prefixes together with its tapes and transformed past, retaining the color functions. In this field the conditional expectation of $E_0$ is $Y$. On a nonloop edge write $F_1=I_{x_1}Z$ with the sign included in $Z$. The pointwise projection is $P_0 F_1=-I_{x_0}Z/2$ since the vertex colors have inner product $-1/2$. This also equals the isometry-row projection by the cross identity, up to the vanishing Gram errors. Thus the diagonal bound applies to this same conditional mean. Given these prefixes and the edge, the time-one input suffix is fresh by the coupling and independence of the perpendicular increments; the successive vertex and prefix histories preserve the same property, as in the vertex-moments lemma. Hence each later innovation has conditional mean zero at its own prefix, and the projection onto the initial row uses only the initial vertex. This proves all the asserted entries with the same bounded-degree and limiting estimates. Immediately after this enlarged block of order 31 put the scalar $(W+3b)/16-y$, then the complementary block of order five. Only one additional variable is used, with magnitude below one.
\end{proof}

\begin{lemma}[The centered predictions in the two orientations]\label{lem:both_outputs}
Use the notation of Lemmas~\ref{lem:first_move} and~\ref{lem:innovations}.
For $Y$ the compressed prediction with actual diagonal $y$, put
\begin{align*}
 a_*&:=16(y-b/4),\\
 d_F&:=4\langle F_0,Y-P_0B_1\rangle,\qquad
 d_L:=4\langle L_0,Y-P_0B_1\rangle.
\end{align*}
There are $q,d'_F,d'_L,b_+,b_-$ with $|q|\le a_*/2$ for
which the following two matrices are positive semidefinite.
In the enlarged $D_\pm$ of Lemma~\ref{lem:first_move} scale
the first and last rows and the corresponding columns by
$v:=\sqrt3/2$. Just before the last row and column insert
a row and column of diagonal $a_*\pm q$ with entries
\[
 d_F\pm d'_F,\qquad d_L\pm d'_L,\qquad b_\pm
\]
against the first three vectors and zeros against all the others.
\end{lemma}
\begin{proof}
Use the common coupling of Lemma~\ref{lem:common_innovations}.
At each increment let $o,o'$ be the two unsigned output prefixes
divided by $\sqrt\Delta$. Write $m_x(k)$ for $v$ times the
conditional mean of the edge sign given $x$ and the corrected
input prefix $\sqrt\Delta k$. Thus for a standard Gaussian
prefix $k$ we have $\E[m_x(k)]=vB_x^s$. With $h:=1/2$ define
\[
 Z_y(o):=4h\{\E_g[m_y(ho+vg)]-vB_y^s\},\qquad
 Z:=Z_y(o),\qquad Z':=Z_x(o'),
\]
where $g$ is an independent standard Gaussian prefix.
All the inner products below average over the increments.

In the first move the next input uses the signed row maps, whose
cross operator is $h{\rm Id}$ up to exponentially small errors on
matches. Thus
\[
 R_0 Z=4(Y-P_0B_1)
\]
in limiting mean square, by the conditional expectation in
Lemma~\ref{lem:terminal_test}. Indeed the independent perpendicular
input supplies covariance $(1-h^2){\rm Id}$, while projection of
the value supplies the other factor $h$. The row errors change
the joint Gaussian law of the two prefixes by $o(1)$ in total
variation, by the Gaussian divergence formula in polynomial
dimension. The predictors are bounded, and loops contribute
$o(1)$. In particular, since $P_0B_1$ is the conditional mean
of $Y$ given the edge,
\[
 \|Z\|^2=\|Z'\|^2=a_*\le W-b .
\]

Conditional on the edge the two unsigned prefixes, in contrast,
have cross covariance $-h{\rm Id}$ up to the same errors.
Both functions are centered under this conditioning.
In the Hermite expansion the degree $k\ge1$ pairing therefore
has multiplier $(-h)^k$. Taking absolute values and applying
Cauchy--Schwarz over degrees, edges and increments gives
$|q|\le ha_*$ for $q:=\langle Z,Z'\rangle$.

The first scalar prediction equals $vM$ up to a vanishing
mean square error by Lemma~\ref{lem:vertex_moments}. The first
drift in scalar coordinates is $X+\sqrt3 S$, where $X$ is as in
Lemma~\ref{lem:two_means}. As $Z,Z'$ are centered given the edge,
both are orthogonal to $S,B_x^s,B_y^s$. Hence
\[
 \langle vM,Z\rangle=d_F,\qquad \langle X,Z\rangle=d_L .
\]
Take $d'_F,d'_L$ to be the corresponding pairings with $Z'$ and
$b_\pm:=\langle P,Z\pm Z'\rangle$. Insert $Z\pm Z'$ in the
half Gram matrices of Lemma~\ref{lem:first_move} with the two
indicated scalings. Reversal exchanges $Z,Z'$ and gives the
stated entries.
\end{proof}

\begin{lemma}[The part visible to later moves]\label{lem:reverse_prefix}
The matrix of order $31$ in Lemma~\ref{lem:innovations} admits
an extension of order $33$. Number its rows from zero and use
$a_*,q,d'_F,d'_L$ of Lemma~\ref{lem:both_outputs}.
For some $0\le a'\le a_*/4$ the last two diagonal entries
are $a'$ and $a_*-a'$, with zero mutual pairing. Against
rows $2,3$ the two columns have entries
\[
 (r_2,r_3),\qquad (d'_F-r_2,d'_L-r_3),
\]
respectively. The first column has entries $q/4$ at both
$5,18$ and $r_i$ at $14\le i\le17$. All unspecified entries
of the two columns are zero. The six $r_i$ are free.
\end{lemma}
\begin{proof}
Use the prefixes $o,o'$ in Lemma~\ref{lem:both_outputs}. At
each increment put
\[
 A:=\E[Z'\mid x_0,x_1,o],\qquad B:=Z'-A .
\]
Append $R_0 A$ and $R_0 B$. Conditional on the edge the
Gaussian averaging operator from $o'$ to $o$ has norm at most
$1/2+o(1)$ on centered functions on hits, by the Hermite
expansion and the cross operator of Lemma~\ref{lem:rows}.
The loop contribution vanishes by boundedness. Thus
$a':=\|A\|^2\le a_*/4$, and orthogonality gives the other
two entries of the last block.

Both vectors have mean zero given the edge, and their sum
is $R_0 Z'$. This gives the entries against $F_0,L_0$ by
Lemma~\ref{lem:both_outputs}, and zeros against rows $0,1,4$
and $6$ through $13$, which are determined by the edge.
Since $Z$ is determined by the edge and $o$, we have
$\langle A,Z\rangle=q$ and $\langle B,Z\rangle=0$.
The formula $R_0 Z=4(Y-P_0B_1)$ now gives the entries against $Y$.

For $E_0$ the same entries follow by conditioning on the first
transition, including both output prefixes. Indeed its perpendicular
noise is independent, so the conditional mean is again $Y$.
For every $E_i$, $1\le i\le4$, the pairing with $R_0B$ is zero.
To see this, conditional on the edge the complete first output
$O$ gives the same prediction of $Z'$ as its prefix: the remaining
increments of $O$ are independent of both prefixes by
Lemma~\ref{lem:common_innovations}. The time-one input is formed
from $O$ and an independent perpendicular array. All further moves
use this input, the vertex at time one and fresh randomness.
Thus $B$ has conditional mean zero even given this input and
the subsequent random choices, with the edge fixed. This proves
the assertion without requiring $Z'$ to be independent of $O$.

Finally the two appended vectors are known after the first
move in the prefix history of Lemma~\ref{lem:vertex_moments}.
The twelve projected innovations have zero pairing with both
by conditional centering. This accounts for all entries.
\end{proof}

\begin{lemma}[Successive conditional predictions]\label{lem:successive_prefix}
Use the matrices of Lemmas~\ref{lem:both_outputs}
and~\ref{lem:reverse_prefix}. There are $s_0,\ldots,s_5$ with
$s_0=a_*,s_1=q,s_2=a'$ such that
\[
 (s_{i+j}/2\pm s_{i+j+1})_{0\le i,j\le2}\succeq0 .
\]
In each half Gram matrix of Lemma~\ref{lem:both_outputs}
denote the inserted row by $C_0$. Append two rows $C_1,C_2$.
The block on $C_0,C_1,C_2$ is
$(s_{i+j}\pm s_{i+j+1})_{0\le i,j\le2}$. The new entries
against the first three vectors are
\[
 d_{i,F}\pm d'_{i,F},\qquad d_{i,L}\pm d'_{i,L},\qquad b_{i,\pm}
 \qquad (i=1,2)
\]
and those against the remaining old vectors other than $C_0$
are zero. Here $d_{1,F}=r_2,d_{1,L}=r_3$.

The order-$33$ matrix of Lemma~\ref{lem:reverse_prefix} extends
to order $35$. Write $\mathsf{A}_1,\mathsf{B}_1$ for its last two rows and append
$\mathsf{A}_2,\mathsf{B}_2$. The entries on these four rows are
\[
 \langle \mathsf{A}_i,\mathsf{A}_j\rangle=s_{i+j},\quad
 \langle \mathsf{B}_i,\mathsf{B}_j\rangle=s_{i+j-2}-s_{i+j},\quad
 \langle \mathsf{A}_i,\mathsf{B}_j\rangle=0 .
\]
Against rows $2,3$ the new pairs of entries are
\[
 (d_{2,F},d_{2,L}),\qquad
 (d'_{1,F}-d_{2,F},d'_{1,L}-d_{2,L}),
\]
respectively. Row $\mathsf{A}_2$ has entries $s_2/4$ at $5,18$ and
free entries at $14$ through $17$. All other new entries
against the first $31$ vectors are zero. Both extended half
Gram matrices and the extended matrix of order $35$ are
positive semidefinite.
\end{lemma}
\begin{proof}
For a scalar field $f$ on an ordered edge and its first
output prefix, write $f'$ for its reversal. Set
\[
 Tf:=\E[f'\mid x_0,x_1,o],\qquad C_i:=T^i Z .
\]
Here and below the operation is performed separately at each
increment. Reversing the edge exchanges the prefixes. Hence
$\langle f,Tg\rangle=\langle f,g'\rangle=\langle Tf,g\rangle$.
The subspace of functions centered given the edge is invariant.
On this subspace $T$ has norm at most $1/2+o(1)$ off loops by
Lemma~\ref{lem:reverse_prefix}. We may set the fields to zero on
loops, as they are bounded and loops have vanishing mass.
Thus with $s_i:=\langle Z,T^iZ\rangle$ in the limit we have
\[
 \langle C_i,C_j\rangle=s_{i+j},\qquad
 \langle C_i,C'_j\rangle=s_{i+j+1}.
\]
Testing $1/2\pm T$ on linear combinations of the first three
fields gives the two asserted inequalities.

Use $C_i\pm C'_i$ in the two half Gram matrices. Put
$d_{i,F}:=\langle vM,C_i\rangle$ and
$d_{i,L}:=\langle X,C_i\rangle$, and use $C'_i$ instead for
the primed entries. The two remaining pairings are
$b_{i,\pm}:=\langle P,C_i\pm C'_i\rangle$. Centering gives the
zeros and reversal gives the stated signs.

Finally use $R_0 C_i$ and $R_0(C'_{i-1}-C_i)$ for the rows
$\mathsf{A}_i,\mathsf{B}_i$, respectively. The first pair is exactly the one
in Lemma~\ref{lem:reverse_prefix}. Conditional expectation
gives orthogonality between the two groups and subtraction
gives their diagonal blocks. In particular the pairing of
$R_0 C_2$ with $Y$ is $\langle C_2,Z\rangle/4=s_2/4$.
As in Lemma~\ref{lem:reverse_prefix}, given the edge and the
complete first output the residual $C'_1-C_2$ has mean zero:
the suffix is independent of both prefixes. Thus it has
zero pairing with every projected future vector $E_i$.
Conditioning on the first transition gives the same entry
for $R_0 C_2$ against $E_0$ as against $Y$. Centering given
the edge and the innovation orthogonality of
Lemma~\ref{lem:innovations} give all remaining zeros.
\end{proof}

\begin{lemma}[The incoming sign and the two projections]\label{lem:incoming_frame}
In Lemma~\ref{lem:split_terminal} the three free terminal pairings
satisfy one linear identity and a positive semidefinite test of order
$31$ with ten additional variables.
\end{lemma}
\begin{proof}
Use $h:=1/2$, $v:=\sqrt3/2$ and the frame $a:=Jv_{x_1}$,
$c:=Ja=U_1$ of Lemma~\ref{lem:project_walk}. Write $P:=P_1$,
$Q:=1-P$ and $\xi:=\xi_{x_1x_0}$. On a hit we have
\[
 Jv_{x_0}=-ha+v\xi c,\qquad U_0-hU_1=v\xi a .
\]
For $D=F_0,L_0,B_0$ put $p_{D,j}:=\langle PD,F_j\rangle$,
$1\le j\le7$. Write $p_D$ for the corresponding pairing with
$P_4U_8$ in Lemma~\ref{lem:split_terminal}, after translating
the starting time from three to zero. We have
\begin{align*}
 p_D&=\sum_{j=1}^4 h^{4-j}p_{D,j},&
 p_{D,1}&=\langle D,F_1\rangle,&
 p_{B_0,j}&=c_{1,j-1},
\end{align*}
where the first step follows by expanding $U_5$ from $U_1$,
the second step uses $PF_1=F_1$, and the last step follows from
Lemma~\ref{lem:middle}. Indeed $PU_1=0$, and $PD$ is known
at the prefix of every subsequent move, so that the centered
innovation in each increment has zero pairing with $PD$.
The conditional mean of $B_0$ given $x_1$ is $G_1$ in that lemma,
and the time-one input is fresh given the two vertices.
Use the first identity for $B_0$ in both directions. For each
of $F_0,L_0$ use this identity to eliminate $p_{D,4}$ and leave
$p_{D,j}$ free for $j=2,3,5,6,7$.

Retain the indices $i=(j,t)$ of Lemma~\ref{lem:joint_projections}
with $t=0$ or $j\le4$ in their original order, forming a list
$\mathcal I$ of size fifteen. Let $\mathcal I'$ omit the three
indices at time one. Write $V_i=x_i a+y_i c$ pointwise and put
$N_i:=v\xi y_i a$. Take the Gram matrix of
\[
 (PV_i)_{i\in\mathcal I},\quad B_1,\quad PF_0,PL_0,\quad
 (N_i)_{i\in\mathcal I'},\quad U_0-hU_1 .
\]
The first sixteen rows and columns use the corresponding submatrix
of Lemma~\ref{lem:middle}. For $D,D'$ in $\{F_0,L_0\}$ use
\begin{align*}
 \langle PD,PV_{jt}\rangle&={\bf1}_{t=0}p_{D,j},&
 \langle PD,B_1\rangle&=\langle D,B_1\rangle,&
 \langle PD,PD'\rangle&=h^2\langle D,D'\rangle .
\end{align*}
The first identity uses the same conditional centering, and the last
one uses that both fields lie on the axis of $Jv_{x_0}$.

For $i\in\mathcal I'$ the remaining entries against $N_i$ are
\begin{align*}
 \langle PV_k,N_i\rangle&=-v^2 A_{ki},&
 \langle B_1,N_i\rangle&=-v^2\langle B_1,Y_i\rangle,\\
 \langle PD,N_i\rangle&=-h(\langle D,V_i\rangle-\langle PD,PV_i\rangle),&
 \langle N_l,N_i\rangle&=v^2\langle QV_l,QV_i\rangle.
\end{align*}
Indeed in the first two pairings the factors other than $\xi$
depend only on the walk from time one. Thus we may replace $\xi$
by its mean given $x_1$ and use Lemmas~\ref{lem:joint_projections}
and~\ref{lem:sign_column}. In the third pairing we cannot make
this replacement. Instead write $D=dJv_{x_0}$ pointwise. Then
$PD=-hd a$ and $QD=v\xi d c$, giving the claimed formula.
The last pairing uses $\xi^2=1$.

Finally $U_0-hU_1$ has squared norm $v^2$. Its pairings with
$PV_i,B_1$ are those of $B_1$ by reversibility and freshness.
Against $PD$ its pairing is $-h\langle D,U_1\rangle$ by the
same calculation with $d$. Against $N_i$ it is
$v^2\langle U_1,V_i\rangle$. This gives every entry using
Lemma~\ref{lem:vertex_moments}. The additional sign and projections
use only boundedly many local color factors. The loop and truncation
errors vanish as in Lemma~\ref{lem:split_terminal}.
\end{proof}

\begin{lemma}[The incoming sign and the output predictions]\label{lem:incoming_output}
The matrix of Lemma~\ref{lem:incoming_frame} extends to order
$36$ with twenty-four additional variables. In the notation of
Lemmas~\ref{lem:both_outputs} and~\ref{lem:reverse_prefix},
\[
 W-b-5a_*+16a'\ge0 .
\]
\end{lemma}
\begin{proof}
For $k\ge1$ let $M_k$ be the mean squared norm of the degree-$k$
Hermite component of $m_x$, averaging over the vertex and the
increments. Sum over all degrees before taking limits. We have
\[
 W-b=\sum_{k\ge1}M_k,\qquad
 a_*=4\sum_{k\ge1}4^{-k}M_k,\qquad
 a'=4\sum_{k\ge1}16^{-k}M_k,
\]
where the first step removes the constant component, the second
step uses the Gaussian averaging at correlation $1/2$ and the
factor two in $Z$, and the last step averages once more at
correlation $-1/2$. The last identity uses stationarity and
the conditional expectation defining $a'$. The negligible row
errors do not change these limits: for each fixed degree use
the tensor power of the cross operator, and bound the remaining
squared norms by a geometric tail after the first averaging.
Thus the coefficient of $M_k$ in the stated inequality is
$(1-4^{1-k})(1-4^{2-k})\ge0$.

Let $K$ be the matrix of order $35$ of
Lemma~\ref{lem:successive_prefix}, with indices starting at zero.
For the five indices $i=5,31,32,33,34$ write the corresponding
fields as $D_i=d_iJv_{x_0}$ pointwise. Append $d_i a$ in this
order to the Gram matrix of Lemma~\ref{lem:incoming_frame}.
Use their principal submatrix of $K$ for the new diagonal block.
Write $q_{ij}:=\langle d_i a,PF_j\rangle$. The entries against
the old columns are
\begin{align*}
 \langle d_i a,PV_{jt}\rangle&={\bf1}_{t=0}q_{ij},&
 q_{i1}&=-2K_{i,18},\\
 \langle d_i a,B_1\rangle&=-2K_{i,7},&
 \langle d_i a,U_0-hU_1\rangle&=K_{i,4},\\
 \langle d_i a,PF_0\rangle&=-hK_{i,2},&
 \langle d_i a,PL_0\rangle&=-hK_{i,3}.
\end{align*}
For $2\le j\le5$ use
\[
 \langle d_i a,N_{j0}\rangle=K_{i,12+j}+hq_{ij}.
\]
The entries against $N_{jt}$ with $t\ne0$ vanish. For $i=32,34$
set all $q_{ij}$ and all entries against $N_{jt}$ equal to zero.
For each remaining $i$ leave $q_{ij}$ for $2\le j\le7$ and the
entries against $N_{60},N_{70}$ free.

Indeed $Jv_{x_0}=-ha+v\xi c$ and $U_1-hU_0=v\xi Jv_{x_0}$
on a hit. In particular
$\langle D_i,F_j\rangle=-hq_{ij}+\langle d_i a,N_{j0}\rangle$,
where the second term is zero at $j=1$. This gives the stated
entries since rows $18,14,15,16,17$ are the projections of
$F_1,\ldots,F_5$ onto the initial row. For a centered innovation
at any later move, condition on the preceding history including
both first output prefixes. The first output suffix remains fresh
by Lemma~\ref{lem:common_innovations}, so the conditional centering
of Lemma~\ref{lem:vertex_moments} still applies. Finally rows
$32,34$ are the two residuals of Lemma~\ref{lem:successive_prefix}.
They average to zero given the edge and the complete first output
and are independent of the fresh perpendicular array and subsequent
randomness under this conditioning. Multiplication by the incoming
sign and the change of axes depend only on the edge and the local
colors, so the same zeros hold after these operations.
\end{proof}

\begin{lemma}[Averaging the incoming sign]\label{lem:averaged_sign}
The order-$36$ test of Lemma~\ref{lem:incoming_output} extends
to order $63$ with $97$ additional variables.
\end{lemma}
\begin{proof}
Use the notation and ordering of Lemma~\ref{lem:incoming_frame}.
Let $m$ be the mean of $\xi$ given $x_1$, retaining the color
functions. Put $s:=v^2=3/4$ and append, in order,
\[
 Z_i:=v m y_i a\quad(i\in\mathcal I'),\qquad
 X_i:=\xi m x_i a\quad(i\in\mathcal I).
\]
For a time-one index set $Z_i=N_i=0$ without adding a column.
Unlike $N_i$, the vector $Z_i$ uses only the walk from time one
onwards. Against $PV_j,B_1$ it therefore has the same entries
as $N_i$. For $C:=U_0-hU_1$ we have
\begin{align*}
 \langle C,Z_i\rangle&=\langle B_1,Z_i\rangle,&
 \langle C,X_i\rangle&=\langle B_1,PV_i\rangle,\\
 \langle Z_i,Z_j\rangle&=\langle Z_i,N_j\rangle=s^2D^-_{ij},&
 \langle X_i,X_j\rangle&=\langle X_i,PV_j\rangle=sD^+_{ij},\\
 \langle X_i,N_j\rangle&=-s A_{ij}.
\end{align*}
Indeed $C=v\xi a$, $B_1=vm a$. In products with one factor
$\xi$ and no other dependence on the past, condition on $x_1$
and use freshness to replace $\xi$ by $m$. With two such factors
use $\xi^2=1$ first. The formulas now follow from
Lemma~\ref{lem:joint_projections}.

For $D=F_0,L_0$, use $W_i:=W_{1,i}$ of Lemma~\ref{lem:lag}.
We have
\[
 \langle PD,X_i\rangle
 =-h(\langle D,W_i\rangle+s^{-1}\langle PD,Z_i\rangle).
\]
In fact $W_i=m(-y_i a+x_i c)/v$. In the direction $Jv_{x_0}$
its coordinate is $\xi m x_i+hm y_i/v$, whereas $D$ has
the form $dJv_{x_0}$ and $PD=-hd a$. This proves the identity
and also gives
\[
 \langle P_0W_i,P_0W_j\rangle
 =\langle X_i+(h/s)Z_i,X_j+(h/s)Z_j\rangle .
\]
Both left-hand pairings involving $W_i$ are specified by
Lemma~\ref{lem:before_multiplier}, since $P_0D=D$.
Thus the last identity fixes the sum of the two mixed entries
$\langle X_i,Z_j\rangle,\langle X_j,Z_i\rangle$. At equal
times the two entries agree since both original vectors are
multiples of the same color direction. At different times they
vanish if the later type is nonzero, by conditional centering.
When one time is one, one of the two entries is already zero.
For each remaining pair leave $\langle X_i,Z_j\rangle$ free
when $i$ precedes $j$ in the list $\mathcal I$. This uses
$3(5+4+3)+2+1=39$ variables.

Against $PF_0,PL_0$ leave the entries of $Z_i$ free at type zero.
Against $B_1$ leave those of $X_i$ free at type zero. Against the
five appended fields of Lemma~\ref{lem:incoming_output} leave
both sets of entries free at type zero except at the two residuals.
Set the remaining unspecified entries to zero. Indeed a nonzero
type is centered given its prefix history, and the residuals
average to zero given the edge and the complete first output
as in that lemma. The factors $\xi,m$ do not affect these
conditionings. This uses $2\cdot6+7+3(6+7)=58$ more variables.
All entries are now those of a Gram matrix. Each extra mean
uses one neighbor and hence only boundedly many additional
local color factors are needed. The same negligible loop and
row errors apply.
\end{proof}

\begin{lemma}[Two successive sign means]\label{lem:next_mean}
The test in Lemma~\ref{lem:averaged_sign} extends to order $87$
with $266$ additional variables.
\end{lemma}
\begin{proof}
Use $a,c,P,Q,\xi$ of Lemma~\ref{lem:incoming_frame} and
$s=v^2$, $m=m_1$. Let $R_p,R_q$ be the two matrices of
Lemma~\ref{lem:adjacent_means}, for the projections $P,Q$,
respectively. Write $R_p(D,E)$ for the entry of the two projected
fields and similarly for $R_q$. Write
$W_{2,i}=p_i a+q_i c$ for $i\in\mathcal I'$ and append, in order,
\[
 J_i:=p_i a\quad(i\in\mathcal I'),\qquad
 T_i:=v\xi q_i a\quad(i\in\mathcal I').
\]
Here $J_i$ is a vector, distinct from the quarter turn $J$.
Use the following entries whenever the corresponding rows occur:
\begin{align*}
 \langle PV_k,J_i\rangle&=R_p(V_k,W_{2,i}),&
 \langle PV_k,T_i\rangle&=-sR_q(Y_k,W_{2,i}),\\
 \langle N_k,J_i\rangle&=-sR_p(Y_k,W_{2,i}),&
 \langle N_k,T_i\rangle&=sR_q(V_k,W_{2,i}),\\
 \langle Z_k,J_i\rangle&=\langle N_k,J_i\rangle,&
 \langle Z_k,T_i\rangle&=-s\langle X_i,J_k\rangle,\\
 \langle X_k,T_i\rangle&=\langle PV_k,T_i\rangle,&
 \langle J_k,J_i\rangle&=R_p(W_{2,k},W_{2,i}),\\
 \langle T_k,T_i\rangle&=sR_q(W_{2,k},W_{2,i}).
\end{align*}
Indeed $(p_i,q_i)=m_2(-y_i,x_i)/v$ and
$Y_k=-m(y_k a+x_k c)/v$. In a product with one incoming
sign and no other dependence on the past we replace $\xi$ by $m$.
In a product with two such signs we use $\xi^2=1$. In particular
$Z_k\cdot T_i=-s X_i\cdot J_k$ pointwise.

For $i=(j,0)$ put $b'_j:=\langle B_0,W_{1,j0}\rangle$
for $1\le j\le7$. With $C=U_0-hU_1$ we have
\begin{align*}
 \langle C,J_i\rangle&=\langle B_1,J_i\rangle=b'_{j-1},&
 \langle C,T_i\rangle&=h b_{j-2}+s e_{j-1}.
\end{align*}
The first step uses the incoming mean and stationarity.
For the second step the left side is $s\langle U_1,W_{2,i}\rangle$.
By translating Lemma~\ref{lem:before_multiplier}, the pairings
of $U_2$ and $U_2-hU_1$ with $W_{2,i}$ are
$b_{j-2}/s$ and $b_{j-2}-h e_{j-1}$, respectively. Subtraction
gives the stated entry. For $D=F_0,L_0$ use
\[
 \langle PD,T_i\rangle=-h(\langle D,W_{2,i}\rangle-\langle PD,J_i\rangle)
\]
by the formula for $Jv_{x_0}$. Use the lag entries of
Lemma~\ref{lem:lag} for $\langle D,W_{2,i}\rangle$, extending
the list by these two entries at $j=7$.

Leave the pairings of $J_i$ with $X_k,T_k$ free except when
the strictly later type is nonzero or at equal times with exactly
one nonzero type. In these cases use zero. Indeed both sign means
are known at time two, no later than the later index in any of
these products. The two lists use $114$ and $96$ entries.
Against $PF_0,PL_0$ leave the entries of $J_i$ free, and
against $B_1$ leave the entries of $T_i$ free. Against the
five fields of Lemma~\ref{lem:incoming_output} leave the entries
of both new lists free except at the two residuals, where they
vanish by the conditioning in that lemma. In these last rules
and the preceding formulas against $C,B_1,PF_0,PL_0$, use zero
for a nonzero type of $i$, by conditional centering. This gives
$114+96+2+6(2+1+6)=266$ additional entries.
\end{proof}

\begin{lemma}[The two projections of the preceding mean]\label{lem:past_projection}
The matrix in Lemma~\ref{lem:next_mean} extends to order $89$
with $28$ additional variables.
\end{lemma}
\begin{proof}
Append $R:=PB_0$, $R':=PG_1$, using $G_i$ of
Lemma~\ref{lem:middle}. In the following formulas abbreviate
the type-zero index $(j,0)$ by $j$ and put $C:=U_0-hU_1$.
Let $K$ and $d_i$ be as in Lemma~\ref{lem:incoming_output}.
Since $\E[B_0\mid x_1]=G_1$ and the subsequent walk uses a
fresh input given $x_1$, the entries of both rows against
$PV_j,B_1$ are $c_{1,j-1},b_1$, respectively. Their diagonal
entries are $h^2 b,c_{11}$ and the mutual entry is $c_{11}$.
The entries of $R$ against $PF_0,PL_0$ are $h^2b,0$, since all
three unprojected vectors are on the same initial axis. Those
of $R'$ against $PF_0,PL_0$ are free. We have
\begin{align*}
 \langle R,C\rangle&=-hb,&
 \langle R,d_i a\rangle&=-hK_{6,i},\\
 \langle R',C\rangle&=b_1,&
 \langle R',d_i a\rangle&=-h b_1{\bf1}_{i=5}.
\end{align*}
Indeed $B_0$ is row six of $K$ and $\langle B_0,U_1\rangle=b$.
For the second line average first given the edge: $d_5 a$
then has mean $-hB_1$, and the four other fields have mean zero.

For $2\le j\le7$ put
\[
 \zeta_{j-1}:=\langle R,Z_j\rangle,\qquad
 t_{j-1}:=\langle B_0,W_{2,j}\rangle,\qquad
 w_{j-1}:=\langle P_0G^0_1,P_0W_{1,(j-1)0}\rangle .
\]
Only the first two lists are new, by Lemma~\ref{lem:before_multiplier}.
Use the entries
\begin{align*}
 \langle R,N_j\rangle&=-h(b_j-c_{1,j-1}),&
 \langle R',N_j\rangle&=\langle R',Z_j\rangle=\zeta_{j-1},\\
 \langle R,J_j\rangle&=\langle R',J_j\rangle=w_{j-1},&
 \langle R,T_j\rangle&=-h(t_{j-1}-w_{j-1}).
\end{align*}
Indeed the two entries involving $N_j,T_j$ against $R$ follow
by resolving $B_0$ along $a,c$ as in
Lemma~\ref{lem:incoming_frame}. Against $R'$ replace $\xi$
in $N_j$ by $m$. Both $Z_j$ and $J_j$ use only the walk from
time one, so we may replace $R$ by $R'$ against either. A time
translation gives the formula for $w_{j-1}$.

Finally for $1\le j\le7$ we have
\[
 \langle R,X_j\rangle=-h(b'_j+\zeta_{j-1}/s)
\]
by the calculation for $PD$ in Lemma~\ref{lem:averaged_sign}
with $D=B_0$. Allow $\zeta_0$ to be free, taking its actual value
zero. Leave the entries of $R'$ against $X_j,T_j$ free.
For nonzero types all entries of both rows against the corresponding
indexed vectors are zero, by conditioning at that move. We have
used $2+12+1+7+6=28$ new variables.
\end{proof}

\begin{lemma}[Conditional means in the incoming frame]\label{lem:frame_means}
The matrix in Lemma~\ref{lem:past_projection} extends to order
$91$ with $58$ additional variables. There are seventeen further
linear equalities among the entries.
\end{lemma}
\begin{proof}
Write $G_i=\gamma_i a+\delta_i c$ and put
\[
 u_{ij}^*:=\E_{\rm joint}[v\xi\gamma_i\delta_j],\qquad
 \ell_j:=-h\gamma_j+v\xi\delta_j .
\]
Thus $H_j$ in Lemma~\ref{lem:first_edge} is $\ell_j Jv_{x_0}$.
Append $\ell_j a$ for $j=1,2$ in this order. We have
\[
 u_{i0}^*=0,\qquad
 u_{0j}^*=\langle B_1,N_{j+1}\rangle,\qquad
 u_{1j}^*=\zeta_j\quad(j\ge1),
\]
where $N_{j+1}$ has type zero. Indeed $G_0=B_1$ and, given
the edge, $F_{j+1}$ has mean $G_j$. For $1\le i,j\le4$
with $\min(i,j)\le2$, put
\[
 A^*_{ij}:=h^2c_{ij}+s(b_{i+j}-c_{ij})-K_{9+i,9+j}.
\]
Expanding $\E_{\rm joint}[\ell_i\ell_j]$ gives
$h(u^*_{ij}+u^*_{ji})=A^*_{ij}$. Keep the equality for
$i=j=1$ and use the others to eliminate $u^*_{22}$ and the
entries with $i>j$. This leaves $u^*_{23},u^*_{24}$ and
$u^*_{ij}$ with $i=5,6$, $j=1,2$ or the reverse indices,
except for $u^*_{15},u^*_{16}$, a total of eight entries.

For the type-zero indices we have
\begin{align*}
 \langle PV_{i+1},\ell_j a\rangle&=-hc_{ij}+u^*_{ij},\\
 \langle N_{i+1},\ell_j a\rangle&=-hu^*_{ji}+s(b_{i+j}-c_{ij}).
\end{align*}
These follow by averaging given the edge and using the two
Grams of Lemma~\ref{lem:middle}. Use the first line also for
$B_1,R'$ at $i=0,1$, respectively. Against $PF_0,PL_0,R$ use
$-hK_{k,9+j}$ at $k=2,3,6$, since projection multiplies the
initial scalar coordinate by $-h$. Against $C,d_i a,\ell_l a$
use $K_{k,9+j}$ at $k=4,i,9+l$, respectively, by the identity
$U_1-hU_0=v\xi Jv_{x_0}$. Leave the entries against $Z,X,J,T$
free at type zero. This uses $2(6+7+6+6)=50$ entries.
All entries against nonzero types vanish by conditional centering.

For the remaining equalities put
\[
 L_{d,i,j}:=\sum_{t=0,2}\langle W_{1,it},W_{1+d,j0}\rangle
 \quad(1\le i<j,\ 1+d\le j).
\]
Use the following three lists in order, followed by $A^*_{11}-2h\zeta_1=0$:
\begin{align*}
 b'_{j-1}-s\sum_{i=1}^{j-1}2^i L_{1,i,j}&=0
 &&(2\le j\le7),\\
 \zeta_{j-1}+hs^2\sum_{i=2}^j 2^{i-1} L_{1,i,j+1}&=0
 &&(2\le j\le6),\\
 t_{j-1}-s\sum_{i=1}^j2^i L_{2,i,j+1}&=0
 &&(2\le j\le6).
\end{align*}
Indeed $B_l=-v m_l JU_l$. Thus
$\langle B_l,W_{k,j0}\rangle=-\E_{\rm joint}[m_lm_k U_l\cdot F_j]$.
Also $PB_0=hv m_0 a$, so
$\zeta_{j-1}=hs\E_{\rm joint}[m_0m_1 U_1\cdot F_j]$.
Translate both formulas by one move. On hits we have
\[
 U_l=2^{j-l}U_j-\sum_{i=l}^{j-1}2^{i+1-l}(V_{i0}+V_{i2}).
\]
The first term has zero dot product with $F_j$ pointwise.
Substitution with $l=1,2,1$, respectively, gives the three
lists since the products in $L$ include the factor $1/s$.
All three formulas use the full lag list of Lemma~\ref{lem:lag},
including the type-two vectors through time six.

Each new pairing has magnitude less than ten by the norm bounds
of Lemmas~\ref{lem:lag} and~\ref{lem:joint_projections} and
Cauchy--Schwarz. For $u^*_{ij}$ use $\|G_i\|,\|G_j\|\le\sqrt b$.
All conditional averages are over walk variables, before taking
the local color inner product. The new products require only a
bounded number of further vertices, so the same loop and truncation
estimates apply.
\end{proof}

\begin{lemma}[Conditioning on the next scalar input]\label{lem:scalar_compression}
Number the rows of Lemma~\ref{lem:frame_means} from zero.
Restrict to the indices
\[
 0,7,8,15,30,31,32,34,48,55,56 .
\]
In this matrix of order $11$, subtract from the principal block
on $31,32,34$ the matrix
\[
 \left(k_i k_j(s_{i+j}-s_{i+j+2})\right)_{0\le i,j\le2},
 \qquad (k_0,k_1,k_2):=(1/4,1,1),
\]
where $s_0,\ldots,s_5$ are as in Lemma~\ref{lem:successive_prefix}
and here $s_6:=s_4/4$. The resulting matrix is positive semidefinite.
\end{lemma}
\begin{proof}
At each increment condition on the edge, the entire scalar input
at time one and the fresh randomness used to perform that move.
Retain the color functions. All rows in the list except $31,32,34$
are unchanged by this conditioning. Indeed the three indices
$0,7,8$ are the time-one fields and $48,55,56$ are their signed
multiples. In particular the retained fields do not need the
perpendicular part of the time-one input.

By Lemmas~\ref{lem:both_outputs} and~\ref{lem:successive_prefix},
after subtracting their means given the edge, the exceptional
three scalar coordinates are $k_i C_i$ up to a common sign,
where $C_i=T^i Z$. Given the edge the first output prefix and
the next scalar input prefix have Gaussian cross operator
$h{\rm Id}$ up to vanishing errors. The input suffix is independent
of the first output prefix, and the fresh randomness gives no
additional information. Hence conditioning the $C_i$ on the
specified data gives Gram entries $s_{i+j+2}$, using temporarily
$s_6=\|T^3Z\|^2$. Indeed on each positive Hermite degree $l$
the two conditional expectations in a pairing supply the factor
$h^{2l}$. This is also the factor for the pair $TC_i,TC_j$,
since reversal exchanges the two vertices and preserves the
edge law, and $(-h)^{2l}=h^{2l}$. The row errors vanish by
the same fixed-degree approximation and geometric tail as in
Lemma~\ref{lem:incoming_output}.

Thus the proposed subtraction replaces the three rows by their
conditional expectations and leaves every other pairing unchanged.
Finally $\|T^3Z\|^2\le\|T^2 Z\|^2/4=s_4/4$. The stated substitution
only increases one diagonal entry.
\end{proof}

\section{The coefficient estimates and the finite comparison}
\label{sec:finite_comparison}

\subsection{A sufficient condition}

\begin{theorem}[The coefficient test]
\label{thm:test}
Under the hypotheses of Theorem~\ref{thm:lower}, put $Z:=2.61250457$
and $\lambda:=0.29671956$. Use the adjusted entropies $\mathcal H_i$
and information unit $D_\alpha$ defined in its proof. We have
\[
 1+\mathcal H_2+\lambda(\mathcal H_4-Z^2V+4.65243517\eta)\ge9.21835-o(1).
\]
\end{theorem}
\begin{proof}
In the coefficient calculations $\alpha,\sigma,G$ are local
parameters, distinct from the score, entropy surplus and gain.
Write $[D]_i:=(i+1)\int_0^1D(v)v^i \d v$ and use the data of
Lemma~\ref{lem:parameters}. Add the scalar and planar estimates
as in Lemma~\ref{lem:collect}, retaining the signed variance
in Lemma~\ref{lem:signed_defect} and the squares in
Lemma~\ref{lem:loss}. Lemma~\ref{lem:mean_payment} gives the
constant $H_*-B_0>9.21835$ and the degree coefficients
$D_i^*$ there. By Lemma~\ref{lem:degrees}, $D_1^*>-0.92636$,
while $D_i^*$ for $i\ge2$ covers the charge
 $3(i+1)G(k_i^*)^2$ of Lemma~\ref{lem:edge_matrix}.
Lemmas~\ref{lem:arrival} and~\ref{lem:integral} give back at
least $0.46731a_1-o(1)$ from the remaining squares and these
payments. Since $a_1=2w_1$ and $2\cdot0.46731>0.92636$,
the sum is at least the stated constant up to $o(1)$.
\end{proof}

\subsection{The square on the path}

\begin{lemma}[Planar coefficients]
\label{lem:square}
Use Lemmas~\ref{lem:planar} and~\ref{lem:reverse}, and write
$J:=\sqrt3 Z\lambda/(2x)$, $P_0:=Jx^2$. Choose
$\omega\ge0$, $0\le\sigma<1$, $0<d<3c$, $\kappa>0$ and
real $\pi,\ell,f_1,\varphi,\tau$. Define
\begin{align*}
 h_*&:=\omega^2\max\{c(1+\sigma)^2,(c+4a/9-4d/3)(1-\sigma)^2\}
       +x\omega\sigma\nu/2,\\
 D_*&:=a+c+h_*,\qquad
 G:=y/8+(ay(2\sqrt3-y/3)/3+cy(2\sqrt3-y)+3h_*)/(2x),\\
 f_0&:=(\ell-d f_1)/c,\quad \ell_1:=d f_0+a f_1,\quad
 N_*:=\varphi(3c-d)/(4d_0),\\
 A&:=7/4+2\sqrt3 d/x-\omega+2\ell/x,\quad
 A_0:=A+2\tau/x,\quad A_1:=A-2yd/(3x)+2\varphi/x,\\
 L'_0&:=y(A+\omega-3/2)-\sqrt3\omega+N_*+2y\tau/(3x),\\
 L'_1&:=y(A_1+\omega-3/2)-\sqrt3\omega+N_*-4y\varphi/(3x).
\end{align*}
For $S$ of Lemma~\ref{lem:sign} define
\begin{align*}
 p'&:=1-d/(3c),\quad D:=(9x\varphi c/(4d_0))^2/(4\kappa),\quad
 A_\kappa:=3\kappa p'(1-p')/2,\quad B_\kappa:=DS(1-S),\\
 G_\tau&:=x\tau(3c-d)/(4d_0),\quad B_\tau:=3G_\tau/4+2\tau f_1-\tau^2c/d_0,
 \quad D_\tau:=7G_\tau/4-2\tau\pi d/d_0,\\
 C_\eta&:=(2Z-4.65243517)\lambda+2xJ\overline{\pi(2a/3-2d)/d_0},
 \qquad C_u:=3C_\eta/16-3xJ\bar f_0/4 .
\end{align*}
Assume
\[
 \overline{2\kappa p'(1-p')+2B_\kappa-3G_\tau}\ge0,\qquad
 9C_\eta/16+3xJ\bar f_0/4\ge0.
\]
Put
\begin{align*}
 C_0^*&:=J\overline{\pi^2 a/d_0+\ell f_0+\ell_1 f_1},\\
 C_w&:=\sqrt3 Z\lambda G-P_0(L_0+R_0/(2\xi))
 +J(2\pi y+2\ell_1 y/3-\varphi^2 c/d_0-SD),\\
 C_b&:=3J\overline{h_*}-P_0(\overline{L_0}+(\xi+b_0/\xi)/2+
                   \overline{\omega\sigma}/(2x\nu))\\
 &\quad+2xJ\overline{\pi(3d/2-a/8)/d_0+\pi f_0/x+9f_1/8}\\
 &\quad+J\overline{B_\tau-\kappa+A_\kappa-91B_\kappa/36}
 -(2Z-4.65243517)\lambda\cdot21/16+3C_\eta/16,\\
 C_g&:=-3\bar\omega Z\lambda/2-(2Z-4.65243517)\lambda\cdot3/8\\
 &\quad+2xJ\overline{3\pi a/(8d_0)-(f_0+3f_1)/8}
 +J\overline{A_\kappa-B_\kappa/2+D_\tau}.
\end{align*}
Put $W_*:=9C_\eta/16+3xJ\bar f_0/4$.
Then for $Y_0:=m_1$, $Y_1:=F'_1$ in planar coordinates,
\begin{align*}
 \sqrt3 Z\lambda\overline{\mathcal B}-(2Z-4.65243517)\lambda\eta
 &\ge-C_0^*+C_b b+C_g g-C_u u+W_*(b-w_*)\\
 &\quad+\overline{C_w w'_j-JD_*p_j}\\
 &\quad+\sqrt3 Z\lambda\sum_{i=0}^1
 \overline{\langle A_i T_0+L'_i F'_0,Y_i\rangle}-o(1).
\end{align*}
\end{lemma}
\begin{proof}
We work at one increment and omit errors vanishing in average.
In the signed coordinates $I_i L:=(-1)^{i+1}LJ_{\rm rot}v_{r_i}$
with quarter turn $J_{\rm rot}$ write
\[
 C_0=I_0 B_0,\quad C_1=I_1 B_1,\quad R_2:=T_2+\sqrt3 F_2=I_2 B_2,
 \quad F_3=I_3 W,\quad F'_2=I_2 L .
\]
Here $C_i$ are from Lemma~\ref{lem:planar}. Put $s_0:=\xi_{10}\xi_{12}$.
When $s_0=1$ the third map is the first; otherwise the three
colors are distinct and $I_2=I_1-I_0$. Set
\[
 B':=(B_0,B_1)^{\mathsf T}+\omega(1+\sigma s_0)B_2
 \begin{cases}
 (1,0)^{\mathsf T},&s_0=1,\\
 (-1,2/3)^{\mathsf T},&s_0=-1.
 \end{cases}
\]
For $D':=(\pi S_0,\tau M_2+\varphi L)^{\mathsf T}
 +P(f_0,f_1)^{\mathsf T}S_1$, expand the nonnegative square
of $PB'+xQW-D'$ in $P^{-1}$ to give
\begin{align*}
 2x\langle C_0+3C_1/2,F_3\rangle
 &\ge-\E_{\mathrm{joint}}[(B')^{\mathsf T}PB'+x^2 W^2 Q^{\mathsf T}P^{-1}Q]\\
 &\quad-2x\omega\langle(1+\sigma s_0)R_2,F_3\rangle\\
 &\quad+\E_{\mathrm{joint}}[2(D')^{\mathsf T}B'
 +2x(D')^{\mathsf T}P^{-1}QW-(D')^{\mathsf T}P^{-1}D'] .
\end{align*}
This is a square on each assignment of the four path colors,
not a conditioning of the walk. Each scalar drift uses linear
combinations of signs with two more vertices per term. The
truncated inverse of Lemma~\ref{lem:rows} costs $2^n$ per
factor, absorbed by the moment precision since the array
energies are bounded. Predictions are averages of incident
signs. Loop classes give zero arrays.

By Lemma~\ref{lem:couple}, $B_2$ is centered given the first
three vertices and prefixes. Thus all linear terms in $B_2$
in the first and last lines vanish. Adjacent signed maps give
the factor $1/2$, and centering $T_i+\sqrt3 F_i$ gives
\begin{align*}
 \|C_i\|^2&=p_j-y_i(2\sqrt3-y_i)w'_j,\qquad y_i:=y/3^i\quad(i=0,1),\\
 \E_{\mathrm{joint}}[B_0 B_1]&=2\langle C_0,C_1\rangle
 =-2\langle C_0,\sqrt3 m_1+(\sqrt3-y/3)F'_1\rangle,\\
 \|R_2\|^2&=p_j-3(b+w'_j),\\
 \langle R_2,F_3\rangle&=\langle T_0+\sqrt3 F'_0,F_1\rangle+\sqrt3 g/2 .
\end{align*}
The last step uses stationarity. Reversing $X_0$ replaces
$\xi_{10}$ by $M_1$ in the correction with $s_0$. Since $W$
is an average of signs, Cauchy--Schwarz gives
$|\langle s_0R_2,F_3\rangle|\le\sqrt b\|R_2\|/2
\le(\nu\|R_2\|^2+b/\nu)/4$.
This gives $h_*$ by taking the larger of the two coefficients
of $B_2^2$. Bound the reverse form by Lemma~\ref{lem:reverse}.

For the last line use the following pairings:
\begin{align*}
 \E_{\mathrm{joint}}[S_i B_i]&=y_i w'_j\quad(i=0,1),&
 \E_{\mathrm{joint}}[S_1 B_0]&=2\langle C_0,F_1\rangle,\\
 \E_{\mathrm{joint}}[M_2 B_1]&=2\langle T_0+y_1 F'_0,m_1\rangle,&
 \E_{\mathrm{joint}}[L B_1]&=2\langle T_0+y_1 F'_0,F'_1\rangle.
\end{align*}
The first follows by exchangeability and the scalar score;
the others follow by the prefix property and stationarity.
In the cost of $D'$ use $\E_{\mathrm{joint}}[S_0 S_1]=\E_{\mathrm{joint}}[S_1 M_2]=-b$,
$\E_{\mathrm{joint}}[S_0 M_2]=-g$ by reversal, and $L$ centered given
the first three vertices with squared norm $w'_j$.

For the pairing with $QW$, use Lemma~\ref{lem:path} for
$S_0,S_1,M_2$. For $L$, reverse the first vertex to replace
$u_0$ by $-u_1/2+3M_1\xi_{13}/4$. Reverse the second in the
remaining $u_1$ term to obtain $1/4+3M_2\xi_{23}/4$. This
gives $xN_*\E_{\mathrm{joint}}[LW]=2xN_*\langle F'_0,F_1\rangle$ plus
an error bounded by Lemma~\ref{lem:product}, since the two
multipliers have common factor $9x\varphi c/(4d_0)$ and
relative weights $p',2(1-p')$.
The resulting coefficient of $P_*$ before multiplying by $J$
is $3G_\tau-2\kappa p'(1-p')-2B_\kappa$. Only after averaging
use $P_*\le(b+g)/4$, giving $B_\tau,D_\tau,A_\kappa$ and
the costs $91B_\kappa/36,B_\kappa/2$.

Multiply by $J$ and add the first two terms of $\mathcal B$
with multiplier $2xJ$. The coefficient of $\eta$ including
the stated subtraction is $-C_\eta$. By Lemma~\ref{lem:path}
substitute $\eta=9b/16+3g/8+3u/16+9w_*/16$.
The coefficient of $w_*$ is now $-9C_\eta/16-3xJ\bar f_0/4$,
so write $-W_*w_*=-W_*b+W_*(b-w_*)$. Collecting the coefficients of $p_j,w'_j$,
the two adjacent pairings and $b,g,u$ gives the displayed bound.
\end{proof}

\subsection{Combining the tests}

\begin{lemma}[The remaining pairings]
\label{lem:collect}
Use Lemma~\ref{lem:square}, the functions in Lemma~\ref{lem:scalar},
$\chi\ge0$, $\gamma,\epsilon>0$ and real step functions $k,\psi$.
Use $\theta\ge0$, $\bar A_0\ge0$ and put
\begin{align*}
 R&:=Z\lambda A_1/(8z\rho),\qquad q_i:=Z\lambda L'_i/(4\sqrt3 z)
 \quad(i=0,1),\\
 J'&:=\overline{\mu^2/\gamma},\quad \Lambda:=4(1+\lambda)\chi^2/3,\quad
 C_*:=9(z\theta+\bar A_0 Z\lambda/4)^2/(2(1+\lambda)),\\
 V_0&:=-6z+9z^2\overline{\vartheta^2}+3\bar\gamma+6z\theta-3z^2J',\\
 V_1&:=6z(z\overline{\vartheta^2}-1+\theta)+3Z\lambda/4+C_g-C_*/2-6z\overline{\psi\mu},\\
 V_2&:=3z^2(\overline{\vartheta^2}+J'),\\
 V_*&:=V_0+(3+3\bar A_0/2)Z\lambda+C_b+3\bar\Lambda-C_*/2\\
 &\quad+6\overline{\psi(\gamma-z\mu)}+3\overline{\gamma\psi^2},\\
 T_*&:=3K(2z-K/\vartheta^2)+C_w-\lambda y^2+6\psi\gamma k-\epsilon+3\gamma k(2-k),\\
 H_*&:=4-3\beta+6z(1+\overline{\vartheta r})-6z^2\overline{\vartheta^2}-3\overline{\gamma\psi^2}
 +\lambda(45Z/8-255Z^2/256)-C_0^* .
\end{align*}
Assume $s+\lambda/3\ge JD_*+\Lambda$, $V_2>C_u$.
Write $A:=\vartheta P_r+2\rho R P_{1/2}$, $B:=K P_r+q_1P_{1/2}$ in
scalar coordinates. Let $Y$ be any bounded energy array with
zero conditional mean given the first edge. Then the expression
in Theorem~\ref{thm:test} is at least, with $\mathcal D,\mathcal U$ defined below,
\begin{align*}
 &H_*+V_* b+V_1g+(V_2-C_u)u+W_*(b-w_*)+\mathcal D+\mathcal U\\
 &\quad+\sum_{i\ge1}([T_*]_i+J_i)w_i
 +6z\overline{(K+q_0-k\mu)\langle F',M_1-N\rangle}\\
 &\quad+\mathcal R+\tfrac{2}{9}(1+\lambda)\overline{(1+\chi)^2 v_j^*}
 +2\sqrt3 z\overline{\langle T',A-Y\rangle}\\
 &\quad-3z^2\overline{\|Y\|^2/\gamma+3\|B-kY\|^2/\epsilon}-o(1).
\end{align*}
\end{lemma}
\begin{proof}
Combine Lemmas~\ref{lem:scalar}, \ref{lem:planar},
\ref{lem:average} and~\ref{lem:square}. The factor $1/2$ in
Lemma~\ref{lem:couple} gives the displayed $R,q_i$. The mean
pairing of $T$ gives $3\bar A_0 Z\lambda b/2$ and leaves
$2\sqrt3(z\theta+\bar A_0Z\lambda/4)D_T$. By Lemma~\ref{lem:drift}
completing the square with $4(1+\lambda)h_0/3$ costs at most
$C_*(b+g)/2+o(1)$. The remaining $4(1+\lambda)(h-h_0)/3$
pays for the variance term at cost $\overline{\Lambda(p_j-3b)}$.
The condition on $s$ therefore leaves $\overline{\gamma p_j}$
and $3\bar\Lambda b$.

Write $Y':=Y+\mu(M_1-N)$. Keep the pairing of $T'$ with $A-Y$.
Since $\|T'\|^2=p_j-3b$ and
$\langle T',F'\rangle=-\sqrt3 w'_j$ at each index, we have
\begin{align*}
 \gamma p_j+2\sqrt3 z\langle T',Y'\rangle
 &=\gamma\|T'+\sqrt3 k F'+\sqrt3 zY'/\gamma\|^2+3\gamma b
 +3\gamma k(2-k)w'_j\\
 &\quad-3z^2\|Y'\|^2/\gamma-6zk\langle F',Y'\rangle .
\end{align*}
Lower bound the square by its tangent at $\sqrt3\psi(S_0-M_0)$.
The pairings of $S_0-M_0$ with $T',F',Y'$ are respectively
$\sqrt3 b+o(1),w'_j,-\mu(b+g)$ by exchangeability, prediction
and reversal. Thus the tangent gives
\[
 6\psi\gamma k w'_j+6\psi(\gamma-z\mu)b-6z\psi\mu g
 -3\gamma\psi^2(1-b)-o(1).
\]
By centering, the mean part of the cost for $Y'$ is
$3z^2 J'(b-u)$. The remaining pairing $6z\langle F',B-kY\rangle$
costs at most $\epsilon w'_j+9z^2\|B-kY\|^2/\epsilon$.
Use Lemma~\ref{lem:hermite} for the weighted $w'_j$.
The terms in $g,u$ are now $V_1g+(V_2-C_u)u$.
Retain the two remainders from the tangent and the last
square completion. Namely, with $S:=S_0-M_0$, they are
\begin{align*}
 \mathcal D&:=\overline{3\gamma\|T'/\sqrt3+kF'+zY'/\gamma-\psi S\|^2}\\
 &\quad+\overline{\epsilon\|F'+3z(B-kY)/\epsilon\|^2}.
\end{align*}
Write $\mathcal U$ for the two extra terms at the end of the proof
of Lemma~\ref{lem:drift}. This gives the assertion.
\end{proof}

\begin{lemma}[The cost at each degree]
\label{lem:loss}
In Lemma~\ref{lem:collect} one can choose $Y$ so that the terms from
$\mathcal R$ onward are bounded below by
$\mathcal E+\mathcal B-\sum_{i\ge1}\mathcal L_i w_i-o(1)$,
where the two squares are given below. For $i\ge13$ put $A_h(v):=\int_0^v r^h$
for $h=1,2$, and write $b_i:=2^{1-i}\rho$,
$u:=K-\vartheta k$, $l:=q_1-2\rho kR$. Then
\begin{align*}
 \mathcal L_i&:=3z^2(i+1)\int_0^1
 \frac{\vartheta^2 A_2^i+2\vartheta b_i R A_1^i+b_i^2 R^2 v^i}{\gamma}\d v\\
 &\quad+9z^2(i+1)\int_0^1
 \frac{u^2 A_2^i+2ul A_1^i/2^i+l^2 v^i/4^i}{\epsilon}\d v .
\end{align*}
For $1\le i\le12$ use $W$ of Lemma~\ref{lem:scalar} and put
\begin{align*}
 D(v)&:=1/\gamma(v)+3k(v)^2/\epsilon(v),\qquad I(t):=\int_t^1 1/D,\\
 P_1(t)&:=2(1+\lambda)t(1-t)(1+\chi(t))^2/9,\qquad P_i(t):=0\quad(i>1),\\
 A_i(d,v)&:=\vartheta(v)d+2^{1-i}\rho R(v),\qquad B_i(d,v):=K(v)d+q_1(v)/2^i,\\
 C_i(d,t)&:=\int_t^1(A_i(d,v)-3k B_i(d,v)/(\epsilon D))\d v,\\
 F_i(d,t)&:=\int_t^1\frac{3B_i(d,v)^2}{\epsilon\gamma D}\d v
           +\frac{C_i(d,t)^2}{I(t)+W(t)+P_i(t)}.
\end{align*}
The one-variable coefficients in the integrals are evaluated at
$v$. With limiting value zero at $t=1$, take
\[
 \mathcal L_i:=3i(i+1)z^2\int_0^1\int_{(0,t)^{i-1}}
 F_i(r(t)\prod_{j<i}r(u_j),t) \d u \d t .
\]
\end{lemma}
\begin{proof}
At degrees $i\ge13$ take $Y=A$ in those degrees. By
Lemma~\ref{lem:hermite} the two predictors $P_r,P_{1/2}$
have squared norms and cross moment at degree $i$ given by
$a_i$ times $A_2^i,v^i/4^i,A_1^i/2^i$, respectively.
Substitution gives the claimed costs. The left sum errors
are uniform by monotonicity on each block and $\sum a_i\le1+o(1)$.

Given the edge $\mathcal X$, write the linear predictors of the
sign at the two ends as $L_0 K,L_1 K$ on a standard input.
Expand degree $i\le12$ at the second end on the output increments.
If $L$ is its symmetric tensor with $a_i=i!\E[\|L\|^2]$, each set of
distinct indices $j_1<\cdots<j_i$ contributes
$i!L(B_{j_1},\ldots,B_{j_i})$ with squared norm $i!\Delta^i a_i$
by independence. Distinct sets and degrees are orthogonal.
Repeated indices have total energy at most
$\binom i2\Delta a_i\le66\Delta a_i$:
in the ordered tensor expansion every tuple has the same
squared tensor norm. Since $\sum_i a_i\le1+o(1)$, the total
cost of leaving these terms unchanged is $o(1)$.

Let $t=j_i\Delta$ be the last time, $u_j=j_j\Delta$ the earlier
times and $v$ a subsequent prefix time. Use $r$ from the left
at increment times. By Gaussian regression the coefficients
in $A,B$ are $A_i(d,v),B_i(d,v)$ with $d=r(t)\prod_{j<i}r(u_j)$.
For this term take in $Y$ the coefficient
\[
 f_i:=\frac{3k B_i/\epsilon+b_i^*}{D},\qquad
 b_i^*:=\frac{C_i(d,t)}{I(t)+W(t)+P_i(t)}.
\]
These are bounded since $I$ dominates a positive multiple of
$1-t$. In units of $3z^2$ times the energy, the two norms cost
\[
 \int_t^1(f_i^2/\gamma+3(B_i-kf_i)^2/\epsilon)
 =\int_t^1 3B_i^2/(\epsilon\gamma D)+(b_i^*)^2 I(t).
\]
The residual coefficient sums to $b_i^*(W(t)+P_i(t))$.
By freshness given the edge and both preceding prefixes and
the martingale property, only the drift difference at the last
index pairs with this residual. For $t=j\Delta$ put
$D_j':=T_{j+1}-T_j$ and let $Z_j$ sum all terms ending at $j$
weighted by $b_i^*$. Completing the square against $\mathcal R$
leaves
\[
 \mathcal E:=\sum_{j<m}W(t)\|D_j'+\sqrt3 z Z_j\|^2,
\]
at cost $(b_i^*)^2W(t)$ in the same units by orthogonality.

For the remaining linear part write $K'$ for the full input,
$V_j:=\sum_{l\le j}A_l-tK'$, $T_j^\circ:=T_{j+1}-
\E[T_{j+1}\mid\mathcal X,K']$ and $C_j^*:=2(1+\lambda)(1+\chi)^2/9$
using the right value of $\chi$. For bounded deterministic $c_j$
and a matrix $L$ fixed given the edge with bounded operator norm
and bounded mean square Hilbert--Schmidt norm, we have
\[
 \sum_{j<m}c_j t(1-t)\langle D_j',LB_j\rangle
 =\sum_{j<m}\Delta c_j\langle T_j^\circ,LV_j\rangle+o(1).
\]
Indeed replace $B_j$ by $A_j-t_0\Delta(T_j+\sqrt3 S_0)$,
$t_0:=\sqrt{2D_\alpha}$. By Lemma~\ref{lem:increments} the
martingale errors have total squared norm $O(\Delta t_0^2)$.
Since $\sum(1-t)\|D_j'\|^2=O(1)$ by telescoping, the pairing
error is $O(t_0\sqrt\Delta)$. Replacing $T_j$ in the subtraction
by $T_{j+1}$ costs $O(t_0\Delta)$. By freshness one may use
$T_{j+1}$ in place of $D_j'$ before these replacements.
Given the edge and $U_j:=\sum_{l\le j}A_l$, use exchangeability
to replace $A_j$ by $\Delta U_j/t$ and use
$\E[K'\mid\mathcal X,U_j]=U_j+t_0(1-t)(T_{j+1}+\sqrt3 S_0)$.
The result follows since $V_j$ is centered given the edge and $K'$.

Use the identity with $L=L_1$, $c_j=b_1^* C_j^*$ and complete
the square in the variance term. This leaves
\[
 \mathcal B:=\sum_{j<m}\Delta C_j^*\|T_j^\circ+\sqrt3 z b_1^* L_1 V_j\|^2
\]
at cost $(b_1^*)^2 P_1(t)$ since the bridge covariance is
$t(1-t)I$. Adding the three costs gives $F_i$. Pass to integrals
of the bounded piecewise continuous coefficients. Replacing the
ordered region for the earlier times by a cube divides
$3i!(i+1)$ by $(i-1)!$, giving the assertion.
\end{proof}

\subsection{Projections on the first edge}

\begin{lemma}[The signed variance]\label{lem:signed_defect}
For $0<t\le W_*$ we have
\[
 W_*(b-w_*)\ge-t(g+u)-t^2b/(4(W_*+t))-o(1).
\]
\end{lemma}
\begin{proof}
Write $M:=M_0$, $S:=S_0$, $K:=\E[SM_1\mid X_0]$,
$D:=M_1-SK$ and $\delta:=N-MK$. All products here use
the joint average $\E_{\mathrm{joint}}[\cdot]$ of Lemma~\ref{lem:reverse}. Ignoring vanishing loop
errors, $\E[D\mid X_0]=\delta$, $\E[SD\mid X_0]=0$ and
$d:=\E_{\mathrm{joint}}[D^2]=b-w_*$ by Lemma~\ref{lem:path}. Reversing the
edge gives
\[
 \E_{\mathrm{joint}}[M^2K]=-\E_{\mathrm{joint}}[MS M_1^2]
 =-\E_{\mathrm{joint}}[M^2K^2+2MKD+MSD^2].
\]
Hence $g+u=\E_{\mathrm{joint}}[M\delta+\delta^2-MSD^2]$.
Also $0\le\E_{\mathrm{joint}}[(1-MS)(D-\delta)^2]
=d-\E_{\mathrm{joint}}[MSD^2+(1+M^2)\delta^2]$, by expanding $M$ into
incident signs and using local positivity. Since $d\ge\E_{\mathrm{joint}}[\delta^2]$,
we have $W_*d+t(g+u)\ge(W_*+t)\E_{\mathrm{joint}}[\delta^2]+t\E_{\mathrm{joint}}[M\delta]$.
Complete the square.
\end{proof}

\begin{lemma}[A common payment for the input predictions]\label{lem:mean_payment}
For sixteen equal blocks indexed from zero let $p>0,e,h,A,B,C$
be block functions. Write $P$ for a positive definite symmetric
matrix with $P_{ii}+2\sum_{j>i}P_{ij}=p_i$ and define
\begin{align*}
 B(f,g)&:=(pf)^{\mathsf T}P^{-1}(pg)/16,\quad
 (B_0,B_1,B_2):=(B(h,h),2B(h,e),B(e,e)),\\
 D_1(v)&:=A(v)v+B(v)(1-v),\quad D_i(v):=v^i\quad(i\ge2),\\
 A_i(f)&:=(i+1)\int_0^1pfD_i(v) \d v,\qquad c_*:=0.242,\qquad t:=0.04 .
\end{align*}
Use $B_2<c_*$, $W_*>t$, and put
\begin{align*}
 U&:=V_2-C_u-t,\qquad V':=V_1-B_1-t,\\
 V''&:=V_*+B_0-B_1-t^2/(4(W_*+t))-(V')^2/(4(U+c_*)).
\end{align*}
Suppose $U>0$ and $V''>c_*$. Then the left hand side in
Theorem~\ref{thm:test} is at least
\[
 H_*-B_0+\sum_{i\ge1}D_i^* w_i+\mathcal Z-C_0 a_1-o(1),
\]
where
\begin{align*}
 D_i^*&:=[T_*]_i+J_i-\mathcal L_i+2A_i(h)
 -\frac{(6z[K+q_0-k\mu]_i-2A_i(e))^2}{4(i+1)(c_*-B_2)}
 -{\bf1}_{i\ge2}[p]_i .
\end{align*}
Here $\mathcal Z$ consists of $\mathcal D,\mathcal U,\mathcal E,\mathcal B$
and the output projections specified below.
\end{lemma}
\begin{proof}
At prefix time $v$ subtract the linear part $L_0\sum_{l<j}A_l$
from $F'_j$, obtaining $R_v$. Add to $R_v$ the vector
$L_0\sum_l a_v((l-1/2)\Delta)A_l$ to get $Y_v^*$, where
\[
 a_v(s):=\begin{cases}
 A(v)+C(v)(s-v/2),&s<v,\\
 B(v),&s\ge v .
 \end{cases}
\]
Group the times $v_i:=u+i/16$, $0\le i<16$, $0\le u<1/16$.
Before observing the edge, $R_v$ is a martingale, the prefix
prediction of the sum of degrees at least two. Thus
$\langle R_v,R_w\rangle=\|R_v\|^2$ for $v<w$. All added linear
parts are orthogonal to these residuals. The integrated squared
norm of $P^{1/2}(Y_{v_i}^*)_i$ is consequently
$\sum_{d\ge2}[p]_d w_d+C_0a_1+o(1)$, with
\[
 C_0:=\int_0^{1/16}\int_0^1\sum_{i,j}P_{ij}a_{v_i}(s)a_{v_j}(s) \d s \d u.
\]
This use of $P$ does not change the cost in any higher degree.

Apply Bessel's inequality to this vector on the spaces linear in
each output increment with edge-measurable coefficients. Include
these squared projections in $\mathcal Z$. In the orthogonal edge
space take the tangent at $P^{-1/2}(p_i(h_i S-e_i D))_i$ with
$S:=S_0-M_0$, $D:=M_1-N$. Its negative squared norm integrates to
$-B_0+(B_0-B_1)b-B_1g-B_2(b-u)$ by reversal since
$\langle S,D\rangle=-b-g$. Conditional on the initial state and
the total input the division into increments is independent of
the move. Thus $Y_v^*$ has conditional mean $\sum_iD_i(v)G_i$,
where $G_i$ are the Gaussian components of the predicted $S$.
The centered linear weights sum to zero. The multipliers for
the other terms follow from Lemma~\ref{lem:hermite}. The linear
pairings therefore add $2A_i(h)w_i$ and subtract
$2A_i(e)\langle G_i,D\rangle/(i+1)$, since
$\langle G_i,S\rangle=a_i$. All integration errors are uniform
by monotonicity of powers and summability of the energies.

Use Lemma~\ref{lem:signed_defect} in Lemma~\ref{lem:collect}.
The terms in $b,g,u$ before the subtraction of $B_2(b-u)$
are at least $c_*(b-u)$: move this quantity to the left and
complete the square using $g^2\le bu$ and $V''>c_*$.
The remaining mixed term is the pairing of $D$ with
$\sum_i(6z[K+q_0-k\mu]_i-2A_i(e))G_i/(i+1)$ by the same
conditioning. Complete the square with $(c_*-B_2)\|D\|^2$ and
use orthogonality. Together with Lemma~\ref{lem:loss} this gives
the stated coefficients.
\end{proof}

\begin{lemma}[The first linear predictor]\label{lem:edge_matrix}
For $0\le j<16$ define
\begin{align*}
 m_j&:=z\mu_j/\gamma_j,\qquad
 T_j(d):=k_j((j+1)^{d+1}-j^{d+1})/(16^d(d+1)),\\
 f_j&:=1-0.048T_j(2),\qquad
 c:=\sum_j\gamma_jm_j f_j/\sum_j\gamma_jm_j^2 .
\end{align*}
Normalize $\gamma_j(f_j-cm_j)$ to weights $\omega_j$ of sum one.
Put
\[
 G:=3/(16\sum_j\omega_j^2/\gamma_j),\qquad k_d^*:=\sum_j\omega_j T_j(d),\qquad
 \alpha:=1+\sum_j\omega_j\psi_j-k_1^*,\qquad g:=k_1^*/\alpha>0 .
\]
Write $t_0:=\sqrt{2D_\alpha}$, $K'$ for the first Gaussian input,
$U:=\E[K'\mid\mathcal X]$, $C:=\E[UU^*\mid X_0]$ and
$V:=C(I+g(I-C))^{-1}/(\sqrt3 t_0)$. In this calculation $L=L_0$
and $L_1$ denote the two linear predictor matrices of
Lemma~\ref{lem:loss}. The projection of the first square of
$\mathcal D$ onto the edge is at least
\[
 G\|V-\alpha L\|^2+(1+2g-1/3)G\|V-\alpha L\|^2_{(I-C)C^+}
 -3G\sum_{d\ge2}(k_d^*)^2a_d-o(1).
\]
Here $C^+$ is the Moore--Penrose inverse and
$\|D\|_R^2:=\E[\tr[DRD^*]]$. Norms include expectation.
\end{lemma}
\begin{proof}
Apply Cauchy--Schwarz with density $16\omega_j/\sqrt{\gamma_j}$
on all sixteen blocks. Since $\sum\omega_jm_j=0$, the
neighbor mean cancels. As in Lemma~\ref{lem:mean_payment}, conditioning
on the full input multiplies degree $d$ by $v^d$ at time $v$.
The projection thus gives $G\|W\|^2$ up to $o(1)$, where
\begin{align*}
 Y&:=\sum_{d\ge2} k_d^*G_d,\\
 W&:=U/(\sqrt3 t_0)-(\alpha+k_1^*)S+k_1^*LU+\E[Y\mid\mathcal X].
\end{align*}
For a matrix $T$ fixed at the start use $\E[SU^*\mid X_0]=L$
and orthogonality of $Y$ to every linear function of $K'$. Then
\[
 \langle W,TU\rangle=\langle A,T\rangle+\langle Y,T(U-CK')\rangle,\qquad
 A:=(V-\alpha L)(I+g(I-C)).
\]
Expanding the squares of $W-TU$ and
$\sqrt3 Y+T(U-CK')/\sqrt3$ gives
\[
 \|W\|^2+3\|Y\|^2\ge2\langle A,T\rangle-\|T\|^2_{C+(C-C^2)/3}.
\]
Use $T:=A(C+(C-C^2)/3)^+$. This is legitimate before introducing
the projection errors: $V,L$ kill $\ker C$, $\|L\|_{C^+}^2\le
\E[\|S\|^2]$ by regression on $U$, and $\E[\tr[C]]=O(t_0^2)$
by the information bound. For $z':=1-c$ at an eigenvalue $c>0$
the excess coefficient is
\[
 \frac{(1+gz')^2}{(1-z')(1+z'/3)}-1-
 (1+2g-1/3)\frac{z'}{1-z'}
 =\frac{(g-1/3)^2(z')^2}{(1-z')(1+z'/3)}\ge0 .
\]
Use orthogonality of the degrees in $Y$ to conclude.
\end{proof}

\subsection{Linear projections at the output times}

\begin{lemma}[The input remaining at a given time]\label{lem:prefix_output}
Suppose $a_1$ stays bounded below. Let $t=i\Delta\le63/64$,
$s=t-\Delta$ and let $\Pi_i$ project onto the space of linear
functions of $B_i$ with coefficients fixed given $\mathcal X$.
Identify this space with matrices by the isometry $D\mapsto
D B_i/\sqrt\Delta$. Write $X_i^*$ for the matrix corresponding
to $\Pi_i LK'/\sqrt\Delta$, and put
\[
 Z_i:=\E[A_i\mid\mathcal X,A_{<i}]/\Delta,\quad
 C_i:=\E[Z_iZ_i^*\mid X_0],\qquad R_i:=I-(1-s)C_i .
\]
We have $0\preceq R_i\preceq I$ and
$\langle X_i^*,L\rangle=\E[\tr[LR_i L^*]]+o(1)$
in weighted absolute mean. For nonnegative piecewise linear
$M$ on $[0,63/64]$ we have
\[
 \sum_i\Delta(M(t)\|X_i^*\|^2-(1-t)M'(t)\langle X_i^*,L\rangle)
 \le M(0)a_1+o(1).
\]
Also for $v=(j-1)\Delta>t$ the projection of $L\sum_{l<j}A_l$
in the same units is $(1-u)L+uX_i^*$, $u:=(v-t)/(1-t)$,
up to vanishing weighted mean square.
\end{lemma}
\begin{proof}
Let $\mathcal F_{i-1}$ consist of the edge and both earlier
prefixes. The residual $K_i:=K'-\E[K'\mid\mathcal F_{i-1}]$
has conditional second moment $(1-s)R_i$ given $X_0$.
Indeed the prediction is $\sum_{l<i}A_l+(1-s)Z_i$ by
exchangeability and Lemma~\ref{lem:increments}. The two parts
are orthogonal given $X_0$ since $Z_i$ averages to zero given
the initial state and input prefix. This proves the matrix bounds.
Conditional on $\mathcal F_{i-1},K'$ the mean of $A_i-\Delta Z_i$
is $\Delta K_i/(1-s)$. Replacing this centered increment by $B_i$
in the pairing with $LK'$ gives the stated identity. The errors
after applying $L$ are martingale differences of total squared
norm $O(\Delta\log E)$ by Lemma~\ref{lem:increments}. Taking
deterministic signs before summing bounds the absolute errors.

The sequence $\|LK_i\|^2-\sum_{j\ge i}\Delta\|X_j^*\|^2$,
with the sum stopping at the cutoff, is nonnegative and
nonincreasing. Indeed each decrease in conditional variance
dominates the corresponding orthogonal projection. At the
start $\|LK_1\|^2\le a_1$. Summation by parts with the nonnegative
weights $M(i\Delta)$ gives the inequality using the previous
identity and the left derivative. Take the grid through all knots.
Finally earlier inputs have zero projection by freshness,
$LA_i$ projects to $L$ in the stated units up to the same
mean square error, and all later increments have identical
projections by exchangeability. This proves the last assertion.
\end{proof}

\begin{lemma}[Comparison of two prefixes]\label{lem:prefix_pair}
Use Lemma~\ref{lem:prefix_output}, writing $C(s):=C_i$ at the
time $s$ before the increment. For any unit vector fixed given
the starting state write $x,y$ for its diagonal entries in
$C(s),C(r)$ with $s<r$. Then $x\le y/(1+(r-s)y)$.
If this vector is an eigenvector of $C$ of eigenvalue $c$,
put $v:=c/(1+g(1-c))$ and $\kappa:=1.2045$.
For $s\le1/8$ and $r\ge7/16$ we have
\[
 y-x\ge v((1-\kappa(1-r))y+(\kappa-8/7)(1-s)x).
\]
For a matrix $D$ fixed at the start of bounded operator norm,
possibly varying with time, we also have
$\langle X_i^*,D\rangle=\E[\tr[LR_iD^*]]+o(1)$
in weighted absolute mean.
\end{lemma}
\begin{proof}
Condition on the start. Project onto the given direction and
let $Y$ be the intervening input sum and $Z_s,Z_r$ the two
predictions in Lemma~\ref{lem:prefix_output}. For $\ell:=r-s$ we have
$\E[Y^2]=\ell$, $\E[YZ_s]=\ell x$ by exchangeability, and
$\E[YZ_r]=0$ by conditioning on the input prefix without the
next state. The predictions form a martingale, so Cauchy--Schwarz
on $Z_r-Z_s,Y-\ell Z_s$ gives $(y-x)(1-\ell x)\ge \ell x^2$.
Taking the earlier time zero gives $y\ge c/(1-rc)$.

Write $A:=1-\kappa(1-r)$ and $B:=(\kappa-8/7)(1-s)$.
Substitute the upper bound on $x$. For $y>0$ it suffices to
have $\ell y\ge v(A+B+A\ell y)$. Since $vA\le1$, use the lower bound
on $y$. For $c>0$ it remains to check
$\ell(1+g-gc)-A(1-sc)-B(1-rc)\ge0$. At zero this equals
$\ell(1+g-\kappa)+8(1-s)/7-1$ and at one it equals
$(1-r)(8(1-s)/7-1)$. Both are nonnegative and the expression
is affine. The zero cases follow by monotonicity.
For the last identity pair $LK'$ with $DB_i$ instead of $LB_i$
in the proof of Lemma~\ref{lem:prefix_output}. The same error
bound holds by the operator norm bound, also with arbitrary
deterministic signs at the individual times.
\end{proof}

\begin{lemma}[The reversed projection]\label{lem:reverse_projection}
Write $F$ for the matrix of $\Pi_i(T_{i+1}-T_i)/\sqrt{3\Delta}$,
and $\mathcal J$ for reversal of the edge. For bounded deterministic
weights $\eta_i$ supported up to $63/64$ with nonpositive partial
sums and total zero we have
$\sum_i\Delta\eta_i\langle F,\mathcal J V\rangle\le o(1)$.
\end{lemma}
\begin{proof}
Put $D:=\mathcal J V$, $C_i(e):=\E[Z_iZ_i^*\mid e]$ and
$M_e:=\E[K'K'^*\mid e]$ for the edge $e:=\mathcal X$.
Replace $B_i$ by $A_i-\Delta Z_i$ in the pairing. The error
is $O(\sqrt{\Delta\log E})$ by Lemma~\ref{lem:increments} and
Cauchy--Schwarz since the sum of squared drift differences is
bounded up to the cutoff. The predictable part pairs to zero.
Given the edge and $K'$, the inputs are Gaussian increments
conditioned on their sum, so
\[
 \E[Z_{i+1}A_i^*\mid e]=\E[A_{i+1}A_i^*\mid e]/\Delta
 =\Delta(M_e-I),\qquad \E[Z_i A_i^*\mid e]=\Delta C_i(e).
\]
Thus the sum equals
$\sum_i\Delta\eta_i\E[\tr[(M_e-I-C_i(e))D]]/(\sqrt3 t_0)+o(1)$.
The first two terms cancel and $C_i(e)$ is nondecreasing by the
martingale property. Use $D\succeq0$ and summation by parts.
\end{proof}

\begin{lemma}[The two row projections]\label{lem:matrix_test}
At $t=i\Delta$ write $F$ for the matrix corresponding to
$\Pi_i(T_{i+1}-T_i)/\sqrt{3\Delta}$ in Lemma~\ref{lem:prefix_output}.
On an ordered edge put $F_\pm:=(F\pm\mathcal J F)/2$, where
$\mathcal J$ reverses the edge, and similarly for $V,L$.
Use block parameters $\tau',e',h',q',r',u',\delta',b',d',r''$
of Lemma~\ref{lem:parameters}, distinct from the parameters of
Lemma~\ref{lem:square}. On a cell $[a,b]$ of length $1/64$
in block $j$ use $X:=X_i^*$ and put
\begin{align*}
 U&:=3(1+\lambda)\min\{a(1-a),b(1-b)\},\\
 b_+&:=b',\qquad b_-:=d'b',\qquad w:=U(5b_+^2-3b_-^2)/2,\\
 g_+&:=1-5(1+\chi)/6,\quad g_-:=1-(1+\chi)/2,\quad
 \widehat h:=h'-5Ub_+^2/2,\quad \widehat\tau_\sigma:=\tau'+\sigma\eta'-4Ug_\sigma b_\sigma,\\
 B&:=2\alpha e'L+\delta'L_1-\sum_{\sigma=\pm}\widehat\tau_\sigma F_\sigma-2wr''L_- -\omega'X .
\end{align*}
Add $0.999\tau'(1/(1-a)-16/(16-j))$ to $q'$ in blocks
$7$ through $14$, and $0.999\tau'(1/(1-b)-8/7)$ in block one.
Put $j_*:=J'_j(15-j)/16$. With $\|D\|_R^2:=\E[\tr[DR_iD^*]]$,
the two positive terms of Lemma~\ref{lem:edge_matrix} and the
full drift square of Lemma~\ref{lem:drift} together dominate
the time average of
\begin{align*}
 &e'\alpha^2a_1+\widehat h\|V\|^2-\langle B,V\rangle
 -w(r'')^2\|L_-\|^2\\
 &\qquad+q'(\|V\|^2-\|V\|_R^2)+j_*\|V-\alpha L\|_{R_i(I-R_i)^+}^2-\omega'\langle L,V\rangle_R
\end{align*}
up to $o(1)$. Use zero on inactive blocks $h'=0$.
\end{lemma}
\begin{proof}
First, for the common start matrix $V$,
\[
 \langle F,V\rangle=-\E[\tr[C_i V]]/(\sqrt3 t_0)+o(1)
\]
in weighted absolute mean on active blocks. Replace $B_i$ by
$A_i-\Delta Z_i$ as in Lemma~\ref{lem:loss}. The predictable
part pairs to zero, and $\E[Z_{i+1}\mid X_0,A_{\le i}]=0$.
The term at $Z_i$ gives the trace by conditioning on the edge
and prefix. The matrix $C_i$ is nondecreasing by the martingale
property. Put $\kappa:=1.2045$.
Pair the negative mass on block one with equal mass on block
seven, uniformly on both. Multiply the second inequality of
Lemma~\ref{lem:prefix_pair} by $v/(3t_0^2)$ and sum in the
eigenbasis of $C$. The trace difference pays the terms
$\|V\|^2-\|V\|_R^2$ at the two times with coefficients
$\kappa-8/7$ and $1/(1-r)-\kappa$ respectively.
The remaining positive mass of $\tau'$ lies in blocks $7$ through
$14$, where $1/(1-s)\ge\kappa$.
We have
\[
 \E[\tr[C_iV]]/(\sqrt3 t_0)\ge
 \kappa\|V\|^2+(1/(1-s)-\kappa)(\|V\|^2-\|V\|_R^2).
\]
Indeed $C_i\succeq C(I-sC)^{-1}$ by the regression in
Lemma~\ref{lem:indicator_time}. For an eigenvalue $c>0$ of $C$
write $v:=c/(1+g(1-c))$ and $z'$ for the corresponding diagonal
entry of $C_i$. Then
$z'(1/v-1+\kappa(1-s))\ge((1+g)(1-c)+\kappa(1-s)c)/(1-sc)
\ge\kappa$ since $g>0.2045$. Multiply by $v^2$ and sum.
By Lemma~\ref{lem:parameters}, $\overline{h'-e'}\le\kappa\bar\tau'$,
$\bar e'<G$, and the resulting coefficients cover $q'$ on each cell.
Writing $D:=V-\alpha L$ we have
\[
 (1-s)\|D\|_{R_i(I-R_i)^+}^2\le\|D\|_{(I-C)C^+}^2,\qquad
 \overline{j_* /(1-s)}\le(1.409-1/3)\bar e'<(1+2g-1/3)G .
\]
Indeed invert the preceding regression bound after adding
$\epsilon I$ on both sides, conjugate by $D$ and pass to the
limit, using $\ker C_i\subseteq\ker C\subseteq\ker D$.
Add the nonpositive weighted pairing of
Lemma~\ref{lem:reverse_projection} with weights $\eta'$ and the
zero pairing $\omega'(\langle X,V\rangle-\langle L,V\rangle_R)$
of Lemma~\ref{lem:prefix_pair}, up to vanishing errors.
Expanding the two edge terms now gives the claim with $b'=0$.
The term with $\delta'$ vanishes on integration since
$\bar\delta'=0$ and $L_1,V$ are independent of the time index.

For the remaining term let $M:=b_+V_++b_-V_-$. Both $M$ and
$\mathcal J M$ are positive semidefinite since $|d'|\le1$.
Use the full observation $Z:=tH_*+N$ in Lemma~\ref{lem:drift},
where $N$ has covariance $\xi I$, $\xi:=t(1-t)$. Denote the
scalar projections at the two ends by subscripts $r,y$.
Write $C_r=I_r J_r$ and similarly at $y$. We have
\begin{align*}
 \langle J,I_r M N_r\rangle&\le\langle J_r,M N_r\rangle,\\
 \langle C_y,I_r M N_r\rangle&=\langle J_y,M N_y\rangle/4+o(1),\\
 \langle J_r,M N_r\rangle&=\sqrt3 \xi\langle F,M\rangle+o(1).
\end{align*}
For the first line the difference is $-t/(t_0(1-t))$ times
the squared norm of
$M^{1/2}(\E[H_r\mid\mathcal X,Z]-\E[H_r\mid\mathcal X,Z_r])$:
the term with $Z_r$ vanishes by conditioning. The second line
uses $-1/2$ for both the value and the Gaussian noise. The last
line is the bridge identity of Lemma~\ref{lem:loss}, with errors
in weighted absolute mean. These tests have bounded operator
norm and bounded expected squared matrix norm; they vanish on
loops since the input is standard in separate loop classes.

Take the tangent in the full drift square at
$-\sqrt3(I_r M N_r+I_y(\mathcal J M)N_y)$, with weight
$U/(3(1+\lambda)\xi)\le1$ where $b'>0$.
The squared norm divided by $3\xi$ is
$2\|M\|^2+\langle M,\mathcal J M\rangle/2$.
The three identities therefore give the extra term
\[
 U(-4\sum_\sigma g_\sigma b_\sigma\langle F_\sigma,V_\sigma\rangle
 -5b_+^2\|V_+\|^2/2-3b_-^2\|V_-\|^2/2).
\]
Write the last two terms with their multiplier as
$-5Ub_+^2\|V\|^2/2+w\|V_-\|^2$. Use the tangent at $r''L_-$
in the last square. This gives the stated coefficients.
\end{proof}

\begin{lemma}[The matrix minimum]\label{lem:minimum}
Use the two orthogonal directions $L+\sigma L_1$ for
$\sigma=\pm1$. In units of the coordinate of $L$ write $x$ for
the coordinate of $X_i^*$ and $d-\sigma z b_1^*$ for that
of $F$, with $b_1^*$ from Lemma~\ref{lem:loss}. Abbreviate
$\widehat h,q',r',u',j_*,\omega'$ by $h,q,r,u,j,\omega$.
For $q>0$ put
\begin{align*}
 k&:=q/(4h(h+q)),\quad D:=1/j+(1-u)/(qu)+1/(hu),\\
 p&:=-(\alpha-r/(2hu)+\omega/(2j))/D,\quad
 m:=Dp^2-\alpha\omega-\omega^2/(4j),\quad M:=(p+\omega/2)^2/j,\\
 \delta&:=2p(h+q)/q,\quad P:=k(r-\delta)^2(1-u+q/h)/(u(1+q/h)),\quad
 E':=(M-P)_+ .
\end{align*}
For $j=0$ take $p=m=M=0$, and for $q=0$ omit the terms
involving $k,m,M,P,E'$. For $0\le p_0\le(P-M)_+$, the lower
contribution of Lemma~\ref{lem:matrix_test} on these directions
per unit $a_1$, after averaging, is the weighted average of
\begin{align*}
 B_\sigma&:=2\alpha e'+\sigma\delta'-\widehat\tau_\sigma(d-\sigma z b_1^*)
             -2wr''{\bf1}_{\sigma=-1}-\omega x,\\
 N_\sigma&:=e'\alpha^2-w(r'')^2{\bf1}_{\sigma=-1}
 -\frac{B_\sigma^2}{4(h+q)}-\frac{k(B_\sigma-r)^2}{1-u}\\
 &\quad+(m+M+E'/4-kr^2/u)x-25E'/64+p_0(x-x^2).
\end{align*}
Use zero on inactive blocks except for the term $-0.0007477x$
on block $15$. The weights are $\|L+\sigma L_1\|^2/(4a_1)$,
with zero directions omitted. Retain on the orthogonal complement the
homogeneous quadratic terms.
\end{lemma}
\begin{proof}
In a column of eigenvalue $y$ of $R_i$ take the tangent in
$V-\alpha L$ at $(p+\omega/2)(1-y)L/j$ for $j>0$.
Its cost is $My(1-y)\|L\|^2$ in that column.
When $y=1$ both $V,L$ vanish there. The transfer term leaves
linear coefficient $2pyL$ in $V$. Completing the square in
$V$ costs
\[
 \frac{\|B-2pyL\|^2}{4(h+q-qy)}
 =\frac{\|B\|^2}{4(h+q)}-\frac{p^2y}{q}\|L\|^2+
  \frac{ky\|B-\delta L\|^2}{1+(q/h)(1-y)} .
\]
For $q=0$ just use the first term. Otherwise subtract
$k\|B-rL\|^2/(1-u)$ from the last term and maximize in $B$.
The remainder in units of $\|L\|^2$ is at most
\[
 \frac{k(r-\delta)^2y}{u+(1-u+q/h)(1-y)}
 \le k(r-\delta)^2y/u-Py(1-y),
\]
where the last step uses the chord of the reciprocal. Substituting
$p$ leaves $(m-kr^2/u)y+My^2+Py(1-y)$ besides the two negative
ordinary squares. If $P\ge M$ the last two terms give
$My+(P-M)y(1-y)$. Otherwise use $y^2\ge5y/4-25/64$ in
$Py+(M-P)y^2$.

Before separating signs apply Lemma~\ref{lem:prefix_pair} with
$D=L,LR_i$ and use $\|X_i^*-LR_i\|^2\ge0$. Thus $y,y^2$
summed with squared column weights give $\langle X_i^*,L\rangle$
and at most $\|X_i^*\|^2$, respectively, in weighted mean up
to $o(1)$. Here $R_i$ depends only on the start.
Nonnegativity of the first sum permits the stated subtraction
on the last block. Split the resulting ordinary squares under
edge reversal. On the complement $L,L_1$ vanish, leaving the
homogeneous terms in the corresponding sign space.
\end{proof}

\begin{lemma}[The arrival integral]\label{lem:arrival}
Let $M$ be the piecewise linear function of Lemma~\ref{lem:parameters}.
For $t\le63/64$ use $b:=b_1^*(t)$, $P_1$ of Lemma~\ref{lem:loss} and
\[
 g(t,v):=3z(B_1(r(t),v)/\gamma-k C_1(r(t),t)/(I+W+P_1))/(\epsilon D).
\]
Here $D,\gamma,k,\epsilon$ use time $v$ and the denominator
$I+W+P_1$ uses $t$. Group the sixteen times as in
Lemma~\ref{lem:mean_payment}. In the following formula use the
parameters $A,B,C$ there at $v$, $u:=(v-t)/(1-t)$, $l:=1-A+B$,
and
\[
 f_v:=l(1-u)+\sigma g(t,v)-C(t-u)/2+((l-Ct/2)u-B)x.
\]
For $v\le t$ set $y_v:=B(v)x$. Let $Q_t(x,d)$ be the integral
in the common offset from zero to $1/16$ of the minimum over
the other $y_v$ of
\[
 y^{\mathsf T}P y+\sum_{v>t}
 (3\gamma(d+k(f_v+y_v))^2+\epsilon(f_v+y_v)^2).
\]
Use the cap $p_0$ in
Lemma~\ref{lem:integral}. For either sign put
\begin{align*}
 \Phi_\sigma(t,x,d)&:=Q_t(x,d)+3(W+P_1)d^2+
 6P_1{\bf1}_{\sigma=-1}(d+zb)^2\\
 &\quad+M(t)x^2-(1-t)M'(t)x+N_\sigma(x,d).
\end{align*}
Then $\mathcal Z-C_0a_1$ plus $3G\sum_{d\ge2}(k_d^*)^2 a_d$
is at least
\[
 a_1\min_{\sigma=\pm1}\{\int_0^{63/64}\min_{x,d}
 \Phi_\sigma(t,x,d) \d t-C_0-M(0)\}-o(1).
\]
\end{lemma}

\begin{proof}
If $a_1\to0$ this is immediate by nonnegativity. Otherwise pass
to a subsequence with $a_1$ bounded below. Use the edge projection
of $\mathcal D$ in Lemmas~\ref{lem:edge_matrix} and~\ref{lem:matrix_test}.
For the projections onto the linear output spaces divide by
$\sqrt\Delta$ as in Lemma~\ref{lem:prefix_output}. The directions
and normalization of Lemma~\ref{lem:minimum} give coordinates
$1,\sigma$ to $L,L_1$. Denote the coordinate of the projection
of $Y_v^*$ by $y_v$. If $v<t$ it equals $B(v)x$ by freshness.
When $v>t$, the projection of the input linear part is
$1-u+ux$ by Lemma~\ref{lem:prefix_output}. The projection of
the centered linear weights in $Y_v^*$ without their factor $C$
is
\[
 t-v/2+\int_t^v(s-v/2)(x-1)/(1-t) \d s=(t-u+tux)/2.
\]
Subtracting the added linear input therefore gives the projection
of $F'_j$ as $f_v+y_v-\sigma g(t,v)$.

In $\mathcal D$ the linear output coefficients of $Y$ and $B$
in the notation of Lemma~\ref{lem:collect} are $f_1$ and
$B_1(r(t),v)$ from Lemma~\ref{lem:loss}, times $L_1$.
By substitution $3z(B_1-k f_1)/\epsilon=g(t,v)$ and
$z f_1/\gamma=kg(t,v)+zb$. By martingale orthogonality the
projection of $T'_j/\sqrt3$ is the projection of the drift
difference, with coordinate $d-\sigma zb$. This gives exactly
the two squares in $Q_t$. The $P$ form is the additional projection
in $\mathcal Z$. One may omit groups containing a tie by
nonnegativity, losing a vanishing portion of the integrated
minimum. All projection errors have vanishing weighted mean
square by Lemma~\ref{lem:prefix_output}. Lemma~\ref{lem:minimum}
now gives $N_\sigma$ together with the term $3Wd^2$ from the
remaining part of $\mathcal E$. Summation by parts as in
Lemma~\ref{lem:prefix_output} supplies the terms with $M,M'$
at cost $M(0)$.

For the bridge terms use affine tangents. The identity in
Lemma~\ref{lem:loss} with bounded combinations of $L,L_1$ shows
that $\mathcal B$ dominates the tangent of $3P_1d^2$ at any
bounded deterministic coordinate. Indeed take the tangent at
$\sqrt3 L^* V_i$ in the bridge square, with $L^*$ the corresponding
linear combination. The bridge covariance gives the squared
term and the identity gives the linear term. For the second
square $2C_i^*\|A^-\|^2$ of Lemma~\ref{lem:drift}, use only
the antisymmetric direction $L-L_1$. The same identity before
adding $zbL_1$ gives the tangent of $6P_1(d+zb)^2$ there.
Both uses concern distinct nonnegative squares.

Take these tangents at the minimizers of $\Phi_\sigma$.
With the bridge quadratics replaced by their tangents the
remaining function is convex by the simultaneous test in
Lemma~\ref{lem:integral}. On the orthogonal complement split
again by reversal. The same homogeneous two-variable forms
without the bridge terms occur there: the offset minimum acts
by scalar coefficients and $L,L_1$ vanish on that complement.
That contribution is therefore nonnegative, and the stationary
point and the minimum are unchanged. The positive pivots in
Lemma~\ref{lem:integral} bound the minimizers on every closed
piece. The corresponding matrices use $(L\pm L_1)/2$, so no
inverse of a nearly singular Gram matrix occurs. The offset
sums converge uniformly on each piece since there are only
sixteen moving cuts and the positive matrices on the free
coordinates have bounded inverses. Equivalently minimize first
in the discrete sums and use convergence of their coefficients.
All remaining integrands are bounded and piecewise continuous.
Take the weighted average of the two directions, whose weights
sum to one, and bound it by the smaller integral.
\end{proof}

\subsection{The numerical inequalities}

\begin{lemma}[The block parameters]\label{lem:parameters}
The following parameters satisfy the hypotheses of the preceding
estimates, with $H_*-B_0>9.21835$.
\end{lemma}
\begin{proof}
Set $\lambda:=0.29671956$, $z:=0.86702603$, $\theta:=0.54832509$,
$\nu:=0.07876119$, $x:=3.21313229$, $\xi:=0.14\cdot6.46750375$
and $Z:=2.61250457$. Number the sixteen equal blocks from zero.

Let $\mathsf L$ interpolate linearly in the block index, in units of
$10^{-3}$ and without rounding. Use indices $0,15$ for a pair and
$0,7,15$ for a triple. Put
$\alpha:=0.2$, $\sigma:=0.09$, $\varphi:=-1.2$ and
$\epsilon_j:=0.0004+0.0796(1-j/6)_+$. We take
{\small\setlength{\jot}{1pt}
\begin{align*}
 r&:=\mathsf L(670,729,763)& \gamma_0&:=\mathsf L(386,332,700)& k&:=\mathsf L(259,1028,1136)\\
 A'&:=\mathsf L(2468,1296,887)& \delta&:=\mathsf L(333,188)& \omega&:=\mathsf L(284,383)\\
 y&:=\mathsf L(496,1137,1438)& \widetilde K&:=\mathsf L(749,830,1017)& \zeta&:=\mathsf L(-546,-136,751)\\
 \chi&:=\mathsf L(107,10,1)& \psi&:=\mathsf L(28,106)& \pi&:=\mathsf L(5,31,157)\\
 \ell&:=\mathsf L(8,-75)& f_1&:=\mathsf L(1,44)& \kappa&:=\mathsf L(3243,20303)\\
 \tau_0&:=\mathsf L(915,551,-158)& p&:=\mathsf L(3535,1081,915)& e&:=\mathsf L(394,200,-831)\\
 h&:=\mathsf L(0,7,-10)& A&:=\mathsf L(-8,-307)& B&:=\mathsf L(-10,43,566)\\
 C&:=\mathsf L(138,-275)& \tau&:=1.0025\tau_0 .
\end{align*}}
With $\rho:=\bar r$ put
\[
 K_j:=\widetilde K_j+0.007{\bf1}_{j\ge1},\qquad
 \vartheta:=1+(r-\rho)/(2z).
\]
Then $\overline\vartheta=1$ and $0<\vartheta<1.025$.
For $M$ interpolate linearly through the values $0,0.030,0.029,0.001$
at $0,1/2,11/16,1$, respectively.

For the parameters of Lemma~\ref{lem:matrix_test} use $\mathsf R$ in the
same units. Its first entry gives the value on block $1$. Linearly interpolate
the remaining entries on blocks $7$ through $14$, using indices
$7,14$ for two entries and $7,9,14$ for three. Put
{\small\setlength{\jot}{1pt}
\begin{align*}
 \tau'&:=\mathsf R(-40,453,357,77)& e'&:=\mathsf R(2078,248,289,312)\\
 \delta'&:=\mathsf R(1015,-579,-415,-25)& \eta'&:=\mathsf R(-1326,657,578,64)\\
 h'&:=\mathsf R(1629,989,461)& r'&:=\mathsf R(1358,898,461)\\
 u'&:=\mathsf R(568,308,336)& d'&:=\mathsf R(-986,-987,-341)\\
 J'&:=\mathsf R(0,2165,12)& \omega'&:=\mathsf R(0,-254,-161).
\end{align*}}
On these nine blocks set $b':=0.23$ and $r'':=0.37$ except that
$r''_1:=0.52$. Before the cell correction in Lemma~\ref{lem:matrix_test}
set $q'_j:=\tau'_j(c_j-1.2045)$, where $c_1:=8/7$ and
$c_j:=16/(16-j)$ for $7\le j\le14$. Elsewhere set $u':=1/2$
and all these parameters to zero, except that on block zero choose
$e',h',\delta',\eta'$ so that
$\sum e'=8.11$, $\sum h'=8.108+1.2045\sum\tau'$ and
$\sum\delta'=\sum\eta'=0$, summing over blocks.
Use the same $\eta'$ on all four cells of each block.
Use the following reconstruction:
\[
 D':=A'/3-8\delta/9,\qquad C':=(32\alpha-16\delta+12A')/27,
 \qquad (a,c,d):=(A',C',D')/(A'C'-(D')^2).
\]
Substitution recovers $\alpha,\delta$ in Lemma~\ref{lem:reverse}.
With $\rho:=\bar r$ and $\beta:=\overline{r^2}$ put
\begin{align*}
 s&:=10^{-7}\lceil10^7(1.73205081 Z\lambda D_* /(2x)
              -\lambda/3+\Lambda)\rceil+0.000005,\\
 \gamma&:=\gamma_0-\overline{\gamma_0}+4/3-\beta-\bar s,\qquad
 \mu:=(1-\theta)\gamma/\bar\gamma+\zeta-\bar\zeta .
\end{align*}
All comparisons here and in Lemma~\ref{lem:degrees} can be
made by rational arithmetic. For $\sqrt3$ use the two successive
multiples of $10^{-26}$ starting at
$173205080756887729352744634/10^{26}$, verified by squaring.
Keep rational subexpressions exact. In interval expressions use
extreme endpoint products and round outward to multiples of
$10^{-26}$ after each operation, with reciprocals in reverse
order for positive denominators. For an affine block of $S$ with
endpoints $l,r'$ use block means $(l+r')/2$ and
$(l^2+lr'+(r')^2)/3$ for $S,S^2$. Substitution gives
\begin{align*}
 \rho&=11581/16000,\qquad 0.524<\beta<0.525,\qquad
 A'C'-(D')^2>0.40,\\
 0&<3d<a<12d,\quad d<3c,\quad A_0>1.53,\quad\ell_1>0.003,\\
 \gamma&>0.177,\quad\epsilon\ge0.00040,\quad 0.479<s+\gamma<1.3333,\\
 &s+\lambda/3-JD_*-\Lambda>0.00000499,\quad W_*>0.088,\\
 &J\overline{2\kappa p'(1-p')+2B_\kappa-3G_\tau}>0.005,\quad
 U>4,\quad 1.40<V'<1.41 .
\end{align*}
Set $D:=\operatorname{diag}(p_j+(31-2j)/6)_{j=0}^{15}$ and
$P:=D-{\bf1}{\bf1}^{\mathsf T}/6$. Then
$P_{ii}+2\sum_{j>i}P_{ij}=p_i$ and
$s_0:={\bf1}^{\mathsf T}D^{-1}{\bf1}<5.35$.
Thus $P$ is positive definite by Cauchy--Schwarz. Direct multiplication gives
\[
 P^{-1}=D^{-1}+D^{-1}{\bf1}{\bf1}^{\mathsf T}D^{-1}/(6-s_0).
\]
Substitution gives $B_2<0.213$, $V''>0.247$, $c_*-B_2>0.027$
and $9.21835<H_*-B_0<9.21836$.

In Lemma~\ref{lem:edge_matrix} we obtain $G>0.508>\bar e'=8.11/16$,
$0.866<\alpha<0.867$ and $g>0.205$. Since $\eta'$ is nonpositive on blocks $0,1$
and nonnegative thereafter, its partial sums are nonpositive. We have $\tau'_1=-0.040$, $\tau'_7=0.453$ and
$\tau'_j\ge0$ for $j\ne1$. Summing over blocks gives
\[
 \sum(h'-e')=2.55154<1.2045(2.12)=1.2045\sum\tau',\qquad
 \sum J'=8.708<(1.409-1/3)\sum e'.
\]
On each active cell $[a,b]$, $\widehat h>0$, $0<u'<1$ and $|d'|\le1$.
The correction replaces $q'$ by a convex combination of its block value
and the cell bound $\tau'(1/(1-b)-1.2045)$ on block one or
$\tau'(1/(1-a)-1.2045)$ on blocks $7$ through $14$. The bound is
at least the block value in either case, by the sign of $\tau'$.
Elsewhere $q'=0$. Whenever $\omega'\ne0$ both $J'$ and $q'$ are positive.
\end{proof}

\begin{lemma}[All degrees]\label{lem:degrees}
The coefficients in Lemma~\ref{lem:mean_payment} satisfy
$D_1^*>-0.92636$ and $D_i^*>3(i+1)G(k_i^*)^2$ for $i\ge2$.
\end{lemma}
\begin{proof}
On each block $[a,b]$ take one-sided endpoint values.
For $T_*$ the contribution to $[T_*]_i$ is
\[
 T_*(b)(b^{i+1}-a^{i+1})+
 \frac{T_*(b)-T_*(a)}{b-a}
 \{(i+1)(b^{i+2}-a^{i+2})/(i+2)-b(b^{i+1}-a^{i+1})\}.
\]
This follows by integrating the affine function, since $S$
is affine and $R_0$ constant there. For a step function the weight of
the block is $b^{i+1}-a^{i+1}$. In Lemma~\ref{lem:loss} use
$(i+1)\int_a^b A_h^i=(A_h(b)^{i+1}-A_h(a)^{i+1})/r^h$
for $i\ge13$ and $h=1,2$.

For $J_1,J_2$ use the linear interpolant of
$3B_K+\lambda B_y$ on $128$ equal intervals and integrate it
against $i(i+1)t^{i-1}$. This is a lower bound by concavity.
Omit $J_i$ thereafter. For $\mathcal L_i$ divide each block
into $1360,584$ equal intervals for $i=1,2$ respectively,
$48$ for $7\le i\le10$ and $16$ for $3\le i\le6$ and $i=11,12$.
On each $[a',b']$ extend
the earlier times to the cube $(0,b')^{i-1}$. This increases
the bound by nonnegativity. At fixed earlier times the two
tail integrals in $F_i$ and $C_i$ are affine before the square,
and $I+W+P_i$ is positive concave for $t<1$. Thus $F_i$ is
convex by the quadratic-over-linear inequality. Use the upper
trapezoid with value zero at one. Evaluate a tail integral of
a step function by summing its block values times the lengths
after $t$. In the quadratic in $d$, replace $d^j$ by
$r(t)^j(\int_0^{b'}r(u)^j\d u)^{i-1}$ for $j=0,1,2$, using
the current block value of $r$. Even adding $10^{-8}$ to each
nonterminal trapezoid ordinate after this substitution gives
\[
 D_1^*>-0.92636,\qquad D_i^*-3(i+1)G(k_i^*)^2>0.053
 \quad(2\le i\le12).
\]
The smallest lower bound in the second comparison occurs at $i=2$.

Check the same difference for $13\le i<160$ by the integrated
bound in Lemma~\ref{lem:loss}, obtaining strict positivity.

For $i\ge160$, $T_*$ decreases on each block with right values
above $-4.4$ and last value above $3.25$. Hence
$[T_*]_i>3.25-7.65(15/16)^{161}$. Since $r$ increases,
$A_2(v)\le\beta v$ and $A_1(v)\le\sqrt\beta v$.
Use $0<R<0.150$, $|K-\vartheta k|<0.50$, $|q_1-2\rho kR|<0.340$,
$|K+q_0-k\mu-pe/(3z)|<0.748$ and $p<4$, with $p\le1.45$
on the last three blocks. Thus
\begin{align*}
 \mathcal L_i&\le3z^2(1.025\cdot0.535^{16}+0.150/2^{32})^2/0.177\\
 &\quad+9z^2(0.50\cdot0.535^{16}+0.340/2^{33})^2/0.00040,\\
 D_i^*&\ge[T_*]_i-\mathcal L_i-(6z\cdot0.748)^2/(644\cdot0.027)\\
 &\quad-2\max|ph|-1.45-4(13/16)^{161}>0.055 .
\end{align*}
Finally $3(i+1)G(k_i^*)^2\le3G(16\max_j|\omega_jk_j|)^2/161
<0.025$ by summing the differences of powers.
\end{proof}

\begin{lemma}[Verification of the arrival integral]\label{lem:integral}
For either sign the integral in Lemma~\ref{lem:arrival}, after
subtracting $C_0+M(0)$, exceeds $0.46731$.
\end{lemma}
\begin{proof}
We describe the rational lower sums. Integrate the product in
$C_0$ first in $s$ by splitting at the two time arguments, then
in the offset by Simpson's rule, exact for the resulting cubic.
For the arrival integral split $[0,63/64]$ at the multiples of
$1/256$ and at $\beta$. Use one-sided formulas on each piece,
keeping the parameters of the containing cell of length $1/64$.
Start with $p_0=0$.
Take $h:=1-t$, $D:=I(t)+W(t)+P_1(t)$ and $H:=hD$.
Form the symmetric matrix of
\[
 H^2\Phi_\sigma(t,hx/H,d/H)
\]
on $(1,x,d)$. For the offset integral split at $t-j/16$ on
arrival block $j$. On each side the free indices are a suffix.
For each free $y_v$ use variable $Hy_v$ and eliminate the
free coordinates in reverse order by completing squares.
Their matrix is the corresponding principal submatrix of
$P+\operatorname{diag}(3\gamma k^2+\epsilon)$, positive definite.
The integrand is quadratic in the offset, so use the endpoints
and midpoint with weights $1,4,1$ times the length divided by six.
The same rule computes all cross terms with the earlier fixed
coordinates. The six matrix entries and $H^2$ are polynomials
of degree at most nine on the piece. Indeed $W,I,C_1$ are affine,
$P_1$ is quadratic, and the scaled offset coefficients can have
degree four from $D C t(1-t)$. Squaring and multiplying by the
offset lengths gives degree at most nine. The remaining terms
have smaller degree by multiplication.

Rescale to $[0,1]$ and use the ten values at $k/9$, interpolating
by forward differences at zero times $\binom{9x}{k}$. Convert to
degree-nine Bernstein coefficients as in Lemma~\ref{lem:agreement}.
For each index use $d,e,f$ for the entries of the lower two by
two matrix, $f_c$ for $f$ minus the coefficient of
$3(2-\sigma)P_1$, and $h_2$ for the coefficient of $h^2$.
We obtain $f_c,h_2>0$ and $(d-e^2/f_c)/h_2>0.0019$.
Take $p_0$ to be the smaller of the cap in Lemma~\ref{lem:minimum}
and $0.85$ times the least lower endpoint of these quotients over
both signs and all indices on the piece. Use cap zero when $q=0$.
Add $p_0 h^2D/2$ to the constant-$x$ entry and subtract
$p_0 h^2$ from the $x^2$ entry, coefficientwise. The homogeneous
matrix without the two bridge terms is positive definite for
each coefficient, hence on the entire piece. This also holds
for the discrete offset sums by uniform convergence.
Bisect the corrected coefficients seven times. For each
bisection take adjacent means repeatedly, reading the left and
right edges of the triangle in increasing parameter order.
On each resulting interval denote the ten denominator coefficients
by $H_j$ and the matrix coefficients by
\[
 \begin{pmatrix}a&b&c\\b&d&e\\c&e&f\end{pmatrix}_j .
\]
Substitution gives $H_j,f,d-e^2/f>0$ throughout. The numerator
is bounded below in the Bernstein basis by the coefficients
$L_j:=a-c^2/f-(b-ce/f)^2/(d-e^2/f)$, by minimizing each
quadratic separately. This also verifies positive pivots for
the true minimum. For $s:=L_0/H_0$ use the lower endpoint of
\[
 s+\frac1{10}\sum_{j=0}^9\frac{L_j-s H_j}
 {[\min_j H_j,\max_j H_j]}
\]
as the lower bound on the interval average. Indeed the basis
is nonnegative with each integral $1/10$, and the interval
encloses the denominator pointwise. Sum with the interval
lengths and subtract $C_0+M(0)$. The arithmetic of
Lemma~\ref{lem:parameters} gives a lower bound of $0.46731$ for both signs.
\end{proof}

\subsection{A two-step estimate from the first edge}

\begin{lemma}[The two-step estimate]\label{lem:height_separate}
In the notation of Theorem~\ref{thm:lower} and Lemma~\ref{lem:first_move}, we have
\[
 H_2\ge5.83878603a+0.56158974ad+\sigma+\mathcal G_m-o(1),
\]
where one may take $\mathcal G_m=0$ for all scores, and when $\alpha\ge1$ one may use
\[
\begin{gathered}
 \mathcal G_m=0.55(2.309401077q_1+1.62651b_0)\\
 -0.275^2(1.710727(b_0+d_1)+0.574851 b_0)-10^{-8}.
\end{gathered}
\]
\end{lemma}
\begin{proof}
Use the calculation of Lemma~\ref{lem:height} with $z:=0.834355$ and the following functions on sixteen equal blocks in units of $10^{-6}$. Each pair of rows lists one function.
{\scriptsize
\[
\setlength{\arraycolsep}{2pt}
\begin{array}{r|rrrrrrrr}
\gamma&149866&567206&89395&198481&92413&119132&31079&61572\\
&38748&40735&41473&45929&50282&68523&105566&214551\\
k&2806178&687928&1916550&871528&1505974&898547&2327776&1381551\\
&1881448&1991011&1547460&1508213&1150043&705004&381647&1323853\\
K&124905&2566204&888209&870265&648589&461596&295757&331093\\
&271742&292840&220931&230559&186449&149337&118919&802125\\
\omega&208799812&6989059&379798285&235396806&406375020&405299345&406445692&412372463\\
&414961381&418795272&422302496&426637944&431410815&436523324&441557329&446634083\\
\mu&308452&12156&560957&104757&205070&367597&238485&417195\\
&280820&305699&293309&322897&335398&359361&347505&149742\\
r&531916&586395&618764&642161&660066&674817&687168&697428\\
&702710&708029&712885&718190&722995&727504&732759&738706\\
\eta_0&74909338&6394557&372792&2443157&1577956&1191305&266407&555489\\
&373348&342379&311850&316929&317060&314564&319074&1511190\\
\delta_0&-28820&13607&-168178&-1859&-141918&12926&-722142&-140568\\
&-435946&-732608&-380190&-570444&-511688&-522764&-368042&-24638\\
\theta_0&62369&-60871&-47820&-57212&-44832&-25472&345996&1608\\
&4233&13823&13490&6905&-8351&-35577&-59662&-86002\\
\zeta_0&25196&115308&1691793&164449&240579&273864&1099617&596512\\
&783154&964833&809265&828115&603615&400059&201670&59351\\
\psi&62940&63005&65079&64651&65342&65212&68837&68159\\
&70745&72759&72147&73372&72658&71440&68994&74602\\
\chi&57779&77766&67415&53958&41495&30661&22541&16774\\
&15699&14623&13090&11130&8829&6351&3791&1179\\
\delta_K&-133182&-1712215&-455061&-55564&51974&268136&544446&378445\\
&454356&402999&430848&417811&491568&386859&815620\\
\delta_k&76&538143&27759&533071&535790&596229&381789&705763\\
&673255&857017&856655&1151856&1540110&2057247&2078077\\
\lambda&884255&913831&931019&943467&953257&961341&968367&974084\\
&977527&980586&983555&986439&989417&992494&996156&1000000
\end{array}
\]}
Append zero to $\delta_K,\delta_k$. Divide the last row by its mean to obtain the time weight $\lambda$, local to this calculation and distinct from the coefficient in Theorem~\ref{thm:test}.
Use $\lambda(v)$ on the same sixteen blocks as $r(v)$. Put $m_2=\int_0^1\lambda^2$, $\rho_\lambda=\int_0^1\lambda r$ and $\Lambda(t)=\int_t^1\lambda$.

Apply Lemma~\ref{lem:height_scalar} to the scalar test and Lemma~\ref{lem:height_charge} to its output costs. Lemma~\ref{lem:height_edge} retains the two means, gives the stated $\mathcal G_m$ after restoring units, and supplies a matrix square. Lemmas~\ref{lem:height_adjustment} and~\ref{lem:height_nonlinear} evaluate the output projections. In particular all degrees above one have nonnegative total contribution up to $o(1)$. Apply Lemmas~\ref{lem:height_reverse}, \ref{lem:height_curvature} and~\ref{lem:height_drift} to the matrix square and drift terms. By Lemma~\ref{lem:height_matrix}, the remaining first-degree contribution is nonnegative up to $o(1)$. The conditional projections onto the edge and the centered output terms are orthogonal, since the output has its original law conditional on that edge. We obtain the intercept $5.83878603$ and coefficient $0.56158974$ of $d$ in adjusted units. Multiply by $a$ and add $\sigma$, using $a,d\ge0$.
\end{proof}

\begin{lemma}[A time-dependent coefficient]\label{lem:height_scalar}
For the data in Lemma~\ref{lem:height_separate}, the scalar calculation of Lemma~\ref{lem:height} holds with the following substitutions. In the information test use $z\lambda$ for the endpoint coefficient, and $K_i/\lambda$ for the coefficient at degree $i$, where $K_1:=K+\delta_K$ and $K_i:=K$ otherwise. In the first completed square use $k_1:=k+\delta_k$ at degree one and $k_i:=k$ otherwise. The intercept before projecting onto the edge is
\[
 3-3\beta+6z(1+\rho_\lambda)-6z^2m_2-3\overline{\gamma\psi^2}.
\]
\end{lemma}
\begin{proof}
Write $D_*=S_0+S_1$, $D=M_1-N$, $S=S_0-M_0$, $I_v=L\sum_{l<j}A_l$ and $P=P_r$. Write $K'$ for the complete scalar input, $A_j,B_j$ for its increments and the corresponding output increments, and $t_0:=\sqrt{2D_\alpha}$. In the information term take
\[
 \sqrt3(z\lambda(v)(D_*-M_0-N)-
              \frac{K(v)F'(v)+\delta_K(v) I_v}{\lambda(v)}),
 \qquad v=(j-1)\Delta .
\]
The second summand is known before the increment. The information subtraction from the second move still uses $\beta=\int r^2$ since the coupling has not changed. The score at $S_0$ is unchanged after integration by exchangeability. In the score at $S_1$, replace $A_j$ by $B_j+t_0\Delta(T_j+\sqrt3 S_0)$ as in Lemma~\ref{lem:couple}. The bounded time weights preserve the vanishing error by the martingale difference estimate on the replacement. Given the edge the output is standard, and the refreshed sum is jointly Gaussian with $B_j$ with cross covariance $\Delta r(v)I$. Thus the sum of the weighted $B_j$ terms divided by $t_0$ contributes $\sqrt3\rho_\lambda+o(1)$ by Gaussian regression and stationarity. In the predictable part $S_1$ may be replaced by $M_1+P_r(v)$ by freshness. Since $\langle S_0,S_1\rangle=-b$ and $\langle T_j,M_1\rangle=D_T+\sqrt3 b$ do not depend on the increment,
\[
 \sum_j\lambda(v)\langle A_j,D_*\rangle/t_0
 =\sqrt3(1+\rho_\lambda)+D_T+\overline{\lambda\langle T',P\rangle}+o(1).
\]
The same holds for the centered endpoint. Its squared norm before multiplication by $3z^2\lambda^2$ is $2-3b-2g-u+o(1)$. Split $D_T$ using $\theta=1-\overline\mu$ and $\langle T',D\rangle=D_T+\sqrt3(b+g)$ at every increment. Consequently the mean contribution before the shift by $\psi S$ and the drift allocations uses
\[
 \begin{aligned}
 h_c^{\rm pre}&=3-3\beta+6z(1+\rho_\lambda)-6z^2m_2,\\
 V_0&=-6z+9z^2m_2+3c+6z\theta-3z^2J_0,\\
 V_1&=6z(zm_2-1+\theta),\qquad V_2=3z^2(m_2+J_0),
 \end{aligned}
\]
where $J_0=\int\mu^2/\gamma$ and the $3c$ and $-3z^2J_0$ terms are the same $p_j$ and first-square contributions as before. Subtract $3\overline{\gamma\psi^2}$ from $h_c^{\rm pre}$ to obtain the intercept before the shift by $\delta_s$.

In the cross term of the information test the two factors $\lambda$ cancel. Use $K_1=K+\delta_K$, $K_i=K$ for $i>1$. The contribution of the pairing of the first-degree adjustment with the first sign and of its extra squared norm before averaging is
\[
 3a_1\int_0^1v\delta_K(v)
 (2z-\frac{2K(v)+\delta_K(v)}{\lambda(v)^2}) \d v .
\]
Let $D_l^{(i)}$ denote the $l$th martingale increment of the degree-$i$ predictor. Replace the coefficient $K_i(v_j)/\lambda(v_j)$ of $D_l^{(i)}$, $j>l$, by
\[
 \lambda(v_j)\frac{\sum_{p>l}K_i(v_p)}
                       {\sum_{p>l}\lambda(v_p)^2}.
\]
This preserves its total pairing with the endpoint because its sum weighted by $\lambda(v_j)$ is unchanged. It remains predictable. By orthogonality the gain is given by the same $3J_i$ with the new variance
\[
\begin{gathered}
 B_{K_i,\lambda}(t)=\int_t^1\frac{K_i^2}{\lambda^2}
 -\frac{(\int_t^1K_i)^2}{\int_t^1\lambda^2},
 \qquad B_{K_i,\lambda}(1)=0,\\
 J_i=i(i+1)\int_0^1 t^{i-1}B_{K_i,\lambda}(t) \d t.
\end{gathered}
\]
This variance is the minimum over $x$ of $\int_t^1(K_i/\lambda-x\lambda)^2$, hence is nonnegative and concave within each block. One may apply the replacement jointly to the martingales $I_v,F'-I_v$, because all degrees above one use the same coefficient. Thus in $D_i$ replace $3K_i(2z-K_i)$ by $3K_i(2z-K_i/\lambda^2)$, retaining the gain $3J_i$ up to degree fifteen.

In the first square of Lemma~\ref{lem:height} before removing $\psi S$ replace $kF'$ by $kF'+\delta_k I_v$. This is an algebraic completion, not an extra input test. By conditional expectation at the input prefix,
\[
 \langle T'/\sqrt3,I_v\rangle=-v a_1,\quad
 \langle F',I_v\rangle=\langle S,I_v\rangle=\|I_v\|^2=v a_1 .
\]
Indeed the unshifted input drift is centered given the start and input prefix, and $I_v$ is the orthogonal projection of the sign onto the linear input prefix. Expanding the difference of the squares and moving it to the other side therefore adds
\[
 3\gamma\delta_k(2+2\psi-2k-\delta_k)v a_1
 -6z\delta_k\langle I_v,Y+\mu D\rangle.
\]
Here $Y$ is the auxiliary prediction in the first square. Write $k_1=k+\delta_k$ and $k_i=k$ for $i>1$. In $D_i$ of Lemma~\ref{lem:height_degrees} use $K_i$ in $3K(2z-K/\lambda^2)$ and $J_i$, and $k_i$ in $3\gamma k(2+2\psi-k)$. Set $q_i=[K_i-k_i\mu]_i$. The latter change incorporates the additional mixed term with $D=M_1-N$:
\[
 6z\int_0^1(\delta_K-\mu\delta_k)\langle I_v,D\rangle \d v
 =6z(\int_0^1v(\delta_K-\mu\delta_k) \d v)\langle G_1,D\rangle+o(1),
\]
where $G_1=LK'$. This follows by conditioning the input on its sum. In particular $J$ in Lemma~\ref{lem:height_edge} acquires the summand $(\int_0^1v(\delta_K-\mu\delta_k) \d v)G_1$. Define
\[
 d_0=\frac{3z}{V'}\int_0^1 v(\delta_K-\mu\delta_k) \d v,\qquad
 \epsilon_j=\delta_{k,j}(2j+1)/32 .
\]
\end{proof}

\begin{lemma}[The drift allocation and output cost]\label{lem:height_charge}
In Lemma~\ref{lem:height_scalar} take $\tau>0.56158974$ and $V'>0.10000$. The intercept exceeds $5.83881065$, and the charge at degree one beyond $63/64$ is less than $0.000308a_1$.
\end{lemma}
\begin{proof}
Write
\[
 q'=\frac{\beta+c}{1-\overline{\chi^2}},\qquad
 s_*=4/3-q',\qquad s_j=4/3-q'(1-\chi_j^2),\qquad \tau=3s_*/4.
\]
Use the value on each of the sixteen blocks for every mesh increment in it. Direct substitution gives $0<\chi_j<1$, $0<q'<4/3$, $\tau>0.56158974$, and
$\gamma_j\le q'(1-\chi_j^2)\le 1+\gamma_j$, strictly on the last block. Thus $1/3\le s_j+\gamma_j\le4/3$ and $\overline{s+\gamma}=4/3-\beta$. The scalar calculation applies with these $s_j$. In fact its reserve is
\[
\begin{gathered}
 \frac43 h+\overline{s_jp_j}
 =s_*(p+h)+q'(h+\overline{\chi_j^2p_j})\\
 \ge \tau d+q'h_0+3q'\overline{\chi^2}b
      +\frac{q'}6\overline{(1+\chi_j)^2v_j^*}-o(1)
\end{gathered}
\]
by the drift estimate with these $\chi_j$ and $p+h=3d/4$. Keep both the full drift and antisymmetric squares from that estimate with the same scaling. The rates in Lemma~\ref{lem:height_tangents} and the bridge weights become
\[
\begin{gathered}
 W(t)=\int_t^1(q'(1-\chi(v)^2)-\gamma(v)) \d v-(\beta-t)_+,\\
 P(t)=\frac{q'}6(1+\chi(t))^2t(1-t).
\end{gathered}
\]
Indeed $W(0)=W(1)=0$, and $W$ increases weakly up to $\beta$ and decreases weakly afterwards. The bridge at arrival $t=i\Delta$ uses the increment $i+1$, so take $\chi(t)$ from the right. For polynomial calculations use the coefficients on the interior of each cell at both endpoints. The bound for degrees at least two uses only $W$, not $P$; the secant argument is unchanged. In the mean calculation use $q'$ in place of $q$ in $r_0,p_m$ and the first squared error. In $\widetilde V_0$ use $3q'\overline{\chi^2}$ instead of $3q\chi^2$. These changes give $V'>0.10000$. The intercept before the shift below is greater than $5.83881065$.

The two mixed terms to decompose, before their common factor $2\sqrt3 z$ and apart from $\delta_K$, are now
\[
 \langle T',\lambda P+\mu D\rangle+\sqrt3 K\langle F',P+D\rangle .
\]
Use the decomposition of Lemmas~\ref{lem:height} and~\ref{lem:prefix_charge} with $P-Y$ replaced by $\lambda P-Y$ and $X=KP-kY$ unchanged. At a fixed arrival $t$, with refresh factors stripped off, the new coefficient $f=f(v,t)$ in $Y$ minimizes
\[
 B_i(t):=\min_f\{\int_t^1(f^2/\gamma+\omega(K-kf)^2)
       +\frac{(\int_t^1(\lambda-f))^2}{W(t)+P_i(t)}\},
\]
where $P_i=P(t)$ for $i=1$ and $P_i=0$ otherwise. With $m=1+\omega\gamma k^2$ we have
\[
 \begin{aligned}
 b_t&=\frac{\int_t^1(\lambda-\omega\gamma kK/m)}
                 {W(t)+P_i(t)+\int_t^1\gamma/m},
 & f&=\gamma(\omega k K+b_t)/m,\\
 B_i(t)&=\int_t^1\omega K^2/m+
 \frac{(\int_t^1(\lambda-\omega\gamma kK/m))^2}
      {W(t)+P_i(t)+\int_t^1\gamma/m}.
 \end{aligned}
\]
Indeed $\int_t^1 f+(W+P_i)b_t=\Lambda(t)$, which gives the first variation. Use the limiting value at $1$. Coefficients stay bounded since the denominator of $b_t$ is at least a positive multiple of $1-t$. For $i\ge2$ the quotient of the square of an affine function by a positive affine function is convex on the cells cut at $\beta$, so the secants are valid. On the last block use $f=K/k$ as a trial coefficient; the first-degree tail cost is at most
\[
 \frac{3z^2r^2}{8192}
 (\frac{K^2}{\gamma k^2}+
 \frac{(\lambda-K/k)^2}{q'(1-\chi^2)-\gamma})<0.000308 .
\]
In both the linear and nonlinear arrivals replace $6a(1-t)d$ by $6a\Lambda(t)d$. Indeed, in the expansion in Lemma~\ref{lem:height_arrival}, the term $6af e_v$ from the first prefix square still cancels the mixed term with $-\delta_k Y$ in Lemma~\ref{lem:height_adjustment}, the coefficient of the projected predictor in the two prefix squares combined remains $6aK$, and the total coefficient on the unshifted drift is $6a(\int_t^1 f+(W+P_i)b_t)$. In particular the term from $\delta_KP$ still uses $H,H_0$ of that lemma with $\delta_K$ alone. The nonlinear charge through $63/64$ still divides the minimized value by $r^2$ when integrating against $\d A$.
\end{proof}

\begin{lemma}[The conditional means on the edge]\label{lem:height_edge}
In the calculation of Lemma~\ref{lem:height_separate} the intercept after the edge projection exceeds $5.83878603$. There remain a nonnegative mean term, at least $\mathcal G_m$ after multiplication by $a$ for $\alpha\ge1$, a term $2G_e\delta_s k_s a_1$ and the matrix square defined below.
\end{lemma}
\begin{proof}
Locally put $t_0:=\sqrt{2D_\alpha}$, $S:=S_0-M_0$, $\mathcal X=(X_0,X_1)$, $U_0=\E[K'\mid\mathcal X]$ and $C=\E[U_0 U_0^*\mid X_0]$. Besides the linear output projections already retained, project each of the three squared norms of $Z-\psi S+\delta_k I_v$, $Y_v^*$ and $F'+z\omega X$ in Lemmas~\ref{lem:height} and~\ref{lem:height_degrees}, in this order, onto functions of the edge $\mathcal X$. This uses disjoint orthogonal subspaces since the output increments are centered given the edge. For the first square use the remainder after removing $\psi S$. Both auxiliary tests $Y,X$ from Lemma~\ref{lem:prefix_charge} have zero edge mean: each uses only positive degrees of the centered output expansion. For $X$ this holds also before the arrival time. In the third square the time operator is diagonal.

At prefix time $v$ write $P_v=\E[F'(v)\mid\mathcal X]$. On block $j$ put $m_j=z\mu_j/\gamma_j$ and $q(v)=v(\delta_0(v)-1)+(1-v)\zeta_0(v)$. The three conditional means are
\[
 \frac{U_0}{\sqrt3 t_0}-(1+\psi_j)S+v\delta_{k,j}LU_0+k_jP_v+m_j(M_1-N),
 \qquad P_v+q(v)LU_0,\qquad P_v.
\]
Indeed the edge mean of the input drift is $U_0/t_0$ before the sign shift, by iterated expectation and exchangeability of the input increments. The added linear shift in $Y_v^*$ has edge mean $(v\delta_0+(1-v)\zeta_0)LU_0$ since the terms with coefficients $2s-v$ sum to zero on the midpoint mesh. Subtracting the degree-one term $vLU_0$ gives the second expression. These computations do not require a formula for $P_v$. Also $\E[I_v\mid\mathcal X]=vLU_0$ by exchangeability.

There is a fourth square. Write $D=M_1-N$ as in Lemma~\ref{lem:height_scalar} and put $\ell(v)=K(v)-k(v)\mu(v)$. For $G_i$ the degree $i$ component of the conditional sign prediction given the start and total input, let
\[
 J=\frac{V'd_0}{3z}G_1+\sum_{i\ge1}(\int_0^1\ell(v)v^i \d v)G_i.
\]
On conditioning first on the start and total input, the prefix is a Gaussian bridge independent of the move. Thus the conditional mean of $F'(v)$ over the bridge is $\sum_{i\ge1}v^iG_i$, by the same regression as in Lemma~\ref{lem:height}. In particular
\[
 \E[J\mid\mathcal X]=\frac{V'd_0}{3z}LU_0+\int_0^1\ell(v)P_v \d v+o(1).
\]
Here and below the integrals containing $P_v$ mean mesh averages. The coefficient errors are uniformly $O(\Delta)$ by monotonicity of $v^i$ on each block, hence the norm error is vanishing by orthogonality and contraction. The signed last pairing in Lemma~\ref{lem:height} is $6z\langle J,D\rangle+o(1)$. Since $\|D\|^2=b-u$ with $u=\|N\|^2$, we have
\[
 V'b+6z\langle J,D\rangle
 =V'u+V'\|D+3zJ/V'\|^2
 -\sum_{i\ge1}\frac{(6zq_i)^2}{4(i+1)V'}w_i .
\]
Here $q_i=[K_i-k_i\mu]_i$. The debit is exactly the one already included in the degree bounds. Keep the projection of the fourth square onto the edge. In Lemma~\ref{lem:joint_means} recombine the first term on the right with the second mean error by
\[
 V'u+V_2\|N+j_mM\|^2
 =(V_2+V')\|N+\widehat jM\|^2
 +\frac{V_2V'j_m^2}{V_2+V'} b,\qquad
 \widehat j=\frac{V_2 j_m}{V_2+V'}.
\]
Here $M=M_0$ and $\|M\|^2=b$. Neither the first mean error nor the degree debit changes.

Arrange weights in three rows of length sixteen and one last coordinate. Put
\[
 \Gamma=(3\gamma,\eta_0,3/\omega,16V'),\quad
 u_*=(1+\psi-\epsilon,-\bar q,0,-d_0),\quad m=(z\mu/\gamma,0,0,1),
\]
where $\bar q_j=q((2j+1)/32)$ is the block average. In the inner product with weights $\Gamma$, project $u_*$ orthogonally off the span of $m$ and the sixteen vectors with entries $(k_j,1,1)$ on their own blocks, $e_j:=3z\ell_j/(16V')$ in the last coordinate, and zeros elsewhere. Multiply the resulting entries by $\Gamma$ and normalize by the sum on the first row. The denominators are positive by substitution. The resulting weights $(\pi,\nu,\rho',\lambda_*)$ satisfy
\[
 \sum_j\pi_j=1,\qquad \sum_j\pi_jm_j+\lambda_*=0,\qquad
 k_j\pi_j+\nu_j+\rho'_j+e_j\lambda_*=0 .
\]
Define
\[
\begin{gathered}
 G_e:=\frac{1}{16\sum_j(\pi_j^2/(3\gamma_j)+\nu_j^2/\eta_{0,j}+\omega_j(\rho'_j)^2/3)+\lambda_*^2/V'},\\
 A_0:=\sum_j(\pi_j(1+\psi_j)-\nu_j\bar q_j-\pi_j\epsilon_j)-d_0\lambda_*,\\
 g_0:=(\sum_j(\nu_j\bar q_j+\pi_j\epsilon_j)+d_0\lambda_*)/A_0 .
\end{gathered}
\]
Apply Cauchy--Schwarz to the three conditional means with densities $16\pi_j,16\nu_j,16\rho'_j$ on each block and the fourth with coefficient $\lambda_*$. The term $P_v$ cancels at each time, and the term in $M_1-N$ cancels upon summation. Thus the four edge projections contribute at least
\[
 G_e\|U_0/(\sqrt3 t_0)-A_0(1+g_0)S+A_0 g_0 LU_0\|^2-o(1).
\]
Here the time-averaging error is $o(1)$ by bounded energy and the affine block averages. There is no additional higher-degree debit.

Put $H_s=A_0(1+g_0)$, $k_s=A_0g_0$, $\delta_s=0.002678$, $A=A_0+\delta_s$ and $g=k_s/A$. Since $\langle U_0,S\rangle=\sqrt3t_0+o(t_0)$ by the score identity and $\langle LU_0,S\rangle=a_1$ by $\E[SU_0^*\mid X_0]=L$, the preceding bound equals
\[
\begin{gathered}
 G_e\|U_0/(\sqrt3 t_0)-A(1+g)S+AgLU_0\|^2
 +G_e\{2\delta_s(1-H_s)-\delta_s^2\}\\
 +G_e(2\delta_sH_s+\delta_s^2)b
 +2G_e\delta_s k_s a_1-o(1).
\end{gathered}
\]
Indeed expand the unshifted square about its argument minus $\delta_s S$ and use $\|S\|^2=1-b+o(1)$. The constant term added to the preceding intercept gives $h_c>5.83878603$, and $2G_e\delta_s k_s$ will be included once in the first degree. The net coefficient on $b$ is
\[
 c_b=G_e(2\delta_sH_s+\delta_s^2)+\frac{V_2V'j_m^2}{V_2+V'}>0.00102196 .
\]
Thus the two retained mean squares and this term are nonnegative. For $\alpha\ge1$, $ab\ge b_0$ since conditioning on the labeled vertex refines conditioning on the vertex without its label. Apply Lemma~\ref{lem:joint_means} with $r=0.275$ and
$q,V_2,j_m$ replaced by $q',V_2+V',\widehat j$, respectively. We have
\[
\begin{gathered}
 p_m(1-\widehat j)>1.6246559,\quad c_b>0.00102196,\\
 1/q'<1.710727,\quad p_m^2/(V_2+V')<0.574851 .
\end{gathered}
\]
By Cauchy--Schwarz, $0\le b_0+d_1\le 2b_0$. Since
\[
 1.6246559+0.00102196/0.55>1.62651,
\]
the two mean squares together with $c_b b$, after multiplication by $a$,
give the bound for $\mathcal G_m$ in Lemma~\ref{lem:height_separate}.
Indeed $|q_1|\le3$ by Cauchy--Schwarz and
$|4/\sqrt3-2.309401077|<3\cdot10^{-9}$, so the rounding costs
less than $10^{-8}$.

Let $a_0=0.971$ and $V=(a_0/A)C(I+g(I-C))^{-1}/(\sqrt3 t_0)$. We have $2.02617<A<2.02618$, $-0.475<g<-0.47499$, $G_e(A/a_0)^2>0.320759$, and $(1+g)A/a_0>1.09551$. We claim the shifted square, including its multiplier, is at least
\[
 0.320759\|V-a_0L\|^2-o(1).
\]
Indeed regress the expression inside the norm against $U_0$ conditional on the start. Its cross moment is
\[
 C/(\sqrt3 t_0)-AL(I+g(I-C))=(A/a_0)(V-a_0L)(I+g(I-C)),
\]
since $\E[SU_0^*\mid X_0]=L$. Each eigenvalue $c$ of $C$ lies in $[0,1]$ by conditional expectation. For $c>0$ the regression factor $(1+g(1-c))^2/c$ is at least one, since $(1+2g)(1-c)+g^2(1-c)^2\ge0$. Both $V$ and $L$ kill the kernel of $C$. This proves the claim even though $g<0$.
\end{proof}

\begin{lemma}[The linear adjustment]\label{lem:height_adjustment}
In the expression minimized in Lemma~\ref{lem:height_arrival}, write $\varepsilon$ for the sign and $a=\varepsilon zr(t)$ locally. With the data of Lemma~\ref{lem:height_scalar}, replace $6a(1-t)d$ by $6a\Lambda(t)d$, replace $\Phi(v,d,U)$ by $\Phi(v,d+\delta_k(v)(1-u+ux),U)$ and add $6a(H_0(t)+H(t)x)$, where $u=(v-t)/(1-t)$ and $H_0,H$ are given below.
\end{lemma}
\begin{proof}
The remaining extra term is now
\[
 6z\int_0^1\langle I_v,\delta_K(v)P_r(v)-\delta_k(v)Y(v)\rangle \d v.
\]
Lemma~\ref{lem:prefix_charge} continues to use $K,k$, not $K_1,k_1$. Write $t=i\Delta$, and let $Z_i$ be the increment ending at $i$ of the refreshed conditional prediction $P_r$. Its degree-one part is $r(t)L_1B_i$ with $r$ evaluated on the increment. Write $Z_i^\perp$ for the remaining degrees. Both are centered given the edge and both earlier prefixes. For $t<v$ the projection of $I_v$ onto their joint increment space is the projection of
\[
 L B_i+\frac{v-t}{1-t}(LK'-L B_i),
\]
up to an error of vanishing total squared norm. In fact the inputs before $i$ have zero projection by freshness. The conditional mean of $A_i$ given the past also has zero projection. Replacing the centered $A_i$ by $B_i$ costs $O(\Delta\log E)$ in the sum of squared norms by Lemma~\ref{lem:increments} and boundedness of $L$. All later inputs have equal pairings by conditional exchangeability after the two prefixes through $i$, since the output prefix gives no further information given the input prefix and the edge. This proves the displayed expression. At $t=v$ the same expression applies with ratio zero; retaining or omitting those boundary times changes the integrated pairing by $o(1)$ by Cauchy--Schwarz and bounded total increment energy. When $t>v$ the projection vanishes.

For output degrees through fifteen, the first-square shift adds $\delta_k(v)(1-u+ux)$ to $d$ in the first projected prefix square at $t<v$ for the linear directions, and $\delta_k(v)u x$ for nonlinear directions, with $u=(v-t)/(1-t)$. Write this additional coefficient as $e_v$. In expanding the squares, the term $6a f e_v$ from $Y$ cancels exactly the projected extra term with $-\delta_k Y$. The rest of the calculation in Lemma~\ref{lem:height_arrival} is unchanged except that $\Phi$ becomes $\Phi(v,d+e_v,U)$. In particular $3(W+P)d^2$ and $6a\Lambda(t)d$ use the unshifted $d$. Since $e_v$ is affine in $v$ on each block, integrate all quadratic terms by the same midpoint and variance formulas. For $v<t$ the shift projects to zero by freshness. For $i\ge16$, $Y=\lambda P_r$ in those degrees, so use $\delta_K-\lambda\delta_k$ in place of $\delta_K$ in the next two functions for those degrees only.

Put
\[
 H(t)=\int_t^1\delta_K(v)\frac{v-t}{1-t} \d v,\qquad
 H_0(t)=\int_t^1\delta_K(v) \d v-H(t).
\]
Both vanish for $t\ge 15/16$. The remaining degree-one term from $\delta_K$ therefore contributes to the objective in Lemma~\ref{lem:height_arrival} in sign $\varepsilon$ precisely
\[
 6\varepsilon zr(t)\{H_0(t)+H(t)x\}.
\]
Indeed the two projected terms are respectively $L$ and $X_i^*$ in units of $\sqrt{\Delta}$, and $L_1$ has coordinate $\varepsilon$. In the other degrees the $L B_i$ term has zero pairing. Apply the same projection separately to each degree from 2 through 15, and to the sum of all remaining degrees with its own $H$. The coefficients just computed are exact in the mesh limit and the errors are bounded by uniform quadrature error times the product of bounded projection energies.
\end{proof}

\begin{lemma}[The higher output degrees]\label{lem:height_nonlinear}
With the data of Lemma~\ref{lem:height_separate}, the higher-degree costs in Lemma~\ref{lem:height_degrees} can be paid while retaining $(D_1-C_{\rm lin})a_1/2$ with $D_1-C_{\rm lin}>1.781419$, before the first-degree arrival calculation. Use the nonnegative piecewise linear weight $Y(t)$ of Lemma~\ref{lem:height_reverse}, distinct from the auxiliary predictor $Y$ of Lemma~\ref{lem:prefix_charge}.
\end{lemma}
\begin{proof}
At each arrival through $63/64$ refine the projection in Lemma~\ref{lem:prefix_output}. In addition to the ordinary matrix-valued linear increments, use the mutually orthogonal spans of the refreshed output increments of each degree $i=2,\ldots,15$ and the span of the sum of all remaining output degrees $\ge16$. Indeed all these vectors lie in the martingale difference space for the joint filtration given both prefixes and the edge, by Gaussian freshness; they are orthogonal in the original path law by conditional Gaussian orthogonality given the edge. Their direct sum can be used in the same conditional variance decrease. Thus the contribution $Y(t)\|X_i^*\|^2$ in Lemma~\ref{lem:prefix_output} may be increased to the squared norm on the enlarged subspace in the same units with the same multiplier. The term with $Y'$ and the charge $Y(0)a_1$ are unchanged. The squares of Lemmas~\ref{lem:height} and~\ref{lem:height_degrees} may also be projected onto the same enlarged subspace by Bessel; all these increments are centered given the edge and orthogonal across arrival times.

Fix degree $i$ from 2 through 15 and arrival $t$. Use only products of distinct increment indices at this degree in all projections. Omitted repeated-index terms have $o(1)$ total energy by Lemma~\ref{lem:prefix_charge}. Let $Z$ be the sum of the output terms of this degree ending at this increment, with refresh multipliers on the earlier inputs but with the final multiplier $r(t)$ omitted. The coefficient of the true output prediction at all later prefixes on this vector is thus $r(t)$. In units of this vector write $x$ for the projection of $LK'$ and $d$ for that of $D'_j/\sqrt3$ when $t=j\Delta$. A zero vector is omitted. For a subsequent prefix $v$ the direct input $LB_j$ has zero projection, so the coefficient of $I_v$ is $ux$ up to the earlier error, $u=(v-t)/(1-t)$. In the formula for $U$ of Lemma~\ref{lem:height_arrival} this removes the constant part of $U$:
\[
 U_{\rm nl}=\{\ell_0(v,t)u-\zeta_0(v)\}x .
\]
Indeed the terms linear in $x$ in the calculation of $U$ in Lemma~\ref{lem:height_arrival} arise entirely from the projected total input and remain unchanged; the direct centered input is zero here. For $v<t$ the contribution of $Y_v^*$ remains $\zeta_0(v)x$. These projections concern bounded total energies before normalization and use only the cutoff $1-t\ge1/64$.

Let $a=zr(t)$ locally. As in the calculation in Lemma~\ref{lem:height_arrival}, the two auxiliary terms have projections $r(t)f$ and $r(t)(K-kf)$ for $t<v$. Here $f$ is given by the prefix charge using $P_i(t)=0$. The rate has the projected square $3W(t)(d+a b_t)^2$; no bridge term is used. Adding these and the prefix squares cancels exactly the negative charge per unit of $\|Z\|^2$, since $\int_t^1 f+W b_t=\Lambda(t)$. The free prefix variable can be minimized exactly as in Lemma~\ref{lem:height_arrival}. The term from $\delta_K$ is $6aH(t)x$, since $LB_j$ has zero projection. With the added prefix-output weight, we obtain the lower estimate per unit of $\|Z\|^2$
\[
\begin{gathered}
 R_{\rm nl}(t):=\min_{x,d}\{
 3W(t)d^2+6a\Lambda(t)d+6aH(t)x\\
 +(Y(t)+\int_0^t\eta_0\zeta_0^2)x^2+
 \int_t^1\Phi(v,d+\delta_k(v)u x,U_{\rm nl}) \d v
 \}.
\end{gathered}
\]
Here $T=3aK(v)$ inside $\Phi$. There is no linear matrix or edge contribution in this test. All errors remain vanishing by Bessel and by the uniform pivots below; alternatively take the deterministic minimizing tangents before normalizing. The martingale-difference projections of $F'$ at any prefix have squared norms summing to at most the energy of $F'$, and the rate increments through the cutoff have bounded total squared norms as in Lemma~\ref{lem:loss}. Thus the limits of coefficient sums are valid even for directions of vanishing energy.

By Gaussian regression the energy of the degree-$i$ increment including the last refresh multiplier is $a_i(A(t)^i-A(t-\Delta)^i)$ up to errors vanishing in absolute sum, where $A(t)=\int_0^t r^2$. Consequently we replace the charge $-3z^2\mathcal L_i$ in $D_i$ for $2\le i\le15$ by
\[
\begin{gathered}
 i(i+1)\int_0^{63/64}\frac{R_{\rm nl}(t)}{r(t)^2}A(t)^{i-1} \d A(t)\\
 -3z^2 i(i+1)\int_{63/64}^1B_i(t)A(t)^{i-1} \d A(t).
\end{gathered}
\]
Here $B_i$ is the time-weighted normalized prefix cost. The second integral covers all remaining times because $\delta_K$ is zero throughout the final block.

For higher degrees use the charge of Lemma~\ref{lem:height_degrees}, completing the extra mixed term with the part of the $Y$-weighted projection onto the remaining span only. This costs, per unit of $w_i$,
\[
 9z^2 i(i+1)\int_0^1 A(t)^{i-1}\frac{H(t)^2}{Y(t)} \d A(t),
\]
with zero quotient on the final block. This follows by completing with $6zH(t)$ times the pairing with the sum of the remaining refreshed increments and using orthogonality of their degrees. If $a_1=o(1)$, the prefix-output inequality with the enlarged projection space still holds directly: all projections of $LK'$ have total squared norm at most $a_1$ by Bessel, so both sides are $o(1)$. The common matrix test can then be omitted, but one retains the nonlinear tests and all four edge projections as before.

Use the $1/1536$ mesh with the extra knot $\beta$ for the degree estimates. The quotient above on each cell before $15/16$ is $N(t)^2/D(t)$ with $N=(1-t)H$ quadratic and $D=(1-t)^2Y$ positive. The degree-four Bernstein coefficients of $D$ are positive. For output degrees at least sixteen choose $Y=\lambda P$, $X=(K-k\lambda)P$. Hence in the suffix test replace $1/\gamma+\omega(K-k)^2$ by $\lambda^2/\gamma+\omega(K-k\lambda)^2$, and use $\delta_K-\lambda\delta_k$ for $H$ in those degrees. To bound the additional mixed charge use the cellwise upper bound $c_{uv}$ on $H^2/Y(t)$ from the degree-four Bernstein ratios on $[u,v]$ (here $Y(t)$ is the prefix weight, not the auxiliary vector). Use $c_{uv}=0$ on the final block. Since $18\beta<16$, for $i\ge16$ the ratio of successive integrands including $i(i+1)$ is $(i+2)A/i\le18\beta/16<1$. Thus a common charge is
\[
 \sum_{[u,v]}9z^2\cdot17c_{uv}(A(v)^{16}-A(u)^{16}),
\]
rounding each term up to a multiple of $10^{-13}$. It is less than $0.000020$. Subtract the actual rounded sum as a constant in the suffix calculation.

For the nonlinear charge multiply by $(1-t)^2$ and apply the same degree-five and degree-six scalar Schur rule as in Lemma~\ref{lem:height_integral}. On every cell each degree-five numerator coefficient has strictly positive definite principal block on $x,d$. Use the linear interpolant of the two endpoint Schur values plus the least of zero and the seven degree-elevation errors, as in Lemma~\ref{lem:height_integral}. This is a pointwise lower bound by the same convex combination argument. Since $r$ is constant on each cell, divide this line by $r^2$ and integrate exactly against $i(i+1)A^{i-1} \d A$. Round each signed contribution down to a multiple of $10^{-13}$. Above $63/64$ retain the usual secants and rounding for the cost. Direct substitution gives $D_1-C_{\rm lin}>1.781419$, $D_i-[\eta_0]_i>0.000664$ for $2\le i\le15$, $V'>0.10000$, and all suffix tests stay positive. For the common matrix integral keep the $1/512$ mesh and degree-five conversion since the extra $H_0,H$ entries have degree at most three after multiplication by $(1-t)^2$.
\end{proof}

\begin{lemma}[Forward and reversed drift]\label{lem:height_reverse}
In the calculation of Lemma~\ref{lem:height_adjustment}, take the homogeneous form on $1,x,d,v_*$ corresponding to $L_\varepsilon,X_\varepsilon,F_\varepsilon,V_\varepsilon$. Here $X=X_i^*$ and $F$ is the unshifted drift matrix; subscripts indicate the two parts under reversal. From the matrix square of Lemma~\ref{lem:height_edge} and the projection bound of Lemma~\ref{lem:prefix_output} we may add
\[
 a_0^2 E+Bv_*^2-2a_0 E v_*+(U+\varepsilon R)d v_*
 +Q_j(2r_*v_*-r_*^2)(1-x)+Yx^2-(1-t)Y'x .
\]
at integrated cost $Y(0)a_1=0.000080a_1$, including the nonlinear terms with weight $Y$ used in Lemma~\ref{lem:height_nonlinear}.
\end{lemma}
\begin{proof}
Read the following nine rows in units of $10^{-6}$ as $U$, $R_*$ (the negatives of the first fourteen partial sums of $R$), nodal values of $Y$, $b_++b_-$, $b_+-b_-$, $r_*$, $\lambda_J,\eta_J,r_J$ respectively.
{\scriptsize
\[
\setlength{\arraycolsep}{2pt}
\begin{array}{r|rrrrrrrr}
U&18679&0&21484&4916&14985&91468&242357&438222\\
&383197&365316&287203&143926&87300&11707&70066\\
R_*&2074320&2934203&3118070&3032321&2893747&2763190&2598589&2287735\\
&1968157&1687861&1395925&1010306&596671&191819\\
Y&80&8804&10697&14162&19017&21148&20161&18607\\
&16683&13663&11369&10321&9151&7814&4712&2998\\
b_++b_-&27662&41825&5828&7708&19807&35423&1778&20850\\
&12420&7492&5344&12155&109694&44156&5609\\
b_+-b_-&1184389&1492167&1449173&1316615&1128615&922352&848078&793285\\
&768879&769266&762150&775406&756606&808749&773897\\
r_*&39353&86724&70709&52068&16801&-2096&7016&10859\\
&9610&8517&7716&10139&10267&1852&8075\\
\lambda_J&3652189&1887619&1381770&756631&488913&139692&359365&30851\\
&151835&22919&0&0&0&0&0\\
\eta_J&1111706&1140523&1101413&1082326&1084229&1084742&1058967&894825\\
&748975&617814&533929&491995&426563&331661&237826\\
r_J&117100&101204&116378&99499&96397&97825&51503&50021\\
&38344&32049&26655&22316&17012&8636&1946
\end{array}
\]}

Use $R$ of total zero on blocks 0 through 14. Append zero at block 15 to every step row, and interpolate $Y$ linearly at the knots $j/16$ with $Y(1)=0$. Write $\lfloor x\rfloor_j=10^{-j}\lfloor 10^jx\rfloor$, $K_0=A/a_0$, $\widehat K=\lfloor K_0\rfloor_5-0.00003$ and $\kappa_0=\lfloor(1+g)K_0\rfloor_5-0.00008$. Set $D=0$ and, on the first fifteen blocks, put
\[
\begin{gathered}
 E_j=\lfloor (G_e K_0^2-10^{-5})16/15\rfloor_7,\\
 B_j=E_j+\kappa_0 U_j-10^{-5},\quad Q_j=U_j(\widehat K/(1-j/16)-\kappa_0).
\end{gathered}
\]
Set $E,B,Q$ to zero on the last block. We have $K_0>\widehat K>\kappa_0>0$, $(1+g)K_0>\kappa_0$, $\bar E<G_eK_0^2$, $\bar B<\bar E+\kappa_0\bar U$, $E,U,Y,B,Q\ge0$ and all partial sums of $R$ are nonpositive. Use the block of $s=t-\Delta$ and the left derivative of $Y$ at $t$. Take a mesh through every block boundary. With $R_i=I-(1-s)C_i$ as in Lemma~\ref{lem:prefix_output}, the first pairing in Lemma~\ref{lem:matrix_test} gives
\[
 -\overline{U\langle F,V\rangle}
 \ge\kappa_0\bar U\|V\|^2+\overline{Q_j\|V\|_{I-R_i}^2}-o(1).
\]
Indeed in an eigenvector of $C$ with eigenvalue $c>0$ put $v=c/(1+g(1-c))$. The diagonal entry $z'$ of $C_i$ is at least $c/(1-sc)$ by regression. Hence
\[
 z'(K_0/v-K_0+\kappa_0(1-s))
 \ge\frac{K_0(1+g)(1-c)+\kappa_0(1-s)c}{1-sc}\ge\kappa_0 .
\]
Multiply by the squared eigenvalue of $V$, sum, and use $K_0/(1-s)-\kappa_0\ge Q_j/U_j$ wherever $U_j>0$. Zero eigenvalues contribute nothing. Use $r_*$ from the corresponding block. Taking the tangent in the last square at $r_* L$ gives
\[
 \|V\|_{I-R_i}^2
 \ge 2r_*\langle L-X_i^*,V\rangle-r_*^2\langle L-X_i^*,L\rangle
\]
up to vanishing weighted error by the comparison of two prefixes and Lemma~\ref{lem:prefix_output}. In particular this argument uses the original start-measurable $V$, before splitting by reversal. Lemma~\ref{lem:reverse_projection} gives $\overline{R\langle F,\mathcal J V\rangle}\le o(1)$ since $V$ is positive semidefinite and $R$ is supported before the cutoff. Both trace arguments apply to this fixed rescaling with bounded expected squared matrix norm. Put $U=R=0$ beyond the cutoff and keep $E,B,D$ on the whole interval. Expanding the edge bound and adding these two nonpositive pairings shows that it dominates the average of
\[
\begin{gathered}
 E a_0^2 a_1+B\|V\|^2-2\langle a_0 E L+D L_1,V\rangle+
 U\langle F,V\rangle+R\langle F,\mathcal J V\rangle\\
 +Q_j\{2r_*\langle L-X_i^*,V\rangle-r_*^2\langle L-X_i^*,L\rangle\} .
\end{gathered}
\]

Indeed the term with $D$ vanishes upon averaging; the unused contribution $(G_e K_0^2-\bar E)\|V-a_0 L\|^2$ is nonnegative. Beyond the cutoff the displayed expression is nonnegative. On the retained interval split by reversal. The linear output projections and minimization in the free prefix variable apply componentwise, with Hilbert--Schmidt inner products in expectation. The terms preceding $Yx^2$ in the display are the expansion above. The last two terms, together with the nonlinear projection cost above, cost at most $Y(0)a_1=0.000080a_1$ in total by Lemma~\ref{lem:prefix_output}, since $Y\ge0$ and the omitted end contribution has the favorable sign.
\end{proof}

\begin{lemma}[The unused part of the regression]\label{lem:height_curvature}
With the notation of Lemma~\ref{lem:height_reverse}, one may also add
\[
 J_j\{-2\eta_J x v_*+(2a_0\eta_J-\eta_J^2+2r_J\eta_J^2)x-\eta_J^2r_J^2\}.
\]
where the coefficients are given below.
\end{lemma}
\begin{proof}
Write $Z=V-a_0 L$, $\Lambda=(1+2g)G_e K_0^2>0$. The spectral regression before rounding $G_e K_0^2$ down to $0.320759$ supplies
\[
 G_eK_0^2\|Z\|^2+\Lambda\|Z\|_{(I-C)C^+}^2
\]
since $(1+g(1-c))^2/c\ge 1+(1+2g)(1-c)/c$. Put
\[
 J_j=\lfloor(\Lambda-0.00005)
 \frac{\lambda_{J,j}(15-j)}{16(\bar\lambda_J+10^{-5})}\rfloor_7
 \quad (0\le j\le14),\qquad J_{15}=0.
\]
Here $\bar\lambda_J$ denotes the average of all sixteen entries. On block $j$ containing $s=t-\Delta$, the regression $C_i\succeq C(I-sC)^{-1}$ gives
\[
 (1-s)\|Z\|_{R_i(I-R_i)^+}^2\le \|Z\|_{(I-C)C^+}^2 .
\]
Indeed regularize the positive matrices before inversion and take the limit; $Z$ vanishes on $\ker C$, which contains $\ker C_i$. Since $\sum_{j=0}^{14}J_j/(15-j)\le\Lambda$, the unused regression curvature pays for the average of $J_j\|Z\|_{R_i(I-R_i)^+}^2$. This uses the left-endpoint convention for $s$ and $1-s\ge(15-j)/16$.

In this last quadratic form take the tangent at $-\eta_J L(I-R_i)$, equivalently the dual test $-\eta_J LR_i$ since $Z$ kills the kernel of $I-R_i$. The result before multiplication by $J_j$ is
\[
 -2\eta_J\langle L R_i,V\rangle
 +(2a_0\eta_J-\eta_J^2)\langle L R_i,L\rangle+\eta_J^2\|L R_i\|^2 .
\]
For eigenvalue one of $R_i$ the two sides contribute zero since $Z$ vanishes there. Use
$\|L R_i\|^2\ge 2r_J\langle L R_i,L\rangle-r_J^2\|L\|^2$,
and the two-prefix identity with $D=L,V$. Thus add to the homogeneous form in Lemma~\ref{lem:height_adjustment}
\[
 J_j\{-2\eta_J x v_*+(2a_0\eta_J-\eta_J^2+2r_J\eta_J^2)x-\eta_J^2r_J^2\}.
\]
These extra entries have degree at most two after clearing denominators.
\end{proof}

\begin{lemma}[The full drift square]\label{lem:height_drift}
In Lemma~\ref{lem:height_reverse} let
\[
 Q_f(t)=\frac{9q'}4t(1-t),\qquad g_\varepsilon=1-\frac{4+\varepsilon}6(1+\chi(t)).
\]
In each sign the contribution of the full drift square allows us to add
\[
 Q_f(t)\{-4g_\varepsilon b_\varepsilon d v_*-(2+\varepsilon/2)b_\varepsilon^2 v_*^2\}.
\]
\end{lemma}
\begin{proof}
The rows give $b_+\ge |b_-|$ on each block.  Here $d$ is still the unshifted drift. The test matrices below have bounded operator norm and bounded expected squared Hilbert--Schmidt norm: indeed $0\preceq C\preceq I$, $\E[\tr[C]]=O(t_0^2)$ and $1+g(1-c)$ is bounded away from zero on $0\le c\le1$. Unused independent coordinates vanish in $C$ and hence in $V$.

Lemma~\ref{lem:drift}, scaled by $q'$ rather than $4(1+\lambda)/3$, leaves
\[
 \frac{3q'}4\|J-\frac{2(1+\chi(t))}3(C_r+C_y)\|^2
\]
independently of the variance and antisymmetric terms already spent in Lemma~\ref{lem:height_tangents}. Use the full observation with projected noises $N_r,N_y$ of variance $\xi=t(1-t)$ and the notation of Lemma~\ref{lem:matrix_test}. Write $C_r=I_r J_r$ and likewise at $y$. Take
$M=b_+V_++b_-V_-$, with $V_\pm=(V\pm\mathcal JV)/2$.
Thus both $M$ and $\mathcal J M$ are positive semidefinite because their coefficients on $V,\mathcal JV$ are nonnegative. The tangent at
$-\sqrt3(I_r M N_r+I_y(\mathcal J M)N_y)$ in the last square is a lower bound. The projected score inequality for $J$ has the required direction because $M$ is positive semidefinite and the test carries a minus sign. In detail, the pairing of $J$ against $I_r M N_r$ is at most the pairing against the first row drift $J_r$ with $M N_r$: subtracting the latter gives
\[
 -\frac{t}{t_0(1-t)}
  \|M^{1/2}(\E[H_r\mid\mathcal X,Z]-\E[H_r\mid\mathcal X,Z_r])\|^2 .
\]
The pairing of $C_y$ with $I_r M N_r$ equals the pairing of the second row drift with $M N_y$ divided by four by two applications of the cross operator. Reversal gives the corresponding terms at the other end. The bridge identity for $\langle J_r,M N_r\rangle$ yields $\sqrt3\xi\langle F,M\rangle$ in integrated mean up to a vanishing error. Therefore after division by $3\xi$ the tangent's linear term is
$-4\sum_\varepsilon g_\varepsilon b_\varepsilon\langle F_\varepsilon,V_\varepsilon\rangle$.
Its norm penalty divided by $3\xi$ is
$2\|M\|^2+\langle M,\mathcal J M\rangle/2$.
This gives the claimed expression. For loops the drift terms vanish up to negligible error; the negative norm penalty may be kept even on loops. Use index $i+1$ in the left-sum drift for arrival $t=i\Delta$, and take the tangent zero at time zero. No weight is lost to a cellwise constant approximation of $\xi$.
\end{proof}

\begin{lemma}[The integrated matrix]\label{lem:height_matrix}
The contribution from degree one in Lemma~\ref{lem:height_separate} is nonnegative up to $o(1)$, including the added term $2G_e\delta_s k_s a_1$.
\end{lemma}
\begin{proof}
Take the sum of the quadratic forms in Lemmas~\ref{lem:height_adjustment}, \ref{lem:height_reverse}, \ref{lem:height_curvature} and~\ref{lem:height_drift}. Use the mesh $j/512$ through $63/64$, augmented by $\beta$, and the same polynomial conversion as in Lemma~\ref{lem:height_integral}. In coordinates $(1,x,d,v_*)$ let $C_j,D_j$ be the degree-five coefficients of the numerator matrix and denominator $(1-t)^2$ on a mesh cell. The new terms have degree at most four after multiplication. Every $D_j$ is positive. On the lower three coordinates of each $C_j$ subtract from the $d^2$ entry the degree-five coefficient of
\[
 (1-t)^2(3+6{\bf1}_{\varepsilon=-1})P(t).
\]
Write $\widehat C_j$ for this lower three-by-three matrix after subtraction. Its principal block on $x,d$ is positive definite by rational substitution (positive first entry and determinant). Thus the block remains positive definite throughout a cell by the Bernstein representation. We do not need positivity of the larger block including $v_*$.

Fix the actual matrices $V_\varepsilon,L_\varepsilon$ and first minimize in the other two variables only with the full two bridge terms. The solution has the form
\[
 X^\circ_\varepsilon=u_\varepsilon(t)L_\varepsilon+v_\varepsilon(t)V_\varepsilon,\qquad
 F^\circ_\varepsilon=r_\varepsilon(t)L_\varepsilon+s_\varepsilon(t)V_\varepsilon.
\]
The four coefficients are bounded and piecewise continuous by the positive two-by-two test and compactness of the retained interval. In the shifted bridge square take the affine tangent determined by $F^\circ_\varepsilon$ plus the shifted term, and in the antisymmetric term use $F^\circ_-$ without shift. The bridge identity permits these tests by the operator and mean-square bounds above, also under reversal. Concretely, each test is a sum of fixed edge-measurable matrices $L,L_1,V,\mathcal JV$ with bounded deterministic time coefficients; these satisfy the hypotheses of the bridge identity separately. Tangency preserves the value and first variation in $(X,F)$ at $(X^\circ,F^\circ)$. The Hessian without the bridge terms in those variables is positive semidefinite, so the tangent quadratic cannot be smaller than this value. This argument never takes a tangent depending on the actual $F$ or $X$.

We have obtained the pointwise Schur complement in $(L_\varepsilon,V_\varepsilon)$ with bridges included. Both matrices are time independent, so integrate the complement and use positivity of its second diagonal entry to minimize in $V_\varepsilon$. This step includes the orthogonal complement and requires no normalization by a possibly vanishing direction. The same error estimates as in Lemma~\ref{lem:height_arrival} apply by taking tangents at the stated bounded minimizers; in particular no convergence in norm of the actual drift is needed.

For a matrix $C$ let $S(C,D)$ be the two-by-two matrix on $(1,v_*)$ obtained by minimizing $C/D$ in $x,d$. Write $S_l=S(C_0,D_0)$ and $S_r=S(C_5,D_5)$. Put $A_j=(6-j)C_j+jC_{j-1}$ and $B_j=(6-j)D_j+jD_{j-1}$ with zero-weight terms omitted. For $0\le j\le6$ set
\[
 T_j=S(A_j,B_j)-((6-j)D_jS_l+jD_{j-1}S_r)/B_j.
\]
Take $e$ to be the minimum of zero and $\min((T_j)_{11},(T_j)_{22})-|(T_j)_{12}|$ over these seven matrices. Each $T_j\succeq eI$ by diagonal dominance. Thus the cell average after minimizing in $x,d$ is bounded below in matrix order by $(S_l+S_r)/2+eI$. Indeed degree elevation and the convex combination argument of Lemma~\ref{lem:height_integral} apply first at fixed $(1,x,d,v_*)$; the resulting bound is independent of $x,d$.

Round each of the three entries down to a multiple of $10^{-10}$, then subtract another $10^{-10}$ from each diagonal. This is a lower bound in matrix order by the same diagonal-dominance test. Multiply by cell lengths and sum. The final lower matrices have bottom diagonal above $0.044476$ and $0.007818$, respectively; their scalar Schur complements exceed $-0.889550$ and $-0.889664$. The final-block cost is less than $0.000308$ and $Y(0)=0.000080$. The total signed margins, including $2G_e\delta_s k_s$, exceed $0.000392$ and $0.000278$, respectively.
\end{proof}

\subsection{Common projections in the two information estimates}

\begin{lemma}[Two estimates with a common predictor]\label{lem:height_joint}
In the notation of Theorem~\ref{thm:lower}, write $\Pi:=-2.61250457^2 V+4.65243517\eta$, $\lambda:=0.29671956$, $C:=9.21835$, and $T_0:=1+\mathcal H_2+\lambda(\mathcal H_4+\Pi)$. In adjusted units,
\[
 \mathcal H_2+2(T_0-C)\ge5.82725028+0.59190882d-o(1).
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:height} with $\chi:=0.02144$, $z:=0.83354$, and the following functions on sixteen equal blocks in units of $10^{-5}$:
{\scriptsize
\[
\setlength{\arraycolsep}{2pt}
\begin{array}{r|rrrrrrrr}
\gamma&16978&700&4154&3128&4038&6981&3066&10647\\
&7378&9591&8508&9402&10749&13399&16798&25964\\
k&1000000&74948&513387&214977&325942&228756&299912&247669\\
&234614&215348&200724&190619&179524&164294&147852&129524\\
K&24459&64117&50653&73701&81483&96485&43068&107414\\
&67167&76322&68897&71310&73979&78665&81614&96448\\
\omega&20931393&1131012&39759191&25311525&44826186&44323245&45000000&45000000\\
&45000000&45000000&45000000&45000000&45000000&45000000&45000000&45000000\\
\mu&15378&-4910&10240&7863&18199&16146&19494&41131\\
&38374&47815&43153&46630&48666&51288&49517&57201\\
r&55697&60985&62824&64441&65660&66639&67415&67980\\
&68541&68899&69285&69666&70033&70402&70773&71161\\
\eta_0&10337700&1307678&123770&555371&445843&439662&1342&495666\\
&222377&218112&177921&149347&107584&55903&10049&14471\\
\delta_0&-46634&2182&-168274&9631&2282&5534&-58221&-8773\\
&-5929&-3615&741&656&180&-331&-4420&-361\\
\theta_0&6667&-6361&-4878&-6024&-5037&-3755&5203&-1998\\
&-1723&-587&59&-1107&-4746&-12128&-23480&-38812\\
\zeta_0&4169&-1739&37098&-3625&-564&-764&60847&11434\\
&15501&17007&13188&15708&21807&27999&21267&8814\\
\psi&2892&547&6978&3757&7630&7003&10059&11343\\
&11881&12303&12791&13287&13367&12729&12079&12316
\end{array}
\]}
Use the degree bounds of Lemma~\ref{lem:height_degrees} and the last-block
charge of Lemma~\ref{lem:height_integral}. Retain the prefix squares in the proof of
Lemma~\ref{lem:height_arrival} before minimizing in $y$, so that both
calculations use the same prediction and the same coordinates $x,d$.

In adjusted units add the height calculation and twice the weighted calculation. For the latter use the time-dependent coefficient of Theorem~\ref{thm:test} and the corresponding lower bound $D_1^*>-0.92636$.
The two calculations use the same first coupling, as allowed by Lemma~\ref{lem:couple}. Only the refresh of the first output for the second input differs. In particular the first input and output, edge, drift, sign function, linear sign matrices $L,L_1$, energy $a_1=2w_1$, and both directions $(L\pm L_1)/2$ coincide. All finite meshes can be taken on a common refinement. The coefficient $x$ in the arrival formulas is the same projection of the linear input sum against the first output increment. If the unshifted drift coefficient is $d$ in direction $\varepsilon=\pm1$, the weighted formula uses $d+\varepsilon z_w b_w(t)$, where $z_w,b_w$ are the weighted $z,b^*_1$; this follows from the equality for the projection of $T'_j/\sqrt3$ in the proof of Lemma~\ref{lem:arrival}. Here $d$ denotes an arrival coordinate, not the divergence.

Lemma~\ref{lem:height_offset} gives the excess from the common prediction. By Lemma~\ref{lem:height_joint_integral} the combined terms at degree one are nonnegative up to $o(1)$. Lemmas~\ref{lem:height_degrees} and~\ref{lem:degrees} apply separately in the other degrees.
The mean squares are nonnegative. Since the divergence $d$ is nonnegative,
the bounds on $h_c,\tau$ in Lemma~\ref{lem:height} give the assertion.
\end{proof}

\begin{lemma}[The same prediction at later times]\label{lem:height_offset}
Use the notation of Lemma~\ref{lem:height_joint}. Put $b_w(t):=b_1^*(t)$ in the weighted test. Write $R_\varepsilon(t,x,d)$ for the objective before minimization in Lemma~\ref{lem:height_arrival} and $\Phi^w_\varepsilon$ for the weighted objective of Lemma~\ref{lem:arrival}. The joint minimum has an additional nonnegative term $E_\varepsilon(t,x,d)$ given below.
\end{lemma}
\begin{proof}
In fact the two calculations have another common projection. For each $v>t$ let $\ell_v$ be the coordinate of the projection of $F'(v)$ on this arrival in this direction, with the same normalization by $\sqrt{\Delta}$. It uses only the first input, and the two added linear terms in the definition of $Y_v^*$ do not change $F'(v)$ itself.
Group the prefix times by the same offset $s\in[0,1/16)$ as in the weighted calculation. Take $v_j=j/16+s$ and let $J=\{j:v_j>t\}$, omitting ties as in the weighted arrival proof. The formulas below use height parameters with subscript $h$ and weighted parameters with subscript $w$ when there is ambiguity. In the height calculation write $U_h(v)$ for $U$ from Lemma~\ref{lem:height_arrival}. Before minimizing in $y$ in the formula for $\Phi(v,d,U)$, put $y=\ell_v-U_h(v)$. The difference over the minimum is precisely
\[
 c_v(\ell_v-\ell_{h,v})^2,\qquad
 c_v=\eta_0+3/\omega_h+3\gamma_h k_h^2,\qquad
 \ell_{h,v}=\frac{\eta_0 U_h(v)-3\gamma_h k_h d-3\varepsilon z_h r_h(t)K_h}{c_v}.
\]
This follows by completing the square, since the linear term from the height shift is $6\varepsilon z_h r_h(t)K_h\ell_v$.

In the weighted calculation set $U_w(v)=f_v-\varepsilon g(t,v)$ in the notation of Lemma~\ref{lem:arrival}, so $y_v=\ell_v-U_w(v)$ for $v>t$. When $v<t$ keep the prescribed $y_v=B(v)x$. Put $d_w=d+\varepsilon z_w b_w(t)$,
\[
\begin{gathered}
 a_v=3\gamma_w k_w^2+\epsilon_w,\qquad b_v=3\gamma_w k_w,\qquad
 A=P_{JJ}+\operatorname{diag}(a_{v_j})_{j\in J},\\
 m_j=a_{v_j} f_{v_j}+b_{v_j}d_w+\sum_{l\notin J}P_{jl}B(v_l)x .
\end{gathered}
\]
Here $P$ is the positive definite sixteen-by-sixteen matrix of the weighted proof. The excess above the weighted offset minimum is
\[
 (\ell-\ell_w)^{\mathsf T}A(\ell-\ell_w),\qquad
 \ell_w=(U_w(v_j))_{j\in J}-A^{-1}m.
\]
Indeed the quadratic in the free coordinates $y$ has matrix $A$ and linear term $2m^{\mathsf T}y$. All occurrences of the two added linear predictors have thus been accounted for without identifying the different $y$ coordinates.

Set $C_h=\operatorname{diag}(c_{v_j})_{j\in J}$. Minimizing the sum of the height excess and twice the weighted excess over the common vector $\ell$ gives
\[
 E(s)=(\ell_h-\ell_w)^{\mathsf T}
 (C_h^{-1}+(2A)^{-1})^{-1}(\ell_h-\ell_w).
\]

For example, at the minimum $C_h(\ell_h-\ell)=2A(\ell-\ell_w)$, which gives the displayed value by substitution. Use $E=0$ on the empty suffix and let $E_\varepsilon(t,x,d)$ be its integral in $s$. This is a nonnegative quadratic form on $(1,x,d)$ and retains that property when the constant coordinate is zero.
The height integral can be grouped at the same offset because its prefix terms are diagonal. For each arrival the terms at $v<t$ are already fixed in both calculations; they produce no additional difference. Before taking the limit omit groups with a tie from both original squared projections, retaining all charges. Their integrated effect on the minimized coefficients vanishes since each such group has weight $O(\Delta)$, the number of blocks is fixed and all inverse matrices are bounded.

Use bridge tangents in each test at the shared minimizer, with that test's shift, and the antisymmetric tangent with the unshifted drift. The resulting sum is convex: in the height calculation this follows from the unminimized positive squares, and in the weighted one from the bridge-free test below. The value and gradient at the shared minimizer are unchanged. The orthogonal complement has nonnegative contribution by the same two arguments. The strict pivots below give bounded piecewise continuous minimizers, so both tangent arguments and the time limit apply unchanged, including for a direction of vanishing norm. When $a_1=o(1)$ neither arrival estimate is needed. The weighted and height tests use separate copies of the left-hand side with their stated multipliers; no reserve spent in one test is borrowed in the other.
\end{proof}

\begin{lemma}[The common arrival integral]\label{lem:height_joint_integral}
The first-degree contribution in Lemma~\ref{lem:height_joint} is nonnegative up to $o(1)$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:height_arrival}, \ref{lem:arrival} and~\ref{lem:height_offset}, the remaining first-degree coefficient per unit $a_1$ is at least the smaller over the signs of
\[
 \begin{aligned}
 &(D_1-C_{\rm lin})/2-0.000305+D_1^*-2(C_0+M(0))\\
 &+\int_0^{63/64}\min_{x,d}
 \{R_\varepsilon(t,x,d)+2\Phi^w_\varepsilon(t,x,d+\varepsilon z_w b_w(t))+E_\varepsilon(t,x,d)\} \d t .
 \end{aligned}
\]

For the rational verification, split at $j/64$ and both values of $\beta$. Use the one-sided formulas of each piece, with $h=1-t$, $D=I_w+W_w+P_{1,w}$, $H_w=hD$ and $C_w=Db_w$. Compute the uncorrected weighted numerator matrix $Q$ on $(1,x,d)$ representing $H_w^2\Phi_\varepsilon^w(t,hx/H_w,d/H_w)$ as in Lemma~\ref{lem:integral}. Interpolate in degree nine throughout, using fractions $j/9$ and the conversion in that lemma. For the cap use the same bridge-free pivots as there in this degree and take $0.81$ instead of $0.85$ times the least lower endpoint, still intersecting with the original admissible cap over the cell. Both pivots before the cap are strictly positive. Add $p_0 h^2D/2$ to the constant-$x$ entry and subtract $p_0 h^2$ from the $x^2$ entry. Use this corrected matrix and set
\[
 U=\begin{pmatrix}1&0&0\\0&D&0\\\varepsilon z_wh C_w&0&hD\end{pmatrix}.
\]
The joint numerator matrix is
$2U^{\mathsf T}QU+D^2 Q_h+H_w^2 Q_E$, with $Q_E$ the matrix of $E_\varepsilon(t,x,d)$, $Q_h$ the height matrix of $h^2R_\varepsilon(t,x,d)$, and common denominator $H_w^2$. This follows by substituting $Dx$ and $hD d+\varepsilon z_wh C_w$ into the weighted matrix. For $Q_E$ use the rank-one inverse formula of Lemma~\ref{lem:parameters}, since $A$ is diagonal minus ${\bf1}{\bf1}^{\mathsf T}/6$ in the weighted offset calculation. Equivalently, if $d_j=A_{jj}+1/6$, the matrix in $E(s)$ is
\[
 \operatorname{diag}(2d_j R_j)-\frac{2RR^{\mathsf T}}{6-\sum_j2/(c_{v_j}+2d_j)},\qquad R_j=\frac{c_{v_j}}{c_{v_j}+2d_j},
\]
by writing it as $C_h-C_h(C_h+2A)^{-1}C_h$. Both denominators are positive by positive definiteness.

Degree nine suffices even after the substitution. Indeed $H_w f_v$ has degree at most four: $H_w=hD$ has degree at most three, $hu=v-t$ for $u=(v-t)/(1-t)$, and $H_w g(t,v)$ has degree at most three. Also $H_w d_w=hDd+\varepsilon z_whC_w$ has degree at most three, and $H_w U_h(v)$ has degree at most four. On each of the two offset intervals cut at $t-\lfloor16t\rfloor/16$, the suffix matrices are constant; $H_w\ell_w,H_w\ell_h$ are affine in the offset and of degree at most four in $t$ even when evaluated at either endpoint or midpoint. Apply the exact three-point Simpson formula there. Squaring and multiplying by the length gives degree at most nine, for the weighted offset minimum as well as $H_w^2 E_\varepsilon$. The remaining weighted terms have degree at most eight by direct multiplication, and $D^2 Q_h$ has degree at most nine. Compute the degree-nine coefficients of the resulting numerator and denominator afresh. Bisect four times and apply Lemma~\ref{lem:integral}'s Bernstein lower sum with ten coefficients. One may use outward fixed-point arithmetic in units $10^{-60}$ starting with $\sqrt3$ enclosed by successive multiples of this unit. All denominator coefficients and both lower pivots are positive. Both integrals are greater than $0.07933$. Since $C_0<0.042272$ and $M(0)=0$, the smaller first-degree coefficient exceeds
\[
 1.88447/2-0.000305-0.92636-2(0.042272)+0.07933=0.010356.
\]
\end{proof}

\begin{lemma}[The combined two-step estimate]\label{lem:height_combined}
Put $\lambda_b:=0.32804414$, $C_b:=9.44860$, and
$T_{0,b}:=1+\mathcal H_2+\lambda_b(\mathcal H_4+\Pi)$ with $\Pi$ as in Lemma~\ref{lem:height_joint}. Write $M:=M_0$, $b:=\|M\|^2$, $N:=\E[M_1\mid X_0]$ as in Lemma~\ref{lem:height}. Then
\begin{align*}
 &\mathcal H_2+.22(T_{0,b}-C_b)\\
 &\quad\ge .89(5.84451+.56158974d)+.11(5.82725028+.59190882d)\\
 &\qquad+.000435+1.33632b+5.155\|N+j'M\|^2\\
 &\qquad+\frac{Q_d}2\|u_*+2P'm\|_{C_e}^2+.291\|Z\|^2-o(1),
\end{align*}
where $Q_d=.9696247$, $.1268<j'<.1269$, $1.39256685<P'<1.39258391$. Here $m,C_e$ are from Lemma~\ref{lem:height}, and $Z$ is defined in Lemma~\ref{lem:height_complement}.
\end{lemma}
\begin{proof}
Use the three calculations of Lemma~\ref{lem:height_separate}, the two-step part of Lemma~\ref{lem:height_joint} and Theorem~\ref{thm:test}, with multipliers $.89,.11,.22$, respectively. We call them the first, second and weighted calculations and distinguish their parameters by subscripts $s,h,w$ when needed. Use the first and weighted data of Lemmas~\ref{lem:height_first_data} and~\ref{lem:height_weighted_data}, respectively, leaving the second data unchanged. Add the calculations before projecting the edge terms or minimizing the first-degree expressions. Fix a common initial row correction and first coupling on a common refinement in all three tests. Conditional on the edge the same first output is used; only its refresh and subsequent moves may differ. As in Lemma~\ref{lem:height_joint}, $L,L_1,X_i^*,F_i$ are common, where $F_i$ is the matrix for the unshifted drift difference. In particular refresh multipliers in the nonlinear arrivals have no effect on these four objects.

Lemma~\ref{lem:height_shared_edge} gives the common edge projection, including the contribution $.000080$ in the first calculation. Lemmas~\ref{lem:height_weighted_matrix} and~\ref{lem:height_shared_offset} give the quadratic form on the common coordinates. By Lemmas~\ref{lem:height_temporal} and~\ref{lem:height_spectral}, it contributes at least $.00685a_1-o(1)$ after integration. Apply Lemma~\ref{lem:height_neighbor} to the means and Lemma~\ref{lem:height_complement} to the last projection and the term $.00685a_1$. This gives the assertion since $.89+.11=1$. If $a_1=o(1)$, no positive linear contribution is needed: the term $.00685a_1$ is itself $o(1)$. Use the same edge projections and mean terms, and omit the nonnegative linear output squares with their vanishing linear charges. The higher-degree calculation still applies by Lemma~\ref{lem:height_nonlinear}.
\end{proof}

\begin{lemma}[The first two-step calculation]\label{lem:height_first_data}
In Lemma~\ref{lem:height_combined}, the first calculation before the edge projection has intercept greater than $5.84443$, coefficient of $d$ greater than $.561594$, and first-degree coefficient at least $.808374$ before the arrival integral.
\end{lemma}
\begin{proof}
Put $z=.837473,\ \delta_s=0$. Apply Lemmas~\ref{lem:height_scalar}--\ref{lem:height_nonlinear} with the following rows in millionths in order $\gamma,k,K,\omega,\mu,r,\eta_0,\delta_0,\theta_0,\zeta_0,\psi,\chi,\delta_K,\delta_k,\lambda$; append zero to $\delta_K,\delta_k$ and one to $\lambda$ in actual units before normalizing $\lambda$ to mean one.
{\scriptsize
\[
\setlength{\arraycolsep}{2pt}
\begin{array}{r|rrrrrrrr}
\gamma&152115&580515&68365&300595&63200&57146&27624&38272\\
&28250&31374&33088&38477&39583&40064&79660&201044\\
k&1352609&235672&1972963&144785&927805&1558178&1876864&1628511\\
&1562584&1374671&1399403&1333566&1296779&1183578&501764&1454214\\
K&520111&966219&722325&221349&264526&379598&211489&242195\\
&164982&156126&162294&175295&170067&153531&128922&809540\\
\omega&208789853&36360680&380030041&236393519&406556940&405737068&406929716&412943587\\
&415513611&419336487&422776475&427076497&431834462&437032113&442043018&446725059\\
\mu&261250&25818&386644&709857&368557&433928&233069&316366\\
&226212&229934&199893&215177&178353&151856&463436&234207\\
r&532542&591356&625508&649022&666429&680888&693229&703391\\
&709825&714950&719927&724833&729690&734621&739904&745218\\
\eta_0&18380716&4094139&973566&692106&478766&376186&158856&201050\\
&131134&128522&121890&144734&156070&166890&209642&1239113\\
\delta_0&-5575&-36014&-151895&-8736&-120642&12629&-428925&-137763\\
&-376761&-560448&-384899&-840644&-1037705&-1071735&-522102&-31362\\
\theta_0&62675&-56882&-46940&-52845&-42187&-23840&235518&3439\\
&5975&15963&15846&9938&-4861&-29548&-45175&-139271\\
\zeta_0&46999&23398&433443&135811&438450&1026333&1464565&1479723\\
&1679945&1759517&1989394&1815574&1624639&1314234&765052&24968\\
\psi&65722&62990&74517&67883&74960&79820&82235&82785\\
&82913&82032&80283&80681&79418&78881&78509&76573\\
\chi&61360&74275&60913&47726&36947&27595&19977&14286\\
&12200&11068&9666&7956&6168&4221&2495&910\\
\delta_K&24235&-506151&371&484200&473831&383171&552142&501370\\
&537271&514655&497103&465236&519401&421613&892219\\
\delta_k&903&1304836&136060&1267927&1179354&441172&607837&665599\\
&1014088&1492869&1285463&1847862&2157343&2530920&3133526\\
\lambda&879715&911310&929897&942423&951704&959650&966695&972609\\
&976487&979633&982691&985774&988948&992302&996217
\end{array}
\]}

The nine rows in the order of Lemma~\ref{lem:height_reverse}, with its conventions at the final block, are in millionths:
{\scriptsize
\[
\setlength{\arraycolsep}{2pt}
\begin{array}{r|rrrrrrrr}
U&201701&0&0&0&0&15935&318300&532537\\
&519606&496919&392547&213672&114542&52481&164977\\
R_*&2443665&3692273&4084447&3984608&3656803&3250460&2889958&2415981\\
&1986299&1667829&1341551&919446&484636&116215\\
Y&80&10383&11318&15403&17895&18174&17203&16135\\
&15332&10657&9552&8102&7076&8065&8128&9140\\
b_++b_-&0&0&0&0&0&0&0&0\\
&0&0&0&0&0&0&0\\
b_+-b_-&1467555&1541737&1385308&1225842&1074337&934097&829607&757994\\
&726197&714171&714653&725184&740515&758849&763627\\
r_*&18907&73902&29440&34276&14355&21691&20114&19830\\
&19814&18491&18558&17351&17193&16558&14028\\
\lambda_J&594953&1301&3906&0&0&0&0&0\\
&0&0&0&0&0&0&0\\
\eta_J&1010423&715975&662522&438481&343579&334174&324484&272195\\
&228496&186147&160541&147818&128006&99405&71265\\
r_J&96746&69483&71657&44494&37905&30906&34612&15586\\
&13567&9673&8003&6698&5103&2590&583
\end{array}
\]}

Use the same tests as in Lemmas~\ref{lem:height_charge} and~\ref{lem:height_nonlinear}, in particular the mesh $1/1536$ cut also at the new $\beta$. We have $V'>.05399$. The intercept exceeds $5.84443$, with $\tau>.561594$. The degree-one comparison exceeds $1.61752$, the other fourteen comparisons exceed $.00107$, the suffix comparisons are positive, the extra upper-degree charge is below $.000057$, and the last-block cost is below $.000306$. We have $2G_e\delta_s k_s=0$. Thus the coefficient is at least $1.61752/2-.000306-.000080=.808374$.
\end{proof}

\begin{lemma}[The weighted coefficients]\label{lem:height_weighted_data}
In Lemma~\ref{lem:height_combined} the weighted intercept exceeds $9.44860$ and the degree-one coefficient before the arrival integral exceeds $-1.35638$ per $w_1$. Each higher degree pays the charge in Lemma~\ref{lem:edge_matrix}.
\end{lemma}
\begin{proof}
Use Theorem~\ref{thm:test} and Lemma~\ref{lem:parameters} with the following parameters. Keep $Z,\epsilon_j$ unchanged and take
\[
\begin{gathered}
 \lambda_b=.32804414,\quad x=3.53989559,\quad \theta=.53482305,\\
 z=.85999074,\quad \xi=.61485133,\quad\nu=.08814958.
\end{gathered}
\]
Use $\lambda_b$ in place of $\lambda$ throughout this weighted lower calculation, including the degree tests, the bridge and full-drift coefficients and the weighted mean row. This is valid since the scalar and planar estimates are combined with arbitrary positive multipliers and their subsequent inequalities are verified below. The count, tensor and direction comparisons continue to use $\lambda$.

Use linear interpolation without rounding through indices $0,3,7,11,15$ in units of $10^{-6}$. In the following list $K^{(0)}$ precedes the addition of $.007\mathbf 1_{j\ge1}$ and $\tau_0$ precedes multiplication by $1.0025$.
\[
\begin{array}{r|rrrrr}
 r&603906&657029&710648&748682&801068\\
 \gamma_0&315656&173073&297942&710097&801157\\
 k&121435&913974&938349&797739&1156326\\
 A'&2840834&1910424&1428545&1142008&1069387\\
 \alpha&212737&191183&174810&168274&173437\\
 \delta&335543&281631&241445&214503&190452\\
 \omega&221647&279765&334736&361139&332125\\
 y&371724&760802&1066995&1265703&1307584\\
 \sigma&100&74739&85113&90553&83499\\
 K^{(0)}&799030&811353&672655&978477&1073739\\
 \zeta&-609428&-262651&-201915&18369&1041417\\
 \chi&53610&46556&6041&7192&1607\\
 \psi&49806&55430&66938&67029&109021\\
 \pi&3633&9621&32826&71479&129500\\
 \ell&-497&-12978&-31803&-52927&-74638\\
 f_1&10405&12010&20338&30817&48584\\
 \varphi&-1013738&-1104134&-1235296&-1333692&-1089505\\
 \kappa&2167137&6454399&10766602&14316175&18692486\\
 \tau_0&906353&732649&475557&186569&5562\\
 p&3622076&1440017&325767&377244&1237740\\
 e&458518&420943&258018&-306948&-910112\\
 h&-1092&1368&7264&2139&-957\\
 A&-185941&-300679&-427533&-408672&-172373\\
 B&-1707&63639&303711&476846&378104\\
 C&139828&111776&-34102&-306609&-589528
\end{array}
\]
All symbols in this array refer to Lemma~\ref{lem:parameters}. In particular $\alpha,\delta$ are nonnegative block coefficients, as allowed in the reversed quadratic form. Reconstruct $s,\gamma,\mu$ as there. Using the same five-knot interpolation and units also take
\[
 \begin{array}{r|rrrrr}
 b'&445739&471274&215287&162652&597777\\
 d'&-34865&-22477&62072&105357&-119582\\
 v'&-3097&-5148&-3141&458&13978
 \end{array}
\]
For the first linear predictor add $d'_j$ to $f_j$ before orthogonalizing against $m$ and normalizing. The proof uses only the normalization and the cancellation of the neighbor mean. Use $\vartheta=1+(r-\rho)/(2z)+v'-\bar v'$ in the time-dependent information test. Its mean is one and it is strictly positive. Set $M$ by linear interpolation on the knots $i/32$, $i=0,4,8,12,16,20,22,24,28,32$, through
\[
 10^{-6}(0,12383,11988,7290,3207,32,2554,7425,0,565).
\]
This is nonnegative throughout the range required by Lemma~\ref{lem:prefix_output}. In the common payment set
\[
 D_i=p_i+(b'_i)^2+2b'_i\sum_{j>i}b'_j,\qquad P=\operatorname{diag}(D_i)-b'(b')^\top .
\]
Thus $P_{ii}+2\sum_{j>i}P_{ij}=p_i$ as required. We have $D_i>0$ and $\sum_i(b'_i)^2/D_i<.881$, so $P\succ0$ by weighted Cauchy--Schwarz. Use this same matrix for all calculations, including the common prefix and edge projections. In particular for every relevant suffix, the inverse of a matrix $D-b'(b')^\top$ is
\[
 D^{-1}+D^{-1}b'(b')^\top D^{-1}/(1-(b')^\top D^{-1}b')
\]

with $D$ the corresponding positive diagonal and $b'$ restricted to this suffix, by direct multiplication. Positive diagonal additions in the prefix costs preserve this formula with the enlarged diagonal.

For clarity, the following numerical checks use the same outward interval rules as Lemma~\ref{lem:height_joint_integral}, at precision $10^{-60}$, except for the prescribed rounding of $s$. We have $\rho=22694807/32000000$, $.5063<\beta<.5064$ and $0<\vartheta<1.1$. Substitution gives the block parameter inequalities on $A'C'-(D')^2,a,c,d,A_0,\ell_1,\epsilon$, the rounding surplus and $W_*$ without change. Here $\gamma>.16$ and $.35<s+\gamma<1.3333$. The bound involving $B_\kappa,G_\tau$ exceeds $.00025$. The weighted checks give
\[
 \begin{gathered}
 H_*-B_0>9.44860,\qquad B_2<.222,\qquad
 V''>.29173,\quad 1.398<V'<1.399,\quad U>4.14499,\\
 G_w>.60631,\quad .7928<\alpha_w<.7929,\quad g_w>.333,\qquad
 C_0+M(0)<.116825.
 \end{gathered}
\]
Here $H_*$ denotes the weighted intercept before subtraction of the common payment $B_0$. Use $c_*=.29140535$ and $t=.0002$ in the common payment. The block conditions for the two-row elimination are not required in the blended calculation.

Use the same degree tests with $\vartheta$, in particular $1360,584$ subintervals per block for degrees one and two, $48$ for seven through fifteen, and $16$ for the other degrees through six. The results are
\[
 D_1^*>-1.35638,\qquad
 D_i^*-3(i+1)G_w(k_i^*)^2>.0047\quad(2\le i\le15).
\]
For $16\le i<160$ the integrated bound gives a difference above $.083$. The use of the minimized loss through degree fifteen instead of twelve is valid since the degree formula is obtained by a separate square completion for each fixed degree. The previous estimates for $i\ge160$ hold with $.535$ replaced by $.57$, $1.025$ by $1.1$, $.177$ by $.16$, using $T_*>-5$ everywhere, $T_*>3.25$ on the last block and hence $[T_*]_i>3.25-8.25(15/16)^{i+1}$, with $|K-\vartheta k|<.70$, $0<R<.205$, $|q_1-2\rho kR|<.40$ and $|K+q_0-k\mu-pe/(3z)|<.748$. The lower bound for $D_i^*$ still exceeds $.055$ and $3G_w(16\max_j|\omega_j k_j|)^2/161<.027$.
\end{proof}

\begin{lemma}[Orthogonal projections on the first edge]\label{lem:height_shared_edge}
For the estimates of Lemma~\ref{lem:height_combined} we may retain both the weighted edge projection of Lemma~\ref{lem:edge_matrix} and the regression at the first edge with parameters given below. A further orthogonal projection increases the first intercept to $5.84451$.
\end{lemma}
\begin{proof}
In this paragraph put $f=11/89$ and divide the blended estimate by $.89$, so the three coefficients are $1,f,2f$. All contributions below are in these units. Write $T=U_0/(\sqrt3t_0)$, $S=S_0-M_0$, $D=M_1-N$, $W=LU_0$ and $P_v=\E[F'(v)\mid\mathcal X]$ as in Lemma~\ref{lem:height_edge}. All five objects are common. In particular conditioning on the first input and the edge does not depend on the refresh. Write $\bar P_j$ for the average of $P_v$ on block $j$ and $\bar v_j=(2j+1)/32$.

For the two heights take the four edge projections used in Lemma~\ref{lem:height_edge}. In the second height use zero for $\delta_K,\delta_k$; its fourth projection is available by the completion that retained $V'u$. No part of this projection was spent in the recovered mean. For either height use its own $m,q,\epsilon,d_0,\ell,V'$ and form the following vector of length 49 with entries in the edge Hilbert space:
\[
 (
 T-(1+\psi)S+\epsilon W+k\bar P+mD,\
 \bar P+\bar q W,\
 \bar P,\
 D+d_0 W+\sum_j \frac{3z\ell_j}{16V'}\bar P_j
 ),
\]
where $\epsilon_j=\bar v_j\delta_{k,j}$, $\bar q_j=\bar v_j(\delta_{0,j}-1)+(1-\bar v_j)\zeta_{0,j}$, and in the first three rows all operations are entrywise. With $\Gamma_i=\operatorname{diag}(3\gamma,\eta_0,3/\omega,16V')$ its squared norm with matrix $\Gamma_i/16$ is paid by the four squares, by averaging over each block. This is the same conditional projection and averaging calculation for both heights. All errors vanish as in that calculation.

For the weighted estimate, in Lemma~\ref{lem:mean_payment} write $p,P,h,e,A,B$ for its parameters, and set
\[
 h'=P^{-1}(p h),\qquad e'=P^{-1}(p e),\qquad
 q'_j=\bar v_j(A_j-1)+(1-\bar v_j)B_j.
\]
Here products of two vectors inside parentheses are entrywise. The linear part of $Y_v^*$ has edge mean $(q'_j+\bar v_j)W$ after block averaging, since the tilt integrates to zero. The residual part has average $\bar P_j-\bar v_j W$. Subtracting the tangent in Lemma~\ref{lem:mean_payment} leaves a square in the edge space. After averaging the common offset this contributes at least the $P/16$ squared norm of $\bar P+q'W-h'S+e'D$. The output projections were taken in an orthogonal space and are unaffected. The two edge means of the squares in $\mathcal D$ are computed as in the first height since the two centered auxiliary tests have zero edge means. Thus in addition to the height vectors we have the following vector of length 48, using the weighted parameters:
\[
 (
 T-(1+\psi)S+k\bar P+mD,\
 \bar P,\
 \bar P+q'W-h'S+e'D
 ),\qquad
 \Gamma_w=\operatorname{diag}(3\gamma,\epsilon,P).
\]
Here $\epsilon$ is the row of positive coefficients in the second square of $\mathcal D$, $m=z\mu/\gamma$, and the squared norm uses $\Gamma_w/16$. The weighted mixed-degree payment has already been made; we do not use its remainder here.

Concatenate the three vectors as
\[
 \mathcal V=aT-bS+cW+dD+\sum_{j=0}^{15}l_j\bar P_j,\qquad
 \Gamma=\operatorname{diag}(\Gamma_s,f\Gamma_h,2f\Gamma_w).
\]
Reserve the direction used by Lemma~\ref{lem:edge_matrix}. Specifically put $r=0$ except on the first weighted row, on which $r_j=\omega_j/(3\gamma_j)$, with the normalized weights $\omega_j$ of that lemma. Project $b-c$ orthogonally off the span of $d,r,l_0,\ldots,l_{15}$ in the inner product with matrix $\Gamma$; denote the result by $p_*$. Set
\[
 \pi=\Gamma p_* /(a^\top\Gamma p_*),\qquad
 G_e=(16\pi^\top\Gamma^{-1}\pi)^{-1},\qquad
 A_0=\pi^\top(b-c),\quad g_0=\pi^\top c/A_0.
\]
The eighteen projection pivots and the normalizing denominator are positive by substitution. Since $\pi^\top r=0$, the scalar coefficient tests $\pi$ and $\Gamma r$ are orthogonal for the inverse matrix. The projection on $\Gamma r$ contributes exactly $2f$ times the usual weighted edge projection before applying Lemma~\ref{lem:edge_matrix}: this is Cauchy--Schwarz with the same constant block weights, so averaging did not lose this test. The other projection gives
\[
 G_e\|T-A_0(1+g_0)S+A_0 g_0 W\|^2 ,
\]
since $\pi^\top d=\pi^\top l_j=0$. Assign this term wholly to the first height and retain the weighted projection with its previous multiplier. Multiplying back by $.89$ gives the original coefficients. Thus only the first height's edge constants change; the mean, higher-degree and output calculations continue to use their own parameters.

Put $A=A_0$, $g=g_0$ as the shift is zero. In this calculation change only the following step of the spectral regression. Put $u_*=.075$, $K_0=A/a_0$,
\[
 G_*=G_eK_0^2(1-g^2u_*^2),\qquad
 \Lambda=G_eK_0^2(1+2g+g^2u_*(2-u_*)).
\]
For every eigenvalue $0<c\le1$ we have
\[
 G_eK_0^2\frac{(1+g(1-c))^2}c
 =G_*+\Lambda\frac{1-c}c+
 G_eK_0^2\frac{g^2(1-c-u_*)^2}c .
\]
Thus the same regression supplies $G_*\|Z\|^2+\Lambda\|Z\|^2_{(I-C)C^+}$, without requiring $g\ge-1/2$. Both matrices still kill the kernel of $C$. Here $Z=V_s-a_0L$, $a_0=.971$ and $V_s$ is $V$ from Lemma~\ref{lem:height_edge} with the present $A,g$. Use $G_*$ in place of $G_eK_0^2$ in $E_j$ and the corresponding budget, and the new $\Lambda$ in the definition of $J_j$. The Gram pivots are positive and
\[
\begin{gathered}
 2.20609<A<2.20612,\qquad -.51686<g<-.51684,\\
 G_eK_0^2>.39136,\qquad (1+g)K_0>1.09769,\qquad \Lambda>.00189 .
\end{gathered}
\]

Keep all the notation of this calculation. Let $e$ be the residual after projecting $a$ onto
\[
 \operatorname{span}(d,r,l_0,\ldots,l_{15},b-c,b)
\]
in the inner product with matrix $\Gamma$. In particular $e$ is orthogonal to both $r$ and $p_*$. The projection of $\mathcal V$ on the additional direction $e$ is exactly $eT$: the other coefficient columns are orthogonal to $e$, and the projection of $a$ is $e$. Compute the twenty pivots of the Gram matrix in the stated order and use its Schur complement on appending $a$; with the data of Lemmas~\ref{lem:height_first_data} and~\ref{lem:height_weighted_data} rational substitution gives positive pivots and
\[
 e^\top\Gamma e/16>.000080 .
\]
The scalar score gives $\langle T,S\rangle=1+o(1)$, while the centered sign has $\|S\|^2\le1+o(1)$. Hence $\|T\|^2\ge 2\langle T,S\rangle-\|S\|^2\ge1-o(1)$. The extra projection adds at least $.000080-o(1)$ to the first height intercept before multiplication by $.89$, with no change to any of the mean or degree estimates. Thus an intercept greater than $5.84443$ before this projection gives one greater than $5.84451$ after it.
\end{proof}

\begin{lemma}[The weighted edge matrix]\label{lem:height_weighted_matrix}
In the weighted calculation of Lemma~\ref{lem:height_combined} omit $N_\varepsilon$ in Lemma~\ref{lem:arrival}. Use instead the following additional terms per weighted copy in coordinates $1,x,d,v_*$ for the matrices $L_\varepsilon,X_\varepsilon,F_\varepsilon,V_{w,\varepsilon}$:
\[
\begin{aligned}
 &E\alpha_w^2+Bv_*^2-2\alpha_w E v_*+(U+\varepsilon R) d v_*+
 Q(2r_*v_*-r_*^2)(1-x)\\
 &+J\{-2\eta_J x v_*+(2\alpha_w\eta_J-\eta_J^2+2r_J\eta_J^2)x-\eta_J^2r_J^2\}\\
 &+3(1+\lambda_b)t(1-t)\{-4g_\varepsilon b_\varepsilon d v_*-(2+\varepsilon/2)b_\varepsilon^2v_*^2\},\\
 &g_\varepsilon=1-\frac{4+\varepsilon}{6}(1+\chi(t)).
\end{aligned}
\]
\end{lemma}
\begin{proof}
Keep Lemma~\ref{lem:edge_matrix} with its $\alpha_w,G_w,g_w,V_w$. Here $V_w$ is the weighted edge matrix, $\alpha_w$ the coefficient of $L$ there, and $g_w=k_1^*/\alpha_w$. By Lemma~\ref{lem:height_weighted_data}, $G_w>.60631$ and $g_w>.333$. The higher-degree charge in that lemma is unchanged. Omit the two-row elimination of Lemma~\ref{lem:minimum}, including its cap and the last-block covariance test. Start instead with the formula of Lemma~\ref{lem:arrival} before those tests: retain the minimized offset quadratic of the two prefix squares and the $P$ form, both bridge contributions, the rate square, and $M x^2-(1-t)M'x$ with $M$ from Lemma~\ref{lem:height_weighted_data}. As usual the weighted drift coordinate is $d+\varepsilon z_w b_1^*(t)$.

Apply Lemmas~\ref{lem:height_reverse}, \ref{lem:height_curvature} and~\ref{lem:height_drift} with $V=V_w$, $a_0=\alpha_w$, $K_0=\widehat K=\kappa_0=1$, $g=g_w$, $q'=4(1+\lambda_b)/3$ and the weighted $\chi$ row. Use $D=0$, omitting $Y,Y'$ since $M$ already supplies this reserve. All occurrences of $d$ here use the unshifted drift. The rows $U$, negatives of the partial sums of $R$, $b_++b_-$, $b_+-b_-$, $r_*,\lambda_J,\eta_J,r_J$ are in millionths with the same zero and partial-sum conventions:
{\scriptsize
\[
\setlength{\arraycolsep}{2pt}
\begin{array}{r|rrrrrrrr}
U&23042&0&247182&224264&226523&190472&0&120913\\
&465440&202299&0&0&315799&265432&128855\\
R_*&2567901&4802409&6738702&7999682&8508903&8258783&7201463&5696469\\
&4337085&3070788&1875744&906326&433371&165832\\
b_++b_-&0&0&0&0&0&0&0&0\\
&0&0&0&0&0&0&0\\
b_+-b_-&468859&558242&542038&564013&585722&608161&638433&643916\\
&623084&629318&640560&637808&578705&558689&541972\\
r_*&173508&-977811&76192&77422&76095&75121&519795&81388\\
&115185&91223&-139234&-23733&91583&84448&71400\\
\lambda_J&1427060&456860&3047042&3200209&3377632&3344063&3225172&3015441\\
&0&1844213&1086927&350486&21653&187049&0\\
\eta_J&284621&787173&225941&238841&245795&259594&285479&308598\\
&-338491&388722&557571&1041479&-1330213&-1835371&-1619275\\
r_J&31283&4725&60353&60285&63570&64530&60761&60560\\
&-1949192&46556&25852&8648&7724&11056&1894
\end{array}
\]}
On the first fifteen blocks put
\[
\begin{gathered}
 E_j=.60631(16/15),\quad B_j=E_j+U_j-.00001,\quad
 Q_j=U_j(16/(16-j)-1),\\
 J_j=1.33(.60631)\frac{\lambda_{J,j}(15-j)}{16(\bar\lambda_J+.00001)}.
\end{gathered}
\]
Set these values to zero on block 15. To check applicability, in the forward regression proof $K_0(1+g_w)=1+g_w>1=\kappa_0$, and $Q_j\ge0$. The reversed pairing applies by the partial sums. The curvature budget is valid since $\sum_{j=0}^{14}J_j/(15-j)<(1+2g_w-1/3)G_w$. Further $\bar E<G_w$, $\bar B<\bar E+\bar U$ and $b_+\ge |b_-|$. The full-drift weight $9q'/4$ is precisely $3(1+\lambda_b)$ in these units. These verifications give the displayed lower form by the same three arguments; in particular this changes no term in the independent weighted bound.
\end{proof}

\begin{lemma}[The common output at a given time]\label{lem:height_shared_offset}
In Lemma~\ref{lem:height_combined} both two-step calculations may be combined with the weighted calculation before the minimization of Lemma~\ref{lem:height_offset}. Use the corrected excess specified below, with multiplier $.11$.
\end{lemma}
\begin{proof}
Write $s,h,w$ as subscripts for the first height, second height and weighted calculation, with relative coefficients $89/11,1,2$ when the factor $.11$ is placed outside. At this stage keep the matrix variables $L_\varepsilon,X_\varepsilon,F_\varepsilon$ in the whole sign space, with scalar notation $1,x,d$ meaning that every quadratic form is homogenized. Group the prefix times $v>t$ at equal offsets as in Lemma~\ref{lem:height_offset}. The conditional prediction $F'(v)$ is the same in all three tests. In particular its projection $\ell_v$ on the output increment arriving at $t$ is common. At each of these times the first height calculation has excess over its separate minimum
\[
\begin{gathered}
 c_{s,v}(\ell_v-\ell_{s,v})^2,\qquad
 c_{s,v}=\eta_0+3/\omega+3\gamma k^2,\\
 \ell_{s,v}=(\eta_0 U_s-3\gamma k(d+\delta_k(1-u+ux))-3\varepsilon z r(t) K)/c_{s,v}.
\end{gathered}
\]
These parameters are those of the first height, $u=(v-t)/(1-t)$ and $U_s$ is $U$ from Lemma~\ref{lem:height_arrival}. Indeed the $\delta_k$ adjustment shifts $d$ only in the first prefix square; the mixed term with $\delta_K$ does not involve $\ell_v$. The formula follows by completing the square. For the second height take its original $c_{h,v},\ell_{h,v}$, i.e. the same rule without $\delta_k$ and using the second parameters.

Replace $c_{h,v}$ and $\ell_{h,v}$ in the joint arrival excess by
\[
 c'_v=c_{h,v}+89c_{s,v}/11,\qquad
 \ell'_v=(c_{h,v}\ell_{h,v}+89c_{s,v}\ell_{s,v}/11)/c'_v.
\]
Also add to that excess the sum over this offset group of
\[
 \frac{89c_{s,v}c_{h,v}}{11c'_v}(\ell_{s,v}-\ell_{h,v})^2.
\]
Integrate in the offset. This is exactly the minimum of the sum of the three excesses: complete the two diagonal squares first, then minimize with the weighted square by the joint arrival formula. Thus the first height retains only its minimum in $\ell_v$ and this new excess belongs wholly to the joint expression. There is no alteration of the projections at $v<t$ or of the nonlinear arrivals. Groups containing a tie can be omitted from the squared projections as before.

For a suffix $J$ let $d_j=A_{jj}+(b'_j)^2$, with $A$ the updated weighted suffix matrix. If $C_h=\operatorname{diag}(c_j)$ denotes the combined height coefficients after merging the two heights, put $R_j=c_j/(c_j+2d_j)$. Then the matrix in the common minimization is
\[
\begin{gathered}
 C_h-C_h(C_h+2A)^{-1}C_h\\
 =\operatorname{diag}(2d_jR_j)-
 \frac{2(b'_jR_j)_j(b'_jR_j)_j^\top}
 {1-2\sum_{j\in J}(b'_j)^2/(c_j+2d_j)} .
\end{gathered}
\]
The off-suffix sum in $m_j$ is now $-b'_j\sum_{i\notin J} b'_i B(v_i)x$. Both substitutions follow directly from $P_{ij}=-b'_i b'_j$ for $i\ne j$. The payment identity uses no condition on $P$ beyond positivity and its stated row sums. Since this changes only the refresh and the numerical tests, the first coupling and its common projections are preserved. The refreshed inputs at each later step still have the standard Gaussian law and give the same vertex path law as before.
\end{proof}

\begin{lemma}[A joint calculation in two variables]\label{lem:height_temporal}
In the calculation of Lemma~\ref{lem:height_combined} the first-degree terms, before using the spectral remainder in Lemma~\ref{lem:height_shared_edge}, are bounded below by the sum of the two forms $M_\varepsilon$ on $L_\varepsilon,V_{s,\varepsilon},V_{w,\varepsilon}$ described below, up to $o(1)$.
\end{lemma}
\begin{proof}
Use the form of Lemma~\ref{lem:height_matrix} before minimizing for the first calculation, with the data of Lemma~\ref{lem:height_first_data} and the new regression of Lemma~\ref{lem:height_shared_edge}. For the second calculation plus twice the weighted one use the integrand of Lemma~\ref{lem:height_joint_integral}, with the data of Lemma~\ref{lem:height_weighted_data}, the additional terms of Lemma~\ref{lem:height_weighted_matrix} in each weighted copy instead of $N_\varepsilon$, and the excess of Lemma~\ref{lem:height_shared_offset}. Use $d+\varepsilon z_w b_w(t)$ in the shifted weighted terms and $d$ in the additional terms. Keep the two edge matrices $V_s,V_w$ in the first and weighted calculations. The two first- and joint-height integrals have the same variables $X_i^*,F_i$ at a given arrival. In each sign, use the ordered coordinates $L,X_i^*,F_i,V_s,V_w$. Insert the two quadratic forms on indices $0,1,2,3$ and $0,1,2,4$, respectively, adding them with multipliers $.89,.11$ before minimizing.  The bridge and antisymmetric tangents can now be taken at the minimizers in the two common variables, which are bounded linear combinations of $L,V_s,V_w$ and their reversals. The remaining quadratic in the two free coordinates is positive semidefinite by the sum-of-squares justification in the earlier arguments. This gives an integrated matrix of order three on $L,V_s,V_w$ in each sign.

In particular, while taking these tangents we fix the actual $L,V_s,V_w$ and minimize only in the other two variables. The positive pivots below ensure the coefficients are bounded and piecewise continuous. The bridge-free Hessian is nonnegative since the two prefix estimates come from squares with nonnegative weights, as does the excess, and the remaining contributions in Lemmas~\ref{lem:height_reverse}, \ref{lem:height_curvature}, \ref{lem:height_drift} and~\ref{lem:height_weighted_matrix} are affine in $X,F$. Thus tangency preserves the minimum. This argument applies to the entire Hilbert space, without choosing normalized directions.

Use the cuts $j/64$ together with all three values of $\beta$. Use the one-sided coefficients of each cell, with $H_w$ of Lemma~\ref{lem:height_joint_integral}. Use the degree-nine rule on the common denominator $H_w^2$; that is, multiply the order-four first-height numerator with denominator $(1-t)^2$ by the square of $H_w/(1-t)$. This preserves the degree bound by the degree-five first-height formula and the quadratic bound on $H_w/(1-t)$. Bisect three times. Eliminate the two common variables and use the degree-ten interpolation error as in Lemma~\ref{lem:height_matrix}, now taking for each of the three rows the diagonal minus the sum of the absolute values of the other two entries. For clarity, the degree-one term independent of the time integrals in the first calculation is at least $1.61752/2-.000306-.000080=.808374$. Include the first-degree coefficient $.89(.808374)-.11(.64810)$ on the top diagonal before the final two-dimensional Schur test.
Indeed the new weighted terms multiply by $H_w^2$ without further substitution, and $H_w(1-u+ux)$ has degree at most four at each offset endpoint or midpoint. Interpolate at $j/9$, $0\le j\le9$ in cell coordinates and use the degree-nine coefficients with three bisections by adjacent averaging. For the lower sum of Lemma~\ref{lem:height_matrix} use $10-j,j$ instead of $6-j,j$ for the two weights (that is, combine indices $j,j-1$ with weights $10-j,j$). Use outward interval arithmetic in units of $10^{-60}$, taking lower diagonal endpoints and upper absolute off-diagonal endpoints in the error. All denominators and both pivots in $x,d$ are positive. The nonintegral term from the second and weighted calculations, before multiplication by $.11$, uses
\[
 1.88447/2-.000305-1.35638-2(.116825)=-.648100 .
\]
\end{proof}

\begin{lemma}[Two functions of the same covariance]\label{lem:height_spectral}
With $M_\varepsilon$ from Lemma~\ref{lem:height_temporal}, the two integrals with their constant terms and the unused first regression energy contribute at least $.00685a_1-o(1)$.
\end{lemma}
\begin{proof}
The two edge matrices are functions of the same conditional second moment $C$. In particular
\[
 .82 V_s\preceq V_w\preceq 2.28 V_s.
\]
Indeed the ratio on the positive spectrum is
$(A/.971)(1+g(1-c))/(1+g_w(1-c))$, increasing from more than $.82$ to less than $2.28$ by the parameter bounds. Put
\[
 B_0=(2.28V_s-V_w)/1.46,\qquad B_1=(V_w-.82V_s)/1.46 .
\]
Both are positive semidefinite, so their mutual pairing and each pairing with their own reversal are nonnegative. The comparison $.82 V_s\preceq V_w$ uses $g_w<.334$, verified by $k_1^*/\alpha_w$ by substitution.
Put
\[
 P=10^{-8}\begin{pmatrix}
 -10&3034885&-1424366\\
 3034885&-8935073&2741154\\
 -1424366&2741154&-764203
 \end{pmatrix}, \qquad
 R=10^{-8}\begin{pmatrix}6447&2978208\\2978208&21709735\end{pmatrix}.
\]

Write $x=.971$ and denote the parameters of the first and weighted regressions by $A,g,g_w$. For a positive eigenvalue $c$ of $C$ put
\[
 l=A(1+g(1-c))/x,\quad m=1+g_w(1-c),\quad h=.093(.925-c)^2 .
\]
On this eigenspace $V_w=(l/m)V_s$. These identities are identities in the original start space, before taking signs. Both matrices and $L$ vanish on $\ker C$. In the first-height regression retain the last term in the decomposition with $u_*=.075$. It supplies at least $(h/c)\|V_s-xL\|^2$ on this eigenspace because $.89(.39136)(.51684)^2>.093$. We show that this dominates $P$ acting on $(L,V_s,V_w)$ there.

Let $p,q,r,s,t,u$ denote the upper triangle of $P$ in row order. Put $y=qm+rl$ and $z=sm^2+2tml+ul^2$. The difference has positive first diagonal $x^2h/c-p$; its determinant multiplied by $cm^2$ is
\[
 h(-x^2z-2xym-pm^2)+c(pz-y^2).
\]
To verify positivity, use the enclosures
\[
\begin{gathered}
 2.20611173472<A<2.20611173474,\\
 -.51684907839<g<-.51684907837,\\
 .33312547788<g_w<.33312547789
\end{gathered}
\]
by substitution. Increase $s$ by $10^{-19}$ in the determinant test only. At the eight endpoint choices all degree-four Bernstein coefficients of the displayed polynomial on each of the 64 equal cells are strictly positive. For fixed $c$, $l/m$ stays between its extreme corner values in an interval of length less than $10^{-9}$. Interpolate the two matrices at the extremes in this ratio. Only the bottom-right entry is quadratic. Undoing the interpolation costs at most $-u(10^{-9})^2<10^{-19}$ in this entry, covered by the increase in $s$. This proves the claim. Summing gives the form $P$ before reversal, or equivalently the sum of this form in the two signs.

In the two signs add $P$ to $M_\varepsilon$ and subtract $\varepsilon R$ on $(B_0,B_1)$, after the integration in Lemma~\ref{lem:height_temporal}. This is valid after summation since all entries of $R$ are nonnegative and both matrices $B_0,B_1$ and their reversals are positive semidefinite. The two lower blocks are positive definite and the Schur complements in sign order $-,+$ exceed $.00688,.00687$. Thus the two integrals with this credit supply $.00685a_1$, as claimed.
\end{proof}

\begin{lemma}[The remaining conditional mean]\label{lem:height_neighbor}
In Lemma~\ref{lem:height_combined} the joint mean terms and an additional edge projection give at least
\[
 1.343 b+5.155\|N+j'M\|^2+
 \frac{Q_d}2\|u_*+2P'm\|_{C_e}^2,
\]
where $j',P',Q_d$ obey the bounds stated there.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:tensor_means} to the three unprojected mean terms. In each two-step calculation use the mean completion of Lemma~\ref{lem:height_edge} with $\delta_s=0$. The first calculation has $\delta_K,\delta_k$ as in Lemma~\ref{lem:height_first_data}, and both vanish in the second. Thus $c_b$ in each case is just $V_2V'j_m^2/(V_2+V')$. In the weighted calculation use $\lambda_b$ and the data of Lemma~\ref{lem:height_weighted_data}. Specifically, write the mean contributions as
\[
 \mathcal A_i:=\frac{q_i}2\|u_*+2p_i m\|_{C_e}^2+d_i\|N+j_iM\|^2+c_i b.
\]
For $i=1,2$ use $q_i=q',q$, respectively, and the corresponding $p_i=p_m$, $d_i=V_2+V'$, $j_i=\widehat j$, $c_i=c_b$. These two contributions follow from the two mean squares in Lemmas~\ref{lem:height} and~\ref{lem:height_edge}. For the weighted calculation put $c_*:=.29140535$ and
\[
 \begin{gathered}
 q_3=4(1+\lambda_b)/3,\qquad
 p_3=\sqrt3(z\theta+\bar A_0 Z\lambda_b/4)/q_3,\\
 d_3=U+c_*,\qquad j_3=V'/(2d_3),\qquad c_3=V''-c_* .
 \end{gathered}
\]
Here $U,V',V''$ refer to Lemma~\ref{lem:mean_payment}. Indeed in Lemma~\ref{lem:collect} the mean completion with $q_3h_0$ has remainder exactly the first square, by $\|m\|_{C_e}^2=(b+g)/2$ and $\|u_*\|_{C_e}^2=2h_0$. In Lemma~\ref{lem:mean_payment}, before paying for the mixed term, retain the excess above $c_*(b-\|N\|^2)$. By expanding the square this excess is at least
\[
 (V''-c_*)b+(U+c_*)\|N+V'M/(2(U+c_*))\|^2 .
\]
These remainders have not entered either the degree or arrival test. In particular $(c_*-B_2)(b-u)$ remains available for the mixed Hermite term. Substitution of the three parameter sets, enclosing $\sqrt3$ between $1.732050807$ and $1.732050808$, gives the bounds of Lemma~\ref{lem:tensor_means}. Hence $.89\mathcal A_1+.11\mathcal A_2+.22\mathcal A_3$ dominates the sum of $.1820b+6.339\|N+j_*M\|^2$ with $.10313<j_*<.10319$ and the drift square stated in Lemma~\ref{lem:tensor_means}.

Use the notation of the common projection:
$\mathcal V=aT-b_{\rm col}S+cW+dD+\sum_j l_j\bar P_j$, where $b_{\rm col}$ is the coefficient column denoted there by $b$. Work in the inner product with matrix $\Gamma$. Project $d$ off
\[
 r,\ l_0,\ldots,l_{15},\ p_*,\ e,\ c
\]
and denote the residual by $v$. Here $p_*$ is the projected column $b_{\rm col}-c$ from the common first arrival, and $e$ is the residual of $a$ from the additional direction. All three previously used directions $r,p_*,e$ are retained without change. In particular, keeping the projection on $v$ makes no second use of any of their contributions. Put
\[
 x=-\frac{\langle v,a\rangle_\Gamma}{\langle v,d\rangle_\Gamma},\qquad
 y=-\frac{\langle v,b_{\rm col}\rangle_\Gamma}{\langle v,d\rangle_\Gamma}.
\]
For these parameters, rational elimination in the indicated order gives positive Gram pivots and
\[
 \frac{\langle v,d\rangle_\Gamma}{16}>1.33,\qquad
 .01231<x<.01232,\qquad .01122<y<.01123.
\]
Indeed one can project first off $r,l_0,\ldots,l_{15}$, subtract the two projections on $p_*,e$ using their squared norms $\langle p_*,b_{\rm col}-c\rangle_\Gamma,\langle e,a\rangle_\Gamma$, respectively, and finally project off the remaining component of $c$. Since $\langle v,d\rangle_\Gamma=\|v\|_\Gamma^2$, after reinstating the weight $.89$ the additional projection contributes at least
\[
 h\|D-xT+yS\|^2,\qquad h=.89\cdot1.33=1.1837 .
\]
There is no term in $W$ or the prefix predictors.

We have $T=U_0/(\sqrt3 t_0)$, $S=S_0-M$, $D=M_1-N$, where $M=M_0$. Write $b=\|M\|^2$, $u=\|N\|^2$ and $g=\langle M,N\rangle$. In the limit,
\[
 \|D\|^2=b-u,\qquad
 \langle S,D\rangle=-b-g,\qquad
 \langle T,D\rangle=D_T/\sqrt3 .
\]
The first identity follows by conditioning on the initial state. The second uses $\langle S_0,M_1\rangle=-b$ by reversal. For the last identity, the uncentered scalar drift has edge mean $\sqrt3(T-S_0)$ by exchangeability, while $\langle T,N\rangle=0$ by centering of the input given the starting state. Indeed the scalar drift paired with $M_1$ is $D_T+\sqrt3 b$, whereas $\langle S_0,M_1\rangle=-b$. Hence $\sqrt3\langle T,M_1\rangle=D_T+\sqrt3 b-\sqrt3 b=D_T$.

Retain the drift square of Lemma~\ref{lem:tensor_means}. In its notation put $Q=\sum Q_i=.9696247$ and $P=\sum Q_i p_i/Q>1.401$, using the lower bounds for the first column and the actual $p_i$. Thus in addition to the lower bound $.1820b+6.339\|N+j_*M\|^2$, where $.10313<j_*<.10319$, we retain
\[
 \frac Q2\|u_*+2Pm\|_{C_e}^2.
\]
By Lemma~\ref{lem:drift}, $D_T=\langle C_e(u_*+2Pm),m\rangle-P(b+g)$, since $\|m\|_{C_e}^2=(b+g)/2$. Drop the square of $-xT+yS$ in the expansion of the additional projection, and complete the retained square against its term $-2hxD_T/\sqrt3$. In addition to the shifted square with $Q_d=Q$ and $P':=P-hx/(\sqrt3Q)$, this gives at least
\[
 h(b-u)+
 (2h(xP/\sqrt3-y)-\frac{h^2x^2}{3Q})(b+g)
 \ge 1.1775 b-hu .
\]
The last inequality uses $0\le b+g\le2b$, the displayed bounds on $x,y,P$ and $\sqrt3<1.732050808$. Finally put $D_*=6.339$. Combining with the preceding mean estimate gives
\[
 (.1820+1.1775+D_*j_*^2-\frac{D_*^2j_*^2}{D_*-h})b+
 (D_*-h)\|N+j'M\|^2,\qquad
 j'=\frac{D_*j_*}{D_*-h}.
\]
Substitution gives the claimed bounds, since the coefficient of $b$ exceeds $1.343$ and $D_*-h=5.1553$. The bounds on $P'$ follow from those on $P$ in Lemma~\ref{lem:tensor_means} and on $x$ above.
\end{proof}

\begin{lemma}[The final edge projection]\label{lem:height_complement}
In Lemma~\ref{lem:height_combined} the remaining edge projection together with $.00685a_1$ gives at least $.000435-.00668b+.291\|Z\|^2-o(1)$, where
\[
 Z:=x_cT-(y_c-\delta)S+W+z_cD,\qquad \delta:=.00685/(2\cdot.291),
\]
with $.9044<x_c<.90442$, $.97381<y_c<.97382$ and $2.3332<z_c<2.3333$.
\end{lemma}
\begin{proof}
Denote the residual of $c$ after projecting away $r,l_0,\ldots,l_{15},p_*,e$ by $w$. Keeping the projection on $w$ is legitimate since the centered-neighbor-mean direction $v$ also projects away $c$. Use the same notation as in that argument. The resulting expression after reinstating the weight $.89$ is
\[
 \frac{.89} {16}\|w\|_\Gamma^2
 \| x_c T-y_c S+W+z_c D\|^2,\qquad
 (x_c,y_c,z_c)=
 \frac{(\langle w,a\rangle,\langle w,b_{\rm col}\rangle,\langle w,d\rangle)_\Gamma}{\|w\|_\Gamma^2}.
\]

The coefficient exceeds $.291$, and $.9044<x_c<.90442$, $.97381<y_c<.97382$, $2.3332<z_c<2.3333$ by projection. Reduce the coefficient to $.291$ and expand about $-\delta S$, retaining the square $.291\|Z\|^2$. Its pairing uses $\langle S,T\rangle=1$, $\|S\|^2=1-b$, $\langle S,W\rangle=a_1$, $\langle S,D\rangle=-b-g$. Since $b+g\ge0$, the remaining terms together with $.00685a_1$ from Lemma~\ref{lem:height_spectral} give at least
\[
 .00685(.06939-.97382 b)-\frac{.00685^2}{4\cdot.291}
 \ge .000435-.00668 b .
\]
\end{proof}

\subsection{The finite comparison}

\begin{lemma}[The finite comparison]\label{lem:finite_comparison}
In the setting of Lemma~\ref{lem:directions}, suppose the maximum
degree is below $2E^{H-1}$, the size bounds in Theorem~\ref{thm:lower}
hold and the loop probability tends to zero. If $T_0\ge C$ and
$G\le\Delta_0$, then $\alpha>1$
and the corrected gain of Lemma~\ref{lem:tensor_restore} satisfies
$\widehat G>0.231085$.
\end{lemma}
\begin{proof}
We form two direct sums of positive semidefinite matrices. Treat a scalar inequality as a block of
order one, taking the larger side minus the smaller. For a bound
$x^2\le ab$ with $a,b\ge0$ use the two by two matrix with diagonal
$a,b$ and off-diagonal $x$.

First take $\mathcal M,\mathcal R,\mathcal T_4,\ldots,\mathcal T_8$
of Lemmas~\ref{lem:vertex_moments} and~\ref{lem:terminal_test},
using $I_*$ throughout and the enlarged $\mathcal T_4$ of
Lemma~\ref{lem:class_projection}. Use also the projected matrix of
that lemma, the two by two matrix of Lemma~\ref{lem:incoming}
and the scalar inequality for $\sigma_*$ in Lemma~\ref{lem:class_entropy}.
Use also
\[
 (m_{i+j})_{0\le i,j\le4},\qquad
 (m_{i+j}-m_{i+j+2})_{0\le i,j\le3}.
\]
The second is positive semidefinite since the negative of the
reversible vertex transition is a self-adjoint contraction.

Take both constraints on $\kappa,\xi$, both bounds on
$\ell$ and both lower comparisons in Lemma~\ref{lem:edge_cost}.
Use the bounds on $I+J$, $4(2p+c)/3$ and $4(I+p+c)/3$ in
Lemma~\ref{lem:two_means}. Include the enlarged $D_\pm$ of
Lemma~\ref{lem:first_move}, $I\ge0$, $p+3+6\beta-I_*\ge0$, and
\[
 \operatorname{diag}(3J/4,s_T),\qquad 3J/4-v_V,\qquad
 \mathcal V,\qquad
 \begin{pmatrix}w-f&z\\ z&3J/4\end{pmatrix}.
\]
The last matrix follows from Lemmas~\ref{lem:edge_products}
and~\ref{lem:fourth}. Include the scalar fourth moment inequality
of Lemma~\ref{lem:fourth}. Use the joint matrix with blocks $K,N,D$,
$C-D$, the seven $Q$ tests omitting the rows and columns at $i=1$,
and the six $R$ tests for $j=2,\ldots,7$ in Lemma~\ref{lem:project_walk}.

Use both bounds on $y_*^T$ in Lemma~\ref{lem:split_score}.
For each of its $25$ intervals use the following $23$ blocks:
the two bounds on $s_i-x_i$, both bounds on $\ell_i$, the identity
for $t_i$ in both directions, the upper bound on $e_i^P$, both
bounds on $m_i^T$, the bound on $\ell_i^2$, the lower bounds on
$e_i^P-y_i,v(s_i-x_i)$, the six-vector Gram matrix, the bounds
on $w_i^2,z_i^2$, the upper bounds on $f_i,p_{0i}$, the four
weighted square inequalities and both lower bounds on $G_i^+$.
Include the comparison with $\sum_i G_i^+$.
Finally impose the sums of the restricted quantities with targets
\begin{gather*}
 1,w,m_0,z,p_0,v_V,v_P,\sqrt3(\beta+\ell),f,p,a_x,\sqrt3\beta,\\
 c+p/2-a_++a_x/2-y_*^T,s,s_T,s_P,y_*^T,\ell ,
\end{gather*}
respectively for the mass, the pairings of
$(M,M),(M,P),(M,V),(P,P),(V,V),(V,P),(S,P)$, the fourth moment,
the pairings of $X$ with $X,P,S,V$, those of $T$ with $M,T,P,X$,
and the loss. Allow error $10^{-8}$ in both directions for each sum.

Replace explicit $\sqrt3,v,4/\sqrt3$ in these blocks by
$1.732050808,0.866025404,2.309401077$, respectively. In particular
use the last number in $q_*$. Add $10^{-8}$ to the diagonals of
the enlarged $D_\pm$, of $\mathcal V$, and of the restricted Gram
matrices except for the $V$ diagonal. Relax both bounds on $m_i^T$
and the lower bound on $v(s_i-x_i)$ by $10^{-8}$.
Indeed each coefficient error is below $5\cdot10^{-10}$ by
squaring. We have $w,b_0,\ell,|\beta+\ell|\le1$ with $b_0$ as
in Lemma~\ref{lem:first_move}, $|q_1|\le\sqrt{3H/4}<2.4$ and
$|s_i|\le u\nu_i$. Thus each absolute row sum of the error is
below $10^{-8}$, the restricted $V$ row is unchanged, and the
same tolerance covers each scalar error, including the sums.

Substitute $w=4W/3$, $\beta=\alpha-1$, $\Psi=G/B-\xi$ and the
other affine identities. Take as variables
$G,I,J,W,\alpha,c,\ell,p,m_0,p_0,d_0,m',r_0,z,\xi,s,s_P$,
$m_2,\ldots,m_{10}$, $u_j,l_j$ for $2\le j\le9$ and $f_j,q_j$
for $1\le j\le8$. Here $m_0$ is the action pairing. Add
$\kappa,f,I_*,b_c,b_d,t_s,\sigma_*,\bar c_\perp,y_*^T$, the $16$ free entries against
$Y$ before appending $T_*$, the $19$ free entries against $T_*$
and $129$ variables from Lemma~\ref{lem:project_walk}.
For the latter use the ten free diagonal-block entries of $D$,
$E_{i0,j}$ for $1\le i\le j\le7$ except $(1,1)$, and
$E_{it,j}$ for $t=1,2$ and $1\le i<j\le7$.
Use $A_{it,j}$ for $0\le t\le2$, $2\le i<j\le7$,
and $s_3,\ldots,s_7$ there. For each interval use the
$18$ quantities in the sum test except $[X,P]_i=-\sqrt3 s_i$,
and $G_i^+$, keeping $t_i$ as a variable. Keep $G_i^+$
subject only to the indicated inequalities in place of their
maximum definition.

For the twelve groups of Lemma~\ref{lem:paired_lengths} impose
reversal by substitution. Include $C^{ij}$ for $i\le j$, and
for each ordered cell use both bounds on $C_{11}$, the three
upper bounds on $C_{44},C_{24},-C_{48}$ and the three identities.
Use the $21$ sum identities for each forward group and the four
global sums in that proof. Use $v=0.866025404$, including its
square in the identity for $C_{22}$. Add $10^{-8}$ to the three
upper bounds and allow $10^{-8}$ in each direction for each
identity except reversal, using the restricted Gram entries
before adding diagonal tolerances. Indeed $|\Delta v|<3\cdot10^{-10}$,
$|a_0|,C_{22}\le1$, and the coefficients of $\sqrt3,v$ in
the restricted products have total absolute value at most one
each in a group. This gives $12\cdot25+66\cdot45=3270$ variables,
$78$ blocks of order nine and $144\cdot11+12\cdot42+8=2096$
scalar blocks.

Use both matrices of Lemma~\ref{lem:group_sign} for $i\le j$
and its twelve scalar bounds. Reversal in $K^{ij}$ exchanges
the two pairs. This adds $12\cdot6+66\cdot10=732$ variables.
For each ordered pair use $t_{ij},u_{ij}$ and the four blocks of
Lemma~\ref{lem:group_squared}, imposing both sums for each
forward group in both directions without error. This adds
$288$ variables and $624$ blocks.

For each ordered cell include both directions of the two equations
in Lemma~\ref{lem:predictable_pairs}, with the stated tolerance.
Include the four by four matrix of Lemma~\ref{lem:score_joint}.
For Lemma~\ref{lem:cell_tangent} take the enlarged moment matrix,
the scalar for each unordered pair and the three tangent inequalities
per ordered pair. Add the forward restrictions of
Lemma~\ref{lem:forward_cell}.

Use all the tests of Lemmas~\ref{lem:joint_projections}
and~\ref{lem:middle}, and the two extensions of
Lemma~\ref{lem:sign_column}. Enlarge the first extension to order
$45$ as in Lemmas~\ref{lem:lag} and~\ref{lem:before_multiplier}.
Include the matrices of orders $89,38,51,51$ of those lemmas and
Lemma~\ref{lem:adjacent_means}, respectively.
Include both directions of the fifteen identities in
Lemma~\ref{lem:two_coordinates}, the five delayed moment identities
and the two moment matrices of orders four and three in
Lemma~\ref{lem:delayed}. Include the two conditional matrices of
Lemma~\ref{lem:second_move}, using also its enlargement of $\mathcal R$.
Use the six identities of Lemma~\ref{lem:projected_powers}, the
order-seven matrix of Lemma~\ref{lem:delayed}, and the five
identities of Lemma~\ref{lem:sign_identity}. Each identity gives
two scalar inequalities. Finally use the three matrices of
Lemma~\ref{lem:split_terminal} and the common matrix in
Lemmas~\ref{lem:common_diagonal}--\ref{lem:innovations} extended to
order $35$ by Lemma~\ref{lem:successive_prefix}, the upper bound on $y$, and the order-five matrix of
Lemma~\ref{lem:first_edge}. Use the five additional variables
$q,d'_F,d'_L,b_+,b_-$ of Lemma~\ref{lem:both_outputs}.
For each sign in turn include $a_*/2\mp q$ and the enlarged
matrix of that lemma with the two further rows of
Lemma~\ref{lem:successive_prefix}. After simplifying products of $\sqrt3$,
replace each remaining $\sqrt3$ in these two matrices by
$1.732050807568877$ and add $10^{-11}$ to every diagonal.
Indeed the error in the radical is below $10^{-15}$ by squaring.
The affected terms are $v(z+m'+m_0/2+s)$, $v(m_0\pm m')$
and $v(b_c\pm b_d)$, where $v=\sqrt3/2$. Each error is less
than $10^{-13}$ by Lemma~\ref{lem:finite_test}. Next append
$a_*/4-a'$ from Lemma~\ref{lem:reverse_prefix}, using its seven
extra variables $a',r_2,r_3,r_{14},\ldots,r_{17}$.
Then use the two matrices of order three of
Lemma~\ref{lem:successive_prefix}. Take $s_3,s_4,s_5$, the four new
pairings with $P$, the two primed pairings for $C_1$, all four
drift and prediction pairings for $C_2$ and its reversal, and
the four free entries against rows $14$ through $17$.
Include the scalar bound of Lemma~\ref{lem:incoming_output}, both directions
of the identity for $B_0$ in Lemma~\ref{lem:incoming_frame} and its matrix
extended to order $36$ by Lemma~\ref{lem:incoming_output}. These two
lemmas introduce ten and twenty-four variables, respectively.
Use the successive extensions in Lemmas~\ref{lem:averaged_sign},
\ref{lem:next_mean}, \ref{lem:past_projection} and~\ref{lem:frame_means},
with $97,266,28,58$ new variables, respectively, retaining the
matrix of order $91$. Follow it by both signs of each equality
in Lemma~\ref{lem:frame_means}, in the indicated order, and the
matrix of order $11$ in Lemma~\ref{lem:scalar_compression}.
All free entries in these
tests are shared whenever the same pairing occurs.

For the first system take $\mathcal G_m=0$ in
Lemma~\ref{lem:height_separate} and keep the three bounds
in Lemma~\ref{lem:two_means}. Use the same three left sides
with the joint bound of Lemma~\ref{lem:height_joint} before
the correction. More precisely, put $\tau_2:=0.59190882$ and use
\begin{align*}
 h_j&:=3+(H-1-5.82725028+2(\Delta_0-G))/\tau_2\\
 &\quad-(1/\tau_2-1)G/B+(4-6.82725028/\tau_2)\kappa
                +(1/\tau_2-1)\xi .
\end{align*}
Indeed $a(T_0-C)\le\Delta_0-G$ by Lemma~\ref{lem:tensor_restore}.
Multiply the inequality of Lemma~\ref{lem:height_joint} by $a$,
add $\sigma$ and substitute $ad=H_1-3a-\sigma$ and
$\sigma\ge\kappa+G/B-\xi$ as in Lemma~\ref{lem:two_means}.
This gives $H_1\le h_j$ without a sign condition on $\kappa$. Include
the twenty-five unit scalars of Lemma~\ref{lem:interval_comparison}
and $1-\alpha$. By Lemma~\ref{lem:finite_test} this excludes
$\alpha\le1$. Thus the corrected bounds now apply.

In the second system take the separate mean correction in
Lemma~\ref{lem:height_separate}. Replace the joint bound by the
blended bound of Lemma~\ref{lem:tensor_blend}, with weight
$0.11$ and the transfer of Lemma~\ref{lem:tensor_transfer}.
In particular, use $2(\Delta_0-\widehat G)$ in its joint term,
retaining $G$ in the bound on $\sigma$. Use the twenty-five
restricted comparisons of Lemma~\ref{lem:interval_comparison}
instead of the unit scalars. If $\widehat G\le0.231085$, we may
append $0.231085-\widehat G$. Lemma~\ref{lem:finite_test}
again gives a contradiction.
\end{proof}

\begin{lemma}[The two finite tests]\label{lem:finite_test}
For each of the two systems defined in the proof of
Lemma~\ref{lem:finite_comparison}, write the
direct sum of the $5164$ blocks of total order $9271$ as
$A_0+\sum_{i=1}^{6470} x_iA_i$. Under $G\le0.231085$, the
limiting moments have $|x_i|\le10$. Neither direct sum can be
positive semidefinite on this box.
\end{lemma}
\begin{proof}
The zero comparator gives $G\ge-4.75\beta$, with $-0.43<\beta<0.155$ since Lemma~\ref{lem:directions} gives
\[
 \sqrt3/2-1/(2\sqrt3)\le\alpha
 \le\E[\sum_j\Delta(h_j+\|P_j\|/\sqrt3)]\le2/\sqrt3 .
\]
The last step uses $h_j^2+\|P_j\|^2=1$ and Cauchy--Schwarz.
Thus $|\kappa|<0.68$ and $|\xi|<6.1$. The divergence calculation of
Lemma~\ref{lem:two_means} yields
\[
 \frac43p\le\frac43(2p+c)\le H-3-8\beta-\Psi
 \le H-3+(-8+4.75/B)\beta+(A/B)(2\beta+\beta^2)<9 .
\]
Indeed $c\ge-p$, and the last quadratic is convex for every $9.35\le A\le11.55$;
use $A=9.35$ at $-0.43$ and $A=11.55$ at $0.155$. In particular $p<7$. Also
$I,J,I_*\le H<8$ and $v_V\le3J/4$. Apart from the weighted walk products, all the actual Gram entries, including
restricted moments, projected entries and the group matrices, have absolute value
at most eight by Cauchy--Schwarz: the underlying vectors have squared norms at
most eight. The weighted walk products are bounded by $4H/3<10$ by Lemma~\ref{lem:joint_projections}. For the auxiliary vectors of Lemma~\ref{lem:project_walk} use the
stated bound $4b/3\le1$. The masses, fourth moments, action losses and raw
correlations are bounded by one in magnitude, $d_0\le1$, and $0\le\sigma_*\le H$.
For the additional entries in Lemmas~\ref{lem:both_outputs}--\ref{lem:successive_prefix}
use $a_*\le W\le3/4$ and Cauchy--Schwarz.
Take the actual positive parts for $G_i^+$; each is bounded above by their sum, at
most the left-hand side $F$ in Lemma~\ref{lem:split_score}. Dropping negative
terms shows
\[
 F\le0.231085+4.75(0.155)+23.45(0.134)+|e-7|vu(0.134)<5.
\]

For the computer-assisted calculation write $Y:=\bigoplus_b P_b/10^{14}$
with symmetric integer matrices of the indicated orders. Put
\[
 r_i:=\tr[Y A_i]\quad(0\le i\le6470),\qquad
 R:=\sum_{i=1}^{6470}|r_i|.
\]
For each system it suffices to find $Y\succ0$ with $r_0+10R<-0.00056701$.
To reproduce the calculation add one common scalar slack to the
three separate height bounds, the three joint bounds and the last
scalar. Minimize this slack and use the dual block multipliers.
In upper triangular coordinates multiply off-diagonal entries by
$\sqrt2$ for the trace inner product and undo this scaling before
rounding. Multiply the multipliers by $10^{14}$, round to the nearest
integer and add the block order to each diagonal. If the pivot test
below fails, add successive multiples $1,10,100,\ldots$ of the identity
to that block until the test passes. Recompute all traces after these
changes. The only tests required are the following rational ones.

For each block record the first diagonal entry $a$, let $u$ be the
rest of the first column and replace the remaining matrix $D$ by
$D-uu^\top/a$. Repeat to exhaustion. In each system all $9271$
pivots are positive. Summing the diagonal products once and the
upper off-diagonal products twice gives, respectively,
\begin{align*}
 r_0&<-0.001188149,& R&<0.000000557,\\
 r_0&<-0.000567647,& R&<0.000000063 .
\end{align*}
Equivalently, one can search the finite box
$|P_{b,ij}|\le10000\cdot10^{14}$ for blocks satisfying these pivot
and trace tests. In both cases $Y\succ0$, whereas
\[
 \tr[Y(A_0+\sum_i x_iA_i)]\le r_0+10R<-0.00056701 .
\]
This is impossible for a positive semidefinite direct sum.
\end{proof}

\bibliographystyle{alpha}
\bibliography{ref}

\section*{Acknowledgments and AI Disclosure}

The author would like to thank Eleanor M. Song and Lichen Zhang for very helpful discussions.

The first version of this paper was obtained by September 28, 2026 \cite{son26}. The author learned of this problem from Victor Reis while visiting Microsoft Research Redmond in August 2026. The AI tools used for the first version to improve the exponent from 0.195 to 0.167 were Codex 5.6, ChatGPT 5.6, and Fable 5. This improvement took many days and a large number of prompts each day. Progress then stalled at 0.167 for several days. After Codex 6 Astra and ChatGPT 6 Pro were released, the author immediately used these tools to break the 1/6 barrier and achieve the current bound. Getting below 1/6 with the new models took only one or two prompts. The title of the first version of this paper was suggested by Victor Reis. 

This is the 2nd version of this paper. In early November 2026, the author already obtained the result with 0.14. The AI tools are being used to obtain 0.14 result is Astra 6.0. The current result is obtained by December 14, 2026. The AI tools being used to improve from 0.14 to current bound 0.136 is Astra 6.3. 

All of the proofs have been carefully verified by the author and different AI models. All of the proofs have been carefully rewritten by the author. The author takes full responsibility for the correctness of the proofs in this work.

\end{document}